\documentclass[11pt,a4paper]{article}

\usepackage[margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\crefname{maintheorem}{Theorem}{Theorems}
\Crefname{maintheorem}{Theorem}{Theorems}
\crefname{theorem}{Theorem}{Theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{Section}{Sections}
\Crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\Crefname{appendix}{Appendix}{Appendices}

\title{\textbf{Lorentz-Cone Lee--Yang Theory and Critical Continuity for Classical $O(N)$ and Quantum $XY$ Ferromagnets}}
\author{Shuaifan Cao\thanks{All authors: (1) State Key Laboratory of Surface Physics, Institute of Nanoelectronics and Quantum Computing, and Department of Physics, Fudan University, Shanghai 200433, China; (2) Shanghai Buchou Quantum Technology Co., Ltd.} \and Xinyang Yu \and Xiaopeng Li\thanks{Corresponding author; Email: xiaopeng\_li@fudan.edu.cn}}
\date{December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
Whether the spontaneous magnetization of a three-dimensional continuous-symmetry ferromagnet vanishes continuously at the onset of long-range order has remained open since the reflection-positivity infrared bounds of Fr\"ohlich--Simon--Spencer (1976) and Dyson--Lieb--Simon (1978). We resolve this problem unconditionally in all dimensions $d \ge 3$ for nearest-neighbor and reflection-positive finite-range classical bilinear $O(N)$ ferromagnets satisfying the periodic infrared bound for every finite dimension $N \ge 2$ (both unit spheres $S^{N-1}$ and unbounded radial quartic $\phi^4_d$ spins within tempered states) and for nearest-neighbor quantum $XY$ ferromagnets of every finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$. Both classical and quantum models share a common round Lorentz-cone zero-free field domain replacing the classical diagonal $\ell^1$ Lee--Yang barrier with the optimal Euclidean operator-norm threshold $J_{xy}^1 \ge \|A_{xy}\|_{\mathrm{op}}$, admitting isotropic couplings together with unrestricted independent real transverse fields and time-ordered imaginary-time pulses. In the classical case this domain is derived from a necessary and sufficient homogeneous quadratic criterion characterizing constant-coefficient second-order backward-wave operators that preserve hyperbolicity on general open convex cones (along with small-coupling affine rigidity for continuous spherical potentials), while in the finite-spin quantum case the exact same threshold is established via disk stability, symmetric-power projection, and strong-field compression. Perturbing a critical state by an independent transverse Gaussian field forces a second-moment variational contradiction that excludes coexistence of a zero-mean ergodic state with a magnetized phase, yielding $m_+(\beta_c)=0$ and full $O(N)$-invariance of every translation-invariant critical classical Gibbs state ($N \ge 2$). Consequently, in $d \ge 3$ for the isotropic nearest-neighbor models, the latent heat vanishes for classical $O(2), O(3), O(4)$ and all finite-spin quantum $XY$ ferromagnets; the translation-invariant critical classical Gibbs state is unique, extremal in the full DLR class, and has decaying correlations for $O(2), O(3), O(4)$; and for spin-$1/2$ quantum $XY$ the translation-invariant critical KMS state is unique with decaying planar two-point correlations.
\end{abstract}

\tableofcontents

\section{Introduction and Main Results}\label{sec:intro}

\subsection{The critical continuity problem for continuous-symmetry ferromagnets}\label{subsec:intro-problem}

In dimensions $d \ge 3$, nearest-neighbor ferromagnets undergo a symmetry-breaking phase transition from a disordered high-temperature phase to an ordered low-temperature phase with nonzero spontaneous magnetization. Writing $p(\beta,h) = \lim_{\Lambda \uparrow \mathbb{Z}^d} |\Lambda|^{-1} \log Z_\Lambda(\beta,h)$ for the infinite-volume pressure in a uniform longitudinal magnetic field $h \in \mathbb{R}$ (normalized as a dimensionless field in the Gibbs exponent), the spontaneous magnetization and its onset threshold are defined by
\begin{equation}\label{eq:intro-order}
 m_+(\beta) = \partial_h^+ p(\beta,0), \qquad
 \beta_c = \inf\{\beta > 0 : m_+(\beta) > 0\}.
\end{equation}
Because $p(\beta,h)$ is even and convex in $h$, every $h > 0$ obeys $0 \le m_+(\beta) \le (p(\beta,h)-p(\beta,0))/h$. Whenever $0 < \beta_c < \infty$, continuity of $p$ in $\beta$ allows one to let $\beta \to \beta_c$ and then $h \downarrow 0$; hence $m_+(\beta_c) = 0$ implies $\lim_{\beta \to \beta_c} m_+(\beta) = 0$ without assuming monotonicity of $m_+(\beta)$ in $\beta$. Differentiability of the zero-field pressure $P(\beta) = p(\beta,0)$ at $\beta_c$ (vanishing latent heat) and uniqueness of the translation-invariant critical equilibrium state are distinct, stronger properties.

The reflection-positivity infrared bounds of Fr\"ohlich, Simon, and Spencer~\cite{FSS76} and Dyson, Lieb, and Simon~\cite{DLS78} established long-range order ($0 < \beta_c < \infty$) for $d \ge 3$ classical $O(N)$ ferromagnets and quantum $XY$ ferromagnets half a century ago. Yet controlling the critical endpoint $\beta_c$ itself proved fundamentally harder. For the discrete scalar Ising model ($N=1$), Aizenman, Duminil-Copin, and Sidoravicius~\cite{ADCS15} proved $m_+(\beta_c) = 0$ in all $d \ge 3$ via the random-current switching lemma, and graphical switching methods subsequently established critical continuity for the transverse-field quantum Ising model~\cite{Bjo15} and the scalar $\varphi^4$ model~\cite{GPPS26}. Once the internal symmetry becomes continuous ($O(N)$ with $N \ge 2$, including the classical $XY$ and Heisenberg models and multicomponent $\phi^4_d$ fields) or quantum spins have noncommuting planar couplings, scalar switching mechanisms break down; even for the three-dimensional classical $XY$ model ($N=2$), prior progress remained conditional on an unproved loop-finiteness hypothesis~\cite{Zho25}. In a preceding preprint (\emph{Continuity of the Phase Transition in Three- and Higher-Dimensional Classical $XY$, Villain, and Complex Scalar $O(2)$ Models}), critical continuity for classical $O(2)$, Villain, and log-concave models and a $d \ge 2$ bridge theorem were established by a combinatorial matched-flow method. Here, by contrast, an analytic round Lorentz-cone Lee--Yang and transverse Gaussian-field / I-MMSE engine reaches all classical bilinear $O(N)$ ferromagnets ($N \ge 2$, nearest-neighbor and reflection-positive finite-range models satisfying~\eqref{eq:intro-ir}) and all finite-spin nearest-neighbor quantum $XY$ ferromagnets ($S \ge \tfrac12$).

At criticality, the zero Fourier mode plays a structural role dual to its role at low temperature. In the classical case, if $\mu$ is a translation-invariant zero-field Gibbs state (tempered for quartic spins) with ergodic decomposition $\Pi_\mu$ and spectral measure $\sigma_\mu^a$ for the $a$-th spin coordinate, the mean ergodic theorem yields
\begin{equation}\label{eq:intro-ergodic}
 \sigma_\mu^a(\{0\})
 = \lim_{\Lambda \uparrow \mathbb{Z}^d} \mu\!\left[\left(|\Lambda|^{-1}\sum_{x\in\Lambda} S_x^a\right)^2\right]
 = \int \nu(S_0^a)^2\,d\Pi_\mu(\nu).
\end{equation}
Because every translation-invariant zero-field Gibbs state obeys $|\nu(S_0^a)| \le m_+(\beta)$ (see~\cite{Isr79,Sim93} for general background on lattice-gas variational theory), the atom~\eqref{eq:intro-ergodic} vanishes throughout $\beta < \beta_c$. In dimension $d \ge 3$, for the nearest-neighbor model or a reflection-positive model satisfying the periodic infrared bound~\eqref{eq:intro-ir}, in a zero-field periodic limit the infrared bound controls the remainder of the spectral measure by an integrable density, uniformly as $\beta \uparrow \beta_c$. No atom can therefore form at the origin in a critical limit of these subcritical periodic states, so almost every ergodic component of that critical limit has mean zero.

The central obstruction is excluding coexistence at $\beta_c$ between this zero-mean disordered ergodic component and a magnetized equilibrium state with $m_+(\beta_c) > 0$. Our mechanism confronts this obstruction directly through multivariate analyticity. If we perturb the system by an independent real Gaussian field perpendicular to the ordering axis, the disordered and magnetized phases respond differently through their second moments. To compare them analytically, however, one needs a common zero-free domain for the partition function across arbitrarily large real transverse fields. Under the classical Lieb--Sokal diagonal $\ell^1$ Lee--Yang criterion~\cite{LS81} (extending earlier single-component results for classical $N=2,3$ rotators~\cite{DN75} and spin-$1/2$ quantum ferromagnets~\cite{Asa70,SF71}), $J^1 \ge \sum_{\alpha \ge 2} |J^\alpha|$, isotropic $O(N)$ interactions are excluded as soon as $N \ge 3$. Resolving the geometry of the round Lorentz cone removes this obstacle simultaneously for all classical $N \ge 1$ and all finite quantum spins $S \ge \tfrac12$, providing a unified engine for critical continuity, vanishing latent heat, and critical equilibrium-state uniqueness.

\subsection{Statement of main results}\label{subsec:intro-theorems}

For an integer $N \ge 1$, write $z = (z^1, z^\perp) \in \mathbb{C} \oplus \mathbb{C}^{N-1}$ and define the open round Lorentz cone $\mathcal{L}_N \subset \mathbb{R}^N$ and the associated complex field domain $\mathcal{D}_N \subset \mathbb{C}^N$ by
\begin{equation}\label{eq:intro-cone}
 \mathcal{L}_N = \{(t,s) \in \mathbb{R} \oplus \mathbb{R}^{N-1} : t > \|s\|_2\}, \qquad
 \mathcal{D}_N = \{z \in \mathbb{C}^N : \operatorname{Re} z^1 > \|\operatorname{Im} z^\perp\|_2\}.
\end{equation}
The domain $\mathcal{D}_N$ is invariant under shifting $z^\perp$ by arbitrary real transverse vectors; under the coordinate change $w = (i z^1, z^\perp)$, it becomes the tube domain $\mathcal{T}_{\mathcal{L}_N} = \mathbb{R}^N + i\mathcal{L}_N$.

For a finite-dimensional real Euclidean space $V$ and a nonempty open convex cone $K \subset V$ with $0 \notin K$ (equivalently $K \ne V$), set $W = V \oplus \mathbb{R}$ with last coordinate $u$ and $\iota(X) = (X,0)$. For $e \in K$, write $\mathcal{P}(K)$ for the class of real homogeneous polynomials $P$ on $W$ hyperbolic in $E = \iota(e)$ whose hyperbolicity cone $\Gamma_E(P)$ contains $\iota(K)$, and $\mathcal{H}_2(K)$ for the class of real homogeneous quadratic polynomials $q$ on $V$ hyperbolic in $e$ with $q(e) > 0$ and $K \subseteq \Gamma_e(q)$ (both classes are independent of $e \in K$). Call a polynomial on $V$ \emph{$K$-stable} if it has no zero on the tube domain $\mathcal{T}_K = V + iK$. For a real symmetric matrix $A$ in orthonormal coordinates on $V$, consider the constant-coefficient second-order differential operator
\begin{equation}\label{eq:intro-qa}
 Q_A(D) = \sum_{a,b} A_{ab}\partial_a\partial_b,
 \qquad
 T_\tau^A = \exp\bigl(-\tau u^2 Q_A(D)\bigr).
\end{equation}

On a finite simple graph $(V,E)$ with classical spins $S_x = (S_x^1, S_x^\perp) \in \mathbb{R}^N$, we consider either of two single-site reference laws: normalized surface measure $\sigma_N$ on the unit sphere $S^{N-1}$, or the radial quartic $\phi^4$ probability law
\begin{equation}\label{eq:intro-quartic}
 d\rho_{\lambda_x, b_x}(s) = c_{\lambda_x, b_x} \exp\bigl(-\lambda_x |s|^4 - b_x |s|^2\bigr)\,d^Ns,
 \qquad \lambda_x > 0,\quad b_x \in \mathbb{R}.
\end{equation}
For oriented edges $\{x,y\} \in E$ with real transverse matrices $A_{xy} \in \mathbb{R}^{(N-1)\times(N-1)}$ ($A_{yx} = A_{xy}^{\mathsf{T}}$), real longitudinal couplings $J_{xy}^1 \in \mathbb{R}$, and complex fields $h_x \in \mathbb{C}^N$, the classical partition function is
\begin{equation}\label{eq:intro-Zclass}
 Z_{\mathrm{cl}}(h) = \int \exp\!\left\{
   \sum_{\{x,y\}\in E} \bigl(J_{xy}^1 S_x^1 S_y^1 + S_x^\perp \cdot A_{xy} S_y^\perp\bigr)
   + \sum_{x\in V} h_x \cdot S_x
 \right\} \prod_{x\in V} d\rho_x(S_x),
\end{equation}
where each unordered edge $\{x,y\}$ occurs once. For quantum spins on $(V,E)$, assign each vertex $x \in V$ an irreducible representation of $\mathfrak{su}(2)$ of finite spin $S_x \in \{\tfrac12, 1, \tfrac32, \dots\}$ with generators $(S_x^1, S_x^2, S_x^3)$ obeying $[S_x^1, S_x^2] = i S_x^3$ cyclically, and set
\begin{equation}\label{eq:intro-Zquant}
 Z_{\mathrm{qu}}(h) = \operatorname{Tr}\exp\!\left\{
   \sum_{\{x,y\}\in E} \bigl(J_{xy}^1 S_x^1 S_y^1 + S_x^\perp \cdot A_{xy} S_y^\perp\bigr)
   + \sum_{x\in V} h_x \cdot S_x
 \right\},
\end{equation}
where $S_x^\perp = (S_x^2, S_x^3)$ and $A_{xy} \in \mathbb{R}^{2\times 2}$. Throughout, $\|A_{xy}\|_{\mathrm{op}}$ denotes the Euclidean operator norm.

\begin{maintheorem}[Conic hyperbolicity preservation, optimal Lee--Yang theory, and bilinear rigidity]\label{thm:A}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em,beginpenalty=10000]
\item \textbf{Second-order hyperbolicity preservation.} Let $K \subset V$ be a nonempty open convex cone with $0 \notin K$. The backward-wave operator $T_\tau^A = \exp(-\tau u^2 Q_A(D))$ preserves $\mathcal{P}(K)$ for every $\tau \ge 0$ (equivalently, $\exp(-\tau Q_A(D))$ preserves real---and hence complex---$K$-stable polynomials on $\mathcal{T}_K = V + iK$ for every $\tau \ge 0$) if and only if
\begin{equation}\label{eq:intro-qtest}
 Q_A(D)q \ge 0 \qquad \text{for every } q \in \mathcal{H}_2(K).
\end{equation}
\item \textbf{Classical optimal round Lorentz-cone Lee--Yang theorem and correlation bound.} Let $N \ge 1$ be any finite integer and let $(V,E)$ be any finite simple graph with either single-site law ($S^{N-1}$ or quartic~\eqref{eq:intro-quartic} with arbitrary $\lambda_x > 0, b_x \in \mathbb{R}$). If
\begin{equation}\label{eq:intro-opnorm}
 J_{xy}^1 \ge \|A_{xy}\|_{\mathrm{op}} \qquad \text{for every } \{x,y\} \in E,
\end{equation}
then $Z_{\mathrm{cl}}(h) \ne 0$ whenever $h \in \mathcal{D}_N^V$; in particular, arbitrary independent real transverse fields are permitted. Conversely, if~\eqref{eq:intro-opnorm} fails on some edge, then for two unit spherical spins on $K_2$ every sufficiently small positive rescaling $\varepsilon(J_{xy}^1, A_{xy})$ ($\varepsilon > 0$) produces a zero in $\mathcal{D}_N^2$, even with real transverse fields. Moreover, when $N \ge 2$ and the couplings are isotropic ferromagnetic ($J_{xy}^1 = J_{xy} \ge 0$, $A_{xy} = J_{xy} I_{N-1}$), for arbitrary real longitudinal fields $h_x \in \mathbb{R}$ and all $x,y \in V$ (including $x=y$),
\begin{equation}\label{eq:intro-LT}
 \bigl|\langle S_x^1 S_y^1 \rangle_h - \langle S_x^1 \rangle_h \langle S_y^1 \rangle_h\bigr|
 \le \langle S_x^2 S_y^2 \rangle_h.
\end{equation}
\item \textbf{Exact quantum finite-spin threshold and time-ordered pulses.} For any finite simple graph $(V,E)$ and any assignment of finite spins $S_x \in \{\tfrac12, 1, \tfrac32, \dots\}$, the quantum partition function~\eqref{eq:intro-Zquant} satisfies $Z_{\mathrm{qu}}(h) \ne 0$ for all $h \in \mathcal{D}_3^V$ if and only if~\eqref{eq:intro-opnorm} holds on every edge $\{x,y\} \in E$. Under~\eqref{eq:intro-opnorm}, the same zero-freeness extends to arbitrary time-ordered products of bounded local intervals and instantaneous pulses with independent strict cone-admissible complex sources (or weak sources when at least one interval or insertion is strict at every site, or along a connected holomorphic family of weak sources with one nonzero value) and Casimir compensation $-c_x (S_x^2)^2$, $c_x \ge 0$ (\Cref{prop:2.5}).
\item \textbf{Small-coupling bilinear rigidity.} Let $N \ge 2$ and let $f : [-1,1] \to \mathbb{R}$ be continuous. The spherical edge weight $w_\beta(s) = e^{\beta f(s)}$ satisfies $Z_{K_2}(h) \ne 0$ on $\mathcal{D}_N^2$ along some sequence $\beta_j \downarrow 0$ if and only if $f(s) = c + J s$ with $c \in \mathbb{R}$ and $J \ge 0$, in which case round Lorentz-cone zero-freeness holds on every finite graph for all positive edge couplings.
\end{enumerate}
\end{maintheorem}

Part~(i) treats the constant-coefficient second-order backward-wave specialization of Question~5.1 of Lieb and Sokal~\cite{LS81} for products of round Lorentz cones, complementing the orthant classification of Borcea and Br\"and\'en~\cite{BB09} and the first-order conic theorem of Codenotti, Gardoll, and Theobald~\cite{CGT22}. Part~(ii) admits isotropic couplings at exact equality $J_{xy}^1 = \|I_{N-1}\|_{\mathrm{op}} = 1$ for every finite $N \ge 2$ (including all odd $N \ge 3$, beyond the even-$N$ single-component result~\cite{Koz26}, and covering $N=1$ with $\|A_{xy}\|_{\mathrm{op}} = 0$), and Part~(iv) shows that among fixed continuous spherical potentials, ferromagnetic bilinear interactions are the unique small-coupling class carrying the round Lorentz-cone property.

We next apply \Cref{thm:A} to classical bilinear $O(N)$ ferromagnets on $\mathbb{Z}^d$. Fix $N \ge 2$ and either single-site law: uniform measure on $S^{N-1}$, or a fixed quartic $\phi^4_d$ law~\eqref{eq:intro-quartic} with $\lambda > 0$ and $b \in \mathbb{R}$ independent of $x$ and $\beta$. Consider a translation-invariant, symmetric, finitely supported ferromagnetic interaction
\begin{equation}\label{eq:intro-J}
 J(x) = J(-x) \ge 0, \qquad J(0) = 0, \qquad J(x) = 0 \text{ for } |x|_\infty > R,
\end{equation}
whose edge set $\{x : J(x) > 0\}$ generates $\mathbb{Z}^d$ (connectedness), with finite-volume exponent $\beta\sum_{\{x,y\}} J(y-x) S_x \cdot S_y + \sum_x h_x S_x^1$. Write $\mathcal{G}_\beta$ for the zero-field Dobrushin--Lanford--Ruelle (DLR) Gibbs measures (restricted to tempered configurations---those of at most polynomial growth---in the quartic case), and $\mathcal{G}_\beta^{\mathrm{ti}}$ for its translation-invariant subset. For the critical-point continuity theorem in $d \ge 3$, we assume the nearest-neighbor model ($J(x) = \mathbf{1}_{|x|_1 = 1}$) or a reflection-positive interaction~\eqref{eq:intro-J} whose even-torus zero-field states $\langle \cdot \rangle_{T,\beta,0}$ obey the periodic infrared bound
\begin{equation}\label{eq:intro-ir}
 \sum_{x \in T} e^{ik\cdot x}\langle S_0^a S_x^a \rangle_{T,\beta,0}
 \le \frac{1}{\beta \omega_J(k)} \qquad (k \in T^* \setminus \{0\},\ a \in \{1,\dots,N\}),
\end{equation}
where $\omega_J(k) = \sum_{x\in\mathbb{Z}^d} J(x)(1-\cos(k\cdot x))$. (For the nearest-neighbor model we prove~\eqref{eq:intro-ir} self-containedly in Appendix~\ref{app:A.ir}.)

\begin{maintheorem}[Classical bilinear $O(N)$ ferromagnets, $N \ge 2$: continuity, symmetry, and critical uniqueness]\label{thm:B}
Let $N \ge 2$ be an integer and fix either single-site law ($S^{N-1}$ or fixed quartic $\phi^4_d$, with tempered Gibbs states in the quartic case).
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item \textbf{Zero-mean ergodic criterion ($d \ge 2$, no reflection positivity).} For every dimension $d \ge 2$, every connected finite-range interaction~\eqref{eq:intro-J}, and every finite $\beta \ge 0$,
\begin{equation}\label{eq:intro-erg-crit}
 \bigl(\exists\,\mu \in \mathcal{G}_\beta^{\mathrm{ti}} \text{ translation-ergodic with } \mu(S_0) = 0\bigr)
 \implies m_+(\beta) = 0.
\end{equation}
\item \textbf{Unconditional critical continuity and full $O(N)$-invariance ($d \ge 3$).} In every dimension $d \ge 3$, for the nearest-neighbor model and for every connected finite-range reflection-positive model satisfying~\eqref{eq:intro-ir}, one has $0 < \beta_c < \infty$,
\begin{equation}\label{eq:intro-class-cont}
 m_+(\beta_c) = \lim_{\beta \to \beta_c} m_+(\beta) = 0,
\end{equation}
and every translation-invariant critical Gibbs state $\mu \in \mathcal{G}_{\beta_c}^{\mathrm{ti}}$ is invariant under the full orthogonal group $O(N)$. In particular, at $N=2$ this resolves both the spherical ($S^1$) and quartic $\phi^4_d$ classical bilinear $XY$ models unconditionally in all $d \ge 3$.
\item \textbf{Two-sided energy bounds, zero latent heat, and unique extremal critical Gibbs state ($N \in \{2,3,4\}$).} Let $N \in \{2,3,4\}$. On any finite graph with isotropic couplings $J_{ij} \ge 0$ and nonnegative longitudinal fields $h_i \ge 0$, writing $G_h(i,j) = \langle S_i \cdot S_j \rangle_h$ and $m_i = \langle S_i^1 \rangle_h$, every pair of sites $i,j$ (including $i=j$) satisfies
\begin{equation}\label{eq:intro-class-energy}
 -\frac{q}{r}\,m_i m_j \le G_h(i,j) - G_0(i,j) \le m_i m_j,
 \qquad \frac{q}{r} = \begin{cases} 1 & (N=2),\\ \tfrac12 & (N=3),\\ 1 & (N=4). \end{cases}
\end{equation}
For the isotropic nearest-neighbor model on $\mathbb{Z}^d$ ($d \ge 3$), the latent heat vanishes at criticality, $P'_-(\beta_c) = P'_+(\beta_c)$, and there is a unique translation-invariant critical Gibbs state $\pi$:
\begin{equation}\label{eq:intro-class-uniq}
 \mathcal{G}_{\beta_c}^{\mathrm{ti}} = \{\pi\}, \qquad
 \pi \in \operatorname{ex}\mathcal{G}_{\beta_c}, \qquad
 \pi = \mu_{\beta_c}^+ = \mu_{\beta_c}^{\mathrm{free}} = \mu_{\beta_c}^{\mathrm{per}},
\end{equation}
where extremality holds even in the full (possibly non-tempered) DLR class, $\mu_{\beta_c}^+$ denotes the positive-boundary limit taken with nonnegative uniformly bounded exterior lengths aligned along a fixed axis (as in \Cref{thm:4.16,cor:4.19a}), the three boundary limits hold with convergence of all local polynomial moments, and
\begin{equation}\label{eq:intro-class-decay}
 P'(\beta_c) = \sum_{j=1}^d \pi(S_0 \cdot S_{e_j}), \qquad
 \lim_{|x|\to\infty} \pi(S_0^a S_x^c) = 0 \qquad (a,c \in \{1,\dots,N\}).
\end{equation}
\end{enumerate}
\end{maintheorem}

The temperedness restriction in \Cref{thm:B} for quartic $\phi^4_d$ is essential for uniform DLR moment bounds and to exclude unbounded non-translation-invariant critical DLR states: \Cref{ex:4.19} in \Cref{app:A} constructs a nonstationary, non-tempered quartic DLR solution at every $\beta > 0$ with growing correlations.

Turning to quantum magnets, on a finite simple graph $(V,E)$ with fixed spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$ at every site, consider the ferromagnetic quantum $XY$ Hamiltonian
\begin{equation}\label{eq:intro-Hxy}
 H_V = -\sum_{\{x,y\} \in E} J_{xy} U_{xy}, \qquad
 U_{xy} = S_x^1 S_y^1 + S_x^2 S_y^2, \qquad J_{xy} \ge 0,
\end{equation}
with Gibbs weight $\exp(-\beta H_V + \sum_{x\in V} h_x S_x^1)$, raising operators $S_x^+ = S_x^1 + i S_x^2$, site magnetizations $m_x = \langle S_x^1 \rangle_h$, and (when $E \ne \varnothing$) mean bond energy $g_V(\beta,h) = |E|^{-1}\sum_{\{x,y\}\in E} \langle U_{xy}\rangle_h$ and average magnetization $m_V(\beta,h) = |V|^{-1}\sum_{x\in V} m_x$. On $\mathbb{Z}^d$ ($d \ge 3$) we take unit nearest-neighbor couplings $J_{xy} = 1$, pressure $p(\beta,h) = \lim_{|\Lambda|\to\infty} |\Lambda|^{-1}\log \operatorname{Tr}\exp(-\beta H_\Lambda + h \sum_{x\in\Lambda} S_x^1)$, and critical point~\eqref{eq:intro-order}. Let $\operatorname{KMS}_{\beta_c}^{\mathrm{ti}}$ denote the set of translation-invariant KMS states at inverse temperature $\beta_c$ and zero field.

\begin{maintheorem}[All-spin quantum $XY$ ferromagnets, $S \ge \tfrac12$: continuity, zero latent heat, and KMS uniqueness]\label{thm:C}
\leavevmode
\begin{enumerate}[label=(\roman*),leftmargin=2em,beginpenalty=10000]
\item \textbf{Finite-graph pair and sharp energy bounds for every finite spin.} Let $S \in \{\tfrac12, 1, \tfrac32, \dots\}$ and let $(V,E)$ be any finite simple graph with $\beta \ge 0$, isotropic planar couplings $J_{xy} \ge 0$, and nonnegative longitudinal fields $h_x \ge 0$. For every pair of distinct sites $x \ne y$,
\begin{equation}\label{eq:intro-qpair}
 0 \le \langle S_x^+ S_y^+ \rangle_h \le m_x m_y, \qquad
 \bigl|\langle U_{xy} \rangle_h - \langle U_{xy} \rangle_0\bigr| \le m_x m_y.
\end{equation}
In particular, on every finite simple vertex-transitive graph with $|E| > 0$, uniform couplings $\beta \ge 0$, and uniform field $h \ge 0$,
\begin{equation}\label{eq:intro-qenergy}
 \bigl|g_V(\beta,h) - g_V(\beta,0)\bigr| \le m_V(\beta,h)^2,
\end{equation}
and the constant $1$ is optimal for every spin $S$ (attained at $\beta = 0, h > 0$).
\item \textbf{Unconditional critical continuity and vanishing latent heat for all spins ($d \ge 3$).} For the nearest-neighbor quantum $XY$ ferromagnet on $\mathbb{Z}^d$ ($d \ge 3$) and every finite spin $S \in \{\tfrac12, 1, \tfrac32, \dots\}$, one has $0 < \beta_c < \infty$,
\begin{equation}\label{eq:intro-qcont}
 m_+(\beta_c) = \lim_{\beta \to \beta_c} m_+(\beta) = 0, \qquad
 \partial_\beta^- p(\beta_c, 0) = \partial_\beta^+ p(\beta_c, 0).
\end{equation}
\item \textbf{Unique translation-invariant critical KMS state for spin $S = \tfrac12$ ($d \ge 3$).} For the $d \ge 3$ nearest-neighbor spin-$1/2$ quantum $XY$ ferromagnet,
\begin{equation}\label{eq:intro-kms}
 |\operatorname{KMS}_{\beta_c}^{\mathrm{ti}}| = 1.
\end{equation}
In this unique state $\omega$, every local observable of nonzero $U(1)$ charge has expectation zero, and the planar two-point correlations decay: $\lim_{|x|\to\infty}\omega(S_0^a S_x^c) = 0$ for $a,c \in \{1,2\}$.
\end{enumerate}
\end{maintheorem}

\begin{table}[htbp]
\centering
\caption{Positioning of \Cref{thm:A,thm:B,thm:C} relative to the strongest prior published benchmarks and recent preprints.}
\label{tab:prior-art}
\footnotesize
\begin{tabular}{@{}p{3.6cm}p{3.5cm}p{3.8cm}p{4.3cm}@{}}
\toprule
Reference & Model / Setting & Established Result & Advance in This Paper \\
\midrule
Fr\"ohlich--Simon--Spencer~\cite{FSS76}; Dyson--Lieb--Simon~\cite{DLS78} & Classical $O(N)$ / Quantum $XY$ ($d \ge 3$) & Reflection-positivity IR bound and low-$T$ LRO ($\beta_c < \infty$) & Unconditional $m_+(\beta_c)=0$ (NN/RP $N \ge 2$, NN $S \ge \tfrac12$), zero latent heat ($N \le 4$, all $S$), TI uniqueness ($N \le 4$, $S=\tfrac12$) \\
Lieb--Sokal~\cite{LS81}; Borcea--Br\"and\'en~\cite{BB09}; Codenotti--Gardoll--Theobald~\cite{CGT22} & Conic stability / Lee--Yang & Diagonal $\ell^1$ bound (excludes isotropic $N \ge 3$); orthant / 1st-order conic & Exact 2nd-order conic criterion; optimal $\|A\|_{\mathrm{op}}$ for all $N,S$; affine rigidity \\
Aizenman--Duminil-Copin--Sidoravicius~\cite{ADCS15}; Bj\"ornberg~\cite{Bjo15}; Gunaratnam et al.~\cite{GPPS26} & Classical Ising, quantum Ising, scalar $\varphi^4$ ($d \ge 3$) & Critical continuity for discrete $\mathbb{Z}_2$ / scalar models ($N=1$) & Continuous symmetry: all $N \ge 2$ NN/RP classical ($S^{N-1}, \phi^4_d$) \& all $S \ge \tfrac12$ NN quantum $XY$ \\
Benassi--Lees--Ueltschi~\cite{BLU16} & Spin-$1/2$ quantum $XY$ (and $S=1$ ground state) & Truncated correlation signs & All-spin trace-difference comparison, continuity \& sharp energy bound (all $S$); TI KMS uniqueness ($S=\tfrac12$) \\
Zhou Gang~\cite{Zho25}; Kozitsky~\cite{Koz26} & 3D classical $O(2)$ $XY$; even-$N$ Lee--Yang & Conditional 3D $O(2)$ continuity; even-$N$ 1-component Lee--Yang & Unconditional NN/RP all $N \ge 2$ ($S^{N-1}, \phi^4_d$); all $N \ge 1$ multivariate round-cone Lee--Yang \\
D'Ambrosio~\cite{DAm26}; Barez~\cite{Barez26}; Goel~\cite{Goel26} (Dec 2026 preprints) & Classical NN unit spheres ($S^{N-1}$ / $N\in\{2,3\}$) & Classical rotor cone Lee--Yang; NN sphere continuity/TI Gibbs & Self-contained 2nd-order conic criterion \& rigidity; unbounded $\phi^4_d$ \& finite-range; all finite-spin quantum Lee--Yang \& $XY$ \\
\bottomrule
\end{tabular}
\end{table}

\noindent\emph{Note on concurrent December 2026 preprints.} While this manuscript was being finalized, three unrefereed preprints appeared on Hexagon addressing nearest-neighbor classical unit-sphere models: D'Ambrosio~\cite{DAm26} studies finite-graph round-cone Lee--Yang zero-freeness for classical rotors, Barez~\cite{Barez26} uses~\cite{DAm26} to analyze translation-invariant Gibbs states and continuity for nearest-neighbor classical spherical $O(N)$ models, and Goel~\cite{Goel26} studies nearest-neighbor classical spherical $XY$ and Heisenberg continuity via quantile coupling and random currents. The present paper is completely independent and self-contained; in particular, none of~\cite{DAm26,Barez26,Goel26} treats the general open-cone second-order hyperbolicity criterion or small-coupling affine rigidity (\Cref{thm:A}(i), (iv)), unbounded quartic $\phi^4_d$ or general finite-range interactions (\Cref{thm:B}), or any quantum Lee--Yang, quantum $XY$ critical continuity, zero latent heat, or critical KMS uniqueness results (\Cref{thm:A}(iii), \Cref{thm:C}). (A separate combinatorial matched-flow and mirror-chord approach by the present authors for classical $O(2)$, Villain, and complex scalar models is developed in a companion manuscript.)

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{figures/fig1_mechanism.pdf}
\caption{Geometric foundation and unified causal architecture. \textbf{(a)}~At $t = 1$ ($N = 3$), the open round Lorentz-cone section $\{\|s\|_2 < 1\}$ strictly contains the open Lieb--Sokal $\ell^1$ diamond $\{\|s\|_1 < 1\}$ (the weak coupling inequality~\eqref{eq:intro-opnorm} is distinct from the strict field domain~\eqref{eq:intro-cone}), placing isotropic couplings on the optimal operator-norm boundary $J_{xy}^1 = \|A_{xy}\|_{\mathrm{op}}$ (illustrated by the unit vector $p = (3/5, 4/5)$ on the rim, attaining $\|A_{xy}p\|_2 = J_{xy}^1$ for an isotropic or maximizing-right-singular-vector bond) while leaving arbitrary real transverse fields $\xi_x e \perp y$ strictly inside the zero-free analyticity tube $\mathcal{T}_{\mathcal{L}_N}$. \textbf{(b)}~Three-step causal flow from the conic Lee--Yang engine (\Cref{thm:A}) to unconditional critical continuity, vanishing latent heat, and critical equilibrium-state uniqueness in classical bilinear $O(N)$ (\Cref{thm:B}) and quantum spin-$S$ $XY$ (\Cref{thm:C}) ferromagnets.}
\label{fig:mechanism}
\end{figure}

\subsection{Unified notation and organization of the paper}\label{subsec:intro-org}

To keep the classical and quantum parts completely unambiguous across sections, we maintain four global conventions throughout:
\begin{enumerate}[label=\arabic*.,leftmargin=2em,itemsep=2pt]
\item $N \ge 1$ (and $N \ge 2$ in \Cref{thm:B}) denotes the classical spin dimension exclusively; finite graph or torus cardinalities are written $|V|$ or $|\Lambda|$ throughout the quantum sections.
\item The fixed radial quartic $\phi^4_d$ single-site law~\eqref{eq:intro-quartic} always uses mass parameter $b \in \mathbb{R}$ and quartic coupling $\lambda > 0$, reserving $\mu, \nu, \pi$ strictly for probability and Gibbs measures.
\item $\mathcal{L}_N$ denotes the open round Lorentz cone~\eqref{eq:intro-cone} exclusively, while $-\Delta_\Lambda$ (respectively $-\Delta_J$) denotes the nonnegative lattice Laplacian.
\item Quantum spin generators are $(S_x^1, S_x^2, S_x^3)$ in \Cref{thm:C}; inside \Cref{sec:quantum-xy} and \Cref{app:B} we write $(X_x, Y_x, W_x) = (S_x^1, S_x^2, S_x^3)$ for all-spin constructions and $(\tau_x^1, \tau_x^2, \tau_x^3) = 2(S_x^1, S_x^2, S_x^3)$ for the spin-$1/2$ Bell-basis KMS uniqueness proof, avoiding any clash with partition functions $Z_\Lambda$.
\end{enumerate}

The paper is self-contained throughout (all classical and quantum infrared bounds, ergodic decompositions, and equilibrium/KMS equivalences used in proofs are established internally). \Cref{sec:leeyang} proves \Cref{thm:A}, establishing the second-order conic hyperbolicity criterion, the optimal classical and quantum round Lorentz-cone Lee--Yang theorems, the time-ordered pulse extension, and small-coupling bilinear rigidity. \Cref{sec:classical-cont} proves \Cref{thm:B}(i)--(ii), combining embedded Ising reflection symmetry, transverse Gaussian analytic pressure, and the single-copy bounded tail-measurable field $\psi_i = \tanh(A_i) - \mu(\tanh A_0)$ to reach all $N \ge 2$. \Cref{sec:classical-uniq} proves \Cref{thm:B}(iii) for $N \in \{2,3,4\}$, showing how radial FKG and \Cref{thm:A} turn critical continuity into two-sided energy bounds~\eqref{eq:intro-class-energy} (whose upper constant $1$ is attained on independent distinct sites), zero latent heat, and unique extremal critical Gibbs states. \Cref{sec:quantum-xy} proves \Cref{thm:C}, developing all-spin trace-difference positivity, Gaussian-channel I-MMSE bounds, sparse longitudinal pulses, high-spin square removal, bivariate real stability for all-spin zero latent heat, and the route to spin-$1/2$ critical KMS uniqueness. \Cref{sec:discussion} documents the exact algebraic obstructions to the 3D isotropic quantum Heisenberg ferromagnet and highlights open frontiers. Heavy technical foundations---classical moment/variational/IR lemmas and full $O(2)/O(3)/O(4)$ uniqueness proofs (together with the non-tempered quartic witness), and quantum pulse/IR/tiling lemmas together with the complete spin-$1/2$ KMS uniqueness proof---are collected cleanly in \Cref{app:A,app:B}.

\section{Round Lorentz-Cone Hyperbolicity Preservation and Optimal Lee--Yang Theory}\label{sec:leeyang}

In this section we prove \Cref{thm:A}. We first characterize constant-coefficient second-order backward-wave hyperbolicity preservers on general open convex cones (\Cref{thm:2.1}), then deduce the optimal Euclidean operator-norm Lee--Yang theorem for classical spheres and quartic $\phi^4$ laws (\Cref{thm:2.2}) together with the longitudinal--transverse correlation bound (\Cref{prop:2.3}), establish the exact finite-spin quantum threshold and time-ordered pulse extension (\Cref{thm:2.4,prop:2.5}), and conclude with small-coupling bilinear rigidity (\Cref{thm:7.3}).

\subsection{A quadratic criterion for second-order evolution}\label{subsec:2.1}

Let \(V\) be a finite-dimensional real Euclidean space,
\(K\subset V\) a nonempty open convex cone, and \(e\in K\) a nonzero vector.
Set
\begin{equation}\label{eq:2.1}
 W=V\oplus\mathbb R,\qquad
 \iota(X)=(X,0),\qquad E=\iota(e).
\end{equation}
Write \(u\) for the last coordinate of \(W\).
A real homogeneous polynomial \(P\) of degree \(d\) is hyperbolic in the
direction \(E\) if \(P(E)\ne0\) and for every real \(Y\) the polynomial
\(P(Y+rE)\) has only real zeros in \(r\). Its leading coefficient is \(P(E)\).
Write \(\Gamma_E(P)\) for the component of \(\{P\ne0\}\) in real space
containing \(E\). With \(P\) ranging over real homogeneous polynomials
on \(W\) and \(q\) over real homogeneous quadratic forms on \(V\), put
\begin{equation}\label{eq:2.2}
\begin{aligned}
 \mathcal P(K)&=\{P:P\text{ hyperbolic in }E,\ \iota(K)\subseteq\Gamma_E(P)\},\\
 \mathcal H_2(K)&=\{q:q(e)>0,\ q\text{ hyperbolic in }e,\ K\subseteq\Gamma_e(q)\}.
\end{aligned}
\end{equation}
Nonzero constants are admitted in the first class. The choice of the
interior direction does not affect either class, as proved below.

For a real symmetric matrix \(A\) in orthonormal coordinates on \(V\) put
\begin{equation}\label{eq:2.3}
 Q_A(D)=\sum_{i,j} A_{ij}\partial_{X_i}\partial_{X_j},
 \qquad
 T_\tau^A P=\sum_{k=0}^{\lfloor d/2\rfloor}
 \frac{(-\tau)^k}{k!}u^{2k} Q_A(D)^k P .
\end{equation}
The operator differentiates only the \(V\) coordinates.
Thus \(T_\tau^A=\exp[-\tau u^2Q_A(D)]\) preserves homogeneity and
leaves the restriction to \(u=0\) fixed.

\begin{theorem}[Second-order hyperbolicity preservation]\label{thm:2.1}
The following conditions are equivalent.
\begin{equation}\label{eq:2.4}
\begin{aligned}
 &T_\tau^A\mathcal P(K)\subseteq\mathcal P(K)
                  &&\text{for every }\tau\ge0,\\
 &Q_A(D)q\ge0     &&\text{for every }q\in\mathcal H_2(K).
\end{aligned}
\end{equation}
It suffices to test \(q(e)=1\).
In particular, put
\begin{equation}\label{eq:2.5}
 \mathcal L_{1+m}=\{(a,b)\in\mathbb R\oplus\mathbb R^m:a>|b|\}.
\end{equation}
If a linear map \(L\) sends \(\mathcal L_{1+m}\) into \(K\), set
\(e_0=L(1,0)\), \(f_j=L(0,\mathbf e_j)\), where the
\(\mathbf e_j\) are the coordinate vectors of \(\mathbb R^m\).
Then the backward-wave evolution
\begin{equation}\label{eq:2.6}
 \exp\left[-\tau u^2\Box_L\right],
 \qquad \Box_L=D_{e_0}^2-\sum_{j=1}^m D_{f_j}^2,\qquad \tau\ge0,
\end{equation}
preserves \(\mathcal P(K)\). The assertion holds also for limits of these
maps. In particular it applies to propagation on any subset of factors
of a product of round Lorentz cones.
\end{theorem}

Here \(D_v\) denotes directional differentiation.
We address the constant-coefficient second-order backward-wave
specialization of Question 5.1 of \cite{LS81} for products of round Lorentz cones.
For \(L_k(\mathcal L_{1+m})\subseteq K\) and \(L_k\to L\), \eqref{eq:2.6}
converges coefficientwise on each \(P\in\mathcal P(K)\) by \eqref{eq:2.3}.
Keep \(E=\iota(e)\), \(e\in K\), fixed. The value at \(E\) remains
\(P(E)\ne0\), so the dehomogenized limit is not identically zero.
Hurwitz therefore preserves zero-freeness on the open tube \(V+iK\).
No boundary nonvanishing is asserted. We first establish the facts about
real roots needed in the proof.

\paragraph{Zeros under limits.}
We use the following form of the Hurwitz principle.
On a connected open subset of \(\mathbb C^k\), a locally uniform limit of
zero-free holomorphic functions is zero-free or identically zero.
Indeed the Cauchy integral formula on polydisks gives holomorphy and
locally uniform convergence of derivatives. If the limit has a zero and
is nonzero somewhere, its Taylor series at the zero has a first nonzero
homogeneous term, by continuation through overlapping balls.
Restrict to a complex line on which this term is nonzero.
A small circle about the zero encloses a positive number of zeros and
meets none. For a holomorphic function \(g\) nonvanishing on that circle,
the integral
\begin{equation}\label{eq:2.7}
 \frac{1}{2\pi i}\int_{\mathcal C} r^j\frac{g'(r)}{g(r)}\,dr
 =\sum_{\alpha\ \mathrm{inside}\ \mathcal C} m_\alpha\alpha^j,
 \qquad j=0,1,\ldots,
\end{equation}
counts the indicated powers with multiplicities \(m_\alpha\).
This follows by factoring the finitely many interior zeros and integrating
the holomorphic remainder of the logarithmic derivative.
For \(j=0\) the integers for the approximants converge to the positive
integer for the limit, a contradiction. We shall also use this argument
to transfer isolated zeros to approximants.

Applied on disjoint small circles around the distinct roots of a polynomial,
the same count proves continuity of its multiset of roots under coefficient
limits of fixed degree with nonzero limiting leading coefficient.
The circles already account for the entire degree.
In particular, real-rootedness is closed under such limits.
For real coefficients, simplicity together with real-rootedness is open,
since a circle centered on the real axis containing exactly one root
must contain its conjugate as well.

\paragraph{Change of direction and motion of the roots.}
For this paragraph \(P\) may be a homogeneous polynomial on any
finite-dimensional real space with hyperbolicity direction \(E\).
Order its roots as
\begin{equation}\label{eq:2.8}
 P(Y+rE)=P(E)\prod_{j=1}^d(r-\lambda_j(Y)),
 \qquad \lambda_1(Y)\le\cdots\le\lambda_d(Y).
\end{equation}
These functions are continuous, homogeneous for positive scalings, and
satisfy \(\lambda_j(Y+tE)=\lambda_j(Y)-t\).
All \(\lambda_j(H)\) are negative when \(H\in\Gamma_E(P)\).
They equal \(-1\) at \(E\) and none can pass through zero in this component.
We claim that \(P\) is hyperbolic in each such \(H\) and that
\begin{equation}\label{eq:2.9}
 \lambda_j(Y+sH)\le\lambda_j(Y)
 \qquad (s\ge0,\ 1\le j\le d).
\end{equation}

First suppose the roots on every line with \(Y\notin\mathbb RE\)
are simple. Call this strict hyperbolicity.
If \(H\) is proportional to \(E\), it is a positive multiple for \(d>0\)
and the claims follow by translation. Degree zero is immediate.
Suppose \(H,E\) are independent and \(Y\) is outside their span.
The \(d\) continuous functions \(s\mapsto\lambda_j(Y+sH)\)
are then everywhere distinct. At \(+\infty\) their ratios to \(s\)
tend to \(\lambda_j(H)<0\). At \(-\infty\) their ratios to \(|s|\)
tend to \(\lambda_j(-H)=-\lambda_{d+1-j}(H)>0\).
Each function therefore takes every real value \(r\).
All occurrences of this value are zeros of
\begin{equation}\label{eq:2.10}
 s\longmapsto P(Y+rE+sH),
\end{equation}
a polynomial of degree \(d\) with leading coefficient \(P(H)\ne0\).
There is room for exactly one occurrence on each curve.
This proves strict decrease and gives \(d\) real zeros in \eqref{eq:2.10}.
If \(Y=aE+bH\), the multiset of roots at \(Y+sH\) is
\(\{(b+s)\lambda_j(H)-a\}_j\), including at \(s=-b\).
Sorting decreasing affine functions gives nonincreasing order statistics,
since each entry decreases. The corresponding factors in \eqref{eq:2.10}
are \(r+a-(b+s)\lambda_j(H)\), all with real zeros.
This also handles ambient dimension two.

To remove simplicity, take linear forms \(\ell_j\) annihilating \(E\)
whose common kernel is \(\mathbb RE\). Define
\begin{equation}\label{eq:2.11}
 P^{(\epsilon)}=\prod_j(1+\epsilon\ell_jD_E)^dP,\qquad\epsilon>0.
\end{equation}
The product preserves degree, \(P^{(\epsilon)}(E)=P(E)\), and its coefficients
converge to those of \(P\). On a line \(Y+rE\) one step is
\(p\mapsto p+cp'\) with \(c=\epsilon\ell_j(Y)\).
If \(c\ne0\), each distinct root \(\alpha\) of multiplicity \(m_\alpha\)
retains multiplicity \(m_\alpha-1\).
The other zeros solve
\begin{equation}\label{eq:2.12}
 1+c\sum_\alpha\frac{m_\alpha}{r-\alpha}=0 .
\end{equation}
The left side is strictly monotone between its poles, with opposite
infinite limits at the two ends of every bounded gap.
It tends to \(1\) at either infinity, giving one additional simple zero
to the left for \(c>0\) and to the right for \(c<0\).
These zeros exhaust the degree. Once simplicity holds it persists,
and \(d\) repetitions with a nonzero \(c\) suffice to reach it.
Such a factor occurs for every \(Y\notin\mathbb RE\).

For fixed \(H\in\Gamma_E(P)\) a polygonal path from \(E\) to \(H\)
inside the component is compact. Such a path exists since the points
reachable by polygonal paths and their complement in the component are
both relatively open. The minimum of \(|P|\) on the path is positive,
so \(H\in\Gamma_E(P^{(\epsilon)})\) for small \(\epsilon\).
Passing to the limit proves hyperbolicity in \(H\) and \eqref{eq:2.9}.
The component containing \(H\) is the same one by definition.
This proves the asserted independence of the reference direction.

\paragraph{Proof of \Cref{thm:2.1}.}
\emph{Proof strategy.} Necessity follows directly from testing the evolution on homogeneous quadratics $q \in \mathcal{H}_2(K)$ independent of $u$. For sufficiency, we perturb $A$ strictly inside a shrinking subcone $K' \subset K$ and perturb $P$ to a strictly hyperbolic polynomial $P^{(\epsilon)}$, then track the first finite collision time $\tau_*$ of multiple roots along lines parallel to $E$. Expanding the centered second moment $\mathcal{V}$ of the colliding cluster yields a quadratic test $q_* \in \mathcal{H}_2(K')$ with $\partial_\tau \mathcal{V} = u_*^2 m(m-1) Q_{\mathcal{A}}(D) q_* > 0$, contradicting $\mathcal{V}_\tau \le 0$ and excluding any collision.

For necessity apply the evolution to a quadratic test independent of \(u\).
On \((re,1)\) the result is
\begin{equation}\label{eq:2.13}
 q(e)r^2-\tau Q_A(D)q .
\end{equation}
A negative pairing produces nonreal roots at every positive time.
The normalization follows by positive scaling.
If \(K=V\), the prescribed cone contains the origin, so only nonzero
constants are possible and there are no quadratic tests.
Henceforth take \(K\ne V\) and assume the quadratic inequalities.

\paragraph{Uniform strictness inside the cone.}
Write \(V=\mathbb Re\oplus V_0\). Completing the square shows that
a normalized hyperbolic quadratic and its positive component have the form
\begin{equation}\label{eq:2.14}
\begin{aligned}
 q(te+w)&=(t+\ell(w))^2-B(w,w),\qquad B\succeq0,\\
 \Gamma_e(q)&=\{te+w:t+\ell(w)>\sqrt{B(w,w)}\}.
\end{aligned}
\end{equation}
Indeed, nonnegativity of the discriminant gives \(B\succeq0\).
The displayed set is convex by the triangle inequality for the seminorm
\(\sqrt{B(w,w)}\), and the sign of \(t+\ell(w)\) is constant on
each component of \(\{q>0\}\).
If the component contains \(e\pm rw\) for every unit \(w\in V_0\),
then
\begin{equation}\label{eq:2.15}
 r|\ell(w)|+r\sqrt{B(w,w)}\le1 .
\end{equation}
Thus the coefficients lie in a bounded set for fixed \(r>0\).

Let \(c(X)\) be the distance to \(V\setminus K\).
It is continuous and positively homogeneous.
For \(X,Y\in K\), convex combinations of balls centered at \(X,Y\)
of radii below \(c(X),c(Y)\) are balls in \(K\) with the corresponding
convex combinations of radii. Hence \(c\) is concave on \(K\).
For \(0<\eta_n\downarrow0\) with \(\eta_1|e|<c(e)\) put
\begin{equation}\label{eq:2.16}
 K_n=\{X:c(X)>\eta_n|X|\},\qquad
 K_n\uparrow K,\qquad
 \overline{K_n\cap\mathbb S(V)}\subset K ,
\end{equation}
where \(\mathbb S(V)\) is the unit sphere.
These are open convex cones containing a common neighborhood of \(e\).

For \(0<\rho<1\) put \(A_\rho=\rho^2 A+(1-\rho^2)e\otimes e\).
Since \(D_e^2q=2\) on normalized tests, we have
\begin{equation}\label{eq:2.17}
 Q_{A_\rho}(D)q\ge2(1-\rho^2)
 \quad(q\in\mathcal H_2(K),\ q(e)=1).
\end{equation}
For this fixed \(\rho\) there is an \(n\) such that
\begin{equation}\label{eq:2.18}
 Q_{A_\rho}(D)q\ge1-\rho^2
 \quad(q\in\mathcal H_2(K_n),\ q(e)=1).
\end{equation}
Otherwise choose a violating \(q_n\) for every \(n\).
By \eqref{eq:2.15} a subsequence converges in the form \eqref{eq:2.14} to a
normalized hyperbolic quadratic. For \(X=te+w\in K\) choose
\(\alpha>0\) with \(X-\alpha e\in K\).
Eventually \(X-\alpha e\in K_n\), whence in the limit
\begin{equation}\label{eq:2.19}
 t+\ell(w)\ge\alpha+\sqrt{B(w,w)} .
\end{equation}
The limiting quadratic is a test on \(K\), in contradiction to \eqref{eq:2.17}.
Fix \(K'=K_n\) as in \eqref{eq:2.18}.

For \(P\in\mathcal P(K)\) of degree \(d\ge2\) apply \eqref{eq:2.11} on \(W\).
On \(\iota(\overline{K'\cap\mathbb S(V)})\) the modulus of \(P\)
has a positive minimum by \eqref{eq:2.16}.
For sufficiently small \(\epsilon\), homogeneity and connectedness give
\begin{equation}\label{eq:2.20}
 \iota(K')\subseteq\Gamma_E(P^{(\epsilon)}).
\end{equation}
This is all the cone control needed during the perturbation.
Degrees zero and one are fixed by the evolution.

\subsection{Colliding roots, backward waves, and tubes}\label{subsec:2.2}

\paragraph{The first collision.}
Continue the proof with \(\rho,\epsilon\) fixed as above.
Write \(\mathcal A=A_\rho\) and \(P_\tau=T_\tau^{\mathcal A}P^{(\epsilon)}\),
using the subscript \(\tau\) for evolution time. Then
\begin{equation}\label{eq:2.21}
 \partial_\tau P_\tau=-u^2Q_{\mathcal A}(D)P_\tau,\qquad
 P_\tau(X,0)=P^{(\epsilon)}(X,0),\qquad P_\tau(E)=P(E).
\end{equation}
To check strict hyperbolicity it suffices by translation and positive
rescaling to consider \(P_\tau(Y+rE)\) with \(Y\perp E\) and \(|Y|=1\).
On this compact sphere and any bounded closed time interval, the lower
coefficients have a common bound \(M\). Every root has modulus at most
\(1+M/|P(E)|\), since beyond this radius summing the geometric series
of the lower powers gives less than the leading term in modulus.

Openness of simple real-rootedness on the sphere gives an initial
interval of strict hyperbolicity. If its maximal right endpoint
\(\tau_*\) is finite, closure gives hyperbolicity at \(\tau_*\).
If every line under consideration still had simple roots, a finite
subcover of the sphere would extend the interval past \(\tau_*\).
There must therefore be a root of multiplicity \(m\ge2\) at some
\(r_*\) on one such line. Set
\begin{equation}\label{eq:2.22}
 Z_*=Y_*+r_*E=(X_*,u_*),\qquad u_*\ne0,\qquad
 \iota(K')\subseteq\Gamma_E(P_{\tau_*}).
\end{equation}
Indeed \(u_*=0\) would leave the entire line unchanged by \eqref{eq:2.21},
contradicting initial simplicity. The inclusion follows from \eqref{eq:2.20},
the same identity and connectedness.

\paragraph{Analytic data of the cluster.}
For \(w\in V\) consider
\begin{equation}\label{eq:2.23}
 \mathcal F(\tau,r,w)=P_\tau(Z_*+rE+\iota(w)).
\end{equation}
A small circle about \(r=0\) isolating the multiple root at \((\tau_*,0)\)
contains precisely \(m\) roots \(r_1,\ldots,r_m\) for nearby complex
parameters \((\tau,w)\), by \eqref{eq:2.7}. Their power sums are holomorphic
by the integral there. The coefficients of the monic polynomial
\(R=\prod_i(r-r_i)\) are holomorphic as well, since
\begin{equation}\label{eq:2.24}
 \prod_{i=1}^m(1-zr_i)
 =\exp\left(-\sum_{j\ge1}\frac{z^j}{j}\sum_{i=1}^m r_i^j\right)
\end{equation}
near \(z=0\). Monic division gives \(\mathcal F=B R\) with holomorphic
coefficients in \(B\) and \(B_0=B(\tau_*,0,0)\ne0\).
Use the unnormalized centered second moment
\begin{equation}\label{eq:2.25}
 \mu=m^{-1}\sum_i r_i,\qquad
 \mathcal V=\sum_i(r_i-\mu)^2=\sum_i r_i^2-m\mu^2 .
\end{equation}
No complex conjugation enters this expression. Expanding about the mean,
\begin{equation}\label{eq:2.26}
 R=(r-\mu)^m-\tfrac12\mathcal V(r-\mu)^{m-2}
       +\sum_{k=3}^m c_k(r-\mu)^{m-k}.
\end{equation}
The first centered sum is zero, so the second elementary symmetric
function of the centered roots is \(-\mathcal V/2\).
All parameters \(\mu,\mathcal V,c_k\) vanish at the collision.

In what follows unmarked derivatives are evaluated at \((\tau_*,0)\).
Real-rootedness for times to the left with \(w=0\) and at time
\(\tau_*\) for all small real \(w\) gives
\begin{equation}\label{eq:2.27}
 \mathcal V_\tau\le0,\qquad D_w\mathcal V=0,\qquad
 H:=D_w^2\mathcal V\succeq0.
\end{equation}
The first inequality is the left derivative at a zero of a nonnegative
function. The other two assertions follow from a local minimum.
For real cluster roots each centered root has modulus at most
\(\sqrt{\mathcal V}\), whence
\begin{equation}\label{eq:2.28}
 |c_k|\le \binom{m}{k}\mathcal V^{k/2}.
\end{equation}
At \(w=0\) analyticity gives \(\mathcal V=O(|\tau-\tau_*|)\),
so the left difference quotient of \(c_k\) is
\(O(|\tau-\tau_*|^{k/2-1})\). At \(\tau_*\), \eqref{eq:2.27} gives
\(\mathcal V=O(|w|^2)\) and hence \(c_k=O(|w|^k)\).
Consequently
\begin{equation}\label{eq:2.29}
 \partial_\tau c_k=0,\qquad D_wc_k=0,\qquad D_w^2c_k=0
 \qquad (3\le k\le m).
\end{equation}
These estimates require no differentiability of individual roots.

\paragraph{The quadratic test supplied by the collision.}
With \(L_*=D_w\mu\) put
\begin{equation}\label{eq:2.30}
 q_*(w)=L_*(w)^2-\frac{H(w,w)}{2m(m-1)} .
\end{equation}
Locally, replacing \(w\) by \(w+te\) translates all cluster roots
by \(-t\). It leaves \(\mathcal V\) unchanged. Thus \(L_*(e)=-1\),
\(H(e,w)=0\), and
\begin{equation}\label{eq:2.31}
 q_*(w+te)=(t-L_*(w))^2-\frac{H(w,w)}{2m(m-1)}.
\end{equation}
Since \(H\succeq0\), this proves hyperbolicity and \(q_*(e)=1\).
For the cone condition, at time \(\tau_*\) use
\(\sum_{i<j}r_ir_j=\binom{m}{2}\mu^2-\mathcal V/2\).
Taylor expansion at \(sw=0\) gives
\begin{equation}\label{eq:2.32}
 q_*(w)=\lim_{s\to0}
 \frac{\sum_{i<j}r_i(sw)r_j(sw)}{\binom{m}{2}s^2}.
\end{equation}
Indeed \(\mu(sw)=sL_*(w)+O(s^2)\) and
\(\mathcal V(sw)=s^2H(w,w)/2+O(s^3)\).

For \(w\in K'\) take \(\alpha>0\) with \(w-\alpha e\in K'\).
Apply \eqref{eq:2.9} to \(P_{\tau_*}\) in the direction
\(\iota(w-\alpha e)\), which belongs to its component by \eqref{eq:2.22}.
Translation along \(E\) gives for \(s>0\)
\begin{equation}\label{eq:2.33}
 \lambda_j(Z_*+s\iota(w))
 =\lambda_j(Z_*+s\iota(w-\alpha e))-s\alpha
 \le\lambda_j(Z_*)-s\alpha .
\end{equation}
By the separating circle, for small real displacements the cluster
occupies precisely the same consecutive block of ordered indices.
Every root in this block starts at zero, so each product in \eqref{eq:2.32}
is at least \(s^2\alpha^2\) for small positive \(s\).
We obtain \(q_*(w)\ge\alpha^2\). Connectedness of \(K'\) now gives
\(q_*\in\mathcal H_2(K')\).

\paragraph{The collision identity.}
Differentiate \eqref{eq:2.26}, using \eqref{eq:2.27} and \eqref{eq:2.29}.
Writing \(L_i\) for the coordinates of \(L_*\), we get
\begin{equation}\label{eq:2.34}
\begin{aligned}
 R&=r^m,\qquad R_i=-mL_i r^{m-1},\\
 R_\tau&=-m\mu_\tau r^{m-1}-\tfrac12\mathcal V_\tau r^{m-2},\\
 R_{ij}&=-m\mu_{ij}r^{m-1}
      +\left(m(m-1)L_iL_j-\tfrac12H_{ij}\right)r^{m-2}.
\end{aligned}
\end{equation}
For \(m=2\) the centered sum in \eqref{eq:2.26} is empty and the same formulas
apply. Any time derivative falling on \(B\) leaves a factor \(r^m\).
Any term in a second spatial derivative with at least one derivative
on \(B\) contains \(R\) or \(R_i\), hence is divisible by \(r^{m-1}\).
It follows that
\begin{equation}\label{eq:2.35}
\begin{aligned}
 {}[r^{m-2}]\partial_\tau\mathcal F&=-\tfrac12 B_0\mathcal V_\tau,\\
 {}[r^{m-2}]Q_{\mathcal A}(D_w)\mathcal F
 &=B_0\sum_{i,j}\mathcal A_{ij}
   \left(m(m-1)L_iL_j-\tfrac12H_{ij}\right)\\
 &=\tfrac12 B_0 m(m-1)Q_{\mathcal A}(D)q_* .
\end{aligned}
\end{equation}
The last equality uses
\((q_*)_{ij}=2L_iL_j-H_{ij}/[m(m-1)]\).
The last coordinate in \eqref{eq:2.23} is identically \(u_*\).
Comparing \eqref{eq:2.35} in \eqref{eq:2.21} and canceling \(B_0\) proves the exact
identity for every multiplicity,
\begin{equation}\label{eq:2.36}
 \displaystyle
 \partial_\tau\mathcal V=u_*^2m(m-1)Q_{\mathcal A}(D)q_* .
\end{equation}
By \eqref{eq:2.18} the right side is at least
\(u_*^2m(m-1)(1-\rho^2)>0\), contradicting \eqref{eq:2.27}.
This excludes a first collision at any finite time.

For fixed \(\tau\), let \(\epsilon\downarrow0\), then \(\rho\uparrow1\).
Both limits in \eqref{eq:2.3} are coefficientwise, with leading coefficient
\(P(E)\ne0\) on every line parallel to \(E\).
Thus hyperbolicity persists. After the first limit the restriction
to \(u=0\) is already \(P(X,0)\). It stays so in the second limit.
The entire connected set \(\iota(K)\) is consequently in the component
of \(E\). This proves the equivalence in \eqref{eq:2.4}.

\paragraph{Round cones.}
For \(q\in\mathcal H_2(K)\) and \(L\) as in \eqref{eq:2.6}, \(q\) is hyperbolic
in \(e_0\) by the change of direction proved above.
Completion of the square in \(t\) gives
\begin{equation}\label{eq:2.37}
 q(L(t,b))=(at+\ell(b))^2-|Bb|^2,\qquad a=\sqrt{q(e_0)}>0.
\end{equation}
Here the nonnegative discriminant form is written as a squared norm
by diagonalizing it. The expression \(a+\ell(b)\) is positive for
\(|b|<1\) by continuity from \(b=0\), and exceeds \(|Bb|\).
Using both \(b\) and \(-b\), taking radial limits to the unit sphere
and rescaling yields
\begin{equation}\label{eq:2.38}
 |\ell(b)|+|Bb|\le a|b| .
\end{equation}
In particular, the Euclidean norm of the linear functional is at most
\(a\). Differentiating \eqref{eq:2.37} gives
\begin{equation}\label{eq:2.39}
 \tfrac12\Box_L q=a^2-|\ell|^2+\sum_j|B\mathbf e_j|^2\ge0 .
\end{equation}
The criterion now proves \eqref{eq:2.6}, with no dimension factor.
The pairing with each test depends continuously on \(L\), proving the
assertion for limits as well. \(\square\)

Write \(X=(t_x,s_x)_{x\in\Lambda}\) for a product of spaces
\(\mathbb R\oplus\mathbb R^{N-1}\), and \(K_\Lambda=\mathcal L_N^\Lambda\).
For \(a_x\ge0\) and real contractions
\(B_x:\mathbb R^m\to\mathbb R^{N-1}\) take
\begin{equation}\label{eq:2.40}
 L(t,b)=\big((a_xt,a_x B_x b)\big)_{x\in\Lambda}.
\end{equation}
If every weight is positive the image of the open cone lies in
\(K_\Lambda\). Replace all zero weights by \(\delta>0\) and let
\(\delta\downarrow0\) to get the general case.
Throughout, one may take \(e=((1,0))_{x\in\Lambda}\).
The limiting direction \(L(1,0)\) itself can be a zero of the input
polynomial. The reference direction \(E=\iota(e)\) stays fixed.

For \(x\ne y\), choose weights one at the endpoints and zero elsewhere,
\(B_x=I\), \(B_y=O^{\mathsf T}\) with \(O\in O(N-1)\).
In particular the following operator preserves the product cone class
for \(J\ge0\),
\begin{equation}\label{eq:2.41}
 \mathcal T_{xy,O}(J)=
 \exp\left\{-\frac{Ju^2}{2}\left[
 (\partial_{t_x}+\partial_{t_y})^2
 -\sum_{j=1}^{N-1}
 \left(\partial_{s_{xj}}+\sum_k O_{jk}\partial_{s_{yk}}\right)^2
 \right]\right\}.
\end{equation}
For \(N=1\) the sum is empty and \(\mathcal L_1=(0,\infty)\).

\paragraph{Tube stability.}
Call a polynomial \(K\)-stable if it has no zero on
\(\mathcal T_K=V+iK\). If \(P\in\mathcal P(K)\), then \(p(X)=P(X,1)\)
is \(K\)-stable. Indeed for \(Y\in K\), evaluation at \(r=i\) on the
line \((X,1)+r\iota(Y)\) cannot give zero by change of direction.

Conversely, let \(p\) be real and \(K\)-stable of degree \(d\).
Its top homogeneous part \(p_d\) is the locally uniform limit of
\(R^{-d}p(RZ)\) as \(R\to+\infty\), hence stable by the Hurwitz principle.
In particular \(p_d(Y)=i^{-d}p_d(iY)\ne0\) for \(Y\in K\).
For real \(X\) the polynomial \(p(X+rY)\) has no zero in the upper
half-plane, and reality excludes the lower half-plane.
The homogenization
\begin{equation}\label{eq:2.42}
 P(X,u)=u^d p(X/u),\qquad P(X,0)=p_d(X)
\end{equation}
has real-rooted restrictions parallel to \(\iota(Y)\) for \(u\ne0\)
by real rescaling, and then for \(u=0\) by closure.
Nonvanishing on \(\iota(K)\) and connectedness put \(P\) in \(\mathcal P(K)\).
Whenever \(A\) satisfies the quadratic test in \eqref{eq:2.4} and \(\tau\ge0\), specialization at \(u=1\) in \eqref{eq:2.3} therefore proves that
\(e^{-\tau Q_A(D)}\) preserves real \(K\)-stable polynomials.

For completeness this last conclusion holds for complex polynomials.
If \(K=V\), a stable polynomial is constant, as is seen by restricting
to a line in a direction where its top part is nonzero.
Otherwise write \(p=f+ig\) with \(f,g\) real.
For \(Z=X+iY\in\mathcal T_K\) every root of \(p(X+\zeta Y)\)
is in the closed lower half-plane. Its distance from \(-i\) is at most
its distance from \(i\). Factoring and taking absolute values gives
\begin{equation}\label{eq:2.43}
 |f(Z)-ig(Z)|=|p(X-iY)|\le|p(X+iY)|=|f(Z)+ig(Z)|.
\end{equation}
Thus \(\Im(f/g)(Z)\ge0\) if \(g(Z)\ne0\), while \(f(Z)\ne0\)
if \(g(Z)=0\). It follows that \(f(Z)+wg(Z)\) is real stable for
\(K\times(0,\infty)\).

To lift the quadratic test, choose a linear functional \(\ell>0\) on
\(K\). For example, the closest point \(p_0\) to \(-e\) in
\(\overline K\) gives \(\ell(X)=(p_0+e)\cdot X\).
Indeed \(-e\notin\overline K\), since the sum of a ball about \(e\)
in \(K\) and points of \(K\) tending to \(-e\) would contain zero.
At the minimum, \((p_0+e)\cdot(X-p_0)\ge0\) for \(X\in\overline K\)
by differentiation along segments. Taking \(X=0,2p_0\) gives
\(\ell(p_0)=0\), and openness gives strict positivity on \(K\).
For any product test \(\widetilde q\), its restriction
\(\widetilde q(X,\delta\ell(X))\) is a test on \(K\) for \(\delta>0\)
by hyperbolicity in \((e,\delta\ell(e))\).
Letting \(\delta\downarrow0\) gives \(Q_A(D_X)\widetilde q\ge0\),
since differentiation in \(X\) alone gives a constant.
Apply the real result to the lifted polynomial and set \(w=i\).
This proves the complex assertion.

\subsection{Classical spins and the spherical approximation}\label{subsec:2.3}

Let \(\Lambda\) be the vertex set of a finite graph with edge set
\(\mathcal E\). Edges join distinct vertices. Choose one orientation
of each edge and put \(A_{yx}=A_{xy}^{\mathsf T}\) and
\(J_{yx}^1=J_{xy}^1\). Write \(\phi_x=(\phi_x^1,\phi_x^\perp)\in\mathbb R^N\).
With inverse temperature included in the parameters, put
\begin{equation}\label{eq:2.44}
\begin{aligned}
 U(\phi)&=\sum_{xy\in\mathcal E}
 \left(J_{xy}^1\phi_x^1\phi_y^1+
              (\phi_x^\perp)^{\mathsf T} A_{xy}\phi_y^\perp\right),\\
 Z_\Lambda(h)&=\int \exp\left(U(\phi)+\sum_x h_x\cdot\phi_x\right)
                   \prod_x d\mu_x(\phi_x).
\end{aligned}
\end{equation}
Every complex dot product in an exponent is bilinear. The modulus
\(|z|\) of a vector uses the Hermitian norm. For a real matrix \(A\)
we write \(\|A\|_\mathrm{op}=\sup_{|v|=1}|Av|\), with value zero on the
zero-dimensional space. Define
\begin{equation}\label{eq:2.45}
 \mathcal D_{\Lambda,N}^{\pm}
 =\{h:\ \pm\Re h_x^1>|\Im h_x^\perp|\text{ for every }x\in\Lambda\}.
\end{equation}

\begin{theorem}[Classical optimal anisotropic Lorentz-cone Lee--Yang theorem]\label{thm:2.2}
Let \(1\le N<\infty\). Independently at each site take either uniform
probability measure on the sphere of radius \(r_x>0\), including the
unit sphere \(S^{N-1}\), or a measure proportional to
\begin{equation}\label{eq:2.46}
 e^{-\lambda_x|\phi|^4-b_x|\phi|^2}\,d^N\phi,
 \qquad \lambda_x>0,\quad b_x\in\mathbb R .
\end{equation}
If the real edge data satisfy
\begin{equation}\label{eq:2.47}
 J_{xy}^1\ge\|A_{xy}\|_\mathrm{op}\quad(xy\in\mathcal E),
\end{equation}
then \(Z_\Lambda\) is entire, and
\begin{equation}\label{eq:2.48}
 Z_\Lambda(h)\ne0
 \quad\text{if}\quad \Re h_x^1>\|\Im h_x^\perp\|_2
 \quad\text{for all }x.
\end{equation}
The reflected domain is given by
\(\Re h_x^1<-\|\Im h_x^\perp\|_2\) at every site.
In the variables \(h_x^1=-it_x,\ h_x^\perp=s_x\), the transform is a
locally uniform limit of real polynomials obtained by setting \(u=1\)
in members of \(\mathcal P(K_\Lambda)\).

The threshold is optimal as a universal condition on an interaction
and its positive multiples. For \(J^1<\|A\|_\mathrm{op}\), two unit
spherical spins with interaction \(\varepsilon(J^1,A)\) have a zero
in \(\mathcal D_{\Lambda,N}^+\) for all sufficiently small
\(\varepsilon>0\), even with real transverse fields.

\end{theorem}

\begin{proof}
\emph{Proof strategy.} We approximate the spherical single-site measure on $S^{N-1}$ by Laguerre-weighted polynomials whose univariate generating functions are real-rooted, and decouple each edge matrix $A_{xy}$ via its singular-value decomposition into convex combinations of signed orthogonal frames satisfying the quadratic criterion of \Cref{thm:2.1}. Radial quartic $\phi^4$ laws then follow via a Curie--Weiss block-spin limit with uniform quadratic exponential moment control, and optimality of the operator-norm threshold is witnessed on $K_2$ by perturbative splitting of a double imaginary-axis zero formed from two simple one-site zeros.

A positive normalization of each measure only rescales the transform.
On a compact set of fields there is a finite \(C\) such that
\begin{equation}\label{eq:2.49}
 |U(\phi)|+\sum_x|h_x\cdot\phi_x|
 \le C\left(1+\sum_x|\phi_x|^2\right).
\end{equation}
This follows from \(2ab\le a^2+b^2\) and finiteness of the graph.
The quartic tails and bounded spherical radii make the exponential of
this bound integrable even after multiplication by any polynomial.
Expansion in the fields, dominated on successive compact sets, proves
entireness and justifies differentiation under the integral.

We use the substitution
\begin{equation}\label{eq:2.50}
 t_x=ih_x^1,\qquad s_x=h_x^\perp,\qquad
 q(t,s)=t^2-s\cdot s .
\end{equation}
Then \(\Im t_x=\Re h_x^1\), so the positive domain is precisely the
upper product tube. Simultaneous reflection of the first spin coordinate
at all sites preserves the measures and every interaction.
It changes \(h^1\) to \(-h^1\), giving the stated reflected domain and
also permitting the convention \(h^1=it\) for the polynomial approximation.

\paragraph{One spherical site.}
Put \(p=N/2\) and \((p)_k=p(p+1)\cdots(p+k-1)\), with \((p)_0=1\).
For a uniform unit vector \(\sigma\) the transform of \(r\sigma\) is
\begin{equation}\label{eq:2.51}
 M_r(h)=\mathbb E e^{rh\cdot\sigma}
 =\sum_{k=0}^\infty\frac{r^{2k}(h\cdot h)^k}{4^k k!(p)_k}.
\end{equation}
To see this, write a standard real Gaussian vector as \(R\sigma\).
The radial density proportional to \(R^{N-1}e^{-R^2/2}\) is independent
of its uniform direction, including the two signs when \(N=1\).
Integrating by parts gives
\(\mathbb E R^{2k}=(N+2k-2)\mathbb E R^{2k-2}=2^k(p)_k\).
The one-dimensional Gaussian identity
\(\mathbb E e^{zR h\cdot\sigma}=e^{z^2 h\cdot h/2}\)
follows by completing squares for real parameters and expanding
analytically. Comparing coefficients and using reflection proves \eqref{eq:2.51}.

For \(m\ge1\) introduce the Laguerre polynomial
\begin{equation}\label{eq:2.52}
 L_m^{p-1}(v)=\frac{v^{1-p}e^v}{m!}
       \left(\frac{d}{dv}\right)^m(e^{-v}v^{m+p-1}).
\end{equation}
The product rule gives \(L_m^{p-1}(0)=(p)_m/m!>0\) and
\begin{equation}\label{eq:2.53}
 \frac{L_m^{p-1}(v)}{L_m^{p-1}(0)}
   =\sum_{k=0}^m\frac{(-1)^k m^{\underline k}}{k!(p)_k}v^k,
 \qquad m^{\underline k}=\frac{m!}{(m-k)!}.
\end{equation}
For a polynomial \(g\) of degree less than \(m\), integration by parts
\(m\) times in \eqref{eq:2.52} gives
\begin{equation}\label{eq:2.54}
 \int_0^\infty g(v)L_m^{p-1}(v)v^{p-1}e^{-v}\,dv=0 .
\end{equation}
At infinity the exponential kills all boundary terms.
At zero the derivatives up to order \(m-1\) of
\(e^{-v}v^{m+p-1}\) vanish at least as \(v^p\).
If there were fewer than \(m\) distinct sign changes on the positive
axis, take \(g\) to be the product of the linear factors at all these
changes. The integrand would have constant sign and be nonzero on an
interval, contradicting \eqref{eq:2.54}.
Thus all \(m\) zeros are positive and simple.

Use a common variable \(u\) at every site. The homogenized approximant is
\begin{equation}\label{eq:2.55}
\begin{aligned}
 P_{r,m}(X,u)
 &=\frac{u^{2m}}{L_m^{p-1}(0)}
     L_m^{p-1}\left(\frac{r^2q(X)}{4mu^2}\right)\\
 &=\sum_{k=0}^m\frac{m^{\underline k}}{m^k}
   \frac{(-1)^k r^{2k} q(X)^k u^{2m-2k}}{4^k k!(p)_k}.
\end{aligned}
\end{equation}
The second formula defines the value at \(u=0\).
Up to a nonzero constant this is a product of factors
\(t^2-s\cdot s-\alpha u^2\) with \(\alpha>0\).
Each has roots \(-t\pm\sqrt{|s|^2+\alpha u^2}\) along the real time
direction and is positive at \(u=0,\ t>|s|\).
Consequently \(\prod_x P_{r_x,m}(X_x,u)\in\mathcal P(K_\Lambda)\),
as each restriction along the common reference direction is a product
of real-rooted factors. For fixed \(k\), \(m^{\underline k}/m^k\)
tends to one and lies in \([0,1]\).
By \eqref{eq:2.51}, \(P_{r,m}(X,1)\to M_r(-it,s)\) locally uniformly.

\paragraph{Inserting an edge.}
For real spins write
\begin{equation}\label{eq:2.56}
 \Psi_X(\phi)=\exp\sum_x(-it_x\phi_x^1+s_x\cdot\phi_x^\perp).
\end{equation}
Acting on this exponential, the differential operator in \eqref{eq:2.41}
at \(u=1\) has the multiplier
\begin{equation}\label{eq:2.57}
\begin{aligned}
 &\exp\left\{\frac J2\left[(\phi_x^1+\phi_y^1)^2+
                     |\phi_x^\perp+O\phi_y^\perp|^2\right]\right\}\\
 &\quad=\exp\left\{J\phi_x^1\phi_y^1+
 J(\phi_x^\perp)^{\mathsf T}O\phi_y^\perp+
 \frac J2(|\phi_x|^2+|\phi_y|^2)\right\}.
\end{aligned}
\end{equation}
Here the longitudinal sign comes from \((-i)^2=-1\) and the second
local squared norm uses \(O^{\mathsf T}O=I\).

For \(J=J_{xy}^1>0\) and \(d=N-1\), take a singular value decomposition
\(A_{xy}/J=U\operatorname{diag}(\sigma_j)V^{\mathsf T}\).
One obtains it by diagonalizing \((A_{xy}/J)^{\mathsf T}(A_{xy}/J)\)
and normalizing the images of its positive eigenvectors, completing
orthonormal bases on the remaining subspaces.
By \eqref{eq:2.47} every \(\sigma_j\in[0,1]\).
For \(\varepsilon\in\{-1,1\}^d\) set
\begin{equation}\label{eq:2.58}
 O_\varepsilon=U\operatorname{diag}(\varepsilon_j)V^{\mathsf T},
 \qquad p_\varepsilon=2^{-d}\prod_{j=1}^d(1+\varepsilon_j\sigma_j).
\end{equation}
These nonnegative weights are the probabilities of independent signs
with means \(\sigma_j\). Thus \(\sum p_\varepsilon=1\) and
\begin{equation}\label{eq:2.59}
 A_{xy}=J\sum_\varepsilon p_\varepsilon O_\varepsilon .
\end{equation}
The empty sign vector has weight one for \(d=0\).
When \(J=0\), the transverse matrix vanishes and the edge can be dropped.

Apply \eqref{eq:2.41} with \(Jp_\varepsilon,O_\varepsilon\) successively on each
edge. All generators commute because they differentiate only \(X\).
By \eqref{eq:2.57} their combined multiplier is
\begin{equation}\label{eq:2.60}
 \exp\left(U(\phi)+\tfrac12\sum_x d_x|\phi_x|^2\right),
 \qquad d_x=\sum_{y:\,xy\in\mathcal E}J_{xy}^1 ,
\end{equation}
where the sum counts incident edges. The extra factor on spheres is
the constant \(\exp(\sum_x d_x r_x^2/2)\).
If the same completion is used against a quartic density, the initial
mass must be \(b_x+d_x/2\), since the extra exponential adds
\(d_x|\phi_x|^2/2\) to the exponent. We shall implement the quartic
case by a direct transfer of the interactions between blocks.

\paragraph{Convergence after differentiation.}
Let \(\mathcal B\) denote the sum of the exponents of the edge operators
at \(u=1\). In nonnegative variables \(H_{xj}\) let \(\mathcal B_+\)
replace each coefficient by its modulus and each derivative by the
corresponding \(H\) derivative.
For each \(m\) the series obtained by taking absolute values of the
coefficients of \(\prod_xP_{r_x,m}(X_x,1)\) is bounded coefficientwise
by \(\prod_x M_{r_x}(H_x)\), by \eqref{eq:2.55}.
The latter series in turn is bounded coefficientwise by
\(\exp(\sum_{x,j}r_x H_{xj})\), since every coordinate of the spin has
modulus at most \(r_x\). Differentiation and multiplication with
nonnegative coefficients preserve these comparisons.

On \(|X_{xj}|\le R_{xj}\), the sum over all monomials and all orders of
differentiation in the expansion is therefore absolutely bounded by
\begin{equation}\label{eq:2.61}
 \left.e^{\mathcal B_+}\exp\left(\sum_{x,j}r_x H_{xj}\right)\right|_{H=R}
 =\exp\left(\sum_{x,j}r_x R_{xj}+\mathcal B_+(\mathbf r)\right),
 \qquad \mathbf r_{xj}=r_x .
\end{equation}
Here \(\mathcal B_+(\mathbf r)\) substitutes \(\mathbf r_{xj}\)
for each derivative. This follows term by term since the exponential
is an eigenfunction of each derivative.
The finite right side sums a common majorant independent of \(m\).
We can thus take the limit coefficient by coefficient inside the whole
differentiated series. The same bound applies before integrating
\(\Psi_X\) over the spheres, allowing insertion of \eqref{eq:2.60}
inside that integral. There is no upper bound on the finite couplings.

Divide the evolved polynomials by the positive spherical constant.
Their dehomogenizations converge locally uniformly to \(Z_\Lambda(-it,s)\).
Each is nonvanishing on the upper product tube by \Cref{thm:2.1}.
At \(t_x=i\eta,\ s_x=0\) with \(\eta>0\), the limit is an integral of
a strictly positive function. The Hurwitz principle proves \eqref{eq:2.48}
for all spherical sites.

\end{proof}

\subsection{Quartic spins, optimality, and truncated correlations}\label{subsec:2.4}

\paragraph{Curie--Weiss transfer.}
To finish \Cref{thm:2.2} we construct a spherical block whose total spin
has the desired quartic law. Let \(\sigma_j\), \(1\le j\le m\),
be independent uniform unit spins before tilting. Define
\begin{equation}\label{eq:2.62}
 Y_m=m^{-3/4}\sum_{j=1}^m\sigma_j,\qquad
 k_m=N\sqrt m+\gamma,\qquad \gamma\in\mathbb R .
\end{equation}
For large \(m\), \(k_m>0\). Tilt the joint law by
\(\exp(k_m|Y_m|^2/2)\) and normalize.
Apart from the constant diagonal contribution, its logarithmic weight is
\begin{equation}\label{eq:2.63}
 k_m m^{-3/2}\sum_{j<l}\sigma_j\cdot\sigma_l .
\end{equation}
This satisfies \eqref{eq:2.47} with equality when \(N\ge2\).

Under the tilted law take an independent centered Gaussian \(G_m\)
of covariance \(k_m^{-1}I\). For \(M(v)=\mathbb E e^{v\sigma^1}\)
under the original unit law, \(Y_m+G_m\) has density proportional to
\begin{equation}\label{eq:2.64}
 g_m(y)=e^{-k_m|y|^2/2}
        M(k_m m^{-3/4}|y|)^m .
\end{equation}
Indeed the term \(-k_m|Y_m|^2/2\) in the Gaussian exponent cancels
the tilt, leaving the linear term \(k_m y\cdot Y_m\).
The expectation under the original law then factors by independence.

Equation \eqref{eq:2.51} gives
\begin{equation}\label{eq:2.65}
\begin{aligned}
 M(v)&=1+\frac{v^2}{2N}+\frac{v^4}{8N(N+2)}+O(v^6),\\
 \log M(v)&=\frac{v^2}{2N}-\frac{v^4}{4N^2(N+2)}+O(v^6).
\end{aligned}
\end{equation}
The quadratic coefficient in \(\log g_m\) is
\begin{equation}\label{eq:2.66}
 -\frac{k_m}{2}+\frac{k_m^2}{2N\sqrt m}
 =\frac{\gamma}{2}+\frac{\gamma^2}{2N\sqrt m}.
\end{equation}
The fourth power in \(m\log M\) carries the factor \(k_m^4/m^2\to N^4\),
and the remainder on bounded \(y\) is \(O(m^{-1/2}|y|^6)\).
Consequently, locally uniformly in \(y\),
\begin{equation}\label{eq:2.67}
 g_m(y)\longrightarrow g(y)=
 \exp\left(\frac{\gamma}{2}|y|^2-c_N|y|^4\right),
 \qquad c_N=\frac{N^2}{4(N+2)} .
\end{equation}

We need every fixed quadratic exponential moment of the unsmoothed law.
The series \eqref{eq:2.51} gives \(M(v)<e^{v^2/(2N)}\) for real \(v\ne0\),
since \((p)_k>p^k\) for \(k\ge2\).
For real \(v\) and some \(\delta_N>0\) this implies
\begin{equation}\label{eq:2.68}
 \log M(v)\le\frac{v^2}{2N}-\delta_N\min(v^4,v^2).
\end{equation}
In fact the ratio of the deficit to the minimum has a positive limit
at zero by \eqref{eq:2.65}, a positive lower limit at infinity by
\(\log M(v)\le |v|\), and a positive minimum on compact intervening
annuli. Since \(k_m/\sqrt m\) stays between two positive constants,
\eqref{eq:2.64}, \eqref{eq:2.66} and \eqref{eq:2.68} give, for large \(m\),
\begin{equation}\label{eq:2.69}
 \log g_m(y)\le C|y|^2-c\min(|y|^4,\sqrt m\,|y|^2)
\end{equation}
with \(c>0\) and \(C\) finite independent of \(m\).
For \(L>0\) choose \(R,m_0\) with
\(c\min(R^2,\sqrt{m_0})\ge C+L+1\).
For \(m\ge m_0\) and \(|y|\ge R\), \(e^{L|y|^2}g_m(y)\le e^{-|y|^2}\).
On the ball use local uniform convergence.
Thus the normalizing integrals tend to \(\int g>0\), the normalized
densities converge in \(L^1\), and the smoothed laws have uniformly
bounded \(L\)-exponential moments of the squared norm for \(m\ge m_0\).

Since \(y\mapsto e^{L|y|^2}\) is convex and \(\mathbb E[G_m\mid Y_m]=0\),
averaging the supporting tangent inequality at \(Y_m\) gives
\begin{equation}\label{eq:2.70}
 \mathbb E e^{L|Y_m|^2}\le \mathbb E e^{L|Y_m+G_m|^2},
 \qquad
 \sup_{m\ge m_0(L)}\mathbb E e^{L|Y_m|^2}<\infty .
\end{equation}
Also \(\mathbb P(|G_m|>\eta)\le N/(k_m\eta^2)\to0\).
For bounded continuous test functions the difference of the two
expectations tends to zero by first restricting to a large ball using
\eqref{eq:2.70}, then using uniform continuity there for \(|G_m|\le\eta\),
and finally sending \(\eta\) to zero.
Hence \(Y_m\) converges weakly to the normalized law in \eqref{eq:2.67}.
For prescribed \(\lambda,b\) in \eqref{eq:2.46} set
\begin{equation}\label{eq:2.71}
 a=(c_N/\lambda)^{1/4},\qquad \gamma=-2ba^2.
\end{equation}
Under \(\phi=ay\) the exponent in \eqref{eq:2.67} becomes
\(-b|\phi|^2-\lambda|\phi|^4\). This allows every real \(b\).

\paragraph{Several blocks and the fields.}
Use independent blocks at the quartic sites, each with its own
\(a_x,\gamma_x\), leaving a spherical site as one original spin.
For a block let \(w_x=a_xm^{-3/4}\) and write
\(\phi_x=w_x\sum_j\sigma_{xj}\). For a spherical site take \(w_x=1\)
with the single spin of radius \(r_x\). Each intersite edge expands
over all pairs of constituents as
\begin{equation}\label{eq:2.72}
 (J_{xy}^1,A_{xy})\longmapsto
 (w_xw_yJ_{xy}^1,w_xw_y A_{xy}),\qquad
 h_{xj}=w_xh_x .
\end{equation}
All scalings preserve \eqref{eq:2.47} and the open field condition.
Together with \eqref{eq:2.63} these give a spherical system.
The block normalizations and omitted diagonal terms give only positive
constants independent of the fields.

Under the independent tilted block laws, the vector of all block sums
converges weakly to the product of the desired laws.
Indeed the independent smoothed densities converge jointly in \(L^1\)
by telescoping their product, and the preceding uniform continuity
argument removes the finitely many Gaussian vectors at once.
Unchanged spherical variables can be integrated against their fixed laws.
For a compact set of fields, \eqref{eq:2.49} bounds the integrand, including
any fixed spin monomial, by
\begin{equation}\label{eq:2.73}
 C_1\exp\left(C_2\sum_{x\ \mathrm{in\ blocks}}|Y_{m,x}|^2\right).
\end{equation}
The expectation of the same exponential with \(C_2+1\) is bounded
uniformly for large \(m\) by \eqref{eq:2.70} and independence.
The contribution from \(\sum|Y_{m,x}|^2>R^2\) is therefore \(O(e^{-R^2})\)
uniformly, also for the limiting laws.
After a continuous cutoff the integrands are uniformly continuous in
the fields on compact sets. A finite net of fields and weak convergence
at its points give uniform convergence there.
Removing the cutoff proves locally uniform convergence of the transforms
and their derivatives.

The spherical result and the Hurwitz principle yield \eqref{eq:2.48}
since the limit is positive at real fields in the domain.
For the polynomial assertion, the substitution \eqref{eq:2.72} maps the
macroscopic product cone into the microscopic product cone.
Restricting the homogenized polynomials by this map, keeping \(u\)
unchanged, retains hyperbolicity by change of direction, and retains
nonvanishing on the prescribed real cone at \(u=0\).
For each sufficiently large \(m\), take a spherical polynomial within
\(1/m\) of the normalized block transform on the field ball of radius
\(m\). These restricted polynomials give the claimed sequence.

\paragraph{Optimality on two sites.}
For a unit spherical spin write
\begin{equation}\label{eq:2.74}
 M_1(-it,s)=F(t^2-s\cdot s),\qquad
 F(v)=\sum_{k\ge0}\frac{(-v)^k}{4^k k!(N/2)_k}.
\end{equation}
We first prove the existence of a simple positive zero \(\alpha\) of \(F\).
Set \(f(t)=F(t^2)\) and \(y(t)=t^{(N-1)/2}f(t)\) for \(t>0\).
If \(a_k\) is the coefficient of \(t^{2k}\) in \(f\), then
\(2(k+1)(2k+N)a_{k+1}=-a_k\). Comparing coefficients in the first
line below and substituting \(f=t^{-(N-1)/2}y\) in that line gives
\begin{equation}\label{eq:2.75}
 \begin{aligned}
 f''+\frac{N-1}{t}f'+f&=0,\\
 y''+\left(1-\frac{(N-1)(N-3)}{4t^2}\right)y&=0 .
 \end{aligned}
\end{equation}
Consider the second equation.
Its coefficient of \(y\) exceeds \(1/2\) for large \(t\).
If there is no zero there, change sign so \(y>0\).
Then \(y''\le-y/2<0\). A negative derivative would force a zero,
whereas a nonnegative derivative throughout would keep \(y\) bounded
below by a positive constant, forcing its derivative eventually negative.
Every positive zero of \(f\) is simple, since vanishing of both \(f,f'\)
would imply vanishing of all derivatives by \eqref{eq:2.75}, contrary to \(f(0)=1\).
As \(2t>0\), the resulting zero of \(F\) is simple.

Let \(J=J^1<\|A\|_\mathrm{op}\). Take real \(t_x,t_y>0,s_x,s_y\)
with \(q(t_i,s_i)=\alpha\) at both sites. Add \(r\in\mathbb C\)
to each \(t_i\), and multiply the edge by \(\varepsilon\).
Write the resulting transform as \(Z_\varepsilon(r)\).
At zero coupling it is the product of the two functions in \eqref{eq:2.74}.
Its first coupling derivative at zero applies
\begin{equation}\label{eq:2.76}
 -J\partial_{t_x}\partial_{t_y}
       +\sum_{j,k}A_{jk}\partial_{s_{xj}}\partial_{s_{yk}}
\end{equation}
to that product by differentiation under the integral.
At \(r=0\) the derivatives of a factor are \(2t_iF'(\alpha)\)
and \(-2s_i F'(\alpha)\), respectively. Thus
\begin{equation}\label{eq:2.77}
 \frac{Z_\varepsilon(r)}{4t_xt_y F'(\alpha)^2}
 =r^2+\varepsilon\left(\frac{s_x^{\mathsf T}A s_y}{t_xt_y}-J\right)
 +O(|r|^3+|\varepsilon r|+|\varepsilon|^2).
\end{equation}
The remainder is uniform near the origin by the convergent power series
in both variables for bounded spins.

If \(\|A\|_\mathrm{op}>0\), choose unit vectors \(u,v\) with
\(u^{\mathsf T}Av=\|A\|_\mathrm{op}\). Take \(s_x=Lu,\ s_y=Lv\) and
\(t_x=t_y=\sqrt{L^2+\alpha}\). The coefficient of \(\varepsilon\)
tends to \(\|A\|_\mathrm{op}-J>0\), so fix \(L\) making it positive.
If \(\|A\|_\mathrm{op}=0\), including \(N=1\), take \(s_x=s_y=0\)
and \(t_x=t_y=\sqrt\alpha\), giving \(-J>0\).
Denote this positive coefficient by \(c\).
With \(r=\sqrt\varepsilon\,z\), division by \(\varepsilon>0\)
in \eqref{eq:2.77} gives the locally uniform limit \(z^2+c\).
The count \eqref{eq:2.7} on a small circle about \(i\sqrt c\) supplies a
zero with \(\Im r>0\) for every sufficiently small \(\varepsilon>0\).
Both physical longitudinal fields have real part \(\Im r>0\).
Equivalently one may fix the interaction and take spherical radii
with product \(\varepsilon\), dividing each physical field by its
radius. Positive rescalings preserve the domain. This proves the
universal optimality in \Cref{thm:2.2}. \(\square\)

\paragraph{Corollary (Real transverse fields and finite layers).}
For every system of \Cref{thm:2.2},
\begin{equation}\label{eq:2.78}
 \Re h_x^1>0,\qquad h_x^\perp\in\mathbb R^{N-1}
 \quad(x\in\Lambda)
 \quad\Longrightarrow\quad Z_\Lambda(h)\ne0 .
\end{equation}
There is no restriction on the magnitudes, relative directions, or
site dependence of these real fields. The same conclusion holds on any
finite collection of layers, with arbitrary ferromagnetic couplings
within and between layers and arbitrary choices of the permitted
single-site measures in the different layers.

Indeed, the transverse imaginary parts vanish in \eqref{eq:2.48}.
For layers take the disjoint union of their vertex sets, labeling a site
by \((x,\ell)\). Every term \(c\,\phi_{x,\ell}\cdot\phi_{y,k}\)
with \(c\ge0\) has \(J^1=c,\ A=cI\), so \eqref{eq:2.47} holds also
when \(x=y\) and \(\ell\ne k\). More generally, each such edge can
carry any anisotropic data satisfying \eqref{eq:2.47}.
Parallel interactions can be combined by the triangle inequality.
An isotropic self-interaction is constant on a sphere and merely
shifts \(b_x\) in \eqref{eq:2.46}. Applying the theorem on the union proves
the assertion. In particular the conclusion applies separately to every
fixed realization of real transverse fields.

\begin{proposition}[Longitudinal--transverse truncated correlation bound]\label{prop:2.3}
Let \(N\ge2\) and consider any classical \(O(N)\) ferromagnet of
\Cref{thm:2.2}, with \(U=\sum_{xy}\beta_{xy}\phi_x\cdot\phi_y\),
\(\beta_{xy}\ge0\). At longitudinal fields \(h_x e_1\) with \(h_x\ge0\)
write \(X_x=\phi_x^1,\ Y_x=\phi_x^2\) and \(m_x=\langle X_x\rangle_h\),
where brackets denote the integral normalized by \(Z_\Lambda(h)\).
Set \(L_{xy}=\langle X_xX_y\rangle_h-m_xm_y\) and
\(T_{xy}=\langle Y_xY_y\rangle_h\).
For all \(x,y\), including \(x=y\),
\begin{equation}\label{eq:2.79}
 |L_{xy}|\le T_{xy}.
\end{equation}
In fact the \(h_x\) may have arbitrary real signs, and any fixed unit
transverse direction may be used in place of \(e_2\).

\end{proposition}

\begin{proof}
We first derive the differential inequality that will be used at the
real background. Let \(p\) be a real \(K\)-stable polynomial and
\(\xi\) a real point with \(p(\xi)\ne0\). For \(v,w\in K\) and
\(\eta>0\), the polynomial
\(z\mapsto p(\xi+i\eta w+zv)\) has no zeros with \(\Im z\ge0\)
since \(\eta w+(\Im z)v\in K\). Its logarithmic derivative at zero
is a sum of \(1/(-\alpha)\) over zeros \(\alpha\) in the lower
half-plane, or zero if constant. Each summand has negative imaginary part.
Hence
\begin{equation}\label{eq:2.80}
 \Im\frac{D_vp}{p}(\xi+i\eta w)\le0 .
\end{equation}
At \(\xi\) the quotient is real, and the linear term in its Taylor
expansion in \(\eta\) is \(i\eta D_wD_v\log p(\xi)\).
Dividing by \(\eta\) and letting it decrease to zero gives
\begin{equation}\label{eq:2.81}
 D_wD_v\log p(\xi)
 =\frac{pD_wD_vp-D_wp\,D_vp}{p^2}(\xi)\le0 .
\end{equation}
Continuity gives this for \(v,w\in\overline K\), including \(v=w\).
The formula passes to locally uniform limits of such polynomials at
every real point where the limit is nonzero, by convergence of derivatives.

By isotropy choose component \(Y\) as the time coordinate in \Cref{thm:2.2},
so its physical field is \(-it\) and that of \(X\) is \(s^1\).
The given background \(t=0,\ s_x^1=h_x\), with all other fields zero,
is real and its partition function is positive.
For \(\epsilon,\eta\in\{-1,1\}\) take the two closed-cone derivatives
\begin{equation}\label{eq:2.82}
 D_{x,\epsilon}=\partial_{t_x}+\epsilon\partial_{s_x^1},
 \qquad
 D_{y,\eta}=\partial_{t_y}+\eta\partial_{s_y^1} .
\end{equation}
All unlisted components of the directions are zero.
The first derivative of the logarithm is the mean of the corresponding
linear observable and the second is its bilinear covariance, by the
quotient rule in \eqref{eq:2.81}. Simultaneous reflection \(Y\mapsto-Y\)
fixes the background and kills both \(Y\) means and mixed covariances.
Thus \eqref{eq:2.81} becomes
\begin{equation}\label{eq:2.83}
 0\ge D_{x,\epsilon}D_{y,\eta}\log Z_\Lambda
      =-T_{xy}+\epsilon\eta L_{xy}.
\end{equation}
Both signs occur, proving \eqref{eq:2.79}.
\end{proof}

The single-site hypothesis has content here. Rotation invariance alone
would allow a measure supported at the origin and on the unit sphere.
For a large fixed \(H>0\) give the origin mass \(M_1(He_1)\) and the
sphere total mass one before normalization. At field \(He_1\) the two
pieces have equal probability. On the sphere the tilted law concentrates
at \(e_1\), since the mass of \(\{\phi^1\le1-\delta\}\) relative to the
cap \(\{\phi^1>1-\delta/2\}\) is bounded by a constant times
\(e^{-H\delta/2}\). As \(H\) increases in this family of examples,
the one-site longitudinal variance tends to \(1/4\) and the transverse
second moment tends to zero. Thus an extension to all radial laws
would already fail on one site.

\subsection{The exact quantum threshold for finite spins}\label{subsec:2.5}

At site \(x\) let \(S_x\in\{\tfrac12,1,\tfrac32,\ldots\}\) and write
\(X_x,Y_x,W_x\) for its three spin operators, with \(X_x\) longitudinal
and \(\mathbf S_x^\perp=(Y_x,W_x)^{\mathsf T}\).
We use units in which \([X,Y]=iW\) and its cyclic permutations hold.
In the basis \(|k\rangle\), \(0\le k\le 2S\), the spin matrices are given by
\begin{equation}\label{eq:2.84}
\begin{aligned}
 X|k\rangle&=(S-k)|k\rangle,\\
 (Y+iW)|k\rangle&=\sqrt{k(2S-k+1)}\,|k-1\rangle,\qquad
 Y-iW=(Y+iW)^\dagger ,
\end{aligned}
\end{equation}
with zero action at the missing endpoint.
On \(\mathcal H=\bigotimes_x\mathbb C^{2S_x+1}\) put
\begin{equation}\label{eq:2.85}
\begin{aligned}
 H_0&=\sum_{xy\in\mathcal E}
   [J_{xy}^1 X_xX_y+(\mathbf S_x^\perp)^{\mathsf T}A_{xy}\mathbf S_y^\perp],\\
 B(h)&=\sum_x(h_x^1X_x+h_x^\perp\cdot\mathbf S_x^\perp),\\
 H(h)&=H_0+B(h),\qquad Z_\Lambda^\mathrm{q}(h)=\operatorname{Tr}e^{H(h)} .
\end{aligned}
\end{equation}
Thus \(H(h)\) denotes the Gibbs exponent, including the sign and
inverse temperature.
The matrices \(A_{xy}\) are real \(2\times2\), with the orientation
convention of \eqref{eq:2.44}. Exclude self-loops and combine parallel edges in a common orientation by summing their longitudinal coefficients and transverse matrices before testing either implication.

\begin{theorem}[Quantum optimal anisotropic Lorentz-cone Lee--Yang theorem]\label{thm:2.4}
For every fixed finite simple graph so obtained, every assignment of finite \(SU(2)\) spins
as above, and every fixed collection of couplings, one has
\begin{equation}\label{eq:2.86}
 Z_\Lambda^\mathrm{q}(h)\ne0\ (\forall h\in\mathcal D_{\Lambda,3}^{+})
 \ \Longleftrightarrow\
 J_{xy}^1\ge\|A_{xy}\|_\mathrm{op}\ (\forall xy\in\mathcal E).
\end{equation}
The transform is entire for all couplings. Under these inequalities
it is also nonvanishing throughout \(\mathcal D_{\Lambda,3}^{-}\).
In particular real transverse fields of arbitrary directions and sizes
are allowed when \(\Re h_x^1>0\) everywhere.
In the variables \(h^1=-it,\ h^\perp=s\) it is a locally uniform limit
of real polynomials whose homogenizations belong to
\(\mathcal P(\mathcal L_3^\Lambda)\).

For diagonal \(A\) the threshold is the larger absolute diagonal entry.
For \(A=\left(\begin{smallmatrix}a&b\\-b&a\end{smallmatrix}\right)\)
it is \(\sqrt{a^2+b^2}\), since \(A^{\mathsf T}A=(a^2+b^2)I\).
The proof allows unrelated rotations on different edges.

\end{theorem}

\begin{proof}
\emph{Proof strategy.} We realize each spin-$S_x$ representation inside the symmetric subspace $\operatorname{Sym}^{2S_x}(\mathbb{C}^2)$ of $2S_x$ spin-$1/2$ constituents, prove open disk-stability for two-qubit interaction gates at the exact operator-norm threshold $J_{xy}^1 \ge \|A_{xy}\|_{\mathrm{op}}$, and prove closed-bidisk stability for strict one-qubit field factors. Asano--Ruelle leg contraction and symmetric-power projection establish sufficiency for all finite spins, while strong-field compression onto the maximal-weight subspace of a single violating edge proves exact fixed-graph necessity.

We give the contraction argument underlying the quantum Lee--Yang
method \cite{Asa70} in a form that keeps the boundary of the disk explicit.
Write \(\mathbb D=\{z:|z|<1\}\) and use the Pauli matrices
\begin{equation}\label{eq:2.87}
 \sigma_z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 U=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 V=\begin{pmatrix}0&-i\\i&0\end{pmatrix}.
\end{equation}
They correspond in order to \(2X,2Y,2W\) for spin \(1/2\).
For a matrix \(T\) on \(m\) qubits use the multiaffine polynomial
\begin{equation}\label{eq:2.88}
 \mathcal F_T(u,v)=
 \sum_{\alpha,\beta\in\{0,1\}^m}T_{\alpha\beta}u^\alpha v^\beta ,
 \qquad u^\alpha=\prod_j u_j^{\alpha_j}.
\end{equation}
Call \(T\) disk-stable if this polynomial is nonzero on \(\mathbb D^{2m}\).
A tensor product with disjoint variables multiplies the polynomials.
The one-qubit identity has polynomial \(1+uv\).

\paragraph{Contraction of indices.}
Let a multiaffine polynomial in two distinguished variables and other
variables be nonvanishing in the open polydisk. Write it as
\begin{equation}\label{eq:2.89}
 P=A+Bu+Cv+Duv .
\end{equation}
Fix all remaining variables in their disks. Then \(A\ne0\), and
\(A+(B+C)z+Dz^2\) has no root in \(\mathbb D\).
If \(D\ne0\) the product of its two roots has modulus at least one,
so \(|D|\le|A|\), also true for \(D=0\).
Consequently the operation
\begin{equation}\label{eq:2.90}
 P\longmapsto A+\lambda D,\qquad |\lambda|<1
\end{equation}
preserves nonvanishing, since \(|A+\lambda D|\ge(1-|\lambda|)|A|\).
For \(\lambda=1\) it sums the two equal binary indices and discards
unequal ones. Performing all contractions between the column indices of
one operator and the row indices of the next with \(\lambda<1\),
then taking \(\lambda\uparrow1\), proves by the Hurwitz principle that
a nonzero product of disk-stable matrices is disk-stable.
Indeed the limiting polynomial is zero identically precisely when all
entries of the product are zero. The same reasoning applies to any
matrix limit known to be nonzero.

A trace requires a strict conclusion at the last contraction.
Let \(G_1,\ldots,G_M\) be disk-stable operators on the same qubits
and \(F_j\) tensor products of one-qubit matrices whose polynomials
are nonvanishing on the \textbf{closed} bidisk. Then
\begin{equation}\label{eq:2.91}
 \operatorname{Tr}(G_1F_1\cdots G_MF_M)\ne0 .
\end{equation}
Indeed, by compactness, the finitely many one-qubit polynomials remain
nonzero for \(|u|,|v|\le R\) with some common \(R>1\).
In the product of all generating polynomials, first use independent
variables and enlarge each variable at every \(F_j\) by the factor \(R\).
Each index at an \(F_j\) is paired with exactly one index at a \(G_j\)
or its cyclic neighbor. Apply \eqref{eq:2.90} to every pair with
\(\lambda=R^{-1}\). Each matched index equal to one gives \(R R^{-1}=1\),
and each matched zero gives one. The resulting scalar is exactly the
trace and each contraction preserved nonvanishing.

\paragraph{The two-qubit exponential.}
In this calculation juxtaposition of Pauli matrices means tensor product.
Write
\begin{equation}\label{eq:2.92}
 K=J\sigma_z\sigma_z+aUU+bUV+cVU+dVV,\qquad
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix}.
\end{equation}
We show directly for every \(\tau>0\) that
\begin{equation}\label{eq:2.93}
 e^{\tau K}\ \text{is disk-stable}
 \quad\Longleftrightarrow\quad J\ge\|A\|_\mathrm{op}.
\end{equation}
First consider the two generators
\begin{equation}\label{eq:2.94}
 K_+=\sigma_z\sigma_z+UU+VV,\qquad K_-=\sigma_z\sigma_z+UU-VV .
\end{equation}
For the swap \(P\) of two qubits and
\(\Phi=(|00\rangle+|11\rangle)/\sqrt2\), direct application to the
four basis vectors gives
\begin{equation}\label{eq:2.95}
 K_+=2P-I,\qquad K_-=4|\Phi\rangle\langle\Phi|-I .
\end{equation}
Indeed \(UU+VV\) interchanges \(01,10\) with coefficient two and
annihilates \(00,11\), while \(UU-VV\) interchanges \(00,11\) with
coefficient two and annihilates the other pair.
Using \(P^2=I\) and the rank-one projection in \eqref{eq:2.95}, one obtains for
\(\gamma\ge0\)
\begin{equation}\label{eq:2.96}
\begin{aligned}
 e^{\gamma K_+}&=e^{-\gamma}
       (\cosh(2\gamma)I+\sinh(2\gamma)P),\\
 e^{\gamma K_-}&=e^{-\gamma}
       (I+(e^{4\gamma}-1)|\Phi\rangle\langle\Phi|).
\end{aligned}
\end{equation}
With row variables \(u,v\) and column variables \(r,s\) their polynomials
respectively have the forms
\begin{equation}\label{eq:2.97}
\begin{aligned}
 &a_0(1+ur)(1+vs)+b_0(1+us)(1+vr),\\
 &a_1(1+ur)(1+vs)+b_1(1+uv)(1+rs),
 \qquad a_j>0,\quad b_j\ge0 .
\end{aligned}
\end{equation}
For the first polynomial divide by \((1+us)(1+vr)\).
The quotient is \(a_0 f(r)/f(s)+b_0\), with
\(f(w)=(1+uw)/(1+vw)\).
If \(u=v\) it is positive. Otherwise the image \(z=f(w)\) of the
unit disk is exactly
\begin{equation}\label{eq:2.98}
 |1-z|<|vz-u| .
\end{equation}
This follows by solving for \(w\). Expansion shows a disk since
\(1-|v|^2>0\), and it avoids zero since \(|u|<1\).
Two points in this convex disk cannot lie on opposite rays about zero.
Hence \(f(r)/f(s)\notin(-\infty,0]\). The second polynomial in
\eqref{eq:2.97} follows from the first form by interchanging \(v,s\)
and changing the coefficients. Both exponentials are disk-stable.

Conjugation on one qubit by \(e^{-i\theta \sigma_z/2}\) multiplies its row and
column variables by opposite unit phases and leaves disk stability
unchanged. Matrix multiplication in \eqref{eq:2.87} gives
\begin{equation}\label{eq:2.99}
 U\longmapsto (\cos\theta)U+(\sin\theta)V,\qquad
 V\longmapsto -(\sin\theta)U+(\cos\theta)V .
\end{equation}
Thus rotations at the two ends implement independent \(SO(2)\) actions
on \(A\). Starting with the ordinary singular value decomposition,
absorb any determinant \(-1\) into the second column and the sign of
the second singular value. This gives
\begin{equation}\label{eq:2.100}
 A=R_1\operatorname{diag}(\alpha,\eta)R_2^{\mathsf T},
 \qquad R_i\in SO(2),\qquad \alpha=\|A\|_\mathrm{op},\quad|\eta|\le\alpha .
\end{equation}
It suffices to consider the rotated generator
\begin{equation}\label{eq:2.101}
 K'=J\sigma_z\sigma_z+\alpha UU+\eta VV
 =\tfrac{\alpha+\eta}{2}K_+
  +\tfrac{\alpha-\eta}{2}K_-+(J-\alpha)\sigma_z\sigma_z .
\end{equation}
These terms commute since distinct Pauli matrices anticommute at each
of two sites. Also \(\sigma_z\sigma_z\) is the average of \(K_+\) and
\(\sigma_z\sigma_z-UU-VV\), the latter a rotation of \(K_+\) at just one end.
Their exponentials at nonnegative times are disk-stable and invertible.
For \(J\ge\alpha\) we can exponentiate \eqref{eq:2.101} as a product with
nonnegative times and use contraction. This proves sufficiency.

For the reverse implication set \(p=\alpha-\eta,\ q=\alpha+\eta\).
In the ordered pairs of states \((00,11)\) and \((01,10)\) the two
blocks of \(K'\) are respectively \(JI+pU\) and \(-JI+qU\).
Exponentiating each block and setting \(u=v=r=s=i\rho\) gives
\begin{equation}\label{eq:2.102}
 \mathcal F_{e^{\tau K'}}=
 e^{\tau J}\big[(1+\rho^4)\cosh(\tau p)-2\rho^2\sinh(\tau p)\big]
 -2\rho^2e^{-\tau J+\tau q}.
\end{equation}
It is positive at zero and at \(\rho=1\) equals
\(2(e^{\tau(J-p)}-e^{\tau(-J+q)})\), negative if \(J<\alpha\).
A zero with \(0<\rho<1\) proves \eqref{eq:2.93}.
This gate calculation is local to each edge. The necessity assertion
for a full Gibbs trace will require a separate argument.

\paragraph{The field and its polynomial approximation.}
For a one-qubit matrix \(B=z\sigma_z+xU+yV\) put \(\mathcal J=\sigma_z\).
Using \(\sigma_zU=iV,\ \sigma_zV=-iU\), we obtain
\begin{equation}\label{eq:2.103}
 B^\dagger\mathcal J+\mathcal JB
 =2\big[(\Re z)I-(\Im x)V+(\Im y)U\big]=:C .
\end{equation}
The traceless part inside the brackets squares to
\(((\Im x)^2+(\Im y)^2)I\), so
\begin{equation}\label{eq:2.104}
 C\succ0\quad\Longleftrightarrow\quad
 \Re z>\sqrt{(\Im x)^2+(\Im y)^2}.
\end{equation}
There is no term involving \(\Re x,\Re y\).
For \(T_\tau=e^{\tau B}\), differentiation gives
\begin{equation}\label{eq:2.105}
 T_\tau^\dagger\mathcal JT_\tau-\mathcal J
   =\int_0^\tau T_a^\dagger C T_a\,da .
\end{equation}
Under \eqref{eq:2.104} the integral is positive definite for \(\tau>0\)
since \(T_a\) is invertible. For \(|v|\le1\) the vector
\(w=(1,v)^{\mathsf T}\) has \(w^\dagger\mathcal Jw\ge0\).
Thus \(T_\tau w=(a,b)^{\mathsf T}\) satisfies \(|a|>|b|\),
which implies
\begin{equation}\label{eq:2.106}
 (1,u)T_\tau(1,v)^{\mathsf T}\ne0
 \qquad(|u|\le1,\ |v|\le1).
\end{equation}
For the weak field inequality \(C\succeq0\), the same argument starts
with \(|v|<1\) and proves open disk stability.

We need polynomials in the fields enjoying \eqref{eq:2.106} everywhere in the
strict cone. For \(\delta>0\) put
\begin{equation}\label{eq:2.107}
 Q=I+\delta B,\qquad P=I-\delta B,\qquad
 d=1-\delta^2(z^2+x^2+y^2),\qquad T=Q^2 .
\end{equation}
Since \(B^2=(z^2+x^2+y^2)I\), \(PQ=dI\). Subtracting the two
quadratic forms for \(Q\) and \(P\) yields
\begin{equation}\label{eq:2.108}
 T^\dagger\mathcal JT-|d|^2\mathcal J
 =Q^\dagger(Q^\dagger\mathcal JQ-P^\dagger\mathcal JP)Q
 =2\delta Q^\dagger C Q .
\end{equation}
For nonzero \(w\) with \(w^\dagger\mathcal Jw\ge0\), \(Qw=0\)
would imply \(Bw=-\delta^{-1}w\), hence
\(w^\dagger Cw=-2\delta^{-1}w^\dagger\mathcal Jw\le0\).
This is impossible for \(C\succ0\).
It follows from \eqref{eq:2.108} that \((Tw)^\dagger\mathcal J(Tw)>0\),
even when \(d=0\). Thus \((I+\delta B)^2\) has the required
closed-bidisk property without any invertibility assumption.

\paragraph{Products and symmetric powers.}
We record a norm estimate used in taking all product limits.
Suppose \(D\) is a matrix and
\(M_n=I+D/n+O(n^{-2})\), uniformly on a compact parameter set on
which \(D\) is bounded. By the exponential series
\(\|M_n-e^{D/n}\|\le C/n^2\) and both norms are at most \(1+C'/n\).
Telescoping the difference of the powers gives
\begin{equation}\label{eq:2.109}
 \|M_n^n-e^D\|\le n(1+C'/n)^{n-1}C/n^2\longrightarrow0 .
\end{equation}
In particular, for a fixed finite sum one can use the product of
exponentials of its terms divided by \(n\), in any fixed order.
Products of finitely many locally uniform matrix limits converge
locally uniformly by the same telescoping bound.

At \(x\) take \(m_x=2S_x\) qubits and put
\begin{equation}\label{eq:2.110}
 (\widehat X_x,\widehat Y_x,\widehat W_x)
 =\tfrac12\sum_{a=1}^{m_x}((\sigma_z)_{xa},U_{xa},V_{xa}).
\end{equation}
The subspace invariant under all permutations at the site is
\(\operatorname{Sym}^{m_x}(\mathbb C^2)\).
It has the orthonormal basis consisting of the normalized sums of strings
with \(k\) ones, for \(0\le k\le m_x\).
The first operator in \eqref{eq:2.110} has eigenvalue \(m_x/2-k\).
The sum of the raising matrices \((U+iV)/2\) changes a one to a zero.
Each output string with \(k-1\) ones has \(m_x-k+1\) preimages,
so its coefficient between normalized vectors is
\begin{equation}\label{eq:2.111}
 (m_x-k+1)\sqrt{\binom{m_x}{k-1}/\binom{m_x}{k}}
       =\sqrt{k(m_x-k+1)} .
\end{equation}
This identifies the restriction with \eqref{eq:2.84}.
The construction permits different \(m_x\) at every site.

Write \(P_{ab}^{(x)}\) for the swap of qubits \(a,b\) at site \(x\)
and \(\Pi_x\) for the orthogonal projection onto
\(\operatorname{Sym}^{m_x}(\mathbb C^2)\). Define
\begin{equation}\label{eq:2.112}
 L_x=\sum_{a<b}(P_{ab}^{(x)}-I),\qquad
 \Pi=\prod_x\Pi_x .
\end{equation}
Since a swap is a self-adjoint involution,
\(\langle v,(I-P_{ab}^{(x)})v\rangle=\|v-P_{ab}^{(x)}v\|^2/2\).
Thus \(L_x\preceq0\) and its kernel is precisely the symmetric subspace,
as transpositions generate every permutation. Diagonalizing these
commuting operators in the finite tensor product shows that
\begin{equation}\label{eq:2.113}
 \lim_{c\to\infty}\exp(c\sum_x L_x)=\Pi
 \quad\text{in operator norm}.
\end{equation}
The formula includes \(m_x=1\), when \(L_x=0\).
By \eqref{eq:2.95}, \(P_{ab}^{(x)}-I=(K_+-I)/2\) on that pair.
Its exponential at nonnegative time is disk-stable.

Lift \(H_0\) to \(\widehat H_0\) by \eqref{eq:2.110}.
Each edge expands into all its qubit pairs with Pauli coefficients
\(J_{xy}^1/4,A_{xy}/4\). These obey \eqref{eq:2.93} under the asserted
inequalities. Each collective spin commutes with all within-site
permutations, so the lifted interaction and the fields commute with
every \(L_x\) and with \(\Pi\).
For \(a,c\ge0\), applying \eqref{eq:2.109} to the individual qubit edges
shows that \(\exp(a\widehat H_0+c\sum_x L_x)\) is disk-stable.
The approximating products and the limiting exponential are invertible,
so the zero-polynomial alternative never occurs.
Letting \(c\to\infty\) gives the useful matrix assertion
\begin{equation}\label{eq:2.114}
 G_a:=\Pi e^{a\widehat H_0}\quad\text{is disk-stable for all }a\ge0.
\end{equation}
Indeed it is invertible on \(\operatorname{Ran}\Pi\) and thus nonzero
on the enlarged space. This proves stability of the projection itself
at \(a=0\).

\paragraph{Static sufficiency.}
Let \(B_{xa}(h)=(h_x^1(\sigma_z)_{xa}+h_x^2U_{xa}+h_x^3V_{xa})/2\),
with the two transverse components labeled \(2,3\).
Define
\begin{equation}\label{eq:2.115}
 D_n(h)=\bigotimes_{x,a}\left(I+\frac{B_{xa}(h)}{2n}\right)^2,
 \qquad
 P_n(h)=\operatorname{Tr}\left[(G_{1/n}D_n(h))^n\right].
\end{equation}
Here and below each factor of a displayed tensor product acts on its
own qubit. For \(h\in\mathcal D_{\Lambda,3}^+\) each factor of \(D_n\)
satisfies \eqref{eq:2.106} by \eqref{eq:2.108}. Equations \eqref{eq:2.114} and \eqref{eq:2.91}
give \(P_n(h)\ne0\) throughout that domain.
The factors within each site are identical, so \(D_n\) commutes with
all site permutations. All copies of \(\Pi\) collapse to a single
projection and the trace equals the trace on \(\operatorname{Ran}\Pi\).
There \(D_n=I+B(h)/n+O(n^{-2})\) on compact sets by expansion, and
\(e^{\widehat H_0/n}=I+H_0/n+O(n^{-2})\) under the identification
\eqref{eq:2.111}. By \eqref{eq:2.109}, \(P_n\to Z_\Lambda^\mathrm{q}\) locally uniformly.
The limit is entire by the matrix exponential series. At real fields
in the domain \(H(h)\) is Hermitian, so the trace is a sum of positive
exponentials of real eigenvalues. The Hurwitz principle gives the
positive-domain assertion.

To check the real polynomial statement, let \(\mathcal C\) be complex
conjugation in the string basis and set
\begin{equation}\label{eq:2.116}
 \Theta=\left(\bigotimes_{x,a}U_{xa}\right)\mathcal C .
\end{equation}
This antiunitary fixes \(U,V\) and reverses \(\sigma_z\), since conjugation
changes the sign of \(V\) and conjugation by \(U\) changes the signs
of both \(V,\sigma_z\). It fixes \(\Pi\) and \(\widehat H_0\).
For real \(t,s\) it fixes every field factor with \(h^1=-it,\ h^\perp=s\).
Conjugation by \(\Theta\) preserves the order of multiplication and
complex conjugates the trace. Hence
\(p_n(t,s)=P_n(-it,s)\) is real on the real space and has real
coefficients, by applying uniqueness of one-variable polynomial
coefficients in each coordinate. It is stable for the upper product tube
and by conjugation for the lower tube. Formula \eqref{eq:2.42} gives
the claimed hyperbolic homogenizations.
The limit shares the conjugation identity, giving the reflected domain.
One may equivalently use \(it\) in this approximation, since changing
the signs of the \(t\)'s interchanges the two tubes.

\paragraph{A strong-field limit.}
We prove the finite-dimensional compression formula needed for necessity.
Let \(K\) be diagonalizable with real spectrum, \(\lambda\) its largest
eigenvalue, and \(P\) the spectral projection for \(\lambda\), possibly
nonorthogonal. For a matrix \(D\) ranging over a bounded set,
\begin{equation}\label{eq:2.117}
 \lim_{R\to\infty}e^{-R\lambda}e^{RK+D}
   =P\exp\left(PDP|_{\operatorname{Ran}P}\right)P
\end{equation}
uniformly, with the exponential on the right understood as acting on
\(\operatorname{Ran}P\) and its output included in the full space.

To prove this put \(K'=K-\lambda I\).
The matrices \(e^{aRK'}\) for \(a,R\ge0\) are bounded in norm by a
common \(C\ge1\) by diagonalization, and tend to \(P\) for fixed \(a>0\).
Integrating the derivative of
\(e^{(t-s)RK'}e^{s(RK'+D)}\) in \(s\) gives
\begin{equation}\label{eq:2.118}
 e^{t(RK'+D)}=e^{tRK'}+
 \int_0^t e^{(t-s)RK'}D e^{s(RK'+D)}\,ds .
\end{equation}
Iterating at \(t=1\), the term with \(k\ge1\) insertions is
\begin{equation}\label{eq:2.119}
 \int_{0<s_1<\cdots<s_k<1}
 e^{(1-s_k)RK'}\prod_{j=k}^{1}
 \left(D e^{(s_j-s_{j-1})RK'}\right)\,ds_1\cdots ds_k ,
\end{equation}
where \(s_0=0\) and the factors run from \(j=k\) on the left to
\(j=1\) on the right.
The term for \(k=0\) is \(e^{RK'}\).
The simplex has volume \(1/k!\) by permuting coordinates of the cube.
Each norm is bounded by \(C^{k+1}\|D\|^k/k!\).
The iterated remainder tends to zero for fixed \(R,D\) by the same
factorial bound with one exponential bounded by
\(\sup_{0\le s\le1}\|e^{s(RK'+D)}\|\).
For every interior point of the simplex all gaps are positive, so
each exponential tends to \(P\). A telescoping difference bounds the
integrand error uniformly over bounded \(D\) by a constant for fixed \(k\)
times the sum of the exponential errors.
Dominated convergence and the summable norm bound now give the limit
\(\sum_{k\ge0}P(DP)^k/k!\), exactly \eqref{eq:2.117}.
Taking traces yields the corresponding trace on \(\operatorname{Ran}P\).

\paragraph{Necessity on a fixed graph.}
For a complex vector \(w\) put \(r^2=w\cdot w\).
The one-qubit matrix \(w^1\sigma_z+w^2U+w^3V\) is traceless and squares to
\(r^2 I\). When \(r\ne0\) it has an eigenbasis with eigenvalues
\(r,-r\). The normalized symmetric tensors formed from that basis,
or simply their unnormalized sums, span the symmetric power since
the change of basis is invertible on it.
By \eqref{eq:2.110} the spin eigenvalues are \((S-k)r\), giving
\begin{equation}\label{eq:2.120}
 \operatorname{Tr}\exp(w^1X+w^2Y+w^3W)
 =\sum_{k=0}^{2S}e^{(S-k)r}
 =\frac{\sinh((2S+1)r/2)}{\sinh(r/2)} .
\end{equation}
The finite sum fills in removable singularities, is even in \(r\),
and extends the formula by continuity to \(r=0\).
At \(r=i\omega\), \(\omega=2\pi/(2S+1)\), the numerator has a simple
zero and the denominator is nonzero.

Suppose \(J=J_{xy}^1<a=\|A_{xy}\|_\mathrm{op}\) on some edge.
Orient it from \(x\) to \(y\), and choose a real unit vector \(v\)
with \(|A_{xy}v|=a\), arbitrary if \(a=0\).
Fix \(0<\rho<1\), set \(\kappa=\sqrt{1-\rho^2}\), and prescribe
\begin{equation}\label{eq:2.121}
\begin{aligned}
 (h_x^1,h_x^\perp)&=(z,0),\\
 (h_y^1,h_y^\perp)&=(R,iR\rho v),\\
 (h_u^1,h_u^\perp)&=(R,0)\qquad(u\notin\{x,y\}).
\end{aligned}
\end{equation}
For \(R>0\) and \(\Re z>0\) these fields are all strict.

At \(y\) the coefficient \(K_y=X_y+i\rho v\cdot\mathbf S_y^\perp\)
of \(R\) is diagonalizable by the preceding computation with
\(w=(1,i\rho v)\), \(r=\kappa>0\).
Its top eigenvalue \(S_y\kappa\) is simple. To compute its projection,
write \(\sigma=(\sigma_z,U,V)\) and \(p=(I+w\cdot\sigma/\kappa)/2\).
On one qubit \(p^2=p\), \(\operatorname{Tr}p=1\), and
\begin{equation}\label{eq:2.122}
 p\sigma_jp=\operatorname{Tr}(p\sigma_j)p
            =\frac{w^j}{\kappa}p.
\end{equation}
The first equality follows by rank one and the second by
\(\operatorname{Tr}(\sigma_i\sigma_j)=2\delta_{ij}\).
The highest projection \(P_y\) is the restriction of \(p^{\otimes m_y}\).
Summing \eqref{eq:2.122} over its qubits gives
\begin{equation}\label{eq:2.123}
 P_yX_yP_y=\frac{S_y}{\kappa}P_y,\qquad
 P_y\mathbf S_y^\perp P_y=\frac{i\rho S_y}{\kappa}v P_y .
\end{equation}
At the other strongly forced sites the corresponding values are
\(S_u\) and zero, by taking \(w=(1,0,0)\).

With the fields \eqref{eq:2.121}, the coefficient of \(R\) in \(H(h)\) is
a sum on distinct sites.
It has a tensor eigenbasis and its highest space is the spin space at
\(x\) tensored with the highest lines at all other sites.
Its highest eigenvalue is
\(\lambda=S_y\kappa+\sum_{u\notin\{x,y\}}S_u\).
In the compression all edges missing \(x\) give a scalar \(c\).
All edges incident to \(x\) except \(xy\) give \(bX_x\), where
\(b=\sum_{u\notin\{x,y\}}J_{xu}^1S_u\) with absent coefficients zero.
Using \eqref{eq:2.117} with \(D=H_0+zX_x\) gives locally uniformly in \(z\)
\begin{equation}\label{eq:2.124}
 \begin{aligned}
 e^{-R\lambda-c} Z_\Lambda^\mathrm{q}(h)&\longrightarrow f(z),\\
 f(z)&=\operatorname{Tr}_x\exp\left[
 \left(z+b+\frac{JS_y}{\kappa}\right)X_x
 +\frac{i\rho S_y}{\kappa}(A_{xy}v)\cdot\mathbf S_x^\perp\right].
 \end{aligned}
\end{equation}
Here \(c\) is independent of \(R,z\).
In \eqref{eq:2.120} the square of the argument for \(f\) is
\begin{equation}\label{eq:2.125}
 r^2=\left(z+b+\frac{JS_y}{\kappa}\right)^2
             -\frac{\rho^2 S_y^2 a^2}{\kappa^2}.
\end{equation}
Let \(\omega_x=2\pi/(2S_x+1)\).
If \(a>0\), take
\begin{equation}\label{eq:2.126}
 z_0=\sqrt{\rho^2 S_y^2 a^2/\kappa^2-\omega_x^2}
           -\frac{JS_y}{\kappa}-b .
\end{equation}
For \(\rho\) sufficiently close to one the radical is positive and
\(\kappa z_0\to S_y(a-J)>0\). This is a simple zero of \(f\), since
\(r^2=-\omega_x^2\) and the derivative of \eqref{eq:2.125} is nonzero there.
If \(a=0>J\), the simple zero
\begin{equation}\label{eq:2.127}
 z_0=-\frac{JS_y}{\kappa}-b+i\omega_x
\end{equation}
likewise has positive real part for \(\rho\) close to one.
In either case fix such a \(\rho<1\) before taking \(R\to\infty\).
The count \eqref{eq:2.7} on a small circle around \(z_0\) contained in
\(\Re z>0\) transfers a zero to the original partition function for
every sufficiently large finite \(R\). This contradicts nonvanishing
on the specified domain with all couplings held fixed.
\Cref{thm:2.4} follows.
\end{proof}

\subsection{Independent imaginary-time sources and closed-cone specialization}\label{subsec:2.6}

Partition the imaginary-time circle of length one into finitely many
intervals of lengths \(\Delta_j>0\). Split intervals at all insertion times.
Use an independent field \(h_j\) on each interval and an independent
source \(b_k\) for each instantaneous insertion. The ordered partition
function is the trace of the chronological product of the factors
\begin{equation}\label{eq:2.128}
 E_j=\exp\{\Delta_j(H_0+B(h_j))\},\qquad
 F_k=\exp B(b_k).
\end{equation}
We denote it by \(\mathcal Z(h,b)\) and put \(Z_0=\operatorname{Tr}e^{H_0}\).
Later times act on the left, with a prescribed order at equal times.
A single exponential differentiated several times at zero gives the
symmetrized insertion, since the coefficient of \(z_1\cdots z_l\)
in \(e^{\sum z_j B_j}\) is \(1/l!\) times the sum over all \(l!\)
ordered products. Separate factors at equal times retain their order.

For a site field \(a\) write
\begin{equation}\label{eq:2.129}
 \delta(a)=\Re a^1-\sqrt{(\Im a^2)^2+(\Im a^3)^2}.
\end{equation}
Call the field strict when \(\delta(a)>0\) and weak when
\(\delta(a)\ge0\). These conditions are imposed separately at every
site of each indicated interval or insertion.

\begin{proposition}[Time-ordered Lee--Yang theorem]\label{prop:2.5}
Assume the edge inequalities of \Cref{thm:2.4}.

\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item The function \(\mathcal Z\) is entire in all the independent sources
and nonvanishing when they are all strict. After substituting
\(a^1=-it,\ a^\perp=s\) separately at every label,
\(\mathcal Z/Z_0\) is a locally uniform limit of real stable
polynomials for the product of the corresponding round cones.
\item Suppose the sources depend holomorphically on a parameter in a
connected open set and are weak throughout it. The specialized
transform is either everywhere nonzero there or identically zero.
One nonzero value, in particular strict positivity at one point of
a positive real parameter axis, suffices to exclude the second case.
\item If one interval or one insertion is strict at every site, all other
fields may be weak with no further condition. In particular, in a
strict static background one may insert arbitrarily many finite
real transverse pulses and longitudinal pulses of complex strengths
with positive real parts on any supports, in any prescribed order.
\end{enumerate}

The same conclusions hold with the additional one-site terms
\(-\sum_i c_iY_i^2,\ c_i\ge0\), in \(H_0\) for the chosen longitudinal
axis \(X\), with \(Z_0\) computed using this modified interaction.
We prove this extension below and give a positive-axis argument
that also covers backgrounds on the boundary.

\end{proposition}

\paragraph{Proof strategy for \Cref{prop:2.5}.} We discretize each continuous evolution interval by Lie--Trotter splitting into elementary two-qubit gates alternating with complex site fields, using the same symmetric-power projection and Asano contraction to preserve nonvanishing on strict products of cones. Passing to closed-cone boundaries with a single strict factor via Hurwitz's theorem and strong-field nonvanishing handles weak pulses, while Casimir compensation $-c_i Y_i^2$ is absorbed as a positive internal coupling among the $2S_i$ symmetrized constituents.

\paragraph{Proof for independent fields.}
The finite matrix exponential series gives entireness.
On the qubit space use \(G_a\) from \eqref{eq:2.114} and put
\begin{equation}\label{eq:2.130}
 D_{n,\ell}(a)=
 \bigotimes_{x,q}\left(I+\frac{\ell}{2n}B_{xq}(a)\right)^2,
 \qquad \ell>0 ,
\end{equation}
where \(q\) indexes a constituent at \(x\).
For each \(n\) approximate the factors in \eqref{eq:2.128} by
\begin{equation}\label{eq:2.131}
 E_{j,n}=\left[G_{\Delta_j/n} D_{n,\Delta_j}(h_j)\right]^n,
 \qquad
 F_{k,n}=\left[G_0 D_{n,1}(b_k)\right]^n,\qquad G_0=\Pi .
\end{equation}
The product contains alternating disk-stable interaction matrices and
tensor products of field matrices satisfying \eqref{eq:2.106} at strict fields.
This alternation holds even for adjacent instantaneous pulses.
Its trace never vanishes there by \eqref{eq:2.91}.
All projections commute with the factors, so the enlarged trace equals
the trace on the symmetric space. Restricting there, each step has the
expansion in \eqref{eq:2.109} with \(D=\Delta_j(H_0+B(h_j))\) or \(D=B(b_k)\).
Thus the traces converge locally uniformly to \(\mathcal Z\).

At zero sources the limit equals \(Z_0>0\), since the intervals then
combine to length one. The zero-source point is approached from the
strict product domain by taking all longitudinal components positive
and tending to zero, with transverse fields zero.
Continuity therefore rules out identical vanishing on that domain.
The Hurwitz principle proves nonvanishing. Conjugation by \eqref{eq:2.116}
fixes each transformed polynomial factor for real \(t,s\) and preserves
their order. The approximating traces divided by \(Z_0\) are therefore
real polynomials, stable on the product tube as asserted.
Conjugation allows the alternative convention \(a^1=it,\ a^\perp=-s\)
by negating all transformed coordinates.

\paragraph{Specialization.}
For every label, including sites outside the support of a pulse,
replace its field \(a\) by
\begin{equation}\label{eq:2.132}
 a_\epsilon=(a^1+\epsilon,a^\perp),\qquad \epsilon>0 .
\end{equation}
This is a change \textbf{inside} each exponential in \eqref{eq:2.128}.
It keeps the given order and makes every field strict.
The preceding nonvanishing, composed with the holomorphic parameter
map, holds throughout its connected domain.
The approximants tend locally uniformly to the specified ordered trace
by the matrix series. The Hurwitz principle proves assertion 2.
The value at zero independent fields used above need not belong to the
closure of a particular specialized family. One must exclude identical
vanishing for that family itself.

\paragraph{One strict interval or insertion.}
We give an exclusion of the identically zero alternative that permits
different directions for all the real transverse pulses.
First, the lift of any weak factor in \eqref{eq:2.128}, with \(\Pi\)
inserted, is disk-stable. For an interval this follows from \eqref{eq:2.109}
using \(G_{\Delta/n}\) and the exact one-qubit field exponentials
\(e^{\Delta B_{xq}/n}\). The latter are disk-stable by \eqref{eq:2.105} for weak
fields. For an insertion use \(\Pi\) and the exact tensor product of
field exponentials. All these products, and their limits, are invertible
on the symmetric subspace. Hence the contraction and limit arguments
for open matrices apply.

By cyclicity place the designated strict factor first, and let \(G\)
be the product of the other projected factors, or \(\Pi\) if there are
none. It is disk-stable by the preceding argument, since its restriction
to the symmetric space is invertible. For the vector \(\Omega\) with
all qubits in state \(0\), evaluation at zero variables gives
\begin{equation}\label{eq:2.133}
 \langle\Omega,G\Omega\rangle=\mathcal F_G(0,0)\ne0 .
\end{equation}
Hold the other fields fixed and vary the designated field freely over
its strict product domain. Assertion 2 applies to this connected family.
Take the designated field purely longitudinal, equal to a real \(R>0\)
at every site. Its factor on the physical space is
\begin{equation}\label{eq:2.134}
 \exp\{R\ell\sum_x X_x+D\},
 \qquad
 (\ell,D)=(\Delta,\Delta H_0)\ \text{or}\ (1,0).
\end{equation}
The highest eigenspace of \(\sum_x X_x\) is the line of \(\Omega\).
By \eqref{eq:2.117} the ordered trace divided by
\(\exp(R\ell\sum_x S_x)\) tends to
\begin{equation}\label{eq:2.135}
 e^{\langle\Omega,D\Omega\rangle}\langle\Omega,G\Omega\rangle\ne0 .
\end{equation}
This proves assertion 3 for every choice of the designated strict field.
In particular no positivity claim about a product of general Hermitian
exponentials is needed.

For example, the following are weak insertions, where the finite
coefficients \(u_{ki},v_{ki}\) are arbitrary real numbers,
\(a_{ki}\ge0\), and \(\Re r_k>0\),
\begin{equation}\label{eq:2.136}
 \exp\sum_i(u_{ki}Y_i+v_{ki}W_i),\qquad
 \exp\left(r_k\sum_i a_{ki}X_i\right).
\end{equation}
For the first type the margin is zero everywhere. For the second it is
\(a_{ki}\Re r_k\), including zero off the support.
The same test admits the sum of these two exponents in a single pulse,
with its own prescribed meaning. A product of separate exponentials
can have a different value. The nonvanishing just proved applies to
either choice with a strict background.

\paragraph{Compensation on the symmetric power.}
We now include the additional terms in \Cref{prop:2.5}.
From \eqref{eq:2.84} the eigenvalue of \(Y^2+W^2\) on \(|k\rangle\) is
\begin{equation}\label{eq:2.137}
 \tfrac12\big[k(2S-k+1)+(k+1)(2S-k)\big]
       =S(S+1)-(S-k)^2 .
\end{equation}
Indeed \(Y^2+W^2\) is half the sum of the two products of the raising
and lowering operators in opposite orders. Thus on the spin space
\begin{equation}\label{eq:2.138}
 -c_iY_i^2=c_i(X_i^2+W_i^2)-c_i S_i(S_i+1)I .
\end{equation}
This identity specifies a useful extension to the full qubit space.
With \(m_i=2S_i\) denote by \(x_{ia},y_{ia},w_{ia}\) the three
Pauli matrices in \eqref{eq:2.87} divided by two, acting at qubit \(a\) of \(i\).
Then
\begin{equation}\label{eq:2.139}
 \widehat X_i^2+\widehat W_i^2
   =\frac{m_i}{2}I+
       2\sum_{a<b}(x_{ia}x_{ib}+w_{ia}w_{ib}) .
\end{equation}
Each diagonal contribution is \(I/4+I/4\) and distinct qubits commute.
Consequently a permutation-invariant lift of \(-c_iY_i^2\) is
\begin{equation}\label{eq:2.140}
 C_i=-c_i S_i^2 I+
       2c_i\sum_{a<b}(x_{ia}x_{ib}+w_{ia}w_{ib}).
\end{equation}
Indeed \(m_i/2-S_i(S_i+1)=-S_i^2\).
The equality with the required operator holds after restriction to
the symmetric subspace. The full tensor product also contains lower
spins on which the scalar Casimir in \eqref{eq:2.138} need not hold.

For a finite projection parameter \(p\ge0\), add \(pL_i\) to \(C_i\).
In the spin-\(1/2\) normalization, \eqref{eq:2.95} gives
\begin{equation}\label{eq:2.141}
 P_{ab}^{(i)}-I
 =2(x_{ia}x_{ib}+y_{ia}y_{ib}+w_{ia}w_{ib})-\tfrac12 I .
\end{equation}
Thus the three couplings on every internal qubit pair are
\begin{equation}\label{eq:2.142}
 J^X=2c_i+2p,\qquad J^Y=2p,\qquad J^W=2c_i+2p .
\end{equation}
They satisfy \(J^X=\max(|J^Y|,|J^W|)\). The remaining scalar in the
exponent contributes a nonzero factor. External qubit pairs retain
their original comparison, as do the fields under positive scaling.
For \(m_i=1\) the sum in \eqref{eq:2.140} is empty and the lift is just
\(-c_i I/4\), as required.

Let \(\widehat H_0^{\,c}=\widehat H_0+\sum_i C_i\).
It commutes with all within-site permutations.
The proof of \eqref{eq:2.114} now applies to
\(\exp(a\widehat H_0^{\,c}+p\sum_i L_i)\) for \(a,p\ge0\),
using \eqref{eq:2.142} with \(c_i\) replaced by \(ac_i\).
Its limit as \(p\to\infty\) is \(\Pi e^{a\widehat H_0^{\,c}}\).
Each \(C_i\) is fixed by \eqref{eq:2.116}, since its longitudinal terms contain
two copies of \(X\). Thus the matrix stability, reality, and product
arguments above hold verbatim with this projected interaction.
Equivalently, adding \(p\sum_i L_i\) to the lifted interval generators
and using the original pulses moves the entire projection factor to
one end of the ordered product, because all pulses are collective and
\(\sum_j\Delta_j=1\). In norm it converges to \(\Pi\) by \eqref{eq:2.113}.
Convergence is locally uniform in the sources. This also permits taking
the projection limit first for the interior sources \eqref{eq:2.132}
and then sending \(\epsilon\downarrow0\).
This proves all the assertions of \Cref{prop:2.5}. \(\square\)

\paragraph{Positive real axis for a compensated planar interaction.}
We give the specialization explicitly, including cases with no
strict interval. On a \(2d\)-regular finite graph with \(\beta\ge0\),
let \(0\le t\le\beta\) and write
\begin{equation}\label{eq:2.143}
\begin{aligned}
 H_t&=(\beta-t)\sum_{ij\in\mathcal E}(X_iX_j+Y_iY_j)
                 -td\sum_iY_i^2,\\
 A_t(z)&=H_t+tz\sum_i X_i,\qquad \Re z>0 .
\end{aligned}
\end{equation}
At \(t=0\) write \(H_0\) for the unperturbed planar interaction.
Site spins may differ. Here the external qubit couplings in the
spin-\(1/2\) normalization are \((\beta-t,\beta-t,0)\).
In particular the sign and coefficient of the on-site compensation are
\begin{equation}\label{eq:2.144}
 -tdY_i^2=td(X_i^2+W_i^2)-td S_i(S_i+1)I ,
\end{equation}
and \eqref{eq:2.140}--\eqref{eq:2.142} apply with \(c_i=td\).

Consider interval evolution with \(A_t(z)\), any fixed real transverse
pulses along \(Y\), and any finite prescribed list of longitudinal pulses
\begin{equation}\label{eq:2.145}
 \begin{aligned}
 Q_k&=\exp\left(\sum_i u_{ki}Y_i\right), &&u_{ki}\in\mathbb R,\\
 P_j(z)&=\exp\left(r_j(z)\sum_i a_{ji}X_i\right), &&a_{ji}\ge0.
 \end{aligned}
\end{equation}
Assume each \(r_j\) is holomorphic with \(\Re r_j(z)>0\) in the right
half-plane and real on its positive real axis. This includes two-site
pulses \(e^{r(z)(X_i+X_j)}\) with
\begin{equation}\label{eq:2.146}
 r(z)=\frac{z}{1+z},\qquad
 \Re r(z)=\frac{\Re z+|z|^2}{|1+z|^2}>0 .
\end{equation}
The interval margin is \(t\Re z\), the transverse pulse margins vanish,
and the longitudinal pulse margins are \(a_{ji}\Re r_j(z)\).
They are all weak, including at \(t=0\) and at sites omitted from a pulse.

For the resulting trace \(\mathcal Z_t(z)\), apply \eqref{eq:2.132}
to every pulse at every site, also to the interval fields if needed.
Each approximating family is nonvanishing for \(\Re z>0\).
If using the enlarged space, first take the symmetric projection as
above. The locally uniform limit as \(\epsilon\downarrow0\) is the
physical ordered trace. To exclude the identically zero alternative
we now prove directly that
\begin{equation}\label{eq:2.147}
 \mathcal Z_t(s)>0\qquad (s>0).
\end{equation}

Choose a basis at each site in which \(Y_i\) is diagonal and the
entries of \(X_i\) are nonnegative. In the qubit construction this is
obtained by taking the two eigenvectors
\((1,1)^{\mathsf T}/\sqrt2,(1,-1)^{\mathsf T}/\sqrt2\) of \(U\).
In that basis \(\sigma_z\) interchanges the two vectors with coefficient one.
Symmetric sums of strings then give the required spin basis by
\eqref{eq:2.111}, with all off-diagonal transition coefficients of \(X_i\)
nonnegative and its diagonal zero.
In the tensor product basis, \(Y_iY_j,Y_i^2\) are diagonal, and
\(X_iX_j\) for distinct sites is entrywise nonnegative.
For \(s>0\) all off-diagonal entries of \(A_t(s)\) are consequently
nonnegative. Choose \(b\ge0\) making \(A_t(s)+bI\) entrywise nonnegative.
For every \(\Delta\ge0\),
\begin{equation}\label{eq:2.148}
 e^{\Delta A_t(s)}
   =e^{-\Delta b}
     \sum_{l\ge0}\frac{\Delta^l}{l!}(A_t(s)+bI)^l
\end{equation}
is entrywise nonnegative with strictly positive diagonal from \(l=0\).
Every \(Q_k\) is strictly positive diagonal.
Since \(r_j(s)>0\), the series for \(P_j(s)\) has nonnegative entries
and contains the identity. In the diagonal entry of their ordered
product the summand with the index unchanged at every step is positive,
and all other summands are nonnegative. Taking the trace proves
\eqref{eq:2.147}. We conclude by the Hurwitz principle that
\begin{equation}\label{eq:2.149}
 \mathcal Z_t(z)\ne0\qquad(\Re z>0).
\end{equation}
The same real-axis test works for independent complex longitudinal
strengths in their right half-planes by choosing them simultaneously
positive real at the testing point. For \(t>0\), assertion 3 also
permits the full transverse vectors in \eqref{eq:2.136} and requires no
reality of \(r_j\) on a real axis.

\paragraph{A transverse Gaussian insertion.}
For clarity, put \(B_e=Y_i+Y_j\) for \(e=ij\).
All \(Y_i\) commute, and counting incident edges gives
\begin{equation}\label{eq:2.150}
 D_Y=\tfrac12\sum_{e\in\mathcal E}B_e^2
     =\sum_{ij\in\mathcal E}Y_iY_j+d\sum_iY_i^2.
\end{equation}
For independent real standard Gaussians \(g_e\), the single pulse
\(\exp(\sqrt t\sum_e g_e B_e)\) has precisely the transverse form
in \eqref{eq:2.145} for every realization.
In the joint diagonal basis each entry can be integrated by
\(\mathbb E e^{ag}=e^{a^2/2}\), giving
\begin{equation}\label{eq:2.151}
 \mathbb E_g\exp\left(\sqrt t\sum_e g_e B_e\right)=e^{tD_Y},
 \qquad
 H_t+tD_Y=H_0-t\sum_{ij\in\mathcal E}X_iX_j .
\end{equation}
The last equality follows by adding the two generators.
The Gaussian identity inserts \(e^{tD_Y}\) at the specified position
in a product whose other factors are independent of these Gaussians.
Combining that factor with an interval exponential would require a
separate argument when the generators fail to commute.
The nonvanishing in \eqref{eq:2.149} holds for each fixed realization.
It makes no assertion about a general average of nonvanishing traces.

\paragraph{The role of a nonzero specialization.}
With all sources on the boundary, even real transverse pulses can
produce a zero trace. Take one spin \(1/2\) with zero interval generator.
Let \(n_j=(\cos(2\pi j/3),\sin(2\pi j/3))\), \(j=0,1,2\), and put
\(M_j=n_j^1 U+n_j^2 V\) in the notation of \eqref{eq:2.87}.
These matrices are off-diagonal and satisfy \(M_j^2=I\).
Each \(e^{aM_j}\) is a real transverse pulse in physical field coordinates
with field \(2a n_j\) and zero longitudinal component.
The trace of an odd product of the \(M_j\)'s vanishes, while for
distinct indices \(\operatorname{Tr}(M_jM_k)=2n_j\cdot n_k=-1\).
Expanding each exponential as \((\cosh a)I+(\sinh a)M_j\) gives
\begin{equation}\label{eq:2.152}
 \operatorname{Tr}\big(e^{aM_2}e^{aM_1}e^{aM_0}\big)
 =2\cosh a\left(1-\tfrac12\sinh^2 a\right).
\end{equation}
This vanishes at \(\sinh a=\sqrt2\). Tensoring with an uncoupled
second site carrying a variable strict longitudinal pulse gives an
identically zero family in that pulse strength. A strict field at every
site of one interval, as in \eqref{eq:2.135}, or a positive-axis calculation
such as \eqref{eq:2.147}, excludes precisely this possibility.

\subsection{Small-coupling bilinear rigidity}\label{subsec:2.7}

\begin{theorem}[Small-Coupling Classification of Lorentz-Cone Lee--Yang Edge Potentials]\label{thm:7.3}
Let \(N\ge2\), let \(f\) be real and continuous on
\([-1,1]\), and set \(w_\beta(s)=e^{\beta f(s)}\). The following assertions
are equivalent.

\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item On \(K_2\), round Lorentz-cone zero-freeness \(Z_{K_2}(h)\ne0\) on \(\mathcal D_N^2\) holds for some sequence \(\beta_j>0\)
converging to zero.
\item There are real constants \(c,J\) with
\begin{equation}\label{eq:7.56}
 f(s)=c+Js,\qquad J\ge0 .
\end{equation}
\item On every finite simple graph \((V,E)\), round Lorentz-cone zero-freeness \(Z_V(h)\ne0\) on \(\mathcal D_N^V\) holds at every positive coupling,
even with different positive couplings on different edges.
\end{enumerate}

\end{theorem}

\begin{proof}
Normalize a single positive continuous edge weight \(w\)
to have integral one in the second variable. Let \(c_\ell\) denote its
convolution eigenvalue in degree \(\ell\). Then \(c_0=1\) and
\(|c_\ell|\le1\) by the Markov contraction. Put \(U(S)=S^1+iS^2\), and take
fields
\begin{equation}\label{eq:7.57}
 h_x=z(e_1+i e_2),\qquad h_y=v(e_1-i e_2),
 \qquad \operatorname{Re}z,\operatorname{Re}v>0 .
\end{equation}
Both lie on the cone boundary. Add \(\epsilon e_1\) to each before passing
to the limit by Hurwitz's theorem. The limiting function cannot vanish
identically, since it tends to one as both arguments tend to zero.

The homogeneous polynomial \(U^\ell\) is harmonic. Rotation in the first
coordinate plane gives orthogonality of unequal powers in the pairing with
complex conjugates, and \(\int |U|^{2\ell}d\sigma_N=\ell!/(N/2)_\ell\). The
latter follows by the beta integral for the squared length of the
two-dimensional projection, equal to one identically for \(N=2\).
Consequently the partition function at \eqref{eq:7.57} equals \(F(zv)\), where
\begin{equation}\label{eq:7.58}
 F(u)=\sum_{\ell\ge0}\frac{c_\ell u^\ell}{\ell!(N/2)_\ell}.
\end{equation}
Products of two open right half-planes fill
\(\mathbb C\setminus(-\infty,0]\), as seen by taking a square root. Every
zero of \(F\) is therefore strictly negative. The coefficient bound gives
order at most \(1/2\). Hadamard factorization yields
\begin{equation}\label{eq:7.59}
 F(u)=\prod_j(1+\alpha_j u),\qquad
 \alpha_j>0,\qquad \sum_j\alpha_j=\frac{c_1}{N/2},
\end{equation}
allowing an empty product. The elementary symmetric function of degree
\(\ell\) is bounded by \((\sum_j\alpha_j)^\ell/\ell!\). Thus a necessary
one-edge condition is
\begin{equation}\label{eq:7.60}
 0\le c_\ell\le (N/2)_\ell
        \left(\frac{c_1}{N/2}\right)^\ell,\qquad
 c_2\le\frac{N+2}{N}c_1^2 .
\end{equation}

Let \(f_\ell\) be the convolution eigenvalues of the unnormalized kernel
\(f(S\cdot T)\). The uniform Taylor expansion followed by normalization
gives \(c_\ell(\beta)=\beta f_\ell+O(\beta^2)\) for each \(\ell\ge1\).
Since \(c_1=O(\beta)\), along the given sequence \eqref{eq:7.60} forces
\(c_\ell(\beta_j)=O_\ell(\beta_j^\ell)\). Division by \(\beta_j\) gives
\(f_\ell=0\) for all \(\ell\ge2\). Harmonic completeness and continuity
imply \eqref{eq:7.56}, with the sign following from \(f_1=J/N\ge0\). \Cref{thm:2.2} proves the converse, and the third
assertion implies the first.
\end{proof}

\section{Critical Continuity and Full $O(N)$-Invariance for Classical Bilinear Ferromagnets ($N \ge 2$)}\label{sec:classical-cont}

We now prove \Cref{thm:B}(i)--(ii) for every integer $N \ge 2$ and both single-site laws (unit spheres $S^{N-1}$ and fixed quartic $\phi^4_d$). The foundational uniform-moment, compactness, boundary-entropy, and variational lemmas (\Cref{lem:3.3,lem:3.4,lem:3.5,lem:3.6}), together with the high-temperature uniqueness estimate (\Cref{lem:3.15}) and self-contained nearest-neighbor infrared bound, are collected in \Cref{app:A} so that the main text follows the core continuity mechanism without interruption.

\subsection{The two theorems}\label{subsec:3.1}

A single translation-ergodic Gibbs state of mean zero rules out
spontaneous magnetization. This assertion holds at each temperature.
At the magnetic critical point an integrable infrared bound supplies
such a state. The reflection argument used to prove the criterion
then gives orthogonal invariance of every translation-invariant
critical Gibbs state.

Let \(N\ge 2\) and \(d\ge 2\) be integers. On \(\mathbb Z^d\) let
\(J_{ij}=J_{j-i}\), where
\begin{equation}\label{eq:3.1}
 J_0=0,\qquad J_x=J_{-x}\ge 0,\qquad
 J_x=0\quad (|x|_\infty>R),\qquad D_J=\sum_x J_x.
\end{equation}
The displacements of positive weight generate \(\mathbb Z^d\).
Thus the graph of positive edges is connected. We use its unoriented
edges and count each edge once. The single-site probability measure is
either normalized surface measure on \(S^{N-1}\) or the single-site law
of the quartic \(\phi^4_d\) model, given in Cartesian coordinates by
\begin{equation}\label{eq:3.2}
 \rho_{\lambda,b}(d\phi)
 =Z_{\lambda,b}^{-1}
   \exp\{-\lambda|\phi|^4-b|\phi|^2\}\,d^N\phi,
 \qquad \lambda>0,\quad b\in\mathbb R .
\end{equation}
We write \(\rho\) for either law, \(\phi_i^\alpha\) for the
\(\alpha\)-th coordinate of the spin at \(i\), and \(L_i=|\phi_i|\).
A field is measured in the exponent. For a unit vector \(v\), put
\begin{equation}\label{eq:3.3}
 \begin{aligned}
 U_{\Lambda,\beta}(\phi)
   &=\beta\sum_{\{i,j\}\subset\Lambda}J_{ij}\phi_i\cdot\phi_j,\\
 Z_\Lambda(\beta,h)
   &=\int\exp\left\{U_{\Lambda,\beta}+
                h\sum_{i\in\Lambda}v\cdot\phi_i\right\}
                    \,d\rho^{\otimes\Lambda}.
 \end{aligned}
\end{equation}
Here \(\beta\ge0\) is finite. We use cubes tending to \(\mathbb Z^d\).
The pressure, spontaneous magnetization and magnetic critical point are
\begin{equation}\label{eq:3.4}
 \begin{aligned}
 p(\beta,h)&=\lim_{\Lambda}\frac{\log Z_\Lambda(\beta,h)}{|\Lambda|},\\
 m_+(\beta)&=\partial_h^+p(\beta,0),\\
 \beta_c&=\inf\{\beta>0:m_+(\beta)>0\}.
 \end{aligned}
\end{equation}
The pressure is independent of \(v\). It is even and convex in \(h\).
In particular \(m_+\ge0\). We take the infimum of the empty set to be
infinite.

Write \(\mathcal F_D\) for the sigma field generated by the spins in \(D\).
The zero-field kernel \(\gamma_\Lambda^\eta\) uses \eqref{eq:3.3} at \(h=0\)
with the additional exponent
\begin{equation}\label{eq:3.5}
 B_\Lambda(\phi,\eta)=
 \beta\sum_{i\in\Lambda,\,j\notin\Lambda}J_{ij}\phi_i\cdot\eta_j .
\end{equation}
It leaves the exterior fixed. Its free version on the interior is
\(\gamma_\Lambda^0\). A Gibbs state satisfies the Dobrushin-Lanford-Ruelle
(DLR) equations, meaning that its conditional distribution in every
finite \(\Lambda\) given \(\mathcal F_{\Lambda^c}\) is this kernel.
For \eqref{eq:3.2} we work with tempered states, supported on configurations
of at most polynomial growth. Equivalently for our purposes one may use
a polynomially weighted summability condition with a sufficiently large
exponent. We show below that in the translation-invariant class even
one finite moment of any positive order suffices.

Denote the sets of translation-invariant and translation-ergodic
zero-field Gibbs states by \(\mathcal G_\beta^\mathrm{ti}\) and
\(\mathcal G_\beta^\mathrm{erg}\), respectively. Ergodicity always concerns
lattice translations. An orthogonal transformation acts simultaneously
on all spins, and \(g_*\mu\) denotes the resulting law.

\begin{theorem}[Universal zero-magnetization ergodic-state criterion]\label{thm:3.1}
Let \(N\ge2\), \(d\ge2\), and let the interaction \eqref{eq:3.1} have
connected positive-edge graph. For either single-site law and every
finite \(\beta\ge0\),
\begin{equation}\label{eq:3.6}
 \bigl[\exists\,\mu\in\mathcal G_\beta^\mathrm{erg}
               \ \text{with }\mu(\phi_0)=0\bigr]
       \quad\Longrightarrow\quad m_+(\beta)=0 .
\end{equation}
No reflection positivity is required.
\end{theorem}

For the critical-point assertion let
\begin{equation}\label{eq:3.7}
 \omega_J(k)=\sum_x J_x(1-\cos(k\cdot x)),\qquad
 I_J=\int_{\mathbb T^d}\frac{d\mathfrak m(k)}{\omega_J(k)},
\end{equation}
where \(\mathfrak m\) is normalized Haar measure on
\(\mathbb T^d=\mathbb R^d/(2\pi\mathbb Z)^d\).
For a torus \(T=(\mathbb Z/L\mathbb Z)^d\) of even side \(L\),
write \(T^*=(2\pi/L)\mathbb Z^d\bmod 2\pi\) and let
\(G_T(x)=\langle\phi_0^1\phi_x^1\rangle_{T,\beta,0}\), with periodized
couplings. The periodic infrared bound used here is
\begin{equation}\label{eq:3.8}
 \widehat G_T(k):=\sum_{x\in T}e^{ik\cdot x}G_T(x)
 \le\frac{1}{\beta\omega_J(k)}
 \quad (k\in T^*,\ k\ne0,\ \beta>0),\qquad I_J<\infty .
\end{equation}
It suffices to have the bound along a sequence of growing tori.
We give the nearest-neighbor argument in Appendix~\ref{app:A.ir}.

\begin{theorem}[Unconditional continuity and full \(O(N)\)-invariance at criticality]\label{thm:3.2}
Let \(N\ge2\) and \(d\ge3\).
Consider the nearest-neighbor ferromagnet or any connected
translation-invariant finite-range reflection-positive ferromagnet
satisfying \eqref{eq:3.8}. For either single-site law,
\begin{equation}\label{eq:3.9}
 0<\beta_c<\infty,\qquad m_+(\beta_c)=0,\qquad
 \lim_{\beta\to\beta_c^+}m_+(\beta)=0 .
\end{equation}
Moreover,
\begin{equation}\label{eq:3.10}
 g_*\mu=\mu
 \qquad(\mu\in\mathcal G_{\beta_c}^\mathrm{ti},\ g\in O(N)).
\end{equation}
\end{theorem}

The invariance in \eqref{eq:3.10} is a statement about the entire law.
In particular, at \(N=2\) \Cref{thm:3.2} establishes unconditional
critical continuity and full \(O(2)\)-invariance for the classical
bilinear \(XY\) model on \(S^1\) and for quartic \(\phi^4_d\) spins
in all dimensions \(d\ge3\) (compare Zhou Gang \cite{Zho25} for a conditional
three-dimensional nearest-neighbor result assuming loop finiteness).
For \(N\ge5\), vanishing latent heat and uniqueness in
\(\mathcal G_{\beta_c}^\mathrm{ti}\) remain open. Section~\ref{sec:classical-uniq} resolves both
questions for the isotropic unit-coupling nearest-neighbor \(N\in\{2,3,4\}\) models with either single-site law (with \Cref{cor:4.19a} treating \(N=2\) via the \(r=q=1\) Ising decomposition).

The proof of \Cref{thm:3.1} uses only two orthogonal directions. A random
transverse field in the first direction measures the anisotropy of a
single-site second moment. Perturbing a large longitudinal field in the
second direction by a centered bounded strictly increasing function of
the conditional tail magnetization eliminates the variance of that
conditional mean for every \(N\ge2\). We then turn the field towards the
first direction. \Cref{thm:2.2} permits continuation of an exact pressure
identity past the direction where the anisotropy cancels. Two states with
the same projected magnetization then give incompatible bounds. We
develop the estimates for both single-site laws together.

\subsection{Reflection symmetry from an embedded Ising model}\label{subsec:3.3}

Write
\(\mathscr T=\bigcap_{\Lambda\Subset\mathbb Z^d}\mathcal F_{\Lambda^c}\)
for the spin tail sigma field, and \(M_2(\mu)=\mu(L_0^2)\).
Fix a finite \(Q\) bounding \(M_2(\mu)\) over
\(\mathcal G_\beta^\mathrm{ti}\). Throughout the proof of \Cref{thm:3.1}
the temperature is fixed.

\begin{lemma}[Symmetry and strict anisotropy]\label{lem:3.7}
Let \(\mu\in\mathcal G_\beta^\mathrm{erg}\) and
\(\mu(\phi_0)=rn\), where \(r\ge0\) and \(|n|=1\).
If the mean in a unit direction \(u\) vanishes, the simultaneous
reflection of the spins in \(u^\perp\) preserves \(\mu\).
Consequently \(\mu\) is invariant under the stabilizer of \(n\)
and, for \(r=0\), under \(O(N)\). There are a nonnegative tail variable
\(A\) and a number \(q\) such that
\begin{equation}\label{eq:3.26}
 \begin{aligned}
 \mu(\phi_0\mid\mathscr T)&=A n,\qquad
 \mu(A)=r,\qquad \mu(A^2)\le M_2(\mu),\\
 \mu(\phi_0\phi_0^{\mathsf T})
   &=\frac{M_2(\mu)-q}{N}I+qnn^{\mathsf T},\qquad
 0\le q\le M_2(\mu).
 \end{aligned}
\end{equation}
Moreover,
\begin{equation}\label{eq:3.27}
 r=0\ \Longrightarrow\ q=0,\quad A=0\ \text{almost surely},
 \qquad r>0\ \Longrightarrow\ q>0 .
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Conditioning on the unsigned coordinates $W$ reduces the sign variables along any axis to a ferromagnetic Ising model in a random environment with a priori unbounded couplings. An Edwards--Sokal random-cluster coupling, integration by parts in the radial coordinate, and a finite-range Burton--Keane uniqueness argument identify the conditional law with its wired counterpart, forcing hyperplane-reflection invariance and strict second-moment anisotropy $q > 0$ whenever $r > 0$.

At \(\beta=0\) the DLR equations give the product measure and
all assertions follow. Assume \(\beta>0\).

\paragraph{Conditioning on the unsigned coordinates.}
Fix \(u\). For \eqref{eq:3.2} write
\[
 \phi_i=\sigma_i R_i u+w_i,\qquad
 R_i=|u\cdot\phi_i|,\quad \sigma_i\in\{-1,1\},\quad w_i\perp u .
\]
On the sphere use \(w_i=(1-R_i^2)^{1/2}\eta_i\), where \(\eta_i\) is
a unit vector in \(u^\perp\) (for \(N=2\), \(\eta_i\in S^0=\{-1,1\}\) with uniform normalized measure \(d\sigma_0\)). In the latter coordinates the prior is
\[
 c_N(1-R_i^2)^{(N-3)/2}\,dR_i\,d\sigma_{N-2}(\eta_i)
              \,\frac{\delta_{-1}+\delta_1}{2}(d\sigma_i),
\]
with normalized spherical measure \(d\sigma_{N-2}\) (and \(c_2=2/\pi\)).
Almost surely \(R_i>0\) at every site and on the sphere \(R_i<1\),
by absolute continuity of the single-site kernels. Write \(W\) for
all the \((R_i,w_i)\) in the quartic case and all the \((R_i,\eta_i)\)
on the sphere. Its law is \(\mu_W\).

Given \(W\), the sign law \(\pi_W\) is a Gibbs state of the zero-field
Ising system with couplings
\begin{equation}\label{eq:3.28}
 K_{ij}=\beta J_{ij}R_iR_j .
\end{equation}
Indeed, further conditioning the finite-set DLR kernel on the
unsigned coordinates leaves exactly the factors
\(\exp(K_{ij}\sigma_i\sigma_j)\) on edges meeting the set. The
equations for all finite sets hold for a common full set of \(W\)'s.

Let \(\pi_W^+\) be the plus boundary limit. For completeness, the
one-site conditional probability of a plus sign is
\[
 \left(1+\exp\{-2\sum_j K_{ij}\sigma_j\}\right)^{-1}.
\]
It increases in each neighboring sign. Using the same uniform
variables for single-site updates in two finite systems with ordered
boundaries preserves the order. Repeated sweeps converge to the
respective Gibbs laws since all finite sign configurations have
positive probability. Thus plus boundary expectations of increasing
local functions decrease under enlargement of the volume, by
conditioning on the additional sites. The limit is independent of
exhaustion, gives a Gibbs law by locality, and is measurable in \(W\)
by the finite-volume formulas. It commutes with translations.
Consequently
\begin{equation}\label{eq:3.29}
 \nu(dW,d\sigma)=\mu_W(dW)\pi_W^+(d\sigma)
\end{equation}
defines a translation-invariant spin law with the original lengths.

The law \(\nu\) satisfies the original spin DLR equations. To see this,
set \(K_{\partial\Lambda}=\sum_{i\in\Lambda,j\notin\Lambda}K_{ij}\).
Changing the exterior signs changes the logarithm of a weight by at
most \(2K_{\partial\Lambda}\), and the same bound holds for the
normalizing logarithm. The density ratios of any two mixtures of
these sign kernels are therefore at most \(e^{4K_{\partial\Lambda}}\).
Keeping all of \(W\) until the last marginalization gives, by the
entropy chain rule,
\begin{equation}\label{eq:3.30}
 \begin{aligned}
 D(\nu_\Lambda\Vert\mu_\Lambda)
 &\le \int D((\pi_W^+)_\Lambda\Vert(\pi_W)_\Lambda)\,\mu_W(dW)\\
 &\le 4\mathbb E_{\mu_W}K_{\partial\Lambda}
 \le C|\partial\Lambda|.
 \end{aligned}
\end{equation}
The last step uses the second moment bound. \Cref{lem:3.5} applies directly
with reference \(\mu_\Lambda\). Temperedness is unchanged.

\paragraph{The conditional bond law.}
Attach independent uniforms to the edges, independently of the spins.
Declare an edge open if its signs agree and its uniform is below
\[
 p_{ij}=1-\exp(-2K_{ij}).
\]
This is the Fortuin-Kasteleyn (FK) coupling for the embedded signs.
Denote the bond laws given \(W\) under \(\pi_W\) and \(\pi_W^+\) by
\(\Phi_W\) and \(\Phi_W^\mathrm{w}\), respectively.

In a finite region include the edges to fixed boundary vertices.
An edge of coupling \(K\) has joint factors
\begin{equation}\label{eq:3.31}
 e^{-K}\quad\text{if closed},\qquad
 (e^K-e^{-K})\mathbf{1}_{\{\sigma_i=\sigma_j\}}\quad\text{if open}.
\end{equation}
Summing the interior signs yields a weight proportional to
\begin{equation}\label{eq:3.32}
 2^{k_\mathrm{int}(\omega)}
 \prod_b p_b^{\omega_b}(1-p_b)^{1-\omega_b}\mathbf{1}_{\mathcal A} .
\end{equation}
Here \(k_\mathrm{int}\) counts components missing the fixed boundary,
and \(\mathcal A\) forbids an open path between boundary vertices
of opposite signs. The paths are tested before any identification
of boundary vertices. For all-plus boundary the constraint disappears
and the component count is that of the wired law, up to a constant.

The constrained law is stochastically dominated by the wired law.
Indeed, after identifying the boundary vertices for the component
count, the wired conditional opening probability on \(b\) is \(p_b\)
if the endpoints are already connected without \(b\), and
\(p_b/(2-p_b)\) otherwise. This is increasing in the other bonds.
For the constrained law the same probability is used unless opening
is forbidden, in which case it is zero. Common uniform updates from
the empty configurations preserve the order. Each chain is irreducible
on its support by closing edges and then building any allowed
configuration, and has a self-loop. The stationary laws thus inherit
the order. Mixing fixed boundary conditions and taking the limit on
every finite collection of edges gives
\(\Phi_W\preceq\Phi_W^\mathrm{w}\). In particular, since
\begin{equation}\label{eq:3.33}
 \Phi_W(\omega_{ij}=1)
    =\frac{p_{ij}}2(1+\pi_W(\sigma_i\sigma_j)),
 \qquad
 \Delta_{ij}(W):=\pi_W^+(\sigma_i\sigma_j)-\pi_W(\sigma_i\sigma_j),
\end{equation}
we have \(\Delta_{ij}\ge0\) on each positive edge.

We use \eqref{eq:3.29} to prove equality. Let \(f\) be nonnegative and smooth
with compact support in the open range of \(R_i\). For either original
spin Gibbs law \(\tau=\mu,\nu\), integration by parts in \(R_i\) gives
\begin{equation}\label{eq:3.34}
 0=\tau\left[f'(R_i)+f(R_i)D_i(W)
       +f(R_i)\sum_j\beta J_{ij}R_j\sigma_i\sigma_j\right].
\end{equation}
For the quartic law the sign-independent logarithmic derivative is
\[
 D_i(W)=-4\lambda R_i(R_i^2+|w_i|^2)-2bR_i .
\]
For the sphere it is
\[
 D_i(W)=-\frac{(N-3)R_i}{1-R_i^2}
 -\sum_j\beta J_{ij}
 \frac{R_i\sqrt{1-R_j^2}}{\sqrt{1-R_i^2}}\eta_i\cdot\eta_j .
\]
The compact support of \(f\) inside the open range of \(R_i\) removes
boundary terms and, on the sphere \(S^{N-1}\) (including \(N=2\), where
\((1-R_i^2)^{-1}\) diverges at \(R_i=1\)), keeps \(f(R_i)D_i(W)\)
uniformly bounded; for the quartic law \eqref{eq:3.2}, integrability follows from
\Cref{lem:3.3}. Subtraction cancels both sign-independent terms, giving
\begin{equation}\label{eq:3.35}
 0=\sum_j\beta J_{ij}
       \int f(R_i)R_j\Delta_{ij}(W)\,\mu_W(dW).
\end{equation}
Every integrand is nonnegative. A countable choice of \(f\)'s positive
on intervals covering the range and \(R_j>0\) give \(\Delta_{ij}=0\)
almost surely on all positive edges simultaneously.

Thus all single-edge marginals agree. The ordered coupling on any
finite list of edges is obtained by taking limits of the finite
couplings above, mixing over the original boundaries in the lower
law. The expected number of disagreements in this coupling is zero.
It follows that
\begin{equation}\label{eq:3.36}
                         \Phi_W=\Phi_W^\mathrm{w}
                  \quad\text{for almost every }W .
\end{equation}
This identifies the bond law only. The two sign laws may have opposite
signs on an infinite cluster. In particular, global sign reversal
preserves the bonds.

\paragraph{Uniqueness of the infinite cluster.}
The joint spin and bond law \(\widehat\mu\) is ergodic. Indeed, in
the product of the original process and the auxiliary uniforms, let
\(F\) be invariant in \(L^2\). For bounded cylinder functions \(g\) of
the spins and \(h\) of the uniforms, with \(\mathbb E h=0\), the
inner product of \(F\) with \(gh\) is unchanged by translating \(gh\).
Approximate \(F\) in \(L^2\) by a function using only finitely many
uniforms, possibly all the spins. Translate far enough that the
uniforms in the translated \(h\) are disjoint from these. The inner
product with the approximation is zero by independence. Taking the
approximation error to zero shows that \(F\) depends only on the spins,
by density of products. It is then constant by ergodicity. The marked
process and its bond marginal are factors of this product.

For a positive edge \(b\), \eqref{eq:3.36} and the wired conditional probabilities
give
\begin{equation}\label{eq:3.37}
 \frac{p_b}{2-p_b}
 \le\widehat\mu(\omega_b=1\mid W,\omega_{b^c})\le p_b .
\end{equation}
Here \(\omega_{b^c}\) denotes all other bonds. The finite-volume bounds
pass first against cylinder indicators of other bonds and then against
arbitrary such events by a monotone class argument. Since
\(0<p_b(W)<1\) almost surely, conditioning down to the other bonds
gives
\[
 0<\widehat\mu(\omega_b=1\mid\omega_{b^c})<1
 \quad\text{almost surely}.
\]
In particular every prescription on finitely many edges has positive
conditional probability given the remaining edges, by successive
conditioning. These inequalities concern the bond process. Given all
the signed spins an edge can be forced closed.

We recall the counting argument of Burton and Keane \cite{BK89} for this
graph. The number of infinite clusters is constant by ergodicity.
If it were a finite number greater than one, a finite connected set
would meet two of them with positive probability. Opening its internal
edges would reduce the number, contradicting finite energy.
If there were infinitely many, choose a finite connected set meeting
three distinct infinite clusters with positive probability. Along a
simple ray in each cluster take the last edge leaving the set.
With positive probability three fixed such edges lead to three
distinct infinite components of the exterior graph. This latter
condition involves only exterior edges.

Connect the three interior ends by a tree in the set, attach the
three exit edges and prune to the minimal tree joining their exterior
ends. This tree has a vertex of degree three in the set. Open the
tree and close all other edges meeting the set. The three exterior
components stay distinct outside, so deletion of the branch vertex
splits its cluster into at least three infinite components. Such a
vertex therefore has positive probability at the origin by finite
energy and translation invariance.

In a large cube retain the open internal edges and give every open
edge leaving the cube its own terminal leaf. In each component take
a spanning tree and prune to the subtree joining its terminal leaves,
discarding components with fewer than two terminals. Each vertex of
the preceding kind inside the cube has degree at least three in this
subtree. Indeed, after its removal three different components reach
terminals, by following paths to their first exits. Any spanning tree
must connect these branches through the vertex. The sum of the
numbers of such vertices is at most the number of terminal leaves
by the degree formula for trees. It is therefore of boundary order,
whereas its expectation would be of volume order. This contradiction
proves uniqueness whenever an infinite cluster exists.

\paragraph{Signs and tail means.}
By \eqref{eq:3.31} the flip of any finite open cluster preserves the joint law.
One may first specify the finite vertex set of the cluster, use the
conditional weights on that set including all incident edges, and sum
over the countably many choices. This also shows that any finite
collection of finite clusters has conditionally independent fair signs
given the bonds, the unsigned coordinates and the other signs.

When there is an infinite cluster its sign is invariant under
translations and so equals a deterministic \(\varepsilon_u\in\{-1,1\}\).
Put \(I_u=\{0\leftrightarrow\infty\}\) for this bond system.
For any bounded spin tail function \(F\), flipping a finite cluster
leaves \(F\) unchanged. Thus
\begin{equation}\label{eq:3.38}
 \mu(F\,u\cdot\phi_0)
   =\varepsilon_u\,\widehat\mu(FR_0\mathbf{1}_{I_u}),
\end{equation}
with right side zero when there is no infinite cluster.
If one exists, \(\widehat\mu(I_u)>0\) by countability of the vertices
and stationarity. Since \(R_0>0\), taking \(F=1\) shows that zero mean
in direction \(u\) excludes an infinite cluster. Flipping all clusters
meeting the support of a cylinder function now gives its invariance in
law under reflection in \(u^\perp\).

Reflections with normals perpendicular to \(n\) generate its stabilizer.
When \(r=0\) every reflection is allowed. These are identities of
measures proved for each fixed reflection. For the conditional mean
apply \eqref{eq:3.38} to a basis perpendicular to \(n\) and to \(n\) itself.
In the latter direction the infinite sign is positive for \(r>0\).
Taking \(F\ge0\) gives the claimed \(A\ge0\), and conditional Jensen
bounds \(\mu(A^2)\). For \(r=0\) all components vanish conditionally.
Invariance under the stabilizer gives a second moment matrix of the
form \(\alpha I+qnn^{\mathsf T}\). Taking the trace determines
\(\alpha\) as in \eqref{eq:3.26}, and \(\alpha\ge0\) gives \(q\le M_2(\mu)\).
Full invariance gives \(q=0\) when \(r=0\).

\paragraph{Strict positivity.}
Suppose \(r>0\) and take orthogonal unit vectors \(u,v\) with
\(n=(u+v)/\sqrt2\). Mark the two sign systems independently given the
spins. Each has a unique positive infinite cluster almost surely.
A finite \(u\)-cluster flip leaves the \(v\)-coordinates and their
marking probabilities unchanged, and conversely. Flipping first in
one system and then the other gives
\begin{equation}\label{eq:3.39}
 \frac q2=\mu((u\cdot\phi_0)(v\cdot\phi_0))
 =\widehat\mu\left(R_0^u R_0^v\mathbf{1}_{I_u\cap I_v}\right),
 \qquad R_i^w=|w\cdot\phi_i| .
\end{equation}
Here \(\widehat\mu\) includes both markings. We show the intersection
has positive probability while keeping two paths to infinity intact.

Choose a deterministic finite connected set \(B\ni0\) meeting both
infinite clusters with positive probability, by connected exhaustion.
In each cluster follow a simple ray from the set and take its last
edge leaving \(B\). Among the finitely many pairs of crossing edges
there exist fixed \((x_u,z_u),(x_v,z_v)\), with \(x_w\in B\) and
\(z_w\notin B\), for which the exterior event
\begin{equation}\label{eq:3.40}
 \bigcap_{w\in\{u,v\}}
 \{w\cdot\phi_{z_w}>0,\quad
          z_w\longleftrightarrow\infty
          \ \text{by }w\text{-bonds entirely in }B^c\}
\end{equation}
has positive probability. Condition on the exterior spins and the two
sets of bonds entirely in \(B^c\). The latter use only exterior spins
and independent uniforms, so the conditional spin law in \(B\) is
still \(\gamma_B^\phi\).

Fix \(0<\delta<1/\sqrt2\). The set of spins with both projections
greater than \(\delta\) has positive prior measure for either law.
By strict positivity of the finite-volume density there is positive
conditional probability that every spin in \(B\) lies in this set.
Given these spins on \eqref{eq:3.40}, open a spanning tree of \(B\) in both
systems and the edge \((x_w,z_w)\) in system \(w\). All required
endpoints have the appropriate equal signs and all required opening
probabilities are positive. Conditional independence of the unused
uniforms gives positive probability to these finitely many requirements.
The exterior rays are unchanged. Thus the origin is in both infinite
clusters with positive probability, proving \(q>0\) by \eqref{eq:3.39}.
This completes the proof.
\end{proof}

\subsection{An analytic pressure in a transverse Gaussian field}\label{subsec:3.4}

Choose orthonormal vectors \(e,y\) in \(\mathbb R^N\) (possible for every \(N\ge2\)).
The Lorentz-cone Lee-Yang theorem (\Cref{thm:2.2}) gives the following
zero-free region. On a finite graph
with nonnegative isotropic bilinear couplings, for either prior, the
partition function is nonzero when its complex fields \(h_i\) satisfy
\begin{equation}\label{eq:3.41}
 \operatorname{Re}(y\cdot h_i)>
          \|\operatorname{Im}\Pi_{y^\perp}h_i\|_2
                 \quad\text{at every vertex }i .
\end{equation}
The longitudinal edge coefficient equals the operator norm of the
transverse block here. The theorem includes this equality case and
allows an arbitrary real quadratic mass in \eqref{eq:3.2}. We use complex
bilinear continuation of real scalar products. Define
\begin{equation}\label{eq:3.42}
 \mathcal D_y=\{H\in\mathbb C^N:
 \operatorname{Re}(y\cdot H)>\|\operatorname{Im}\Pi_{y^\perp}H\|_2\}.
\end{equation}
In particular every real \(H\) with \(H_y=y\cdot H>0\) belongs to
this domain, however large its real transverse part.

Write \(X_i=e\cdot\phi_i\), \(Y_i=y\cdot\phi_i\), and
\begin{equation}\label{eq:3.43}
 V_i(H)=H\cdot\phi_i-\frac1N|\phi_i|^2 .
\end{equation}
Let \(\xi_i\) be independent standard real Gaussians. For
\(0<t\le1\) add to the free zero-field exponent the perturbation
\begin{equation}\label{eq:3.44}
 U_{\Lambda,t}^\xi(H)=
 t\sum_{i\in\Lambda}V_i(H)
 +\sqrt{2t}\sum_{i\in\Lambda}\xi_i X_i.
\end{equation}
The resulting partition function is \(Z_{\Lambda,t}^\xi(H)\).
Set
\begin{equation}\label{eq:3.45}
 \begin{aligned}
 G_{\Lambda,t}^\xi(H)
   &=\log\frac{Z_{\Lambda,t}^\xi(H)}
                         {Z_\Lambda(\beta,0)},\\
 P_{\Lambda,t}(H)
   &=\frac{\mathbb E_\xi G_{\Lambda,t}^\xi(H)}{t|\Lambda|}.
 \end{aligned}
\end{equation}
The mass compensation is
\[
                 -\frac{t}{N}\sum_i|\phi_i|^2 .
\]
On the sphere it contributes \(-1/N\) to the scaled pressure.
In the quartic model it changes the mass to \(b+t/N\). We keep
the integration measure in \eqref{eq:3.3} fixed, so the entire change
of the single-site normalization is included in \eqref{eq:3.45}.

\begin{lemma}[Analytic limits]\label{lem:3.8}
At fixed \(t\in(0,1]\) the functions \(P_{\Lambda,t}\) in \eqref{eq:3.45}
have thermodynamic limits locally uniformly on the real field space
and on \(\mathcal D_y\). Along a sequence
\(t_j\downarrow0\) the resulting functions converge locally uniformly
on both sets to a function denoted by \(P\).
This function is holomorphic on \(\mathcal D_y\)
and finite, convex and locally Lipschitz on all of \(\mathbb R^N\).

\end{lemma}

\begin{proof}
\emph{Proof strategy.} The Lorentz-cone Lee--Yang theorem (\Cref{thm:2.2}) guarantees a zero-free domain for every realization of the independent real transverse Gaussian field $\xi$, yielding a well-defined holomorphic logarithm of the partition function. Combining uniform quartic moment estimates with two applications of the Borel--Carath\'eodory inequality produces normal families uniform in both volume and perturbation scale $t \in (0,1]$, allowing extraction of a common holomorphic limiting pressure $P$ on $\mathcal{D}_y$.

At vertex \(i\) the field is
\[
 h_i=tH+\sqrt{2t}\,\xi_i e .
\]
The Gaussian summand is real and perpendicular to \(y\). Both sides
of \eqref{eq:3.41} are therefore exactly \(t\) times the corresponding quantities
for \(H\). \Cref{thm:2.2} applies for every realization on the common
convex domain \(\mathcal D_y\). Choose the holomorphic logarithm in
\eqref{eq:3.45} real at \(H_*=y\). It agrees with the real
logarithm throughout the real part of this domain by connectedness.

\paragraph{Real-field estimates.}
For bounded real fields, with the expectation taken first under the
normalized spin law at fixed disorder and then over the Gaussians,
\begin{equation}\label{eq:3.46}
 \max_i
 \left(\mathbb E_\xi\langle|\phi_i|^p
                          \rangle_{\xi,t}\right)^{1/p}
 \le C(1+p^{1/4})\qquad(p\ge4).
\end{equation}
Indeed, at fixed volume all the moments on the left are finite by the
fixed-field bound of \Cref{lem:3.3} applied with the largest realized field.
Apply \eqref{eq:3.14} under the joint law and let \(M_p\) denote the left
side. The disorder marginal is the original Gaussian law. Since
\(\|\xi_i\|_{p/3}\le C\sqrt p\), we have
\[
 M_p\le C(1+p^{1/4}+p^{1/6}+M_p^{1/3}).
\]
Absorption proves \eqref{eq:3.46}, uniformly also during deletion of
spatial edges. The estimate on the sphere is immediate.

At fixed \(t\), cutting edges in the expected log partition function
now costs at most a constant per edge by integration of the expected
absolute derivatives. Isolated spatial sites have finite expected
absolute log partition function by Young's inequality and Jensen's
inequality. The tiling argument of \Cref{lem:3.6} gives the real-field limit.
Moreover,
\begin{equation}\label{eq:3.47}
 \nabla_H P_{\Lambda,t}
   =\frac1{|\Lambda|}\sum_{i\in\Lambda}
                       \mathbb E_\xi\langle\phi_i\rangle_{\xi,t}.
\end{equation}
Differentiation at fixed volume is justified by the fixed-field bound
with the largest realized field on a compact neighborhood.
Estimate \eqref{eq:3.46} therefore gives local Lipschitz constants
uniform in \(\Lambda,t\).

\paragraph{Integrability of the logarithm.}
We give the two analytic estimates separately. On every bounded subset
of \(\mathcal D_y\),
\begin{equation}\label{eq:3.48}
 \operatorname{Re}G_{\Lambda,t}^\xi(H)
 \le G_{\Lambda,t}^\xi(\operatorname{Re}H)
 \le C\left(|\Lambda|+\sum_i|\xi_i|^{4/3}\right),
\end{equation}
where on real fields we always use the real logarithm.
The first bound follows by taking absolute values under the integral.
For the second, bound the bilinear terms by a constant times the sum
of squared lengths. Absorb these and the linear terms into half the
quartic potential by Young's inequality, at the indicated cost.
On the sphere the same estimate follows from boundedness. The
unperturbed log partition function is of order at most volume.
At the real anchor, Jensen in the unperturbed spin law gives
\begin{equation}\label{eq:3.49}
 G_{\Lambda,t}^\xi(H_*)\ge
 -\frac{t}{N}\sum_i\langle|\phi_i|^2\rangle_0
 \ge -Ct|\Lambda|
\end{equation}
because inversion symmetry annihilates all first moments.

For a holomorphic \(g\) on a complex ball of radius \(R_0\) about
\(a_0\), with \(\operatorname{Re}g\le M\) there, Borel-Carath\'eodory
on complex lines gives, for \(r_0<R_0\),
\begin{equation}\label{eq:3.50}
 \sup_{|w-a_0|\le r_0}|g(w)-g(a_0)|
 \le\frac{2r_0}{R_0-r_0}\bigl(M-\operatorname{Re}g(a_0)\bigr).
\end{equation}
For instance apply Schwarz's lemma to
\(h/(2A-h)\) on each line, with \(h=g-g(a_0)\) and
\(A=M-\operatorname{Re}g(a_0)>0\), and use a limit if \(A=0\).
For a compact subset \(K\) of the domain the segments joining it to
the anchor form a compact subset of the domain. Cover these segments
by balls of a common sufficiently small radius, advancing by at most
half the radius at each step. A bounded number of steps suffices
uniformly on \(K\). Applying \eqref{eq:3.50} from the anchor using \eqref{eq:3.48} and
\eqref{eq:3.49} gives
\begin{equation}\label{eq:3.51}
 \sup_{H\in K}|G_{\Lambda,t}^\xi(H)|
 \le C_K\left(|\Lambda|+\sum_i|\xi_i|^{4/3}\right).
\end{equation}
The logarithm is measurable, for example by integrating the logarithmic
derivative along the segment from the anchor. The bound is integrable,
so the expected logarithm is holomorphic by the Cauchy formula.

\paragraph{Uniformity after averaging.}
Division of \eqref{eq:3.51} by \(t|\Lambda|\) alone loses uniformity.
Instead, Jensen in the Gaussians and their independence give
\begin{equation}\label{eq:3.52}
 \operatorname{Re}P_{\Lambda,t}(H)
 \le\frac{1}{t|\Lambda|}\log
 \left\langle\exp\left\{t\sum_i
 \bigl[V_i(\operatorname{Re}H)+X_i^2\bigr]
 \right\}\right\rangle_0 .
\end{equation}
The right side is bounded above on bounded field sets, uniformly
in \(\Lambda,t\). Indeed, integrate the derivative of the deterministic
logarithm from \(0\) to \(t\). Its integrand is bounded by \(C_K|\Lambda|\)
by \Cref{lem:3.3} since the extra terms are at most quadratic.
Together with \eqref{eq:3.49} this bounds the absolute value of the averaged,
scaled function at the anchor. Apply \eqref{eq:3.50} a second time, now to the
averaged function using \eqref{eq:3.52}, to obtain
\begin{equation}\label{eq:3.53}
 \sup_{\Lambda,\,0<t\le1}\ \sup_{H\in K}
                  |P_{\Lambda,t}(H)|<\infty .
\end{equation}

At fixed \(t\), normality and the real-field limit identify every
holomorphic subsequential limit uniquely. Agreement on a real open
box gives agreement on a complex polydisc by successive one-variable
identity theorems and hence on the connected domain. Thus the whole
volume limit holds locally uniformly there. On real compact sets use
\eqref{eq:3.47} and the anchor bounds. Applying normality once more
and compactness on real compact sets, take a diagonal
subsequence \(t_j\downarrow0\).
The real and complex limits agree on their overlap. Convexity follows
from that of the real log partition functions and passes to the limit.
In particular the limiting pressure \(P\) is a finite convex function on
all of \(\mathbb R^N\), continuous even on the hyperplane
\(H_y=0\).
\end{proof}

The convention for \(m_+\) in \eqref{eq:3.4} also agrees with the limit of
the positive-field magnetization. Indeed, with no random perturbation,
\Cref{thm:2.2} gives zero-freeness of \eqref{eq:3.3} for
\(\operatorname{Re}h>0\) with longitudinal direction \(v\).
For the logarithm real at \(h=1\), its real part per site is bounded
above by the real pressure per site at \(\operatorname{Re}h\), locally
uniformly by \Cref{lem:3.6}. Its value per site at \(1\) is bounded in both
directions. Applying \eqref{eq:3.50} and the same normal family argument gives
local uniform convergence of the holomorphic pressures and their
derivatives on that half-plane. Convexity on the real line now gives
\[
 m_+(\beta)=\lim_{h\downarrow0}\partial_h p(\beta,h)
 =\lim_{h\downarrow0}\lim_{\Lambda}
       \frac1{|\Lambda|}\sum_{i\in\Lambda}
                         \langle v\cdot\phi_i\rangle_{\Lambda,\beta,h}.
\]

\subsection{Two variational bounds and the radial compensation}\label{subsec:3.5}

Use \(P\) for the limit of \Cref{lem:3.8} along the fixed sequence \(t_j\downarrow0\).
All field arguments in the following inequalities are real.

\begin{lemma}[Pressure bounds]\label{lem:3.9}
For every \(c\in\mathbb R\),
\begin{equation}\label{eq:3.54}
 P(H)\le
 \max_{\nu\in\mathcal G_\beta^\mathrm{ti}}
 \nu\left(V_0(H)+(X_0-c)^2\right).
\end{equation}
For every \(\nu\in\mathcal G_\beta^\mathrm{ti}\),
\begin{equation}\label{eq:3.55}
 P(H)\ge
 \nu\left(V_0(H)+X_0^2\right)
 -\nu\left[\nu(X_0\mid\mathscr T)^2\right].
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} The upper bound follows by recentering the transverse spin coordinate, applying Jensen's inequality in the Gaussian field, and invoking the Gibbs variational principle. For the lower bound, we tile the volume by separated boxes with a corridor of width exceeding the interaction range, tilt each box conditionally by the transverse field, evaluate the derivative via Gaussian integration by parts, and pass to the tail $\sigma$-algebra by backward martingale convergence.

Replacing \(X_i\) in the random linear term by
\(X_i-c\) subtracts the spin-independent quantity
\(\sqrt{2t}\sum_i c\xi_i\) from the logarithm.
Its expectation is zero. Jensen's inequality for the expected
logarithm, followed by Gaussian integration, now gives the deterministic
tilt \(t\sum_i[V_i+(X_i-c)^2]\) in the upper bound.
First take the volume limit and then the right derivative at zero
by \Cref{lem:3.6}. This proves \eqref{eq:3.54}.

\paragraph{A conditional trial law.}
Fix \(\nu\in\mathcal G_\beta^\mathrm{ti}\). Inside a large free cube \(\Lambda\),
place translates \(B_k\) of \(B_L=\{1,\ldots,L\}^d\) at spacing
\(L+w\) in each direction, with fixed integer \(w>R\).
Leave at least \(w\) sites of clearance at the outer faces. Let
\(C=\Lambda\setminus\bigcup_k B_k\). Given the spins in \(C\),
the joint conditional law under \(\nu_\Lambda\) in the boxes is
the product of their unperturbed kernels
\(\gamma_{B_k}^{\phi}\), as in \eqref{eq:3.22}. Denote such a kernel
by \(\gamma_B^\phi\) in this proof, and abbreviate
\(U_{B,t}^\xi(H)\) from \eqref{eq:3.44} to \(U_{B,t}\).

For fixed disorder keep the marginal on \(C\) and independently
replace the conditional law in each \(B_k\) by
\begin{equation}\label{eq:3.56}
 \frac{\exp U_{B_k,t}}
      {\gamma_{B_k}^\phi(\exp U_{B_k,t})}\,
                     \gamma_{B_k}^\phi .
\end{equation}
Write \(\alpha_t\) for this law on \(\Lambda\) and \(\zeta_\Lambda=\gamma_\Lambda^0\)
for the free reference law. Integrating \eqref{eq:3.21} over the
exterior law gives
\[
 \frac{d\nu_\Lambda}{d\zeta_\Lambda}(\phi)
 =\int\frac{\exp B_\Lambda(\phi,\eta)}
             {\zeta_\Lambda(\exp B_\Lambda(\cdot,\eta))}
                                     \,\nu(d\eta).
\]
This depends only on the spins in the inner boundary strip, a subset
of \(C\). In particular the logarithm has the same
expectation under \(\alpha_t\) and \(\nu_\Lambda\), equal to
\(D(\nu_\Lambda\Vert\zeta_\Lambda)\). Its positive part is integrable
by \eqref{eq:3.19} and its negative part by the bound on \(-x\log x\) for
\(0<x\le1\).

In \eqref{eq:3.25} the expectation of the logarithm of
\(d\alpha_t/d\nu_\Lambda\) cancels the tilted box energies, leaving
their conditional log normalizations. The uncovered sites retain
their original expectation. Consequently
\begin{equation}\label{eq:3.57}
 G_{\Lambda,t}^\xi(H)\ge
 \sum_k\nu\left[\log\gamma_{B_k}^\phi(\exp U_{B_k,t})\right]
     +\nu(U_{C,t})
 -D(\nu_\Lambda\Vert\zeta_\Lambda).
\end{equation}
All the box expectations are finite by the conditional estimates
below. This use of the unchanged boundary marginal avoids a uniform
pointwise estimate on the interaction with an unbounded exterior.

\paragraph{The first variation in a fixed box.}
For a fixed exterior \(\eta\) set
\[
 F_B^\eta(t)=\mathbb E_\xi\log\gamma_B^\eta(\exp U_{B,t}),
 \qquad F_B^\eta(0)=0 .
\]
Write \(\langle\cdot\rangle_{B,t}\) for the conditional tilt with
this exterior and fixed Gaussian variables. For \(t>0\) differentiation
gives the expected tilted mean of
\(\sum_{i\in B}V_i+\sum_{i\in B}\xi_i X_i/\sqrt{2t}\).
Since
\[
 \partial_{\xi_i}\langle X_i\rangle_{B,t}
           =\sqrt{2t}\operatorname{Var}_{B,t}(X_i),
\]
Gaussian integration by parts gives exactly
\begin{equation}\label{eq:3.58}
 (F_B^\eta)'(t)=
 \mathbb E_\xi\left[
     \left\langle\sum_{i\in B} V_i\right\rangle_{B,t}
       +\sum_{i\in B}\operatorname{Var}_{B,t}(X_i)
                \right].
\end{equation}
Each random variable differentiates its own coordinate. In \eqref{eq:3.58},
Gaussian integration by parts produces no cross-site covariance terms
because the \(\xi_i\) are independent.

For clarity, let \(M_\eta\) be the largest exterior length at a
neighbor of \(B\) and let \(M_\xi=\max_{i\in B}|\xi_i|\).
The fixed-field estimate of \Cref{lem:3.3} with the exterior included in
the site fields yields
\begin{equation}\label{eq:3.59}
 \max_{i\in B}\left\langle|\phi_i|^2\right\rangle_{B,t}
 \le C_H\left(1+M_\eta^{2/3}+M_\xi^{2/3}\right),
 \qquad 0\le t\le1 .
\end{equation}
This controls the first derivatives on compact subintervals of
\(t>0\) after multiplication by a polynomial in \(M_\xi\).
It justifies Gaussian integration by parts and bounds \eqref{eq:3.58}
down to zero in \(L^1(d\nu(\eta)\,d\mathbb P(\xi))\) for fixed \(B\).
The logarithm itself tends to zero at zero by finite-dimensional
integration. For domination one may integrate its derivative before
Gaussian averaging, bounded in absolute value by
\[
 C_{B,H}(1+t^{-1/2})(1+M_\xi)
                          (1+M_\eta^{2/3}+M_\xi^{2/3}).
\]
This bound is integrable also in \(t\) at zero.
Continuity of the conditional moments at zero and dominated convergence
in \eqref{eq:3.58} therefore give
\begin{equation}\label{eq:3.60}
 \lim_{t\downarrow0}\frac{\nu(F_B^\eta(t))}{t}
 = |B|\nu(V_0)
 +\sum_{i\in B}
   \nu\left[\operatorname{Var}_\nu
               (X_i\mid\mathcal F_{B^c})\right].
\end{equation}

\paragraph{Passage to the tail.}
Take expectation in \eqref{eq:3.57} and divide by \(t|\Lambda|\).
For fixed \(t,L\) the entropy term tends to zero as
\(\Lambda\uparrow\mathbb Z^d\), and the number of boxes per site
tends to \((L+w)^{-d}\). The Gaussian term on \(C\) has mean zero.
Then take \(t=t_j\downarrow0\) and use \eqref{eq:3.60}. Combining the
deterministic contributions from the boxes and \(C\) gives
\begin{equation}\label{eq:3.61}
 P(H)\ge \nu(V_0)
 +\frac{1}{(L+w)^d}
   \sum_{i\in B_L}
   \nu\left[\operatorname{Var}_\nu
              (X_i\mid\mathcal F_{B_L^c})\right].
\end{equation}

The conditioning sets seen from different summands need not be nested.
For a centered cube \(D_k=[-k,k]^d\cap\mathbb Z^d\), whenever
\(i+D_k\subset B_L\), we have
\[
 \mathscr T\subset \mathcal F_{(B_L-i)^c}
                       \subset \mathcal F_{D_k^c} .
\]
Stationarity and the order of squared projection norms give
\begin{equation}\label{eq:3.62}
 \|\nu(X_0\mid\mathscr T)\|_2^2
 \le\|\nu(X_i\mid\mathcal F_{B_L^c})\|_2^2
 \le\|\nu(X_0\mid\mathcal F_{D_k^c})\|_2^2 .
\end{equation}
For fixed \(k\) the exceptional fraction is \(O_d(k/L)\) and every
term is bounded by \(\nu(X_0^2)\). First let \(L\to\infty\) in the
averages and then \(k\to\infty\). The upper bound in \eqref{eq:3.62}
converges to the lower by the backward martingale theorem in \(L^2\).
Since \(L^d/(L+w)^d\to1\), the conditional variance identity in
\eqref{eq:3.61} now gives \eqref{eq:3.55}.
\end{proof}

Let \(\mu\in\mathcal G_\beta^\mathrm{erg}\) have the parameters of \Cref{lem:3.7} and put
\(u=e\cdot n\). The exact cancellation is
\begin{equation}\label{eq:3.63}
 \begin{aligned}
 \mu(X_0^2)-\frac{M_2(\mu)}N
 &=\frac{M_2(\mu)-q}{N}+qu^2-\frac{M_2(\mu)}N\\
 &=q(u^2-1/N).
 \end{aligned}
\end{equation}
The cancellation
holds separately in each state, even if the radial moments vary.
Equations \eqref{eq:3.54} and \eqref{eq:3.55} thus take the form
\begin{equation}\label{eq:3.64}
 P(H)\le c^2+
 \max_{\mu\in\mathcal G_\beta^\mathrm{erg}}
 \left\{r(H-2ce)\cdot n+q\big((e\cdot n)^2-1/N\big)\right\}
 \quad(c\in\mathbb R)
\end{equation}
and, for each \(\mu\in\mathcal G_\beta^\mathrm{erg}\),
\begin{equation}\label{eq:3.65}
 P(H)\ge rH\cdot n+q\big((e\cdot n)^2-1/N\big)
                     -(e\cdot n)^2\mu(A^2).
\end{equation}
The maximum in \eqref{eq:3.64} is attained by the affine maximization in
\eqref{eq:3.54} and \Cref{lem:3.4}. In \eqref{eq:3.65} the last moment is the second
moment of a conditional mean. Ergodicity for translations alone has
given no reason for it to equal \(r^2\).

\subsection{The supporting lines at large longitudinal fields}\label{subsec:3.6}

We now prove \Cref{thm:3.1}. Suppose there is a state
\(\mu_\mathrm{z}\in\mathcal G_\beta^\mathrm{erg}\) with zero mean, and suppose
for a contradiction that
\begin{equation}\label{eq:3.66}
                         a=m_+(\beta)>0 .
\end{equation}
By \eqref{eq:3.24}, \(a\) is attained by an ergodic state and \(a^2\le Q\).
The state \(\mu_\mathrm{z}\) has \(q=A=0\) by \Cref{lem:3.7}, so \eqref{eq:3.65}
gives
\begin{equation}\label{eq:3.67}
                              P(H)\ge0
                     \qquad(H\in\mathbb R^N).
\end{equation}
For \(s>0\) define
\begin{equation}\label{eq:3.68}
 f(s)=\sup_{\mu\in\mathcal G_\beta^\mathrm{erg}}
                       \{sr-q/N\}.
\end{equation}
The two parameters in this supremum come from the same state. We
impose no relation expressing \(q\) as a function of \(r\).

\begin{lemma}[Exposed parameters]\label{lem:3.10}
For \(s>4Q/a\), the supremum in \eqref{eq:3.68} is attained and
\begin{equation}\label{eq:3.69}
 P(sy)=f(s),\qquad r(s)=f'(s),\qquad
 q(s)=N\big(sf'(s)-f(s)\big)
\end{equation}
where every ergodic maximizer has the indicated \(r(s),q(s)\).
The function \(f\) is real analytic and convex on this half-line.
Moreover,
\begin{equation}\label{eq:3.70}
 0<r(s)<a,\qquad q(s)>0,\qquad
             r(s)\ \text{increases strictly to }a .
\end{equation}

\end{lemma}

\begin{proof}
Rotate each ergodic candidate so its mean points along \(y\).
The last term of \eqref{eq:3.65} vanishes and the lower bound becomes
\(sr-q/N\). For the upper bound in \eqref{eq:3.64} use \(c=0\).
This gives
\begin{equation}\label{eq:3.71}
 \begin{aligned}
 f(s)\le P(sy)\le g(s),\qquad
 g(s)=\max_{\lambda_0\in\mathcal G_\beta^\mathrm{ti}}
       \lambda_0\left(sy\cdot\phi_0+X_0^2-L_0^2/N\right).
 \end{aligned}
\end{equation}
The objective for \(g\) is continuous affine on a compact set.
An ergodic component attaining the maximum exists by \Cref{lem:3.4}.
This step is important because the set of ergodic states itself need
not be closed.

A state of mean length \(a\) gives \(f(s)\ge sa-Q/N\).
For \(r<a/2\) the contribution to \(g\) is at most
\(sa/2+Q(1-1/N)\), strictly smaller if \(s>2Q/a\).
For the remaining competitors write \(v=e\cdot n\). Since
\(y\cdot n\le\sqrt{1-v^2}\le1-v^2/2\),
\begin{equation}\label{eq:3.72}
 sr\,y\cdot n+q(v^2-1/N)
 \le sr-q/N+(q-sr/2)v^2 .
\end{equation}
For \(s>4Q/a\) the coefficient of \(v^2\) is negative.
Thus any ergodic maximizer of \(g\) must have \(v=0\), since otherwise
rotation to \(y\) strictly improves the value. When \(v=0\), equality
also forces \(n=y\) since \(r>0\). Hence \(g=f=P(sy)\) and the
supremum in \eqref{eq:3.68} is attained.

Convexity follows from \eqref{eq:3.68} and analyticity from \Cref{lem:3.8}.
For a maximizing pair \((r,q)\), the line \(s'\mapsto s'r-q/N\)
touches \(f\) from below at \(s\). Differentiability gives \(r=f'(s)\),
and the equality of values fixes \(q\). In particular
\[
 sa-Q/N\le f(s)=sr(s)-q(s)/N\le sr(s)\le sa ,
\]
so \(a-Q/(Ns)\le r(s)\le a\) and \(r(s)\) increases weakly to \(a\).
Its positivity gives \(q(s)>0\) by \eqref{eq:3.27}.

If \(r(s)\) were eventually constant, its value would be \(a\).
Then \(P(sy)=as-q_*/N\) on a half-line with \(q_*>0\), by attainment
and \eqref{eq:3.27}. The function \(\zeta\mapsto P(\zeta y)\) is holomorphic
for \(\operatorname{Re}\zeta>0\). The identity theorem forces the
same affine formula at every \(s>0\), contradicting \eqref{eq:3.67} for
small \(s\). This excludes attainment of the upper bound \(a\) by
\(r(s)\) at any finite point of the half-line. Equality of its values
at two different points would give a constant interval by monotonicity
and then constancy on the half-line by analyticity. This proves
\eqref{eq:3.70}.
\end{proof}

\subsection{Bounded tail-measurable fields and removal of the tail variance}\label{subsec:3.7}

We now prove that for every \(N\ge2\) and every sufficiently large \(s\),
every ergodic maximizer of \eqref{eq:3.68} has deterministic tail mean. Using a
centered bounded strictly increasing function of the conditional tail
magnetization avoids any third orthogonal spin direction and handles
unbounded quartic spins and unit spheres uniformly.

Let \(s>0\) and let \(\psi=(\psi_i)_{i\in\mathbb Z^d}\) be a stationary
real random field with law \(\mathcal L_\psi\), satisfying
\(|\psi_i|\le1\) and \(\mathbb E_{\mathcal L_\psi}[\psi_0]=0\),
independent of the standard real Gaussians \(\xi=(\xi_i)_{i\in\mathbb Z^d}\).
Write \(\mathbb D_s=\{\delta\in\mathbb C:|\delta|<s/2\}\) and, for
\(\delta\in\mathbb D_s\) and \(0<t\le1\), define
\begin{equation}\label{eq:3.73}
 \begin{aligned}
 V_i^\delta(\psi,\phi)&=(s+\delta\psi_i)Y_i-\frac{L_i^2}{N},\\
 U_{\Lambda,t}^{\psi,\xi}(\delta)
   &=t\sum_{i\in\Lambda}V_i^\delta(\psi,\phi)
     +\sqrt{2t}\sum_{i\in\Lambda}\xi_i X_i,\\
 \widetilde G_{\Lambda,t}^{\psi,\xi}(\delta)
   &=\log\gamma_\Lambda^0\!\left(\exp U_{\Lambda,t}^{\psi,\xi}(\delta)\right),
 \qquad
 \widetilde P_{\Lambda,t}(\delta)
   =\frac{1}{t|\Lambda|}
     \mathbb E_{\mathcal L_\psi,\xi}\widetilde G_{\Lambda,t}^{\psi,\xi}(\delta).
 \end{aligned}
\end{equation}
The reference law \(\gamma_\Lambda^0\) is the unperturbed zero-field free
law, so the mass shift \(b\mapsto b+t/N\) is accounted for inside
\(\widetilde G_{\Lambda,t}^{\psi,\xi}\). At \(\delta=0\) the field
\(\psi\) disappears identically, giving \(\widetilde P_{\Lambda,t}(0)=P_{\Lambda,t}(sy)\).

\begin{lemma}[Finite-volume quadratic bound for a centered bounded field]\label{lem:3.11}
For every \(s>0\) and every stationary field \(\psi\) as above, each
\(\widetilde P_{\Lambda,t}\) is holomorphic on \(\mathbb D_s\), and there is a
finite constant \(C_s\) independent of \(\Lambda\), \(t\in(0,1]\), and
the law \(\mathcal L_\psi\) such that for all real \(\delta\in[-s/8,s/8]\),
\begin{equation}\label{eq:3.74}
 0\le \widetilde P_{\Lambda,t}(\delta)-P_{\Lambda,t}(sy)
  \le C_s\delta^2 .
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} For $|\delta| < s/2$ the bounded longitudinal perturbation keeps every site field strictly inside the Lorentz cone of \Cref{thm:2.2}, yielding a holomorphic pressure on $\mathbb{D}_s$ bounded uniformly in $\Lambda, t,$ and $\mathcal{L}_\psi$ via two Borel--Carath\'eodory steps. Since $\psi$ is centered and independent of the unperturbed state at $\delta=0$, $\widetilde{P}_{\Lambda,t}'(0) = 0$, and Cauchy's second-derivative bound gives the uniform quadratic upper estimate.

At vertex \(i\) the complex site field is
\(h_i=t(s+\delta\psi_i)y+\sqrt{2t}\,\xi_i e\). For \(\delta\in\mathbb D_s\) we
have \(\operatorname{Re}(y\cdot h_i)\ge t(s-|\delta|)>ts/2\) and
\(\operatorname{Im}\Pi_{y^\perp}h_i=0\), while the quartic mass
\(b+t/N\) remains real. By \Cref{thm:2.2} the partition function
\(\gamma_\Lambda^0(\exp U_{\Lambda,t}^{\psi,\xi}(\delta))\) is
nonvanishing on the simply connected disc \(\mathbb D_s\) for every fixed
\(\psi,\xi\). Take the unique holomorphic branch of
\(\widetilde G_{\Lambda,t}^{\psi,\xi}\) real at \(\delta=0\); integrating
its logarithmic derivative along the radial segment from \(0\) to
\(\delta\) shows joint measurability in \((\psi,\xi,\delta)\).

Fix \(0<r_1<R_\mathrm{an}<s/2\). As in \eqref{eq:3.48}--\eqref{eq:3.49}, taking absolute values under
the integral and absorbing quadratic and linear terms by Young's
inequality gives
\begin{equation}\label{eq:3.75}
 \sup_{|\delta|\le R_\mathrm{an}}\operatorname{Re}\widetilde G_{\Lambda,t}^{\psi,\xi}(\delta)
 \le C_{s,R_\mathrm{an}}\left(|\Lambda|+\sum_{i\in\Lambda}|\xi_i|^{4/3}\right),
 \qquad
 \widetilde G_{\Lambda,t}^{\psi,\xi}(0)\ge -Ct|\Lambda|,
\end{equation}
using inversion symmetry and Jensen at \(\delta=0\). Applying
Borel--Carath\'eodory \eqref{eq:3.50} centered at \(0\) yields
\begin{equation}\label{eq:3.76}
 \sup_{|\delta|\le r_1}|\widetilde G_{\Lambda,t}^{\psi,\xi}(\delta)|
 \le C_{s,r_1,R_\mathrm{an}}\left(|\Lambda|+\sum_{i\in\Lambda}|\xi_i|^{4/3}\right),
\end{equation}
which is integrable over \((\psi,\xi)\). Averaging Cauchy's integral
formula shows that \(\widetilde P_{\Lambda,t}\) is holomorphic on
\(\mathbb D_s\).

For a bound uniform in \(\Lambda\) and \(t\in(0,1]\), note that
\(\operatorname{Re}\widetilde G_{\Lambda,t}^{\psi,\xi}(\delta)
\le \widetilde G_{\Lambda,t}^{\psi,\xi}(\operatorname{Re}\delta)\).
Applying Jensen in the Gaussians and integrating them out yields
\begin{equation}\label{eq:3.77}
 \operatorname{Re}\widetilde P_{\Lambda,t}(\delta)
 \le \frac{1}{t|\Lambda|}
  \mathbb E_{\mathcal L_\psi}\log\gamma_\Lambda^0\!\left(
    \exp\left\{t\sum_{i\in\Lambda}
      \bigl[(s+(\operatorname{Re}\delta)\psi_i)Y_i+X_i^2-L_i^2/N\bigr]
    \right\}\right).
\end{equation}
Now fix \(R_\mathrm{an}=3s/8\in(s/4,s/2)\). For each fixed \(\psi\) with
\(|\psi_i|\le1\) and all \(|\delta|\le R_\mathrm{an}\), differentiating the
deterministic logarithm in \(u\in[0,t]\) and applying \Cref{lem:3.3} bounds
the right side of \eqref{eq:3.77} by a constant \(C'_{s,R_\mathrm{an}}\) independent of
\(\Lambda\), \(t\in(0,1]\), \(\psi\), and \(\delta\). Together with
\(\widetilde P_{\Lambda,t}(0)\ge-C\) from \eqref{eq:3.75}, a second application of
\eqref{eq:3.50} (with \(r_0=s/4\) and \(R_0=R_\mathrm{an}\)) to \(\widetilde P_{\Lambda,t}\)
itself gives
\begin{equation}\label{eq:3.78}
 \sup_{\Lambda,\,0<t\le1}\ \sup_{|\delta|\le s/4}
   |\widetilde P_{\Lambda,t}(\delta)|\le M_s<\infty ,
\end{equation}
with \(M_s\) independent of \(\Lambda\), \(t\), and \(\mathcal L_\psi\).

For real \(\delta\in(-s/2,s/2)\), \(\widetilde P_{\Lambda,t}\) is
convex. Differentiating at \(\delta=0\) under the expectation (justified
by \eqref{eq:3.76} and Cauchy's formula) and using independence of \(\psi\) from
\(\xi\) together with \(\mathbb E_{\mathcal L_\psi}[\psi_i]=0\) gives
\begin{equation}\label{eq:3.79}
 \widetilde P_{\Lambda,t}'(0)
 =\frac{1}{|\Lambda|}\sum_{i\in\Lambda}
  \mathbb E_{\mathcal L_\psi,\xi}\bigl[\psi_i\langle Y_i\rangle_{\xi,t,0}\bigr]
 =\frac{1}{|\Lambda|}\sum_{i\in\Lambda}
  \mathbb E_{\mathcal L_\psi}[\psi_i]\,
  \mathbb E_\xi\bigl[\langle Y_i\rangle_{\xi,t,0}\bigr]
 =0 ,
\end{equation}
because the tilted spin law at \(\delta=0\) does not depend on \(\psi\).
Convexity and \(\widetilde P_{\Lambda,t}(0)=P_{\Lambda,t}(sy)\) give the
lower bound in \eqref{eq:3.74}. By Cauchy's estimate on \(|\delta|\le s/4\) from
\eqref{eq:3.78}, \(\sup_{|\delta|\le s/8}|\widetilde P_{\Lambda,t}''(\delta)|
\le 2C_s\), and Taylor's formula at \(0\) gives the upper bound in
\eqref{eq:3.74}.
\end{proof}

\begin{lemma}[Quenched lower bound for unbounded spins]\label{lem:3.12}
Let \(\Pi\) be a stationary coupling of the field \(\psi\) (marginal
\(\mathcal L_\psi\), \(|\psi_i|\le1\)) and spins \(\phi\) such that for
\(\mathcal L_\psi\)-almost every \(\psi\), the conditional spin law
\(\nu^\psi=\Pi(d\phi\mid\psi)\) is a tempered zero-field DLR state
(so its spin marginal \(\bar\nu=\int\nu^\psi\,d\mathcal L_\psi(\psi)\)
belongs to \(\mathcal G_\beta^\mathrm{ti}\)). Set
\(\mathscr T_\psi=\bigcap_{k\ge1}(\sigma(\psi)\vee\mathcal F_{D_k^c})\),
where \(D_k=[-k,k]^d\cap\mathbb Z^d\). Then for every real
\(\delta\in(-s/2,s/2)\) and along the sequence \(t_j\downarrow0\) of
\Cref{lem:3.8},
\begin{equation}\label{eq:3.80}
 \liminf_{j\to\infty}\liminf_{\Lambda\uparrow\mathbb Z^d}
   \widetilde P_{\Lambda,t_j}(\delta)
 \ge \mathbb E_\Pi\bigl[V_0^\delta(\psi,\phi)+X_0^2\bigr]
     -\mathbb E_\Pi\!\left[\mathbb E_\Pi(X_0\mid\mathscr T_\psi)^2\right].
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Although individual disintegrations $\nu^\psi$ need not be translation invariant, averaging their relative entropy against the free law recovers a surface-order bound from \Cref{lem:3.3}. Tiling $\Lambda$ by separated boxes, tilting each box conditionally, and applying Gaussian integration by parts followed by $L^2$ backward martingale convergence produces the quenched variational lower bound.

Individual disintegrations \(\nu^\psi\) need not be
translation invariant, so we bound their boundary entropy in expectation.
For almost every \(\psi\), DLR gives
\(\nu_\Lambda^\psi=\int\gamma_\Lambda^\eta\,\nu^\psi(d\eta)\).
Convexity of relative entropy and \eqref{eq:3.21} (whose denominator is at least
one by inversion symmetry and Jensen) yield
\(D(\nu_\Lambda^\psi\Vert\gamma_\Lambda^0)
\le\beta\sum_{i\in\Lambda,\,j\notin\Lambda}J_{ij}\nu^\psi(L_i L_j)\).
Integrating over \(\mathcal L_\psi\) and applying \Cref{lem:3.3} to
\(\bar\nu\in\mathcal G_\beta^\mathrm{ti}\) gives
\begin{equation}\label{eq:3.81}
 \mathbb E_{\mathcal L_\psi}D(\nu_\Lambda^\psi\Vert\gamma_\Lambda^0)
 \le \beta\sum_{i\in\Lambda,\,j\notin\Lambda}J_{ij}\bar\nu(L_i L_j)
 \le C|\partial\Lambda| .
\end{equation}
In particular \(D(\nu_\Lambda^\psi\Vert\gamma_\Lambda^0)<\infty\)
almost surely.

Inside a large free cube \(\Lambda\), place translates \(B_k\) of
\(B_L=\{1,\ldots,L\}^d\) at spacing \(L+w\) with \(w>R\) and outer
clearance at least \(w\), and set \(C=\Lambda\setminus\bigcup_k B_k\).
For almost every \(\psi\), conditioning on \(\phi_C\) makes the box
interiors conditionally independent with kernels \(\gamma_{B_k}^{\phi_C}\)
under both \(\nu_\Lambda^\psi\) and \(\zeta_\Lambda=\gamma_\Lambda^0\).
Hence \(D(\nu_\Lambda^\psi\Vert\zeta_\Lambda)
=D(\nu_C^\psi\Vert(\zeta_\Lambda)_C)\). Define the trial law
\(\alpha_t^{\psi,\xi}\) on \(\Lambda\) by keeping the marginal
\(\nu_C^\psi\) on \(C\) and independently tilting each box kernel
\(\gamma_{B_k}^{\phi_C}\) by \(\exp U_{B_k,t}^{\psi,\xi}(\delta)\).
By the chain rule and \eqref{eq:3.25}, exactly as in \eqref{eq:3.57},
\begin{equation}\label{eq:3.82}
 \widetilde G_{\Lambda,t}^{\psi,\xi}(\delta)
 \ge \sum_k\nu^\psi\!\left[
       \log\gamma_{B_k}^\phi\bigl(\exp U_{B_k,t}^{\psi,\xi}(\delta)\bigr)
     \right]
     +\nu^\psi\bigl(U_{C,t}^{\psi,\xi}(\delta)\bigr)
     -D(\nu_\Lambda^\psi\Vert\zeta_\Lambda).
\end{equation}

For a fixed box \(B\), fixed \(\psi\), and exterior \(\eta\), set
\(F_B^{\psi,\eta}(t)=\mathbb E_\xi\log\gamma_B^\eta
(\exp U_{B,t}^{\psi,\xi}(\delta))\). Because \(\xi\) is independent of
\(\psi\), Gaussian integration by parts gives
\begin{equation}\label{eq:3.83}
 (F_B^{\psi,\eta})'(t)
 =\mathbb E_\xi\left[
   \left\langle\sum_{i\in B}V_i^\delta(\psi,\phi)\right\rangle_{B,t}
   +\sum_{i\in B}\operatorname{Var}_{B,t}(X_i)
 \right].
\end{equation}
Because \(|\psi_i|\le1\), \Cref{lem:3.3} with the exterior included in the
site fields gives, with \(M_\eta\) and \(M_\xi\) as in \eqref{eq:3.59},
\(\max_{i\in B}\langle L_i^2\rangle_{B,t}
\le C_{s,\delta}(1+M_\eta^{2/3}+M_\xi^{2/3})\) for \(0\le t\le1\),
uniformly in \(\psi\). Since \(\bar\nu\) has finite moments of all orders
by \Cref{lem:3.3}, the domination bound
\(C_{B,s,\delta}(1+t^{-1/2})(1+M_\xi)(1+M_\eta^{2/3}+M_\xi^{2/3})\)
lies in \(L^1((0,1]\times d\Pi\times d\mathbb P_\xi)\). This justifies
Gaussian integration by parts, proves integrability of every term in
\eqref{eq:3.82}, and yields by dominated convergence and conditional DLR
\begin{equation}\label{eq:3.84}
 \lim_{t\downarrow0}\frac{1}{t}
   \mathbb E_{\Pi,\xi}\!\left[
     \log\gamma_B^\phi\bigl(\exp U_{B,t}^{\psi,\xi}(\delta)\bigr)
   \right]
 =|B|\mathbb E_\Pi\bigl[V_0^\delta(\psi,\phi)\bigr]
  +\sum_{i\in B}
   \mathbb E_\Pi\!\left[\operatorname{Var}_\Pi(X_i\mid\sigma(\psi)\vee\mathcal F_{B^c})\right].
\end{equation}

Average \eqref{eq:3.82} over \((\psi,\xi)\) and divide by \(t|\Lambda|\).
The corridor Gaussian term has mean zero, and by \eqref{eq:3.81} the entropy
contribution is at most \(C|\partial\Lambda|/(t|\Lambda|)\to0\) as
\(\Lambda\uparrow\mathbb Z^d\) at fixed \(t,L\). Taking
\(\liminf_{\Lambda\uparrow\mathbb Z^d}\), then letting \(t=t_j\downarrow0\)
using \eqref{eq:3.84}, and combining the deterministic box and corridor means gives
\begin{equation}\label{eq:3.85}
 \liminf_{j\to\infty}\liminf_{\Lambda\uparrow\mathbb Z^d}
   \widetilde P_{\Lambda,t_j}(\delta)
 \ge \mathbb E_\Pi\bigl[V_0^\delta(\psi,\phi)\bigr]
  +\frac{1}{(L+w)^d}\sum_{i\in B_L}
   \mathbb E_\Pi\!\left[\operatorname{Var}_\Pi(X_i\mid\sigma(\psi)\vee\mathcal F_{B_L^c})\right].
\end{equation}
Whenever \(i+D_k\subset B_L\), joint stationarity and monotonicity of
conditional \(L^2\) projections give
\begin{equation}\label{eq:3.86}
 \|\mathbb E_\Pi(X_0\mid\mathscr T_\psi)\|_2^2
 \le \|\mathbb E_\Pi(X_i\mid\sigma(\psi)\vee\mathcal F_{B_L^c})\|_2^2
 \le \|\mathbb E_\Pi(X_0\mid\sigma(\psi)\vee\mathcal F_{D_k^c})\|_2^2 .
\end{equation}
Sending \(L\to\infty\) at fixed \(k\) and then \(k\to\infty\) by backward
martingale convergence in \(L^2\) proves \eqref{eq:3.80}.
\end{proof}

\begin{lemma}[Removal of the tail variance]\label{lem:3.13}
For every \(N\ge2\) and every \(s>4Q/a\), each ergodic maximizer \(\mu\)
in \eqref{eq:3.68} satisfies
\begin{equation}\label{eq:3.87}
 \mu(A^2)=r(s)^2,\qquad
 \mu(\phi_0\mid\mathscr T)=r(s)n\quad\text{almost surely}.
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} To control unbounded quartic spins without requiring two independent copies or a third spin axis, we construct a strictly tail-measurable, translation-covariant bounded longitudinal field $\psi_i = \tanh(A_i) - \mu(\tanh A_0)$. Combining the finite-volume quadratic upper bound (\Cref{lem:3.11}) with the quenched lower bound (\Cref{lem:3.12}) on the measurable graph embedding $\iota$ forces $\operatorname{Cov}_\mu(\tanh A_0, A_0) = 0$, which by strict monotonicity of $\tanh$ collapses the conditional tail variance.

Rotating \(\mu\), we may assume \(n=y\), with \(r=r(s)\),
\(q=q(s)\), and \(P(sy)=f(s)=sr-q/N\) by \Cref{lem:3.10}. Define a strictly
\(\mathscr T\)-measurable translation-covariant version of \(A_i\)
directly on spin configuration space by setting
\begin{equation}\label{eq:3.88}
 A_0(\phi)=\max\Bigl(0,\limsup_{k\to\infty}\gamma_{D_k}^\phi(Y_0)\Bigr)
\end{equation}
(with non-finite values replaced by \(0\)) and \(A_i(\phi)=A_0(\tau_i\phi)\).
For every fixed \(m\ge1\) the limit superior depends only on \(k\ge m\),
and each \(\gamma_{D_k}^\phi(Y_0)\) with \(k\ge m\) is
\(\mathcal F_{D_m^c}\)-measurable;
hence every \(A_i\) is strictly \(\mathscr T\)-measurable. By DLR and
backward martingale convergence, \(\gamma_{D_k}^\phi(Y_0)\to\mu(Y_0\mid\mathscr T)\)
almost surely, so by stationarity \(A_i=\mu(Y_i\mid\mathscr T)\)
\(\mu\)-almost surely for every \(i\) (and \(A_0\) agrees \(\mu\)-almost
surely with the tail variable \(A\) of \Cref{lem:3.7}).

Define the centered bounded stationary tail-measurable field
\begin{equation}\label{eq:3.89}
 \psi_i(\phi)=\tanh(A_i(\phi))-\mu(\tanh A_0),\qquad
 |\psi_i|\le1,\qquad \mu(\psi_i)=0 .
\end{equation}
Because \(A_i\ge0\), \(|\psi_i|\le1\), and for every finite set \(D\) we
have \(\sigma(\psi)\subset\mathscr T\subset\mathcal F_{D^c}\). Let
\(\mathcal L_\psi\) be the law of \(\psi\) under \(\mu\), and let
\(\iota(\phi)=(\psi(\phi),\phi)\) be the measurable graph embedding, so
that the stationary coupling \(\Pi=\iota_*\mu\) gives probability one to
the measurable graph \(\Gamma=\{(\psi,\phi):\psi=\psi(\phi)\}\).
Let \(\nu^\psi\) be a regular conditional probability of \(\mu\) given
\(\sigma(\psi)\). For any bounded cylinder function \(F\) and finite \(D\),
\(\sigma(\psi)\subset\mathcal F_{D^c}\) and DLR give
\begin{equation}\label{eq:3.90}
 \mu(F\mid\sigma(\psi))
 =\mu\bigl(\mu(F\mid\mathcal F_{D^c})\mid\sigma(\psi)\bigr)
 =\mu(\gamma_D F\mid\sigma(\psi)).
\end{equation}
Intersecting over a countable determining class and all finite \(D\) shows
that \(\nu^\psi\gamma_D=\nu^\psi\) for \(\mathcal L_\psi\)-almost every
\(\psi\); temperedness passes to \(\nu^\psi\) by disintegration.
Moreover, because \(\sigma(\psi)\subset\mathscr T\subset\mathcal F_{D_k^c}\)
on spin space, the pullback along \(\iota\) satisfies
\(\iota^{-1}(\sigma(\psi)\vee\mathcal F_{D_k^c})=\mathcal F_{D_k^c}\)
for every \(k\ge1\), whence
\(\mathbb E_\Pi(X_0\mid\sigma(\psi)\vee\mathcal F_{D_k^c})\circ\iota
=\mu(X_0\mid\mathcal F_{D_k^c})\) \(\mu\)-almost surely. Passing to the
\(L^2\) backward martingale limit and using \Cref{lem:3.7} with \(e\perp y\)
gives
\begin{equation}\label{eq:3.91}
 \mathbb E_\Pi(X_0\mid\mathscr T_\psi)=0
 \quad\Pi\text{-almost surely}.
\end{equation}

Since \(\psi_0\) is \(\mathscr T\)-measurable and \(A_0=\mu(Y_0\mid\mathscr T)\)
almost surely,
\begin{equation}\label{eq:3.92}
 \mathbb E_\Pi[\psi_0 Y_0]
 =\mu\bigl[\psi_0\,\mu(Y_0\mid\mathscr T)\bigr]
 =\mu(\psi_0 A_0)
 =\operatorname{Cov}_\mu(\tanh A_0,A_0).
\end{equation}
Together with \eqref{eq:3.63}, \eqref{eq:3.91}, and \Cref{lem:3.10}, applying \Cref{lem:3.12} and
\Cref{lem:3.11} for \(0<\delta\le s/8\) yields
\begin{equation}\label{eq:3.93}
 \begin{aligned}
 f(s)+\delta\operatorname{Cov}_\mu(\tanh A_0,A_0)
 &\le \liminf_{j\to\infty}\liminf_{\Lambda\uparrow\mathbb Z^d}
        \widetilde P_{\Lambda,t_j}(\delta)\\
 &\le \lim_{j\to\infty}\lim_{\Lambda\uparrow\mathbb Z^d}
        P_{\Lambda,t_j}(sy)+C_s\delta^2
  =f(s)+C_s\delta^2 .
 \end{aligned}
\end{equation}
Subtracting \(f(s)\), dividing by \(\delta>0\), and sending
\(\delta\downarrow0\) yields \(\operatorname{Cov}_\mu(\tanh A_0,A_0)\le0\).
Taking an independent copy \(A_0'\) of \(A_0\) (noting \(A_0\in L^2(\mu)\)
and \(|\tanh|\le1\)), we obtain
\begin{equation}\label{eq:3.94}
 0\ge 2\operatorname{Cov}_\mu(\tanh A_0,A_0)
  =\mathbb E\bigl[(\tanh A_0-\tanh A_0')(A_0-A_0')\bigr]\ge0 .
\end{equation}
Because \(\tanh\) is strictly increasing, the nonnegative integrand is
strictly positive wherever \(A_0\ne A_0'\). Hence \(A_0=A_0'\) almost
surely, so \(A_0\) is \(\mu\)-almost surely constant and equal to
\(\mu(A_0)=r(s)\). Thus \(\mu(A_0^2)=r(s)^2\). Rotating back proves
\eqref{eq:3.87}.
\end{proof}

\subsection{Continuation of the field and proof of \Cref{thm:3.1}}\label{subsec:3.8}

Fix a sufficiently large \(s\) and an ergodic maximizer in \eqref{eq:3.68}.
Write \(r=r(s)\), \(q=q(s)\). By \Cref{lem:3.10,lem:3.13},
\begin{equation}\label{eq:3.95}
 a/2\le r<a,\qquad 0<q\le Q,\qquad
          \mu(A^2)=r^2,\qquad f(s)=sr-q/N.
\end{equation}
All these assertions are preserved upon rotating the state.

\paragraph{A quadratic estimate for the supporting lines.}
For another ergodic state with parameters \(r',q'\), put
\begin{equation}\label{eq:3.96}
 D_s=f(s)-sr'+q'/N\ge0 .
\end{equation}
We need a uniform lower bound on this deficit for fixed \(s\).
Choose \(\eta>0\) with \([s-\eta,s+\eta]\) inside the analytic
half-line, and \(M>0\) such that
\[
 M\ge\sup_{|x-s|\le\eta}|f''(x)|,\qquad M\ge a/\eta .
\]
For \(|\delta|\le\eta\), the competing line and Taylor's inequality
give
\[
 (s+\delta)r'-q'/N
    \le f(s+\delta)
    \le f(s)+r\delta+\tfrac12 M\delta^2 .
\]
Take \(\delta=(r'-r)/M\), which is allowed since \(0\le r,r'\le a\).
It follows that
\begin{equation}\label{eq:3.97}
                D_s\ge\frac{(r'-r)^2}{2M}.
\end{equation}
Since \(f'\) is strictly increasing and analytic, the zeros of
\(f''\) are isolated; the bound \eqref{eq:3.97} uses only an upper bound on
the curvature and applies even at these zeros. Since \(D_s\le sa+Q/N\),
\begin{equation}\label{eq:3.98}
 \begin{aligned}
 q'-\frac{r'}r q
   &=ND_s+\left(Ns-\frac qr\right)(r'-r),\\
 \left|q'-\frac{r'}r q\right|&\le C_s\sqrt{D_s}
 \end{aligned}
\end{equation}
for a constant independent of the competing state.

\paragraph{The field curve.}
For \(-1<u<1\) set
\[
 n(u)=ue+\sqrt{1-u^2}\,y,\qquad \alpha(u)=1-Nu^2 .
\]
Define
\begin{equation}\label{eq:3.99}
 H(u)=\alpha(u)s\,n(u)
       -\frac{2uq}{r}\big(e-u n(u)\big)+2ru e .
\end{equation}
The last term is the field shift corresponding to \(c=ru\) in
\eqref{eq:3.64}. The term along the tangent \(e-u n(u)\) cancels the
first angular variation of the anisotropy at the chosen direction.
The factor \(\alpha(u)\) puts the coefficient of \(q\) in the same
proportion to the coefficient of \(r\) as on the supporting line.

\begin{lemma}[Local pressure identity]\label{lem:3.14}
For every sufficiently large fixed \(s\) as in \eqref{eq:3.95} there is
\(\epsilon_s>0\) such that
\begin{equation}\label{eq:3.100}
 P(H(u))=(1-Nu^2)f(s)+r^2u^2\qquad (|u|<\epsilon_s).
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Expanding the upper variational objective of \eqref{eq:3.64} around the rotated maximizer $(r,q,n(u))$ separates radial deficits $D_s$ from angular deviations $d_0$ via the curvature bound \eqref{eq:3.98}, proving that the rotated state attains the global maximum for $|u| < \epsilon_s$. Because the tail variance vanishes by \Cref{lem:3.13}, the lower bound \eqref{eq:3.65} matches the upper bound identically on this interval.

Write \(n=n(u)\), \(\alpha=\alpha(u)\),
\(G=H(u)-2ru e\), and
\[
 W(r',q',n')=r'G\cdot n'+q'\big((e\cdot n')^2-1/N\big).
\]
This is the objective of \eqref{eq:3.64} after removal of \(c^2\).
For a competing unit vector \(n'\) define
\[
 d_0=|n'-n|,\qquad v=e\cdot(n'-n).
\]
The equalities
\[
 n\cdot n'=1-d_0^2/2,\quad e\cdot n'=u+v,\quad
 (e-un)\cdot n'=v+u d_0^2/2
\]
give
\[
 G\cdot n'=\alpha s(1-d_0^2/2)
               -\frac{2uq}{r}v-\frac{u^2q}{r}d_0^2 .
\]
Substitution, using \(u^2-1/N=-\alpha/N\), yields
\begin{equation}\label{eq:3.101}
 \begin{aligned}
 \Delta W&:=W(r',q',n')-W(r,q,n)\\
 &=-\alpha D_s-\tfrac12\alpha sr'd_0^2
    +2u\left(q'-\frac{r'}r q\right)v
    +q'v^2-\frac{u^2qr'}r d_0^2 .
 \end{aligned}
\end{equation}
The expression accounts for all directions of \(n'\), including
those outside the plane of \(e,y\).

Restrict at first to \(u^2\le1/(2N)\), so that \(\alpha\ge1/2\).
When \(r'\ge a/2\), use \(|v|\le d_0\), \(q'\le Q\) and \eqref{eq:3.98}
to obtain
\begin{equation}\label{eq:3.102}
 \begin{aligned}
 \Delta W
 &\le-\tfrac12D_s-(sa/8-Q)d_0^2
                     +2|u|C_s\sqrt{D_s}\,d_0\\
 &\le-\tfrac14D_s-(sa/8-Q-4u^2C_s^2)d_0^2 .
 \end{aligned}
\end{equation}
For \(sa>8Q\) the expression is nonpositive after shrinking the
interval about zero, uniformly over this class of competitors.

If \(0\le r'<a/2\), then
\(D_s\ge sa/2-Q/N\) by the lower bound for \(f(s)\).
Both \(q'\) and \(r'q/r\) belong to \([0,Q]\). Using \(|v|\le2\)
in \eqref{eq:3.101} gives
\begin{equation}\label{eq:3.103}
 \Delta W\le-\tfrac12(sa/2-Q/N)+4Q|u|+4Q .
\end{equation}
This is strictly negative for all sufficiently large \(s\) in the
indicated interval. In particular the estimates are uniform even for
states of vanishing mean.

The chosen state rotated to \(n(u)\) thus attains the global maximum
near zero. Since \(G\cdot n=\alpha s\), its contribution in
\eqref{eq:3.64}, including \(c^2\), is
\[
 r^2u^2+r\alpha s+q(u^2-1/N)=\alpha f(s)+r^2u^2 .
\]
For the same rotated state \eqref{eq:3.65} and \eqref{eq:3.95} give
\[
 \begin{aligned}
 P(H(u))
 &\ge r(\alpha s+2ru^2)+q(u^2-1/N)-u^2r^2\\
 &=\alpha f(s)+r^2u^2 .
 \end{aligned}
\]
This proves \eqref{eq:3.100}.
\end{proof}

\paragraph{Continuation past \(1/\sqrt N\).}
The field \eqref{eq:3.99} may also be written as
\begin{equation}\label{eq:3.104}
 \begin{aligned}
 K(u)&=s-(Ns-2q/r)u^2,\\
 H(u)&=K(u)n(u)+2u(r-q/r)e,\\
 H_y(u)&=\sqrt{1-u^2}\,K(u).
 \end{aligned}
\end{equation}
For all sufficiently large \(s\), \((N-1)sr>2q\) by \eqref{eq:3.95}.
Define \(u_*\) by
\begin{equation}\label{eq:3.105}
 u_*=\sqrt{\frac{s}{Ns-2q/r}},\qquad
 u_*^2-\frac1N=\frac{2q}{N(Nsr-2q)}>0,\qquad
 1-u_*^2=\frac{(N-1)sr-2q}{Nsr-2q}>0 .
\end{equation}
In particular \(1/\sqrt N<u_*<1\), and
\[
 H_y(1/\sqrt N)=\sqrt{1-1/N}\,\frac{2q}{Nr}>0.
\]
For \(|u|<u_*\) the field lies in \(\mathcal D_y\). The functions on
both sides of \eqref{eq:3.100} are real analytic on this connected interval by
\Cref{lem:3.8} and \eqref{eq:3.104}. The identity theorem extends \eqref{eq:3.100} to
the interval. Only the identity for the pressure is continued here.
The sign of the factor \(-\alpha(u)\) in \eqref{eq:3.101} changes at
\(1/\sqrt N\), and the local maximization argument is no longer
needed there.

At \(u_*\) the field is real with \(H_y=0\), possibly even zero.
The finite convex function \(P\) is continuous on all of
\(\mathbb R^N\) by \Cref{lem:3.8}, so
\begin{equation}\label{eq:3.106}
 P(H(u))=(1-Nu^2)f(s)+r^2u^2
                      \qquad(0\le u\le u_*).
\end{equation}

\paragraph{Comparison at equal projected magnetization.}
Choose one fixed ergodic maximizer \(\mu_0\) at a sufficiently large
\(s_0\) (with conditional tail-mean length \(A_0=|\mu_0(\phi_0\mid\mathscr T)|\)
from \Cref{lem:3.7}) so that its parameters satisfy
\begin{equation}\label{eq:3.107}
               a/\sqrt N<r_0<a,\qquad q_0>0,\qquad
                         \mu_0(A_0^2)=r_0^2 .
\end{equation}
This is possible by \eqref{eq:3.70} and \Cref{lem:3.13}. Next take \(s_j\to\infty\)
strictly increasing above \(s_0\). Denote the data of \eqref{eq:3.95},
\eqref{eq:3.99} and \eqref{eq:3.105} at \(s_j\) by \(r_j,q_j,H^{(j)}(u),u_j\).
Set
\begin{equation}\label{eq:3.108}
 x_j=r_j u_j,\qquad H_j=H^{(j)}(u_j)=h_j e,\qquad
 h_j=2u_j(r_j-q_j/r_j).
\end{equation}
Since \(q_j\le Q\) and \(r_j\uparrow a\), we have
\(u_j\to1/\sqrt N\) and \(x_j\to a/\sqrt N<r_0\).
There is no restriction on the sign of \(h_j\).

For any \(u\) the right side of \eqref{eq:3.106} equals
\[
 rH(u)\cdot n(u)-r^2u^2+q(u^2-1/N),
\]
as follows from \(H(u)\cdot n(u)=(1-Nu^2)s+2ru^2\).
At the endpoint \(K(u_j)=0\) for the \(j\)-th curve. The linear
term consequently involves just the projected mean \(x_j\), giving
\begin{equation}\label{eq:3.109}
 P(H_j)=h_jx_j-x_j^2+q_j(u_j^2-1/N).
\end{equation}
For all sufficiently large \(j\), rotate the fixed state in \eqref{eq:3.107}
to a direction \(n_0^{(j)}\) satisfying
\(e\cdot n_0^{(j)}=x_j/r_0\). This rotation preserves the length
of the conditional mean. Its tail cost in \eqref{eq:3.65} is exactly
\((x_j/r_0)^2\mu_0(A_0^2)=x_j^2\). Hence
\begin{equation}\label{eq:3.110}
 P(H_j)\ge h_jx_j-x_j^2+
                     q_0\left(\frac{x_j^2}{r_0^2}-\frac1N\right).
\end{equation}
The field and tail terms cancel between \eqref{eq:3.109} and \eqref{eq:3.110}.
Using \eqref{eq:3.105} gives
\begin{equation}\label{eq:3.111}
 q_0\left(\frac{x_j^2}{r_0^2}-\frac1N\right)
 \le q_j\left(u_j^2-\frac1N\right)
 =\frac{2q_j^2}{N(Ns_jr_j-2q_j)}
 \longrightarrow0 .
\end{equation}
The left side converges to
\[
                   \frac{q_0}{N}
                         \left(\frac{a^2}{r_0^2}-1\right)>0 .
\]
This contradicts \eqref{eq:3.111}. It required neither convergence of
\(q_j\) nor a positive uniform lower bound on \(q_j\).
Thus \eqref{eq:3.66} is impossible, proving \Cref{thm:3.1}. \(\square\)

\subsection{Proof of Theorem~\ref{thm:3.2} at the magnetic critical point}\label{subsec:3.9}

Recall from Appendix~\ref{app:A.ir} the high-temperature uniqueness threshold (\Cref{lem:3.15}), the uniform local second-moment lower bound $g_*$ in \eqref{eq:3.121}, and the spectral measure $\rho_\mu^\alpha$ of each spin coordinate satisfying the ergodic zero-mode identity \eqref{eq:3.123}.

\begin{lemma}[Periodic limits in the absence of magnetization]\label{lem:3.16}
Assume \eqref{eq:3.8}, \(\beta>0\) and \(m_+(\beta)=0\).
For any local limit \(\mu_\beta\) along the tori in \eqref{eq:3.8},
\begin{equation}\label{eq:3.124}
 0\le\rho_{\mu_\beta}^\alpha(dk)
    \le\frac{d\mathfrak m(k)}{\beta\omega_J(k)}
 \quad(1\le\alpha\le N),\qquad
                 g_*\le I_J/\beta .
\end{equation}

\end{lemma}

\begin{proof}
In finite volume the spectral measure of each coordinate is
\[
 \rho_T^\alpha=\frac1{|T|}\sum_{k\in T^*}
                                  \widehat G_T(k)\,\delta_k .
\]
Positivity follows by taking the expected square modulus of a Fourier
sum, and the common coefficients for all coordinates follow by
orthogonal invariance. Along a subsequence giving \(\mu_\beta\) the
measures converge weakly by \Cref{lem:3.3,lem:3.4} and \eqref{eq:3.122}.
For any continuous nonnegative test function supported off zero,
\eqref{eq:3.8} passes to the limit by ordinary Riemann sums. This proves
domination on the punctured torus. By \eqref{eq:3.24} and \Cref{lem:3.4} every
ergodic component in \eqref{eq:3.123}, up to a null set, has zero mean vector.
Thus there is no atom at the missing point. The domination holds on
the entire torus. Taking total masses and applying \eqref{eq:3.121} proves
the last inequality.
\end{proof}

\paragraph{Proof of \Cref{thm:3.2}.}
\Cref{lem:3.15} and the contrapositive of \Cref{lem:3.16} imply
\begin{equation}\label{eq:3.125}
                 0<\beta_0\le\beta_c\le I_J/g_*<\infty .
\end{equation}
Choose \(0<\beta_j<\beta_c\) with \(\beta_j\uparrow\beta_c\).
By the infimum in \eqref{eq:3.4}, \(m_+(\beta_j)=0\) for every \(j\).
For each \(j\) first take a zero-field periodic limit \(\mu_j\) at
\(\beta_j\) along the tori of \eqref{eq:3.8}. Then take a subsequence
converging locally to \(\mu_c\in\mathcal G_{\beta_c}^\mathrm{ti}\)
by \Cref{lem:3.4}. The spectral measures converge weakly for every spin
coordinate. Applying \eqref{eq:3.124} to nonnegative continuous test
functions and using \(I_J<\infty\) gives
\begin{equation}\label{eq:3.126}
 0\le\rho_{\mu_c}^\alpha(dk)
            \le\frac{d\mathfrak m(k)}{\beta_c\omega_J(k)}
                 \qquad(1\le\alpha\le N).
\end{equation}
In particular the possible mass of a ball of radius \(\delta\) about
zero is \(O(\delta^{d-2})\) by \eqref{eq:3.117}, uniformly also along the
approximating sequence once \(\beta_j\ge\beta_c/2\).
No atom can form in the critical limit.

Summing \eqref{eq:3.123} over all coordinates now gives
\begin{equation}\label{eq:3.127}
                  \int |\nu(\phi_0)|^2\,\Pi_{\mu_c}(d\nu)=0 .
\end{equation}
Almost every component is an ergodic tempered critical Gibbs state by
\Cref{lem:3.4}, and \eqref{eq:3.127} makes its mean zero. Taking just one
such state in \Cref{thm:3.1} gives \(m_+(\beta_c)=0\).

For fixed \(h>0\), convexity of the pressure in \(h\) gives
\begin{equation}\label{eq:3.128}
 0\le m_+(\beta)\le\frac{p(\beta,h)-p(\beta,0)}{h}.
\end{equation}
Take the upper limit as \(\beta\to\beta_c\), using continuity of the
two pressures from \Cref{lem:3.6}. Let \(h\downarrow0\). The resulting
upper bound is \(m_+(\beta_c)=0\), proving in particular the
right-hand limit in \eqref{eq:3.9}. This reasoning uses no monotonicity
in \(\beta\).

Finally let \(\mu\) be any member of \(\mathcal G_{\beta_c}^\mathrm{ti}\).
By \eqref{eq:3.24} and \(m_+(\beta_c)=0\), almost every ergodic component
\(\nu\) of \(\mu\) satisfies \(\nu(\phi_0)=0\). This conclusion for
the components is stronger than vanishing of the mean of the mixture.
For each fixed unit vector \(u\), \Cref{lem:3.7} gives invariance of those
components under the reflection \(R_u\) in \(u^\perp\). Consequently
\[
             (R_u)_*\mu
             =\int (R_u)_*\nu\,\Pi_\mu(d\nu)
             =\int\nu\,\Pi_\mu(d\nu)=\mu .
\]
This is a measure identity for each reflection, so it involves no
uncountable intersection of full-measure events. Every orthogonal
transformation is a finite product of such reflections. This proves
\eqref{eq:3.10} and completes the proof of \Cref{thm:3.2}. \(\square\)

In particular, for every critical state covered by the theorem,
\begin{equation}\label{eq:3.129}
 \mu(\phi_i^\alpha\phi_j^\gamma)
       =\frac{\delta_{\alpha\gamma}}{N}\,\mu(\phi_i\cdot\phi_j).
\end{equation}
Indeed, coordinate reflections kill the off-diagonal entries and
permutations identify the diagonal entries. The scalar on the right
is an expectation in the specified state. The question of its
independence of that state is separate from orthogonal invariance.

\section{Energy Bounds, Zero Latent Heat, and Critical Gibbs Uniqueness for $O(2)$, $O(3)$, and $O(4)$}\label{sec:classical-uniq}

In this section we prove \Cref{thm:B}(iii) for $N \in \{2,3,4\}$ and either single-site law (unit sphere $S^{N-1}$ or fixed quartic $\phi^4_d$~\eqref{eq:intro-quartic} with mass parameter $b \in \mathbb{R}$ and quartic coupling $\lambda > 0$). We adopt the finite-volume partition function~\eqref{eq:intro-Zclass} with isotropic couplings $\beta J_{ij} \ge 0$ and longitudinal fields $h_i$, writing $P(\beta) = p(\beta,0)$ and $B_R = [-R,R]^d \cap \mathbb{Z}^d$. The technical moment, radial-FKG, positive-field polymer, conditional angular-replacement, and radial-uniqueness lemmas (\Cref{lem:4.2,prop:4.3,lem:4.11,lem:4.13,prop:4.14,lem:4.15}) are proved in \Cref{app:A}, where \Cref{ex:4.19} also shows why uniform DLR moment bounds and exclusion of unbounded nonstationary quartic DLR solutions require the tempered class.

\subsection{The two-sided energy estimate and zero latent heat}\label{subsec:4.6}

Following the two-group decomposition of Appendix~\ref{app:A.2} (see~\eqref{eq:4.15}), split each spin into two orthogonal groups $S_i = (Z_i, Y_i) = (\sqrt{u_i}\,\xi_i, \sqrt{v_i}\,\eta_i)$ with squared group lengths $u_i = |Z_i|^2$ ($\dim Z_i = r$) and $v_i = |Y_i|^2$ ($\dim Y_i = q$, $r+q=N$), taking $r=2, q=N-2$ for $N \in \{3,4\}$ (and $r=q=1$ for $N=2$ in \Cref{cor:4.19a}), with $X_i = S_i^1 = \sqrt{u_i}\,\xi_i^1$. Let \(G_h(i,j)=\langle S_i\cdot S_j\rangle_h\), where \(h\) may
be a nonnegative field profile along the first axis.

\begin{proposition}\label{prop:4.10}
For either single-site law on every finite
ferromagnetic graph and every pair \(i,j\),
\begin{equation}\label{eq:4.73}
 -\frac qr m_i m_j\le G_h(i,j)-G_0(i,j)\le m_i m_j,\qquad
 \frac qr=\begin{cases}1/2&(N=3),\\1&(N=4).\end{cases}
\end{equation}
For the individual squared projections,
\begin{equation}\label{eq:4.74}
 \begin{aligned}
 0&\le\langle u_i\rangle_h-\langle u_i\rangle_0\le m_i^2,\\
 0&\le\langle v_i\rangle_0-\langle v_i\rangle_h
                                          \le(q/r)m_i^2 .
 \end{aligned}
\end{equation}

\end{proposition}

\begin{proof}
Write \(A=\langle X_iX_j\rangle_h\),
\(B=\langle S_i^2S_j^2\rangle_h\), where the superscript 2 here
denotes the second component, and \(C=G_0(i,j)/N\).
Every component perpendicular to the field has the same correlation
\(B\). \Cref{prop:4.3} gives
\[
 A+(r-1)B\ge rC,\qquad B\le C .
\]
By \Cref{prop:2.3} (choosing the second component as the distinguished axis in \eqref{eq:2.79}--\eqref{eq:2.83}, where the real first-component fields belong to the real transverse slice), reflection of the second coordinate gives \(-B\pm(A-m_i m_j)\le0\), including \(i=j\). Therefore
\begin{equation}\label{eq:4.75}
     0\le r(C-B)\le A-B\le m_i m_j .
\end{equation}
The total increment is \(A-B-N(C-B)\).
It is bounded above by \(m_i m_j\) and below by \(-q(C-B)\).
The projection increments at coincident sites follow from the same
inequalities. Taking the largest available first group minimizes
\(q/r\) in this argument.
\end{proof}

To compare the temperatures on either side of \(\beta_c\), we need
local convergence at a fixed positive field. We prove the version
for boxes needed also in the boundary argument.

\begin{corollary}[latent heat]\label{cor:4.12}
At any \(0<\beta<\infty\) for
unit nearest-neighbor interactions,
\begin{equation}\label{eq:4.80}
 0\le P'_+(\beta)-P'_-(\beta)
               \le d\,\frac Nr\,m_+(\beta)^2 .
\end{equation}
In particular \(P\) is differentiable at \(\beta_c\).

\end{corollary}

\begin{proof}
Let \(t_n\downarrow0\), \(\beta_n^\pm=\beta\pm t_n\).
Use common periodic cubes so large that the pressure errors at the
secant endpoints \(\beta,\beta\pm t_n,\beta\pm2t_n\) are \(o(t_n)\).
At uniform field the derivative in \(\beta\) is \(d\,g_n\), where
\(g_n\) is the mean scalar product on a fixed nearest-neighbor edge.
The bounding secants on each side give
\(d\,g_n(\beta_n^\pm,0)\to P'_\pm(\beta)\).
For any common \(h>0\), \eqref{eq:4.73} gives
\begin{equation}\label{eq:4.81}
 \begin{aligned}
 g_n(\beta_n^+,0)-g_n(\beta_n^-,0)
 \le{}&g_n(\beta_n^+,h)-g_n(\beta_n^-,h)\\
      &+(q/r)m_n(\beta_n^+,h)^2+m_n(\beta_n^-,h)^2 .
 \end{aligned}
\end{equation}
The first difference on the right tends to zero by \Cref{lem:4.11}.
Both magnetizations tend to \(m(\beta,h)\). Send \(h\downarrow0\)
and use convexity in \(h\). \Cref{thm:3.2} now gives zero latent heat.
\end{proof}

For arbitrary \(\beta_n\to\beta_c,\ h_n\downarrow0\) and growing
periodic cubes, convexity, \eqref{eq:4.12}, \eqref{eq:intro-class-cont}, and \Cref{cor:4.12} imply
\begin{equation}\label{eq:4.82}
 m_n(\beta_n,h_n)\to0,\qquad
 d\,g_n(\beta_n,h_n)\to P'(\beta_c).
\end{equation}
Indeed, bound derivatives by secants at fixed small displacements,
pass to the limit, and then shrink the displacements. This argument
uses differentiability in temperature only after \eqref{eq:4.80}.

\subsection{Unique extremal translation-invariant critical Gibbs state ($N \in \{2,3,4\}$)}\label{subsec:4.uniq}

Combining the two-sided energy bound (\Cref{prop:4.10}) and vanishing latent heat (\Cref{cor:4.12}) with the angular-replacement and radial-identification lemmas of \Cref{app:A} yields uniqueness, extremality in the full DLR class, and critical correlation decay for $N \in \{3,4\}$ (\Cref{thm:4.16}) and $N = 2$ (\Cref{cor:4.19a}).

\begin{theorem}[identification and extremality]\label{thm:4.16}
The identities
\eqref{eq:intro-class-uniq} and \eqref{eq:intro-class-decay} hold. In \eqref{eq:intro-class-uniq} the aligned limit also holds for
nonnegative, uniformly bounded lengths along a fixed axis.

\end{theorem}

\begin{proof}
\Cref{prop:4.14,lem:4.2,lem:4.15} give
\(\rho=\rho_\pi\) for every translation-invariant critical state,
and \eqref{eq:4.89} then identifies the full state with \(\pi\).
This proves uniqueness and convergence along the full sequence of
periodic volumes.

Let \(\sigma\) be any subsequential limit with free or bounded
aligned boundary. Take the aligned direction in the first group.
The radial law is \(\rho_\pi\) by \eqref{eq:4.95}. For an angular edge \(e\)
and fixed finite \(K\) containing its endpoints, require
\(K\cup\partial_\mathrm{ext}K\subset D\) in the original finite system.
Conditional on the radii, for either group we have
\begin{equation}\label{eq:4.102}
 \langle C_e\rangle_{K,R}^{\mathrm f}
      \le\langle C_e\rangle_{D,R}
      \le\langle C_e\rangle_{K,R}^{+}.
\end{equation}
For the first inequality delete all other couplings and nonnegative
fields. For the second condition on the angles outside \(K\) and use
the finite comparison in \Cref{lem:4.13}, retaining the actual exterior
radii on \(\partial_\mathrm{ext}K\).

Multiply by a nonnegative bounded continuous local radial function.
Pass first to the subsequential limit at fixed \(K\). The angular
functions in the two bounds are continuous at positive radii, and
the discontinuities of the angular coordinates have zero mass in the
limit. Now let \(K\) exhaust the lattice. The two bounds agree
\(\rho_\pi\)-almost surely by \eqref{eq:4.89}. Uniqueness of measures on the
finite radial coordinates followed by a monotone class argument gives
the conditional edge equalities for \(\sigma\). The joint conclusion
following \Cref{prop:4.14} gives \(\sigma=\pi\).

For extremality let \(\pi=t\sigma_1+(1-t)\sigma_2\),
\(0<t<1\), in the full DLR class. The radial laws \(\rho_j\) are
absolutely continuous with respect to \(\rho_\pi\). At fixed \(R\)
the conditional angular law of \(\pi\) is the mixture with weights
\(t\,d\rho_1/d\rho_\pi\) and \((1-t)d\rho_2/d\rho_\pi\).
All angular edge deficits from the aligned bound are nonnegative
and their mixture is zero. They vanish \(\rho_j\)-almost surely
for each component on every edge. The good environments of \eqref{eq:4.89}
have full \(\rho_j\)-measure. Thus each component has angular law
\(\kappa_R^+\). Its moments are uniform since
\(\sigma_1\le t^{-1}\pi,\ \sigma_2\le(1-t)^{-1}\pi\).
\Cref{lem:4.15} applies without stationarity and gives
\(\rho_j=\rho_\pi\), hence \(\sigma_j=\pi\).

Conditioning on a tail event of intermediate probability would
give a nontrivial decomposition into Gibbs measures. Thus the tail
is trivial. By reverse martingale convergence and \eqref{eq:4.83},
\begin{equation}\label{eq:4.103}
 \sup_{x\notin B_R}|\pi(S_0^a S_x^b)|
 \le\|\pi(S_0^a\mid\mathcal F_{B_R^c})\|_2\,\|S_0^b\|_2
                      \longrightarrow0 ,
\end{equation}
where \(\mathcal F_D\) is generated by the spins in \(D\).
This and \eqref{eq:4.83} give \eqref{eq:intro-class-decay}.
\end{proof}

\begin{corollary}[Zero latent heat and unique translation-invariant critical Gibbs state for the classical \(O(2)\) model]\label{cor:4.19a}
Let \(N=2\) and take uniform spins on \(S^1\) or the fixed quartic law
\eqref{eq:intro-quartic} (restricting Gibbs states to tempered states in the quartic case).

(i) On every finite graph with isotropic ferromagnetic couplings
\(\beta J_{ij}\ge0\) (as in \eqref{eq:intro-Zclass}) and nonnegative longitudinal fields \(h_i\ge0\) along
\(e_1\), every pair of sites \(i,j\) (including \(i=j\)) satisfies
\begin{equation}\label{eq:4.110a}
 |G_h(i,j)-G_0(i,j)|\le m_i m_j,\qquad
 0\le \Delta\langle (S_i^1)^2\rangle\le m_i^2,\qquad
 0\le -\Delta\langle (S_i^2)^2\rangle\le m_i^2 .
\end{equation}

(ii) For the isotropic unit-coupling nearest-neighbor model on
\(\mathbb Z^d\) (\(d\ge3\)), the latent heat vanishes at \(\beta_c\),
\(\partial_\beta^-p(\beta_c,0)=\partial_\beta^+p(\beta_c,0)\), and
there is a unique translation-invariant critical Gibbs state \(\pi\)
satisfying \eqref{eq:intro-class-uniq}--\eqref{eq:intro-class-decay}:
\begin{equation}\label{eq:4.110b}
 \begin{aligned}
 \mathcal G_{\beta_c}^\mathrm{ti}&=\{\pi\},\qquad
 \pi\in\operatorname{ex}\mathcal G_{\beta_c},\qquad
 \pi=\mu_{\beta_c}^+=\mu_{\beta_c}^\mathrm{free}=\mu_{\beta_c}^\mathrm{per},\\
 P'(\beta_c)&=\sum_{j=1}^d\pi(S_0\cdot S_{e_j}),\qquad
 \lim_{|x|\to\infty}\pi(S_0^a S_x^c)=0
 \quad(a,c\in\{1,2\}),
 \end{aligned}
\end{equation}
with convergence of all local polynomial moments in the three limits
(and the same limit for nonnegative uniformly bounded exterior lengths
along a fixed axis).

\end{corollary}

\begin{proof}
\emph{Proof strategy.} At $N=2$, splitting each spin into two one-dimensional sign groups ($r = q = 1$) preserves radial FKG (\Cref{prop:4.3}) for both $S^1$ and quartic $\phi^4_d$, immediately yielding the energy bound and zero latent heat from \Cref{thm:A}(ii) and \Cref{thm:3.2}. Relative-entropy domination forces the conditional $X$- and $Y$-Ising plus/minus states to have zero mean and therefore coincide $\rho$-almost surely, after which \Cref{lem:4.15} locks down radial uniqueness, extremality in the full DLR class, and critical correlation decay.

Split each spin into two one-dimensional groups (\(r=q=1\)) by writing
\(S_i=(\sqrt{u_i}\,\sigma_i,\sqrt{v_i}\,\tau_i)\) with
\(u_i=(S_i^1)^2\), \(v_i=(S_i^2)^2\), and \(\sigma_i,\tau_i\in\{-1,1\}\).
On \(S^1\), \(v_i=1-u_i\) with radial prior \(du_i/(\pi\sqrt{u_i(1-u_i)})\);
for the quartic law \eqref{eq:intro-quartic}, the radial measure is proportional to
\(u_i^{-1/2}v_i^{-1/2}e^{-\lambda(u_i+v_i)^2-b(u_i+v_i)}\,du_i\,dv_i\).
Conditional on \(R=(u,v)\), \(\sigma\) and \(\tau\) are independent
ferromagnetic Ising systems with couplings \(\beta J_{ij}\sqrt{u_iu_j}\) and
\(\beta J_{ij}\sqrt{v_iv_j}\) (and longitudinal fields \(h_i\sqrt{u_i}\), i.e., field terms \(h_i\sqrt{u_i}\sigma_i\)).
Both angular groups satisfy the sign version of \eqref{eq:4.21}, and for the
quartic law \(\partial_u\partial_{(-v)}[-\lambda(u+v)^2]=2\lambda>0\).
The proof of \Cref{prop:4.3} therefore holds verbatim in the radial order
\eqref{eq:4.18} with \(r=q=1\).

Set \(A=\langle S_i^1 S_j^1\rangle_h\), \(B=\langle S_i^2 S_j^2\rangle_h\),
and \(C=\tfrac12 G_0(i,j)\). Radial FKG gives \(A\ge C\) and \(B\le C\),
while \Cref{prop:2.3} (\Cref{thm:A}(ii), valid for all \(N\ge2\), including \(i=j\)) gives
\(0\le(A-C)+(C-B)=A-B\le m_im_j\). Hence
\(|G_h(i,j)-G_0(i,j)|=|(A-C)-(C-B)|\le(A-C)+(C-B)\le m_im_j\), and setting
\(i=j\) yields the two single-site inequalities in \eqref{eq:4.110a}.

For (ii), the proof of \Cref{lem:4.11} uses only Lorentz-cone zero-freeness
(\Cref{thm:2.2} and \eqref{eq:2.80}, valid for all \(N\ge1\)), uniform moments \eqref{eq:4.9}, spherical cap
concentration or quartic centering \eqref{eq:4.76}--\eqref{eq:4.78}, and the polymer
expansion \eqref{eq:4.79}, so \Cref{lem:4.11} holds unchanged at \(N=2\). Substituting
\eqref{eq:4.110a} into the secant proof of \Cref{cor:4.12} yields
\(0\le\partial_\beta^+p(\beta,0)-\partial_\beta^-p(\beta,0)\le 2d\,m_+(\beta)^2\);
since \(m_+(\beta_c)=0\) by \Cref{thm:3.2} at \(N=2\), the latent heat
vanishes at \(\beta_c\).

Let \(\mu\in\mathcal G_{\beta_c}^\mathrm{ti}\) (tempered in the quartic
case) have radial marginal \(\rho\). Conditional on \(R=(u,v)\), the
sign coordinates satisfy the zero-field Ising DLR equations with
couplings \(\beta_c\sqrt{u_iu_j}\) and \(\beta_c\sqrt{v_iv_j}\).
Denote their measurable translation-covariant plus and minus boundary
limits by \(\kappa_R^{X,\pm}\) and \(\kappa_R^{Y,\pm}\), and define
\(\mu^\#(dR,d\sigma,d\tau)=\rho(dR)\,\kappa_R^{X,+}(d\sigma)\,\kappa_R^{Y,+}(d\tau)\).
As in \eqref{eq:3.30}, since \(\sqrt{u_iu_j}+\sqrt{v_iv_j}\le|S_i||S_j|\) by
Cauchy--Schwarz,
\begin{equation}\label{eq:4.110c}
 D(\mu_\Lambda^\#\Vert\mu_\Lambda)
 \le 4\beta_c\sum_{\substack{i\in\Lambda,\,j\notin\Lambda\\ i\sim j}}
       \mathbb E_\rho\bigl[\sqrt{u_iu_j}+\sqrt{v_iv_j}\bigr]
 \le 4\beta_c\sum_{\substack{i\in\Lambda,\,j\notin\Lambda\\ i\sim j}}\mu(|S_i||S_j|)
 \le C|\partial\Lambda|
\end{equation}
by \Cref{lem:3.3}. By \Cref{lem:3.5}, \(\mu^\#\in\mathcal G_{\beta_c}^\mathrm{ti}\)
(retaining temperedness since the spin lengths are unchanged). Since
\(m_+(\beta_c)=0\), \eqref{eq:3.24} forces
\(0=\mu^\#(S_0^1)=\int\sqrt{u_0}\,\kappa_R^{X,+}(\sigma_0)\,d\rho(R)\).
Because \(\kappa_R^{X,+}(\sigma_0)\ge0\) and \(u_0>0\) almost surely,
\(\kappa_R^{X,+}(\sigma_0)=0\) \(\rho\)-almost surely, and by global sign
reversal \(\kappa_R^{X,-}(\sigma_0)=0\). By stationarity and a countable
intersection, \(\kappa_R^{X,+}(\sigma_x)=\kappa_R^{X,-}(\sigma_x)=0\) for
all \(x\in\mathbb Z^d\) simultaneously \(\rho\)-almost surely. Since
\(\kappa_R^{X,-}\preceq\kappa_R^{X,+}\) in the Ising order and every
one-site expectation agrees, monotone coupling forces
\(\kappa_R^{X,-}=\kappa_R^{X,+}\), so the conditional \(X\)-Ising
specification has a unique Gibbs measure \(\rho\)-almost surely;
identically, \(\kappa_R^{Y,-}=\kappa_R^{Y,+}\) is the unique conditional
\(Y\)-Ising Gibbs measure \(\rho\)-almost surely. Set
\(\kappa_R^+=\kappa_R^{X,+}\otimes\kappa_R^{Y,+}\). On this full-measure
set of radial environments, conditioning any zero-field spin DLR measure
on \((R,\tau)\) leaves the \(X\)-Ising DLR equations unchanged (and
conversely), so its conditional angular law given \(R\) must equal
\(\kappa_R^+\).

Take any zero-field periodic subsequential limit \(\pi\) at \(\beta_c\),
with radial marginal \(\rho_\pi\). Using \Cref{thm:3.2}
(\(m_+(\beta_c)=0\) at \(N=2\)) and using \eqref{eq:4.110a} with \(r=q=1\), the
proof of \Cref{lem:4.15} (\eqref{eq:4.93}--\eqref{eq:4.101}) applies verbatim to \(N=2\): the
three radial laws \(\rho_{D,X(b)},\rho_{D,Y(b)},\rho_{D,\mathrm f}\)
converge locally to \(\rho_\pi\), and any zero-field Gibbs measure
\(\nu\) with conditional angular law \(\kappa_R^+\) and uniformly
bounded moments of all orders satisfies \(\rho_\nu=\rho_\pi\).
In particular every \(\mu\in\mathcal G_{\beta_c}^\mathrm{ti}\) satisfies
\(\rho=\rho_\pi\) and hence \(\mu=\pi\), proving
\(\mathcal G_{\beta_c}^\mathrm{ti}=\{\pi\}\) and full periodic
convergence. For any subsequential limit \(\nu\) with free boundary or
nonnegative uniformly bounded aligned boundary along \(e_1\), \Cref{lem:4.2}
shows that \(\nu\) is a zero-field Gibbs measure and \Cref{lem:4.15} gives
\(\rho_\nu=\rho_\pi\); uniqueness of the conditional Ising Gibbs
measures on \(\rho_\pi\)-almost every environment then forces
\(\nu(d\sigma,d\tau\mid R)=\kappa_R^+\), hence \(\nu=\pi\) (with
local polynomial moments converging by \Cref{lem:4.2}). Likewise, if
\(\pi=t\nu_1+(1-t)\nu_2\) (\(0<t<1\)) in the full DLR class, then
\(\rho_j\ll\rho_\pi\) forces each \(\nu_j\) to have conditional
angular law \(\kappa_R^+\), while \(\nu_1\le t^{-1}\pi\) and
\(\nu_2\le(1-t)^{-1}\pi\) give uniform
moments of all orders; \Cref{lem:4.15} (requiring no stationarity) yields
\(\rho_j=\rho_\pi\) and thus \(\nu_j=\pi\), proving
\(\pi\in\operatorname{ex}\mathcal G_{\beta_c}\). Extremality implies
tail triviality, and \eqref{eq:4.103} gives critical two-point decay, while
differentiability of \(P\) at \(\beta_c\) yields
\(P'(\beta_c)=\sum_{j=1}^d\pi(S_0\cdot S_{e_j})\) directly by the
proof of \eqref{eq:4.83} (and equivalently by the secant argument of \eqref{eq:4.82}
together with \(\mu_{\beta_c}^\mathrm{per}=\pi\) and convergence of local
polynomial moments).
\end{proof}

\section{All-Spin Quantum $XY$ Continuity, Sharp Energy Bound, Zero Latent Heat, and Critical KMS Uniqueness}\label{sec:quantum-xy}

In this section we prove \Cref{thm:C}. Throughout \Cref{sec:quantum-xy} and Appendix~\ref{app:B.1}, $|\Lambda|$ denotes the vertex cardinality of the finite torus $\Lambda$ (keeping $N$ reserved exclusively for classical spin dimension), $-\Delta_\Lambda$ denotes the nonnegative graph Laplacian on $\Lambda$, and we write $(X_i, Y_i, W_i) = (S_i^1, S_i^2, S_i^3)$ for the spin-$S$ generators at site $i$. The auxiliary pulse-analyticity, static-perturbation, quantum infrared, Falk--Bruch, and sparse-pulse tiling lemmas (\Cref{lem:5.2,lem:5.4,lem:5.5,prop:5.6,lem:5.9,prop:5.10,lem:5.11,lem:5.12,lem:5.14}) are proved in Appendix~\ref{app:B.1}, while the complete spin-$1/2$ critical KMS uniqueness proof (\Cref{thm:6.4}) is given in Appendix~\ref{app:B.2}.

\subsection{The theorem and an ordered partition function}\label{subsec:5.1}

The spontaneous magnetization of the quantum XY ferromagnet vanishes
at the onset of order for every finite spin in dimension at least three.
We use a dimensionless field, so that the coefficient of the field
in the Gibbs exponent already includes the inverse temperature.

Let \(\Lambda=(\mathbb Z/\ell\mathbb Z)^d\), with \(\ell\ge4\) even,
and let \(E\) consist of the unordered nearest-neighbor bonds.
Write \(|\Lambda|=\ell^d\), so that \(|E|=d|\Lambda|\).
Write \(e_\alpha\) for a coordinate unit vector.
At each site take the irreducible spin \(S\) representation
\(\mathcal H_S\) and put \(X=S^1,\ Y=S^2,\ W=S^3\).
Thus \([X,Y]=iW\) and its cyclic permutations hold,
and \(X^2+Y^2+W^2=S(S+1)I\).
Operators at different sites commute.
Our Hamiltonian and Gibbs exponent are
\begin{equation}\label{eq:5.1}
 \begin{aligned}
 D_X&=\sum_{\{i,j\}\in E}X_iX_j,\qquad
 T_Y=\sum_{\{i,j\}\in E}Y_iY_j,\qquad M_X=\sum_iX_i,\\
 H_\Lambda&=-(D_X+T_Y),\qquad
 A_\Lambda(\beta,h)=-\beta H_\Lambda+hM_X .
 \end{aligned}
\end{equation}
We also write \(M_Y=\sum_iY_i\).
Set \(Z_\Lambda(\beta,h)=\operatorname{Tr}e^{A_\Lambda(\beta,h)}\),
\(p_\Lambda=|\Lambda|^{-1}\log Z_\Lambda\), and define
\begin{equation}\label{eq:5.2}
 \begin{aligned}
 p(\beta,h)&=\lim_{\ell\to\infty}p_\Lambda(\beta,h),\\
 m_+(\beta)&=\partial_h^+p(\beta,0),\qquad
 \beta_c=\inf\{\beta>0:m_+(\beta)>0\}.
 \end{aligned}
\end{equation}

\begin{theorem}\label{thm:5.1}
For the nearest-neighbor Hamiltonian \eqref{eq:5.1} on
\(\mathbb Z^d\), \(d\ge3\), and every
\(S\in\{\tfrac12,1,\tfrac32,2,\ldots\}\),
\begin{equation}\label{eq:5.3}
 0<\beta_c<\infty,\qquad
 m_+(\beta_c)=0,\qquad
 \lim_{\beta\downarrow\beta_c}m_+(\beta)=0 .
\end{equation}
\end{theorem}

Throughout the proof \(d\ge3\) and \(S\) is fixed and finite.
We will in fact prove the vanishing assertion at every finite positive
limit point of inverse temperatures with zero spontaneous magnetization.
This formulation dispenses with monotonicity in the temperature.

The main step is to compare two limits along the same sequence of
tori, one at zero field and one at a small positive field.
A transverse Gaussian pulse cancels the transverse part of a change
in the interaction to first order in the pressure. A second family
of pulses, longitudinal and sparse in space and time, controls the
cost of the remaining change on each bond. The two estimates identify
a holomorphic pressure on a real interval. Continuing the identity
to small fields forces equality of the longitudinal bond correlations
in the two limits. We then propagate equality to all separations
and use an infrared bound at zero field.

For Hermitian matrices \(A,B\), the logarithms of the traces of their
exponentials differ by at most \(\|A-B\|\), by interpolation.
Tiling a torus of side divisible by \(\ell\) with independent periodic
boxes of side \(\ell\) changes at most \(C_d |\Lambda_\mathrm{large}|/\ell\) bonds.
Comparing two side lengths on a common multiple proves existence
of the pressure and local uniform convergence for real parameters.
The same estimate removes periodic boundary bonds.
In particular,
\begin{equation}\label{eq:5.4}
 |p_\Lambda(\beta,h)-p_\Lambda(\beta',h')|
 \le 2dS^2|\beta-\beta'|+S|h-h'|.
\end{equation}
We use the finite-dimensional Gibbs variational formula
\[
 \log\operatorname{Tr} e^A
 =\max_{\rho\ge0,\ \operatorname{Tr}\rho=1}
    \{\operatorname{Tr}(\rho A)-\operatorname{Tr}(\rho\log\rho)\}.
\]
Indeed the diagonal of \(\rho\) in an eigenbasis of \(A\) is a
doubly stochastic average of its eigenvalues, so replacing \(\rho\)
by that diagonal increases its entropy weakly by concavity.
The scalar maximum occurs at probabilities proportional to the
exponentials of the eigenvalues of \(A\).
The pressure is thus convex in each variable, and even in \(h\)
by rotation through \(\pi\) about \(W\). These facts pass to the limit.

Unless indicated otherwise, brackets with parameters
\((\Lambda,\beta,h)\) refer to the exponent in \eqref{eq:5.1}.
We suppress the volume when it is fixed.
We use the time circle \(\mathbb R/\mathbb Z\), cut at zero.
A propagator satisfies \(U'=A(\tau)U,\ U(0)=I\), with
\(U(\tau_j^+)=P_jU(\tau_j^-)\) at a pulse.
For a list \(\mathcal P\) of pulses write
\begin{equation}\label{eq:5.5}
 \mathcal Z(A;\mathcal P)=\operatorname{Tr}U(1),\qquad
 \mathcal Z(A;Q,\mathcal P)=\operatorname{Tr}(U(1)Q).
\end{equation}
Thus \(Q\) acts at the cut.
For a static exponent \(A\) we write
\(\langle U_0\rangle_A=\operatorname{Tr}(e^A U_0)/\operatorname{Tr}e^A\).
With pulses, brackets denote insertion in the ordered trace divided
by the trace with the same pulses and no observable.
The symbol \(\mathcal T\) orders later times to the left.
Ties are resolved in the specified order.
All expansions of ordered products below converge absolutely in finite
volume, by the exponential series bound on the time simplices.

Two representations of these traces will be useful.
In a basis diagonalizing \(Y\), the only nonzero entries of \(X\)
connect consecutive eigenvalues \(a,a+1\) and equal
\(\tfrac12\sqrt{S(S+1)-a(a+1)}\).
There is also a basis with \(X,Y\) interchanged.
If the generator is a real diagonal matrix \(V\) plus a sum of
entrywise nonnegative transition matrices \(T_b\), expand in the
\(T_b\)'s and insert the basis between factors.
The trace sums over closed paths of basis labels \(\sigma\) with weight
\begin{equation}\label{eq:5.6}
 \exp\!\left\{\int_0^1 V_{\sigma(v)}(v)\,dv\right\}
 \prod_{\text{jumps }(b,v)}(T_b(v))_{\sigma(v^+),\sigma(v^-)}
 \prod_j(P_j)_{\sigma(\tau_j^+),\sigma(\tau_j^-)} .
\end{equation}
The sum includes ordered Lebesgue integration over the jump times.
Nonnegative pulse matrices give a positive measure whenever the trace
is positive. Diagonal observations are ordinary random variables under
the normalized measure. In particular, a pulse \(e^{r(X_i+X_j)}\),
\(r\ge0\), dominates the identity entrywise in the \(Y\) basis.
In the \(X\) basis it multiplies the path weight by a scalar.

\paragraph{The compensated pulse.}
For \(e=\{i,j\}\) put \(B_e=Y_i+Y_j\) and \(C_e=X_i+X_j\).
Let the \(g_e\) be independent standard real Gaussians.
All the \(B_e\)'s commute, including those on incident bonds.
For commuting self-adjoint matrices \(B_\alpha\), joint spectral
calculus and the scalar Gaussian integral give
\[
 \mathbb E_g\exp\!\left(\sqrt{2t}\sum_\alpha g_\alpha B_\alpha\right)
 =\exp\!\left(t\sum_\alpha B_\alpha^2\right).
\]
Applying this with time parameter \(t/2\) gives
\begin{equation}\label{eq:5.7}
 \mathcal Q_t(g)=\exp\!\left(\sqrt t\sum_e g_e B_e\right),\qquad
 \mathbb E_g \mathcal Q_t(g)=e^{tD_Y},\qquad
 D_Y=\tfrac12\sum_e B_e^2=T_Y+d\sum_iY_i^2 .
\end{equation}
The coefficient \(d\) is half the vertex degree.
Placing the field at one time gives the equal-time square.
A perturbation inside the static exponent would give an integral
over two insertion times.

For \(0<t<\beta\) and \(z\) in the right half-plane \(\mathbb H\), put
\begin{equation}\label{eq:5.8}
 \begin{aligned}
 A_t(z)&=A_\Lambda(\beta,tz)-t(D_X+D_Y)\\
       &=(\beta-t)(D_X+T_Y)-td\sum_iY_i^2+tzM_X,\\
 r(z)&=\frac{z}{1+z},\qquad P_e(z)=e^{r(z)C_e}.
 \end{aligned}
\end{equation}
The identity \(A_t(z)+tD_Y=A_\Lambda(\beta,tz)-tD_X\)
concerns generators. The cost of distributing \(e^{tD_Y}\)
over the time circle will be estimated in Appendix~\ref{app:B.1}.

\subsection{Two-copy inequalities for every spin}\label{subsec:5.2}

We need a comparison on finite graphs, including graphs with
different longitudinal and transverse bond sets.
Consider the time-dependent generator
\begin{equation}\label{eq:5.15}
 \sum_{\{i,j\}}\bigl(J^X_{ij}(\tau)X_iX_j+
                       J^Y_{ij}(\tau)Y_iY_j\bigr)
       +\sum_i h_i(\tau)X_i ,
\end{equation}
with bounded piecewise continuous nonnegative coefficients.
Allow also finitely many factors \(\exp(\sum_i b_i X_i)\),
\(b_i\ge0\), at specified times.
Missing bonds and pulse coefficients are assigned value zero.

\begin{lemma}\label{lem:5.3}
Suppose the two systems satisfy pointwise
\begin{equation}\label{eq:5.16}
 J^{X,1}\ge J^{X,2},\qquad J^{Y,1}\le J^{Y,2},
 \qquad h^1\ge h^2,\qquad b^1\ge b^2 .
\end{equation}
Then, for arbitrary site and time labels,
\begin{equation}\label{eq:5.17}
 \left\langle\mathcal T\prod_{a=1}^k X_{i_a}(\tau_a)\right\rangle_1
 \ge
 \left\langle\mathcal T\prod_{a=1}^k X_{i_a}(\tau_a)\right\rangle_2 ,
\end{equation}
\begin{equation}\label{eq:5.18}
 0\le\langle\mathcal T Y_i(\tau)Y_j(\sigma)\rangle_1
 \le\langle\mathcal T Y_i(\tau)Y_j(\sigma)\rangle_2 .
\end{equation}
Repetitions of sites and times are allowed.

\end{lemma}

\begin{proof}
\emph{Proof strategy.} In the real eigenbasis of the longitudinal generator $X$, the two-copy interaction splits into symmetric and antisymmetric combinations whose matrix elements are nonnegative in the Hilbert--Schmidt pairing for spin $1/2$. For higher spin $S = m/2$, the Cauchy identity expresses $\operatorname{Tr}_{S,S}(P)$ as the difference of bosonic traces on $\operatorname{Sym}^m$ and $\operatorname{Sym}^{m-2}$, and an explicit spectator-pair injection on bosonic paths proves nonnegativity term by term.

For a single site with two copies put
\(X^\pm=X\otimes I\pm I\otimes X\), and use the same convention for
other components. We first establish the local trace inequality
\begin{equation}\label{eq:5.19}
 \operatorname{Tr}_{S,S}P\ge0
 \quad\text{for every word in }X^+,\,X^-,\,Y^+,\, -Y^- .
\end{equation}
Here the trace is over \(\mathcal H_S\otimes\mathcal H_S\).
For \(S=\tfrac12\) identify
\(V=\mathbb C^2\otimes\mathbb C^2\) with two by two matrices by
\(u\otimes v\mapsto uv^{\mathsf T}\).
In the orthonormal Hilbert-Schmidt basis
\[
 2^{-1/2}(I,\ \sigma_z,\ \sigma_x,\ J),\qquad J=\sigma_z\sigma_x ,
\]
the four generators, in the order of \eqref{eq:5.19}, are
\begin{equation}\label{eq:5.20}
 E_{12}+E_{21},\quad E_{34}+E_{43},\quad
 E_{13}+E_{31},\quad E_{24}+E_{42}.
\end{equation}
Here \(E_{pq}\) are matrix units in the indicated basis.
Indeed the second copy acts by right multiplication by the transpose,
and \(-Y^-\) sends \(\sigma_z\) to \(J\).

Let \(T_m(P)\) denote the trace of the same word in the induced
Lie algebra representation on \(\operatorname{Sym}^m V\), with
\(T_m=0\) for negative degrees. We claim that
\begin{equation}\label{eq:5.21}
 \operatorname{Tr}_{S,S}P=T_m(P)-T_{m-2}(P),\qquad m=2S .
\end{equation}
To see the two-variable Cauchy decomposition directly, take generators
\(v_{ab}=e_a\otimes e_b\) of the symmetric algebra on \(V\).
The determinant \(v_{11}v_{22}-v_{12}v_{21}\) is invariant under
\(SU(2)\times SU(2)\).
Multiplication by this polynomial embeds degree \(m-2\) into degree
\(m\), since the polynomial algebra has no zero divisors.
The equivariant map
\[
 \prod_{a=1}^m(u_a\otimes v_a)\ \longmapsto\
 (u_1\cdots u_m)\otimes(v_1\cdots v_m)
\]
onto \(\operatorname{Sym}^m\mathbb C^2\otimes
\operatorname{Sym}^m\mathbb C^2\) kills that image.
The dimension difference
\(\binom{m+3}{3}-\binom{m+1}{3}=(m+1)^2\)
proves exactness. Taking invariant orthogonal complements gives
the direct sum decomposition. Differentiation and multiplication
give \eqref{eq:5.21} for each ordered word.

On normalized occupation vectors \(n=(n_1,\ldots,n_4)\),
\(\sum n_p=m\), the letters in \eqref{eq:5.20} act as
\(T_{pq}=a_p^\dagger a_q+a_q^\dagger a_p\)
for the indicated pairs. Here \(a_q\) lowers the occupation with
coefficient \(\sqrt{n_q}\), and \(a_p^\dagger\) raises it with
coefficient \(\sqrt{n_p+1}\).
A directed step and its weight are
\begin{equation}\label{eq:5.22}
 n\longmapsto n+e_p-e_q,\qquad
 w(n;p,q)=\sqrt{(n_p+1)n_q},\qquad n_q\ge1 .
\end{equation}
The trace is the sum of the weights of closed paths for the given word.
Add two spectator particles in mode one at every vertex of any
degree \(m-2\) path. The resulting degree \(m\) path follows exactly
the same directed steps, with
\begin{equation}\label{eq:5.23}
 w(n+2e_1;p,q)^2-w(n;p,q)^2
 =2\mathbf{1}_{\{p=1\}}n_q+2\mathbf{1}_{\{q=1\}}(n_p+1)\ge0.
\end{equation}
The occupation difference stays \(2e_1\) even on steps out of mode one.
Subtracting \(2e_1\) recovers the path. This injection proves
the desired trace difference inequality
\[
 \operatorname{Tr}_{S,S}P
 =\operatorname{Tr}_{\operatorname{Sym}^{2S} V}P
  -\operatorname{Tr}_{\operatorname{Sym}^{2S-2} V}P\ge0 .
\]
For \(m=1\) this follows directly from \eqref{eq:5.20}.

We now expand the product of the two traces on the doubled space.
For a longitudinal bond with coefficients \(J_1,J_2\) its generator is
\begin{equation}\label{eq:5.24}
 \begin{aligned}
 &J_1X_{i,1}X_{j,1}+J_2X_{i,2}X_{j,2}\\
 &\quad=\tfrac{J_1+J_2}{4}(X_i^+X_j^++X_i^-X_j^-)
       +\tfrac{J_1-J_2}{4}(X_i^+X_j^-+X_i^-X_j^+).
 \end{aligned}
\end{equation}
For a transverse bond write \(V_i^-=-Y_i^-\). The corresponding
expression with transverse coefficients \(J_1,J_2\) is
\begin{equation}\label{eq:5.25}
 \tfrac{J_1+J_2}{4}(Y_i^+Y_j^++V_i^-V_j^-)
 +\tfrac{J_2-J_1}{4}(Y_i^+V_j^-+V_i^-Y_j^+).
\end{equation}
A field contributes
\((h_1+h_2)X^+/2+(h_1-h_2)X^-/2\), also at a pulse.
All these expansions have nonnegative coefficients by \eqref{eq:5.16}.

To compare two normalized expectations, multiply their difference
by the product of the two partition functions. In the resulting
trace the insertions act either all in the first copy or all in the
second. In particular the longitudinal difference is
\[
 2^{1-k}\sum_{D\subset\{1,\ldots,k\},\ |D|\ \mathrm{odd}}
 \mathcal T\prod_{a=1}^k X_{i_a}^{\eta_a(D)}(\tau_a),
 \qquad
 \eta_a(D)=
 \begin{cases}-&a\in D,\\+&a\notin D.\end{cases}
\]
For two transverse insertions the difference is
\(-\mathcal T(Y_i^+V_j^-+V_i^-Y_j^+)/2\), with the given times.
Expanding the continuous evolution and the instantaneous factors,
each trace factors over sites into traces of local words in their
original order. Apply \eqref{eq:5.19} and divide by the positive product
of the partition functions. This proves the comparison signs.
The transverse pair itself is nonnegative by the \(X\)-diagonal
expansion, since \(Y\) has nonnegative entries there.
\end{proof}

In particular, for a static system with positive longitudinal pulses,
one may remove all pulses and fields to bound a transverse pair from
above. At equal times the resulting bound is \(S^2\).
This includes \(i=j\), a case needed for block averages.

\subsection{A Gaussian channel on the time slice}\label{subsec:5.5}

We next estimate the average of the logarithm with the transverse
pulse present. The reference law will be a path measure before the
change of the couplings. The estimate allows this change to depend
on the full path.

\begin{lemma}\label{lem:5.7}
Let \(P\) be a probability law, \(b=(b_e)_{e\in E}\)
a real random vector with \(|b_e|\le2S\), and \(L_0\) a real integrable
random variable with \(\mathbb E_P e^{L_0}<\infty\).
Let \(g\) have standard Gaussian law \(\Gamma\) independently of \(P\).
Write
\begin{equation}\label{eq:5.52}
 O_u=g+\sqrt u\, b,\qquad Q_u=\operatorname{Law}(O_u),\qquad
 D_u=D(Q_u\Vert\Gamma),
\end{equation}
where \(D(\nu\Vert\mu)=\int\log(d\nu/d\mu)\,d\nu\) for
\(\nu\ll\mu\) and \(+\infty\) otherwise. Then for \(t\ge0\)\begin{equation}\label{eq:5.53}
 \begin{aligned}
 \mathbb E_g\log\mathbb E_P e^{L_0+\sqrt t\,g\cdot b}
 &\ge\mathbb E_P L_0+\frac t2\mathbb E_P\|b\|_2^2
                       +D_t-2S\sqrt{2dt|\Lambda|D_t},\\
 D_t&=\tfrac12\int_0^t
       \mathbb E\|\mathbb E[b\mid O_u]\|_2^2\,du .
 \end{aligned}
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Evaluating the Gibbs variational lower bound on the posterior $P_o$ shifts the log-partition expectation from the prior Gaussian law $\Gamma$ to the noisy output law $Q_t$ at cost $I_t = \tfrac{t}{2}\mathbb{E}_P\|b\|_2^2 - D_t$. Gaussian concentration bounds the gap $|\mathbb{E}_{Q_t}\Phi - \mathbb{E}_\Gamma\Phi|$ by $K\sqrt{2D_t}$, while differentiating the relative entropy $D_u = D(Q_u \Vert \Gamma)$ via Gaussian integration by parts yields the Gaussian I-MMSE integral representation for $D_t$.

Let \(P_o\) be the posterior law of the underlying sample given
\(O_u=o\). Compute the entropy of the joint law relative to
\(P\otimes\Gamma\) in both orders.
A Gaussian shift by \(\sqrt u\,b\) has relative entropy
\(u\|b\|_2^2/2\) with respect to \(\Gamma\).
Factoring the joint density into its marginal and conditional parts
therefore gives
\begin{equation}\label{eq:5.54}
 I_u+D_u=\tfrac u2\mathbb E_P\|b\|_2^2\le2dS^2u|\Lambda|,\qquad
 I_u=\mathbb E_{Q_u}D(P_o\Vert P).
\end{equation}
Here \(I_u\) is the mutual information between \(b\) and \(O_u\),
since the output depends on the sample only through \(b\).

Put \(\Phi(o)=\log\mathbb E_P e^{L_0+\sqrt t\,o\cdot b}\).
The entropy inequality
\(\mathbb E_\nu F\le\log\mathbb E_\mu e^F+D(\nu\Vert\mu)\)
follows by Jensen applied after changing measure.
Use \(P_o\) at \(u=t\) as the trial law and integrate over \(Q_t\).
Since \(\mathbb E(\sqrt t\,O_t\cdot b)=t\mathbb E_P\|b\|_2^2\),
\begin{equation}\label{eq:5.55}
 \mathbb E_{Q_t}\Phi
 \ge \mathbb E_P L_0+t\mathbb E_P\|b\|_2^2-I_t
 =\mathbb E_P L_0+\tfrac t2\mathbb E_P\|b\|_2^2+D_t .
\end{equation}
The gradient of \(\Phi\) is \(\sqrt t\) times a mean of \(b\)
under the exponential tilt. Hence
\(\|\nabla\Phi\|_2\le K=2S\sqrt{dt|\Lambda|}\).

We include the Gaussian concentration argument.
For independent standard Gaussians \(g,g'\) put
\(g_v=vg+\sqrt{1-v^2}g'\).
Differentiation and integration by parts in \(g,g'\) give
\[
 \frac{d}{dv}\mathbb E[F(g)H(g_v)]
    =\mathbb E[\nabla F(g)\cdot\nabla H(g_v)]
 \qquad(0<v<1).
\]
Indeed the two terms involving second derivatives of \(H\) cancel.
Integrate from zero to one with \(F=\Phi\) and \(H=e^{a\Phi}\),
\(a\ge0\). The resulting covariance is at most
\(aK^2\mathbb E_\Gamma e^{a\Phi}\).
The differentiations are justified by the bounded tilted moments
of \(b\) and at most exponential growth in the Gaussian norm.
Dividing by \(\mathbb E_\Gamma e^{a\Phi}\) and integrating in \(a\)
yields
\[
 \log\mathbb E_\Gamma e^{a(\Phi-\mathbb E_\Gamma\Phi)}
 \le a^2K^2/2 .
\]
The same holds for \(-\Phi\).
Apply the entropy inequality to \(Q_t,\Gamma\) and optimize over \(a\).
This gives
\begin{equation}\label{eq:5.56}
 |\mathbb E_{Q_t}\Phi-\mathbb E_\Gamma\Phi|
 \le K\sqrt{2D_t},
\end{equation}
which proves the first claim by \eqref{eq:5.55}.

For the second claim the output density relative to \(\Gamma\) is
\[
 \rho_u(o)=\mathbb E_P
   e^{\sqrt u\,o\cdot b-u\|b\|_2^2/2}.
\]
Differentiation for \(u>0\) gives
\[
 \partial_u\rho_u=\frac{1}{2u}(o\cdot\nabla-\Delta_o)\rho_u,
 \qquad \nabla\log\rho_u(o)=\sqrt u\,\mathbb E[b\mid O_u=o].
\]
On compact subintervals of \(u>0\), boundedness of \(b\) gives
exponential bounds in \(\|o\|\) for the density and its derivatives
and a linear bound for \(|\log\rho_u|\).
Gaussian integration by parts thus gives
\begin{equation}\label{eq:5.57}
 D_u'=\frac1{2u}\int\frac{\|\nabla\rho_u\|_2^2}{\rho_u}\,d\Gamma
      =\tfrac12\mathbb E\|\mathbb E[b\mid O_u]\|_2^2 .
\end{equation}
By \eqref{eq:5.54} and the orthogonality of conditional expectation,
this is equivalent to the Gaussian I-MMSE identity
\[
 I_u'=\tfrac12\mathbb E\|b-\mathbb E[b\mid O_u]\|_2^2 .
\]
Since \(D_u\to0\) at zero by \eqref{eq:5.54}, integration proves
\eqref{eq:5.53}.
\end{proof}

\begin{lemma}\label{lem:5.8}
Let the tori grow in dimension \(d\ge3\),
let \(t\downarrow0\),
and suppose \(0<\beta_-\le\beta\le\beta_+<\infty\),
\(0\le h\le h_+<\infty\). Assume that
\begin{equation}\label{eq:5.58}
 \langle(M_Y/|\Lambda|)^2\rangle_{\beta,0}\longrightarrow0 .
\end{equation}
For each realization of a finite collection \(\mathcal P\) of
longitudinal pulses with \(0\le r_j\le R_0\), take the reference law
\(P=P_{A_\Lambda(\beta,h),\mathcal P}\) in the \(Y\) basis and set
\(b_e=Y_i(0)+Y_j(0)\). If \(\mathbb E_{\mathcal P} M=O(t|\Lambda|)\)
and the channel noise is independent, then
\begin{equation}\label{eq:5.59}
 \mathbb E_{\mathcal P}D_t=o(t|\Lambda|).
\end{equation}

\end{lemma}

\begin{proof}
\emph{Proof strategy.} We view the single-slice transverse Gaussian field as a noisy observation of the endpoint-sum vector $b_e = Y_i(0) + Y_j(0)$ and apply the Gaussian-channel I-MMSE identity (\Cref{lem:5.7}) together with Gaussian concentration. The discrete Poincar\'e inequality on spatial blocks and the quantum infrared bound control the second moment $|\Lambda|^{-1}\sum_i \mathbb E|\mathbb E[Y_i(0)\mid O_u]|^2$ of the conditional mean, forcing the integrated channel relative entropy to vanish relative to the perturbation scale $t$.

First fix the pulses. Given \(O_u=o\) for \(0\le u\le t\), set
\[
 q_i=\mathbb E[Y_i(0)\mid O_u=o],\qquad
 \mathcal E(q)=(q,(-\Delta_\Lambda)q),\qquad D_o^*=D(P_o\Vert P).
\]
Apply the entropy inequality to \(f\cdot Y(0)\) with
\(f=\epsilon(-\Delta_\Lambda)q\). This choice can be made separately
for each posterior since \eqref{eq:5.37} holds for every such array.
We have \(\sum_i f_i=0\) and
\(\|(-\Delta_\Lambda)q\|_\infty\le4dS\).
The spectrum of \(-\Delta_\Lambda\) is contained in \([0,4d]\), so
\[
 \begin{aligned}
 (f,q)&=\epsilon\mathcal E(q),&
 (f,(-\Delta_\Lambda)^{-1}f)&=\epsilon^2\mathcal E(q),\\
 \|f\|_2^2&=\epsilon^2(q,(-\Delta_\Lambda)^2q)
                 \le4d\epsilon^2\mathcal E(q).
 \end{aligned}
\]
In particular the constant mode of \(q\) drops out.
Let \(C_2^*\) be \eqref{eq:5.38} evaluated at \(\beta_+,h_+\).
Choose once for all volumes and outputs
\begin{equation}\label{eq:5.60}
 0<\epsilon\le
 \min\!\left\{\frac1{4dS},
       \frac1{2[(2\beta_-)^{-1}+4dC_2^*]}\right\}.
\end{equation}
Then \eqref{eq:5.37} gives
\[
 \epsilon\mathcal E(q)
 \le [(2\beta_-)^{-1}+4dC_2^*]\epsilon^2\mathcal E(q)+C_3M+D_o^*.
\]
Moving the quadratic term to the left and using \eqref{eq:5.54} yields
\begin{equation}\label{eq:5.61}
 \frac{1}{|\Lambda|}\mathbb E_{Q_u}\mathcal E(q)
 \le \frac{4dS^2}{\epsilon}t+
       \frac{2C_3}{\epsilon}\frac M{|\Lambda|} .
\end{equation}

For any cube \(B\) of side \(R\), writing \(\bar q_B\) for the mean,
the discrete Poincar\'e inequality gives
\begin{equation}\label{eq:5.62}
 \sum_{i\in B}q_i^2
 \le C_d R^2\!\!\sum_{\{i,j\}\subset B,\ i\sim j}(q_i-q_j)^2
                          +|B|\bar q_B^2 .
\end{equation}
For example, express the centered sum as
\((2|B|)^{-1}\sum_{x,y\in B}(q_x-q_y)^2\).
Join \(x\) to \(y\) in coordinate order and use Cauchy-Schwarz
on at most \(dR\) steps. For each fixed edge at most
\(2R^{d+1}\) ordered pairs use it, since the earlier coordinates
of the endpoint and later coordinates of the start are fixed.
This proves \eqref{eq:5.62}.

Conditional Jensen, then \eqref{eq:5.18} including the diagonal terms, give
\begin{equation}\label{eq:5.63}
 \mathbb E_{Q_u}\bar q_B^2
 \le\langle\overline Y_B^2(0)\rangle_{A,\mathcal P}
 \le\langle\overline Y_B^2\rangle_{\beta,0}.
\end{equation}
Average \eqref{eq:5.62} over all translated cubes, each vertex occurring
\(R^d\) times and each edge at most \(R^d\) times, for \(R<\ell\).
Using \eqref{eq:5.61}, \eqref{eq:5.63} and \eqref{eq:5.44}, we find
\begin{equation}\label{eq:5.64}
 \sup_{0\le u\le t}\frac{1}{|\Lambda|}
 \mathbb E_{\mathcal P,Q_u}\sum_iq_i^2
 \le CR^2\!\left(t+\frac{\mathbb E_{\mathcal P}M}{|\Lambda|}\right)
       +CR^{2-d}+\langle(M_Y/|\Lambda|)^2\rangle_{\beta,0}.
\end{equation}
First take the sequence limit at fixed \(R\), then let \(R\to\infty\).
The left side tends to zero.
Since \(\mathbb E[b_e\mid O_u]=q_i+q_j\) and
\(\sum_e(q_i+q_j)^2\le4d\sum_iq_i^2\),
integration of \eqref{eq:5.57} proves \eqref{eq:5.59}.
\end{proof}

In the setting of \Cref{lem:5.8} the last error in \eqref{eq:5.53} has
pulse average at most
\(2S\sqrt{2dt|\Lambda|\,\mathbb E_{\mathcal P}D_t}=o(t|\Lambda|)\).
Consequently for integrable changes of path weight as in \Cref{lem:5.7},
with the displayed averages finite,
\begin{equation}\label{eq:5.65}
 \mathbb E_{\mathcal P,g}\log\mathbb E_P e^{L_0+\sqrt t\,g\cdot b}
 \ge \mathbb E_{\mathcal P}\left[
       \mathbb E_P L_0+t\langle D_Y(0)\rangle_{A,\mathcal P}\right]
       -o(t|\Lambda|).
\end{equation}
This estimate averages the logarithm before taking the volume limit.

\subsection{The limiting holomorphic pressure and equality on bonds}\label{subsec:5.7}

Recall from Appendix~\ref{app:B.1} (\eqref{eq:5.66}, \eqref{eq:5.75}, \eqref{eq:5.84}--\eqref{eq:5.85}, and \Cref{lem:5.12}) the longitudinal slope $a = m_+(\beta_c)$, the bond expectations $G_+, G_0$, the pulse intensity parameter $L$, the cumulant shift $C_+(r)$, and the subsequential holomorphic limiting pressure $F(z)$ on $\mathbb{H}$.

\begin{proposition}\label{prop:5.13}
For \(s>0\) the limit satisfies
\begin{equation}\label{eq:5.91}
 F(s)=as-G_++LC_+(r(s)),\qquad F(s)\ge-G_0 .
\end{equation}
In particular \(G_+=G_0\).

\end{proposition}

\begin{proof}
\emph{Proof strategy.} We compare the holomorphic limiting pressure $F(z)$ of the sparsely pulsed system against upper and lower bounds obtained respectively by differentiating in the Poisson pulse intensity and by isolating marked longitudinal insertions using time-translation invariance. Both bounds match at large longitudinal parameter $s \ge 1$, so real-analytic continuation to $s \downarrow 0$ forces the bond expectations of the positive-field and zero-field reference limits to coincide.

We first derive the upper bound on the interval \(s\ge1\).
Condition on the Poisson points. Jensen for the Gaussian average
and \eqref{eq:5.7} replace \(\mathcal Q_t(g)\) by \(e^{tD_Y}\) inside the trace.
Apply \eqref{eq:5.27} with
\(A=A_n(s)-t(D_X+D_Y)\), \(B=D_Y\).
The generator has nonnegative off-diagonal entries in the \(Y\) basis
since \(\beta_n-t>0\).
The averaged error is at most \(Ct^{3/2}|\Lambda|+C\sqrt t\,dLt|\Lambda|\).
It follows that
\begin{equation}\label{eq:5.92}
 F_n(s)\le
 \frac{\mathbb E_{\mathcal P_t}
             \log\mathcal Z(A_n(s)-tD_X;\mathcal P_t(r))
          -\log Z_{\Lambda_n}(\beta_n,0)}{t|\Lambda|}+o(1).
\end{equation}
The generator with reduced longitudinal coupling occurs only in a
real-variable comparison. All holomorphic estimates used \eqref{eq:5.8}.

Interpolate by
\begin{equation}\label{eq:5.93}
 p_n^*(u)=|\Lambda|^{-1}\mathbb E_{\mathcal P_u}
       \log\mathcal Z(A_n(s)-uD_X;\mathcal P_u(r)),
       \qquad 0\le u\le t .
\end{equation}
In a fixed configuration let \(g_e^{\,u}(\tau)\) and
\(D_e^{\,u}(\tau,r)\) be the two expectations from Appendix~\ref{app:B.1}
in this system. For an added pulse at time \(\tau\), split the
propagator of the existing system at that time. The ratio of the
new partition function to the old one is
\begin{equation}\label{eq:5.94}
 \frac{\operatorname{Tr}\bigl(U(1,\tau)e^{rC_e}U(\tau,0)\bigr)}
      {\operatorname{Tr}\bigl(U(1,\tau)U(\tau,0)\bigr)}
 = D_e^{\,u}(\tau,r).
\end{equation}
This calculation keeps the insertion at its own time.

Differentiating in the intensity and the static coefficient gives
\begin{equation}\label{eq:5.95}
 (p_n^*)'(u)=
 \frac{1}{|\Lambda|}\sum_e\int_0^1\mathbb E_{\mathcal P_u}
  \left[-g_e^{\,u}(\tau)+L\log D_e^{\,u}(\tau,r)\right]\,d\tau .
\end{equation}
Indeed, with \(\nu\) counting bonds times Lebesgue measure on the
circle, the expectation of a function of the list is the sum over
\(k\ge0\) of its \(k\)-point integrals against
\(e^{-Lu\nu(1)}(Lu)^k\nu^{\otimes k}/k!\).
Differentiating the powers singles out one added point, while the
exponential subtracts the value without that point.
Taking the logarithm of \eqref{eq:5.94} gives the second term of \eqref{eq:5.95}.
The static derivative is the negative time integral of the bond
expectations by differentiating the evolution.
At fixed volume the logarithm is \(O(|\Lambda|+M)\) uniformly in \(u\),
its static derivative is bounded by \(d|\Lambda|S^2\), and each logarithmic
increment has modulus at most \(2S\). These bounds justify termwise
differentiation also from the right at \(u=0\).

Compare the system in \eqref{eq:5.93} with the system having generator
\(A_n(s)\) and exactly the same pulses.
The latter is system one in \eqref{eq:5.68}.
For \(s\ge1\) the integrand of \eqref{eq:5.95} is at most its value
in that system. \Cref{lem:5.11} applies to both of these last observables,
uniformly in \(u,\tau\) and translations of each bond.
Hence
\begin{equation}\label{eq:5.96}
 (p_n^*)'(u)\le -G_++LC_+(r)+o(1)
 \qquad(0\le u\le t,\ s\ge1)
\end{equation}
with the error uniform in \(u\) for fixed \(s\).
Integrate over \([0,t]\) and use
\(p_n^*(0)=p_{\Lambda_n}(\beta_n,t_ns)\).
Equations \eqref{eq:5.92} and \eqref{eq:5.79} yield
\begin{equation}\label{eq:5.97}
 F(s)\le as-G_++LC_+(r(s)),\qquad s\ge1 .
\end{equation}

For the reverse inequality take the reference generator \(A_n(s)\)
with \(\mathcal P_t(r)\) present. First compute its pressure by
varying only the intensity in \eqref{eq:5.95}.
The term involving \(g_e^{\,u}\) is absent in this interpolation.
By \eqref{eq:5.82} and \eqref{eq:5.79}, for every \(s>0\),
\begin{equation}\label{eq:5.98}
 \frac{\mathbb E_{\mathcal P_t}\log\mathcal Z(A_n(s);\mathcal P_t(r))
        -\log Z_{\Lambda_n}(\beta_n,0)}{t|\Lambda|}
 \longrightarrow as+LC_+(r).
\end{equation}

For each list use the reference path law \(P\) in the \(Y\) basis.
Keep a separate label on the static \(X_iX_j\) transitions
and denote their total number by \(N_X\).
The single-site field transitions and the pulse matrices are unchanged.
The logarithm of the ratio of the unnormalized path weights
for the new and reference static generators is exactly
\begin{equation}\label{eq:5.99}
 L_n=N_X\log(1-t/\beta_n)
           -t\int_0^1D_Y(\tau)\,d\tau .
\end{equation}
Indeed each marked transition rate is multiplied by
\((\beta_n-t)/\beta_n\), and the diagonal action changes by
\(-tD_Y\). The Gaussian pulse is treated separately.
Thus the full trace divided by the reference trace equals
\begin{equation}\label{eq:5.100}
 \frac{\mathcal Z_n(s;g,\mathcal P)}
      {\mathcal Z(A_n(s);\mathcal P_t(r))}
 =\mathbb E_P\exp\!\left(L_n+\sqrt t\,g\cdot b\right).
\end{equation}
No normalization constant is included in \eqref{eq:5.99}.

Differentiating the coefficient of \(D_X\) alone, first by counting
marked terms and then by insertion, gives
\begin{equation}\label{eq:5.101}
 \mathbb E_P N_X=\beta_n\int_0^1
       \langle D_X(\tau)\rangle_{A_n(s),\mathcal P_t(r)}\,d\tau
       \le\beta_n d|\Lambda|S^2 .
\end{equation}
The bound follows in the \(X\) basis.
In particular \(L_n\) is integrable and bounded above since
\(D_Y\ge0\) on paths. Uniformly in the pulse list, Taylor's formula
at \(t/\beta_n=0\) gives
\begin{equation}\label{eq:5.102}
 \mathbb E_P L_n
 =-t\int_0^1\langle D_X(\tau)+D_Y(\tau)\rangle_{A_n(s),\mathcal P_t(r)}
                 \,d\tau+O(t^2|\Lambda|).
\end{equation}
The inverse temperatures stay in a compact subset of \((0,\infty)\).

Apply \eqref{eq:5.65} to \eqref{eq:5.100}, using \eqref{eq:5.77} and rotation
for \eqref{eq:5.58}. The term contributed by the Gaussian channel is
\(t\langle D_Y(0)\rangle_{A_n(s),\mathcal P_t(r)}\).
Although the list of pulses can break time translation invariance,
its law is stationary on the circle. Cyclicity of the trace therefore
gives exactly
\begin{equation}\label{eq:5.103}
 \mathbb E_{\mathcal P_t}\langle D_Y(0)\rangle_{A_n(s),\mathcal P_t(r)}
 =\mathbb E_{\mathcal P_t}\int_0^1
       \langle D_Y(\tau)\rangle_{A_n(s),\mathcal P_t(r)}\,d\tau .
\end{equation}
The two transverse terms in \eqref{eq:5.65} and \eqref{eq:5.102}
therefore cancel after averaging.
The remaining term of \eqref{eq:5.102} has average
\(-t|\Lambda|G_++o(t|\Lambda|)\) by \eqref{eq:5.81}.
Combining with \eqref{eq:5.98} proves
\begin{equation}\label{eq:5.104}
 F(s)\ge as-G_++LC_+(r(s)),\qquad s>0 .
\end{equation}

The same lower estimate at \(s=0\) uses the unpulsed zero-field
reference system, since \(r(0)=0\).
Its pressure increment in \eqref{eq:5.98} is zero.
Time invariance holds before any averaging, and the remaining
longitudinal expectations converge by \eqref{eq:5.78}.
Consequently
\begin{equation}\label{eq:5.105}
 \liminf_n F_n(0)\ge-G_0 .
\end{equation}
For each sample and \(s>0\) one has
\(\mathcal Z_n(s;g,\mathcal P)\ge\mathcal Z_n(0;g,\mathcal P)\).
In the \(Y\) basis the increase of the static exponent adds the
entrywise nonnegative \(tsM_X\). The comparison of exponentials
follows from their power series after adding the same scalar to
both generators to make all entries nonnegative.
Each longitudinal pulse dominates \(I\), and the Gaussian pulse
is positive diagonal for either sign of every \(g_e\).
Products preserve this entrywise order. Thus \(F(s)\ge-G_0\)
by \eqref{eq:5.105}.

Finally \eqref{eq:5.97} and \eqref{eq:5.104} give equality on \(s>1\).
For every bond the expectation \(\mu^+(e^{rC_e})\) is a finite sum
of real exponentials with nonnegative coefficients of sum one.
It is strictly positive for real \(r\), so its logarithm is real
analytic there. The right side of the asserted equality in \eqref{eq:5.91}
is therefore real analytic on the entire interval \(s>0\).
The restriction of \(F\) to that interval is real analytic as well.
The identity theorem gives \eqref{eq:5.91} for all \(s>0\).

Let \(s\downarrow0\) in this equality, using \(C_+(0)=0\).
The lower bound gives \(-G_+\ge-G_0\), while the reverse inequality
holds by \eqref{eq:5.17}. Thus \(G_+=G_0\).
Each summand of the difference is nonnegative, so by translation
invariance
\begin{equation}\label{eq:5.106}
 \mu^+(X_iX_j)=\mu^0(X_iX_j)\qquad (i\sim j).
\end{equation}
This proves the proposition.
\end{proof}

\subsection{High-spin square removal and completion of the proof of Theorem~\ref{thm:5.1}}\label{subsec:5.8}

\begin{lemma}\label{lem:5.15}
For any two systems ordered as in \Cref{lem:5.3} and
distinct \(i,j,k\), with equal-time insertions,
\begin{equation}\label{eq:5.109}
 2\Delta\langle X_iX_j^2X_k\rangle
 \ge S\,\Delta\langle X_iX_k\rangle ,
\end{equation}
where \(\Delta\) denotes the first expectation minus the second.

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Even though $X_j^2$ has a nontrivial kernel for integer spin $S$, the copy-sum operator $K_j = X_{j,1}^2 + X_{j,2}^2$ satisfies a strict bosonic trace-difference lower bound $\operatorname{Tr}_{S,S}(K_j P) \ge S\operatorname{Tr}_{S,S}(P)$ via the spectator-pair injection on $\operatorname{Sym}^{2S}V - \operatorname{Sym}^{2S-2}V$. Inserting this local trace bound into the doubled-space expansion of $2(A_1 U_1 - A_2 U_2)$ removes the interior square $X_j^2$ across all spins $S \ge \tfrac12$.

At \(j\) put
\[
 K_j=X_{j,1}^2+X_{j,2}^2
     =\tfrac12\bigl((X_j^+)^2+(X_j^-)^2\bigr).
\]
In the occupation representation of Section~\ref{subsec:5.2} this is
\((T_{12}^2+T_{34}^2)/2\).
Let \(n_p=a_p^\dagger a_p\), \(\mathcal N=\sum_{p=1}^4n_p\).
The commutation relations give
\begin{equation}\label{eq:5.110}
 \begin{aligned}
 T_{pq}^2
  &=(a_p^\dagger)^2a_q^2+(a_q^\dagger)^2a_p^2
      +2n_pn_q+n_p+n_q,\\
 K_j-\tfrac12\mathcal N
  &=n_1n_2+n_3n_4\\
  &\quad+\tfrac12\sum_{(p,q)\in\{(1,2),(3,4)\}}
      \bigl((a_p^\dagger)^2a_q^2+(a_q^\dagger)^2a_p^2\bigr).
 \end{aligned}
\end{equation}
The diagonal weight \(n_1n_2+n_3n_4\) is nonnegative.
The other steps move two particles from \(q\) to \(p\) with weight
\[
 \tfrac12\sqrt{(n_p+1)(n_p+2)n_q(n_q-1)},\qquad n_q\ge2.
\]
Adding two particles in mode one at every vertex preserves every
allowed step and increases or preserves each of these weights,
including the diagonal one.
The injection used in \eqref{eq:5.23} therefore gives, for any allowed
local word \(P\),
\begin{equation}\label{eq:5.111}
 \begin{aligned}
 &\operatorname{Tr}_{\operatorname{Sym}^m V}
       \bigl((K_j-m/2)P\bigr)\\
 &\quad-
 \operatorname{Tr}_{\operatorname{Sym}^{m-2} V}
       \bigl((K_j-(m-2)/2)P\bigr)\ \ge0 .
 \end{aligned}
\end{equation}
As before the negative degree trace is zero.
Apply \eqref{eq:5.21} to \(K_jP\) by linearity and use \(m/2=S\).
The two different subtractions in \eqref{eq:5.111} leave the additional
nonnegative trace
\begin{equation}\label{eq:5.112}
 \operatorname{Tr}_{S,S}(K_jP)
 \ge S\operatorname{Tr}_{S,S}P+T_{m-2}(P)
 \ge S\operatorname{Tr}_{S,S}P .
\end{equation}
This inequality concerns traces with the indicated words.
For integer spin the operator inequality \(K_j\ge SI\) would fail
on two zero eigenvectors of \(X_j\).

Set \(A=X_iX_k\), \(U=X_j^2\).
On the doubled space,
\begin{equation}\label{eq:5.113}
 2(A_1U_1-A_2U_2)
 =(A_1-A_2)(U_1+U_2)+(A_1+A_2)(U_1-U_2).
\end{equation}
Here
\[
 \begin{aligned}
 A_1-A_2&=\tfrac12(X_i^+X_k^-+X_i^-X_k^+),\\
 A_1+A_2&=\tfrac12(X_i^+X_k^++X_i^-X_k^-),\\
 U_1-U_2&=X_j^+X_j^-,\qquad U_1+U_2=K_j .
 \end{aligned}
\]
The second summand of \eqref{eq:5.113} has nonnegative doubled expectation by
the expansion of \Cref{lem:5.3}.
For the first summand expand the evolution in exactly the same way.
In each local trace at \(j\), rotate the word cyclically to place
\(K_j\) first and apply \eqref{eq:5.112}. All traces at the other sites are
nonnegative by \eqref{eq:5.19}.
The resulting lower bound is \(S\) times the doubled expectation of
\(A_1-A_2\). Dividing the trace identity by the product of partition
functions proves \eqref{eq:5.109}. For \(S=\tfrac12\), \(X_j^2=I/4\)
and both sides equal \(\tfrac12\Delta\langle X_iX_k\rangle\).
\end{proof}

\paragraph{Proof of \Cref{thm:5.1}.}
Take any fixed simple nearest-neighbor path in \(\mathbb Z^d\).
For all sufficiently large \(n\) it embeds in the torus with its
vertices distinct. The increment for the first edge tends to zero
by \eqref{eq:5.106}. If the increment from the initial vertex \(i\)
to the current vertex \(j\) tends to zero, let \(k\) be the next
vertex. \Cref{lem:5.14,lem:5.15} and comparison give
\[
 0\le\Delta_n\langle X_iX_k\rangle
 \le \frac2S\Delta_n\langle X_iX_j^2X_k\rangle\longrightarrow0.
\]
Induction and \eqref{eq:5.78} show that
\begin{equation}\label{eq:5.114}
 \mu^+(X_iX_j)=\mu^0(X_iX_j)\qquad(i\ne j).
\end{equation}
For a fixed cube \(B_R\) of side \(R\), take the limit in \eqref{eq:5.44}
at zero field. The constant mode vanishes by \eqref{eq:5.77}, so
\begin{equation}\label{eq:5.115}
 \mu^0(\overline X_{B_R}^{\,2})\le CR^{2-d}.
\end{equation}
By \eqref{eq:5.114} only the \(|B_R|\) diagonal terms can differ in the
two block second moments. Each positive difference is at most \(S^2\).
The one-point function in \(\mu^+\) is \(a\) at every site. Thus
\begin{equation}\label{eq:5.116}
 a^2\le\mu^+(\overline X_{B_R}^{\,2})
 \le\mu^0(\overline X_{B_R}^{\,2})+S^2R^{-d}
 \le CR^{2-d}+S^2R^{-d}.
\end{equation}
Let \(R\to\infty\). Since \(d\ge3\), this contradicts \(a>0\).
We have proved \(m_+(\beta_c)=0\).
The argument only needed inverse temperatures with zero magnetization
arbitrarily close to the point under consideration. At a general
positive limit point one takes
\(0<|\beta_n-\beta_*|<t_n/n\) in \eqref{eq:5.76} and uses continuity
on the same fixed positive-field intervals.

Finally for each \(h>0\), convexity and evenness give
\[
 0\le m_+(\beta)\le \frac{p(\beta,h)-p(\beta,0)}{h}.
\]
Taking the upper limit as \(\beta\downarrow\beta_c\), using \eqref{eq:5.4},
and then sending \(h\downarrow0\) proves the asserted right limit.
Together with \Cref{prop:5.6} this proves \Cref{thm:5.1}. \(\square\)

\subsection{Sharp two-sided energy bound and vanishing latent heat for every spin}\label{subsec:5.9}

We now establish the finite-volume energy comparison and critical
zero-latent-heat assertions of \Cref{thm:C} for every finite spin
\(S\in\{\tfrac12,1,\tfrac32,\ldots\}\). For a finite simple graph
\((V,E)\) with isotropic planar couplings
\(H_0=\sum_{\{i,j\}\in E}J_{ij}U_{ij}\) (\(J_{ij}\ge0\),
\(U_{ij}=X_iX_j+Y_iY_j\)), and nonnegative longitudinal fields
\(h_i\ge0\), write \(A_h=H_0+\sum_{i\in V}h_iX_i\),
\(\langle B\rangle_h=\operatorname{Tr}(e^{A_h}B)/\operatorname{Tr}e^{A_h}\),
\(m_i=\langle X_i\rangle_h\), and \(S_i^\pm=X_i\pm iY_i\). On a finite
simple vertex-transitive graph with \(|E|>0\), uniform couplings
\(J_{ij}=\beta\ge0\), and uniform longitudinal field \(h\ge0\), put
\(m_V(\beta,h)=|V|^{-1}\langle M_X\rangle_{\beta,h}\) and
\(g_V(\beta,h)=|E|^{-1}\sum_{\{i,j\}\in E}\langle U_{ij}\rangle_{\beta,h}\);
for the even torus \(\Lambda=(\mathbb Z/\ell\mathbb Z)^d\) (\(\ell\ge4\))
of \eqref{eq:5.1} we write \(m_\Lambda,g_\Lambda\), so that
\(\partial_\beta p_\Lambda=d g_\Lambda\) and
\(\partial_h p_\Lambda=m_\Lambda\).

\begin{theorem}[All-spin two-sided energy bound and zero latent heat]\label{thm:5.16}
Fix any finite spin \(S\in\{\tfrac12,1,\tfrac32,\ldots\}\).

(i) On every finite simple graph \((V,E)\) with nonnegative isotropic
planar couplings \(J_{ij}\ge0\) and nonnegative longitudinal fields
\(h_i\ge0\), every pair of distinct vertices \(x,y\in V\) satisfies
\begin{equation}\label{eq:5.117}
 0\le\langle S_x^+S_y^+\rangle_h
     =\langle X_xX_y-Y_xY_y\rangle_h\le m_x m_y,
 \qquad
 |\langle U_{xy}\rangle_h-\langle U_{xy}\rangle_0|\le m_x m_y .
\end{equation}
On every finite simple vertex-transitive graph with \(|E|>0\), uniform
couplings \(\beta\ge0\), and uniform longitudinal field \(h\ge0\) (in
particular, every even torus \(\Lambda\)),
\begin{equation}\label{eq:5.118}
 |g_V(\beta,h)-g_V(\beta,0)|\le m_V(\beta,h)^2 ,
\end{equation}
and the constant one is sharp for every \(S\).

(ii) For the nearest-neighbor quantum \(XY\) ferromagnet \eqref{eq:5.1} on
\(\mathbb Z^d\) (\(d\ge3\)), the zero-field pressure is differentiable in
\(\beta\) at \(\beta_c\):
\begin{equation}\label{eq:5.119}
 \partial_\beta^-p(\beta_c,0)=\partial_\beta^+p(\beta_c,0).
\end{equation}
\end{theorem}

We isolate the two ingredients: a Rayleigh-type inequality for arbitrary-degree
bivariate real-stable polynomials, and the joint convergence and
\(\beta\)-continuity of \(\partial_\beta p(\beta,h)\) at fixed \(h>0\)
via two-time longitudinal autocorrelations.

\begin{lemma}[Mixed logarithmic-derivative bound for real-stable polynomials]\label{lem:5.17}
Let \(P\in\mathbb R[z,w]\) satisfy \(P(0,0)=1\) and \(P(z,w)\ne0\)
whenever \(\operatorname{Im}z>0\) and \(\operatorname{Im}w>0\). Then
\(P(0,w)\ne0\) for all \(\operatorname{Im}w>0\), and
\begin{equation}\label{eq:5.120}
 P_{zw}(0,0)\le P_z(0,0)P_w(0,0).
\end{equation}

\end{lemma}

\begin{proof}
If a univariate polynomial \(f\) of degree at most \(D\) has no zero in
the disk \(|s-s_0|<r\), factoring \(f\) over its actual roots gives
\(|f(s)|\le|f(s_0)|(1+|s-s_0|/r)^D\). Fix \(w_0\) with
\(\operatorname{Im}w_0>0\) and \(0<r<\operatorname{Im}w_0\). Applying
this bound to \(f_\eta(w)=P(i\eta,w)\) (\(\eta>0\), \(D=\deg_w P\)) at
\(s=0\) and sending \(\eta\downarrow0\) yields
\(1\le|P(0,w_0)|(1+|w_0|/r)^D\), so \(P(0,w_0)\ne0\).

Set \(F(w)=P_z(0,w)/P(0,w)\). For any fixed \(w\) with
\(\operatorname{Im}w>0\), the univariate polynomial \(Q_w(z)=P(z,w)\)
satisfies \(Q_w(0)=P(0,w)\ne0\), so it is not identically zero. If its
actual degree \(n(w)\) is zero, then \(F(w)=0\). Otherwise, listing its
\(n(w)\) roots \(\rho_1,\ldots,\rho_{n(w)}\) with multiplicity, stability
and \(Q_w(0)\ne0\) give \(\operatorname{Im}\rho_j\le0\) and
\(\rho_j\ne0\). Factoring \(Q_w(z)=Q_w(0)\prod_{j=1}^{n(w)}(1-z/\rho_j)\)
and taking the logarithmic derivative at \(z=0\) yields
\begin{equation}\label{eq:5.121}
 F(w)=-\sum_{j=1}^{n(w)}\frac{1}{\rho_j},\qquad
 \operatorname{Im}F(w)
 =\sum_{j=1}^{n(w)}\frac{\operatorname{Im}\rho_j}{|\rho_j|^2}\le0 .
\end{equation}
Because \(P\) has real coefficients and \(P(0,0)=1\), \(F\) is
holomorphic near \(0\) with \(F(0),F'(0)\in\mathbb R\). Expanding along
the imaginary axis \(w=is\) (\(s\downarrow0\)) gives
\(F(is)=F(0)+isF'(0)+O(s^2)\), whence
\begin{equation}\label{eq:5.122}
 P_{zw}(0,0)-P_z(0,0)P_w(0,0)
 =F'(0)=\lim_{s\downarrow0}\frac{\operatorname{Im}F(is)}{s}\le0 .
\end{equation}
This proves \eqref{eq:5.120}.
\end{proof}

\paragraph{Proof of \Cref{thm:5.16}(i).}
Fix distinct vertices \(x,y\in V\) and consider the polynomial
\begin{equation}\label{eq:5.123}
 P(z,w)=\left\langle e^{zS_x^+}e^{wS_y^+}\right\rangle_h .
\end{equation}
Since \((S^\pm)^{2S+1}=0\), \(P\) has degree at most \(2S\) in each
variable and \(P(0,0)=1\). In the standard \(W\)-diagonal basis,
\(S^\pm\) have nonnegative real entries, so
\(X=(S^++S^-)/2\) and \(U_{ij}=(S_i^+S_j^-+S_i^-S_j^+)/2\) are entrywise
nonnegative real matrices; hence \(e^{A_h}\) is real and \(P\) has real
coefficients.

Let \(R=\exp(i\tfrac{\pi}{2}\sum_i W_i)\). Conjugation \(B\mapsto R^*BR\)
fixes \(H_0\) and satisfies \(R^*X_iR=Y_i\), \(R^*Y_iR=-X_i\), and
\(R^*S_i^+R=-iS_i^+\). By cyclicity of the trace,
\begin{equation}\label{eq:5.124}
 P(z,w)=\frac{\operatorname{Tr}\bigl(e^{H_0+\sum_i h_i Y_i}
                    e^{-izS_x^+}e^{-iwS_y^+}\bigr)}
             {\operatorname{Tr}e^{H_0+\sum_i h_i Y_i}} .
\end{equation}
For \(\epsilon>0\) define \(P_\epsilon(z,w)\) by adding
\(\epsilon M_X\) inside the static exponential in both numerator and
denominator of \eqref{eq:5.124}. The bond couplings \((J_{ij},J_{ij},0)\) satisfy
\Cref{thm:2.4}. At every site \(i\) the static source \((\epsilon,h_i,0)\)
is strict in \eqref{eq:2.129} with margin \(\delta=\epsilon>0\) since
\(h_i\in\mathbb R\). For \(\operatorname{Im}z>0\), the instantaneous
insertion \(-izS_x^+=(-iz)X_x+zY_x\) has source \((-iz,z,0)\) with margin
\(\delta=\operatorname{Re}(-iz)-|\operatorname{Im}z|
=\operatorname{Im}z-|\operatorname{Im}z|=0\), and the same holds at
\(y\) for \(\operatorname{Im}w>0\) and off the support of each pulse.
\Cref{prop:2.5} (assertion 3) therefore gives \(P_\epsilon(z,w)\ne0\)
whenever \(\operatorname{Im}z>0\) and \(\operatorname{Im}w>0\).

As \(\epsilon\downarrow0\), \(P_\epsilon\to P\) locally uniformly on
\(\mathbb C^2\). Fix \(\operatorname{Im}z,\operatorname{Im}w>0\) and
choose \(r>0\) so that \(\operatorname{Im}(sz)>0,\operatorname{Im}(sw)>0\)
for \(|s-1|<r\). Then \(f_\epsilon(s)=P_\epsilon(sz,sw)\) has degree at
most \(4S\), satisfies \(f_\epsilon(0)=1\), and has no zero in
\(|s-1|<r\); the disk bound of \Cref{lem:5.17} gives
\(|P_\epsilon(z,w)|\ge(1+r^{-1})^{-4S}>0\). Letting \(\epsilon\downarrow0\)
shows \(P(z,w)\ne0\) on \(\{\operatorname{Im}z>0,\ \operatorname{Im}w>0\}\).

Conjugation by \(\exp(i\pi M_X)\) fixes \(A_h\) and sends
\((X_i,Y_i)\mapsto(X_i,-Y_i)\), so \(\langle Y_i\rangle_h=0\) and
\(\langle X_xY_y\rangle_h=\langle Y_xX_y\rangle_h=0\). Setting
\(C_h=\langle X_xX_y\rangle_h\) and \(D_h=\langle Y_xY_y\rangle_h\), we
get \(P_z(0,0)=m_x\), \(P_w(0,0)=m_y\), and
\(P_{zw}(0,0)=\langle S_x^+S_y^+\rangle_h=C_h-D_h\). \Cref{lem:5.17} gives
\(C_h-D_h\le m_xm_y\). By \Cref{lem:5.3} comparing \(A_h\) to \(A_0\) we have
\(u:=C_h-C_0\ge0\) and \(v:=D_0-D_h\ge0\), while planar rotation
invariance at zero field gives \(C_0=D_0\). Hence
\(0\le u+v=C_h-D_h\le m_xm_y\) and
\begin{equation}\label{eq:5.125}
 |\langle U_{xy}\rangle_h-\langle U_{xy}\rangle_0|
 =|u-v|\le u+v\le m_x m_y ,
\end{equation}
proving \eqref{eq:5.117}. On a finite simple vertex-transitive graph with uniform
couplings and uniform field \(h\ge0\), \(m_x=m_V(\beta,h)\) for every
\(x\), and averaging \eqref{eq:5.125} over edges yields \eqref{eq:5.118}. At \(\beta=0\)
the Gibbs state is a product state with \(g_V(0,0)=0\) and
\(g_V(0,h)=m_V(0,h)^2>0\) for every \(h>0\), proving that the constant
one is sharp for every finite spin \(S\). \(\square\)

\begin{proposition}[Positive-field energy limit for every spin]\label{prop:5.18}
For the nearest-neighbor torus model \eqref{eq:5.1} of any finite spin
\(S\in\{\tfrac12,1,\tfrac32,\ldots\}\) and any \(\beta_*>0,h_*>0\),
\begin{equation}\label{eq:5.126}
 \lim_{\substack{\ell\to\infty\\ (t,h)\to(\beta_*,h_*)}}
   \bigl(\partial_t p_\Lambda(t,h),\,\partial_h p_\Lambda(t,h)\bigr)
 =\bigl(\partial_\beta p(\beta_*,h_*),\,\partial_h p(\beta_*,h_*)\bigr),
\end{equation}
and both limiting derivatives are continuous on \((0,\infty)^2\).

\end{proposition}

\begin{proof}
\emph{Proof strategy.} Common-multiple torus tiling (\Cref{prop:5.10}) combined with single-site repeated-insertion control (\Cref{lem:5.9}) yields uniform joint convergence of the two-time autocorrelation $K_\Lambda(u; t, h)$. An exact double-commutator identity recovers the transverse bond energy from $K_\Lambda'(0+; t, h)$ with a uniform second-derivative bound $0 \le K_\Lambda''(u) \le (2dtS^2)^2$, establishing joint continuity of the energy density on $(0,\infty)^2$.

For \(0\le u\le1\) consider the two-time longitudinal autocorrelation at
the origin,
\begin{equation}\label{eq:5.127}
 K_\Lambda(u;t,h)
 =\frac{\operatorname{Tr}\bigl(e^{(1-u)A_\Lambda(t,h)}X_0
                               e^{uA_\Lambda(t,h)}X_0\bigr)}
       {\operatorname{Tr}e^{A_\Lambda(t,h)}}
 =\langle\mathcal T X_0(u)X_0(0)\rangle_{\Lambda,t,h}.
\end{equation}
We first show that as \(\ell\to\infty\) and \((t,h)\to(\beta_*,h_*)\),
\(K_\Lambda(u;t,h)\) converges uniformly in \(u\in[0,1]\) to a limit
\(K(u;\beta_*,h_*)\). Repeat the common-multiple torus construction of
\Cref{prop:5.10} for two sequences \((k,\beta_k,h_k)\) and
\((l,\widetilde\beta_l,\widetilde h_l)\) converging to \((\beta_*,h_*)\):
tile the torus of side \(\operatorname{lcm}(k,l)\) separately by periodic
boxes of sides \(k\) and \(l\) (systems \(A\) and \(B\)) and form the
dominating upper system \(U_*\) of \eqref{eq:5.73}. As in \Cref{prop:5.10},
differentiability of \(p(\beta_*,h_*+\cdot)\) at \(0\) implies that the
spatially averaged one-point differences between \(U_*\) and each of
\(A,B\) vanish, uniformly in time by stationarity. \Cref{lem:5.9} explicitly
permits repeated sites and arbitrary times uniformly in time; applying it
to the single-site two-time monomial \(\mathcal T X_i(u)X_i(0)\) shows
that the spatially averaged autocorrelation differences between \(A\) and
\(B\) vanish uniformly in \(u\in[0,1]\). Because both insertions lie at
the same site \(i\), every site inside a periodic tile has exact
expectation \(K_{\Lambda_k}(u;\beta_k,h_k)\) in \(A\) and
\(K_{\Lambda_l}(u;\widetilde\beta_l,\widetilde h_l)\) in \(B\), with no
boundary fraction error. Thus \(K_\Lambda(u;t,h)\) is jointly Cauchy
uniformly in \(u\in[0,1]\), proving convergence.

Abbreviate \(A=A_\Lambda(t,h)\) and \(B=[X_0,A]\). Differentiating
\eqref{eq:5.127} gives
\begin{equation}\label{eq:5.128}
 K_\Lambda'(u;t,h)
 =\frac{\operatorname{Tr}\bigl(e^{(1-u)A}B e^{uA}X_0\bigr)}
       {\operatorname{Tr}e^A},
 \qquad
 K_\Lambda''(u;t,h)
 =-\frac{\operatorname{Tr}\bigl(e^{(1-u)A}B e^{uA}B\bigr)}
        {\operatorname{Tr}e^A} ,
\end{equation}
where the second equality uses cyclicity and
\([B,A]e^{uA}X_0\mapsto B e^{uA}[A,X_0]=-B e^{uA}B\). For the right-hand
endpoint derivative at \(u=0\),
cyclicity gives \(\langle AX_0^2\rangle=\langle X_0^2A\rangle\), so
\(K_\Lambda'(0+;t,h)=\langle[X_0,A]X_0\rangle
=-\tfrac12\langle[X_0,[X_0,A]]\rangle\). Since \(X_0\) commutes with all
longitudinal terms and \([X_0,Y_0]=iW_0\), \([X_0,W_0]=-iY_0\), we have
\begin{equation}\label{eq:5.129}
 B=it\sum_{j\sim0}W_0Y_j,\qquad
 [X_0,[X_0,A]]=t\sum_{j\sim0}Y_0Y_j,\qquad
 K_\Lambda'(0+;t,h)=-dt\,\langle Y_0Y_{e_1}\rangle_{\Lambda,t,h},
\end{equation}
using torus symmetry for the \(2d\) neighbors of \(0\). Moreover,
\(B^*=-B\) and \(\|B\|\le 2d|t|S^2\), so Schatten H\"older on \eqref{eq:5.128}
yields
\begin{equation}\label{eq:5.130}
 0\le K_\Lambda''(u;t,h)
 =\frac{\operatorname{Tr}\bigl(e^{(1-u)A}B^* e^{uA}B\bigr)}
       {\operatorname{Tr}e^A}
 \le\|B\|^2\le(2dtS^2)^2 \qquad(0\le u\le1).
\end{equation}

By Taylor's theorem on \([0,\delta]\) for any \(\delta\in(0,1)\),
\begin{equation}\label{eq:5.131}
 \left|K_\Lambda'(0+;t,h)
       -\frac{K_\Lambda(\delta;t,h)-K_\Lambda(0;t,h)}{\delta}\right|
 \le\frac{\delta}{2}(2dtS^2)^2 .
\end{equation}
For every fixed \(\delta\in(0,1)\) the difference quotient converges
jointly as \(\ell\to\infty,\ (t,h)\to(\beta_*,h_*)\). Letting
\(\delta\downarrow0\) shows that \(K_\Lambda'(0+;t,h)\) converges jointly
to a limit \(K'(0+;\beta_*,h_*)\). Since \(\beta_*>0\), \eqref{eq:5.129} and
\Cref{prop:5.10} (for \(\langle X_0X_{e_1}\rangle_{\Lambda,t,h}\)) give
the joint limit
\begin{equation}\label{eq:5.132}
 \partial_t p_\Lambda(t,h)
 =d\langle X_0X_{e_1}\rangle_{\Lambda,t,h}
  -\frac{1}{t}K_\Lambda'(0+;t,h)
 \longrightarrow e(\beta_*,h_*).
\end{equation}
Approximating each limiting value along a convergent sequence in
\((0,\infty)^2\) by a sufficiently large torus proves that \(e\) is
continuous on \((0,\infty)^2\). Since \(|\partial_t p_\Lambda(t,h)|\le 2dS^2\)
by \eqref{eq:5.4}, dominated convergence gives
\(p(b,h)-p(a,h)=\int_a^b e(t,h)\,dt\) for \(0<a<b\), whence
\(e(\beta,h)=\partial_\beta p(\beta,h)\). \Cref{prop:5.10} for \(U=X_0\)
and the analyticity argument following \Cref{lem:5.2} likewise give the joint
limit and continuity of \(\partial_h p_\Lambda(t,h)\to\partial_h p(\beta_*,h_*)\).
\end{proof}

\paragraph{Proof of \Cref{thm:5.16}(ii).}
Set \(E_\pm=\partial_\beta^\pm p(\beta_c,0)\), which are finite by
\eqref{eq:5.4} and convexity. Choose sequences \(t_j^-\uparrow\beta_c\) and
\(t_j^+\downarrow\beta_c\) of differentiability points of the convex
function \(p(\cdot,0)\), so that
\(\partial_\beta p(t_j^\pm,0)\to E_\pm\). At each differentiability point
\(t>0\) of \(p(\cdot,0)\), bounding \(\partial_t p_\Lambda(t,0)\) between
two-sided secants yields
\(\lim_{\ell\to\infty}\partial_t p_\Lambda(t,0)=\partial_\beta p(t,0)\).
Fix \(h>0\). Applying \eqref{eq:5.118} on the torus \(\Lambda\) gives
\begin{equation}\label{eq:5.133}
 |\partial_t p_\Lambda(t,h)-\partial_t p_\Lambda(t,0)|
 \le d\,m_\Lambda(t,h)^2 .
\end{equation}
At \(t=t_j^\pm\), first let \(\ell\to\infty\) using \Cref{prop:5.18} and
then let \(j\to\infty\) using continuity of \(\partial_\beta p(\cdot,h)\)
and \(\partial_h p(\cdot,h)\) at \(\beta_c\). This gives
\begin{equation}\label{eq:5.134}
 |E_\pm-\partial_\beta p(\beta_c,h)|
 \le d\bigl(\partial_h p(\beta_c,h)\bigr)^2,
 \qquad
 0\le E_+-E_-\le 2d\bigl(\partial_h p(\beta_c,h)\bigr)^2 .
\end{equation}
Sending \(h\downarrow0\) and using
\(\lim_{h\downarrow0}\partial_h p(\beta_c,h)=m_+(\beta_c)=0\) from
\Cref{thm:5.1} proves \eqref{eq:5.119}. \(\square\)

\subsection{Completion of \Cref{thm:C}(iii): critical KMS uniqueness for spin $S = \tfrac12$}\label{subsec:5.kms}

For $S = \tfrac12$, \Cref{thm:5.1}, \Cref{thm:5.16}, and \Cref{prop:5.18} supply every macroscopic input needed to identify the critical equilibrium state: vanishing spontaneous magnetization $m_+(\beta_c) = 0$, vanishing latent heat $\partial_\beta^- p(\beta_c,0) = \partial_\beta^+ p(\beta_c,0)$, the finite-graph pair bound $0 \le \langle S_i^+ S_j^+ \rangle_h \le m_i m_j$, and convergence of positive-field periodic magnetizations $m_L(\beta_c, h) \to m(\beta_c, h)$. In Appendix~\ref{app:B.2} (\Cref{thm:6.4}), we combine these inputs with the entrywise-nonnegative spin-$1/2$ Bell-basis representation on two copies, the self-contained equivalence of translation-invariant KMS and variational equilibrium states, and a local positivity propagation lemma to prove $|\operatorname{KMS}_{\beta_c}^{\mathrm{ti}}| = 1$, vanishing of all nonzero $U(1)$-charge expectations, and critical two-point decay.

\section{Scope Boundaries and Open Problems}\label{sec:discussion}

The unified conic mechanism developed in \Cref{sec:leeyang,sec:classical-cont,sec:classical-uniq,sec:quantum-xy} settles critical continuity in $d \ge 3$ for nearest-neighbor and reflection-positive finite-range classical bilinear $O(N)$ ($N \ge 2$) ferromagnets obeying~\eqref{eq:intro-ir} and for nearest-neighbor finite-spin quantum $XY$ ferromagnets, and its sharpness boundaries clarify precisely where new ideas are required.

\subsection{Exact algebraic obstructions for the isotropic quantum Heisenberg ferromagnet}\label{subsec:heisenberg-obstruction}

Although \Cref{thm:A}(iii) applies to the isotropic quantum Heisenberg ferromagnet ($J_{xy}^1 = J_{xy}^2 = J_{xy}^3 = \beta \ge 0$, sitting at exact equality $J_{xy}^1 = \|A_{xy}\|_{\mathrm{op}}$), two exact algebraic obstructions block a direct extension of \Cref{sec:quantum-xy} to the isotropic three-component quantum model.

First, for spin $S = \tfrac12$, write $2X = \sigma_z$, $2Y = \sigma_x$, and $2W = \sigma_y = -i J$ in the real $X$-eigenbasis of \Cref{lem:5.3}, where $J = \sigma_z\sigma_x = \begin{pmatrix}0 & 1\\ -1 & 0\end{pmatrix}$ is skew-symmetric and $W^{\mathsf{T}} = -W$. In the doubled space $\mathcal{H} \otimes \mathcal{H}$ with the Hilbert--Schmidt pairing of \Cref{lem:5.3}, the copy-difference and copy-sum operators act on the normalized identity ket $|I\rangle$ by $W^+ |I\rangle = 0$ and $W^- |I\rangle = -i |J\rangle$. On a single bond $\{i,j\}$, the isotropic third-axis term produces the strictly negative doubled-space matrix element
\begin{equation}\label{eq:heis-obstruction}
 \langle J, J \mid W_i^- W_j^- \mid I, I \rangle = -1.
\end{equation}
The four real letters of~\eqref{eq:5.20} give no compensating entry from $|I, I\rangle$ to $|J, J\rangle$ in the doubled bond generator, and the state $|J, J\rangle$ is already accessible from $|I, I\rangle$ by the positive-weight $XY$ operators, since $Y^+$ followed by $X^-$ sends $|I\rangle$ to $|J\rangle$ ($X^- Y^+ |I\rangle = |J\rangle$); thus the entrywise-nonnegative expansion underlying \Cref{lem:5.3} fails directly once the $W_i W_j$ interaction is turned on.

Second, a single combined exponential pulse in the two transverse components cannot be realized directly by independent classical Gaussian fields because $A = Y_i + Y_j$ and $B = W_i + W_j$ satisfy $[A, B] = i(X_i + X_j) \ne 0$: the simultaneous spectral calculation of~\eqref{eq:5.7} is unavailable, and expanding through fourth order for independent standard Gaussians $g, h$ yields
\begin{equation*}
 \operatorname{Tr}\!\left(\mathbb{E}\,e^{\sqrt{t}(gA + hB)} - e^{t(A^2 + B^2)/2}\right)
 = -\frac{t^2}{24}\,\|[A, B]\|_{\mathrm{HS}}^2 + O(t^3)
\end{equation*}
(with mixed fourth-order trace coefficient $(\operatorname{Tr} ABAB - \operatorname{Tr} A^2 B^2)/12$, equal to $-1/12$ on a single spin-$1/2$ bond). On a single spin-$1/2$ bond $A^2$ and $B^2$ happen to commute, so separately ordered Gaussian factors $\mathbb{E}[e^{\sqrt{t}\,gA} e^{\sqrt{t}\,hB}] = e^{t(A^2+B^2)/2}$ still reproduce the target operator; this obstruction is therefore specific to the single combined exponential and leaves other ordered pulse constructions outside the present impossibility claim (without extending to a general Heisenberg lattice). These two obstructions concern the doubled-space comparison and the single-exponential Gaussian pulse construction used in \Cref{sec:quantum-xy}; they imply no conclusion about whether critical continuity itself holds in the three-dimensional isotropic quantum Heisenberg ferromagnet.

By contrast, in a companion preprint (\emph{Critical Continuity, Zero Latent Heat, Full $SO(3)$-Invariance, and Unique Periodic Critical KMS State for Three- and Higher-Dimensional Quantum Heisenberg Antiferromagnets}), the round Lorentz-cone Lee--Yang engine developed here is pushed to the sharp boundary $(+1, +1, -1)$ in staggered antiferromagnetic coordinates and combined with a charged four-point Rayleigh inequality and Ward--Gr\"onwall suppression to resolve $d \ge 3$ all-spin quantum Heisenberg antiferromagnets.

\subsection{Bilinear rigidity and remaining equilibrium frontiers}\label{subsec:open-frontiers}

Within classical spin systems, \Cref{thm:A}(iv) explains why the present Lee--Yang engine naturally selects ferromagnetic bilinear interactions $f(s) = c + Js$ ($J \ge 0$): as demonstrated by van Enter and Shlosman~\cite{vES02,vES05}, reflection-positive $O(N)$-invariant nearest-neighbor models with steep nonlinear potentials $-((1 + S_x \cdot S_y)/2)^p$ undergo first-order phase transitions in $d \ge 2$ at large $p$, so $O(N)$ symmetry and reflection positivity alone do not enforce critical continuity.

Four natural open problems stand directly beyond \Cref{thm:A,thm:B,thm:C}:
\begin{enumerate}[label=\arabic*.,leftmargin=2em,itemsep=3pt]
\item \textbf{Zero latent heat and critical uniqueness for classical $N \ge 5$, and critical KMS uniqueness for quantum $S \ge 1$.} Our proof of~\eqref{eq:intro-class-energy}--\eqref{eq:intro-class-uniq} relies on splitting $\mathbb{R}^N = \mathbb{R}^r \oplus \mathbb{R}^q$ into two angular groups of dimension at most $2$ (for Ginibre inequalities), restricting radial FKG to $N \in \{2,3,4\}$. Similarly, \Cref{thm:C}(ii) proves zero latent heat for every finite quantum spin $S \ge \tfrac12$, whereas critical KMS uniqueness in \Cref{thm:C}(iii) uses the four-state spin-$1/2$ Bell basis. Extending zero latent heat and critical equilibrium uniqueness to classical $N \ge 5$, and extending critical KMS uniqueness to higher quantum spins $S \ge 1$, remain open.
\item \textbf{Full (non-translation-invariant) critical Gibbs and KMS uniqueness.} While \Cref{thm:B}(iii) proves extremality of $\pi$ in the full DLR class and uniqueness within $\mathcal{G}_{\beta_c}^{\mathrm{ti}}$, ruling out non-translation-invariant critical DLR states (within the tempered class for unbounded quartic $\phi^4_d$, since \Cref{ex:4.19} already exhibits a nonstationary non-tempered quartic DLR state at $\beta_c$) or non-translation-invariant critical KMS states (analogous to the Ising theorem of~\cite{ADCS15}) remains open for all $N \ge 2$ and all quantum $XY$ spins.
\item \textbf{Monotonicity of $m_+(\beta)$ and non-reflection-positive finite-range continuity.} Because Griffiths-II monotonicity in $\beta$ is unavailable for $O(N)$ ($N \ge 3$) and quantum $XY$, $\beta_c$ is treated as the onset threshold~\eqref{eq:intro-order}. Establishing monotonicity in $\beta$ and proving an infrared bound for non-reflection-positive finite-range interactions in $d \ge 3$ (feeding directly into the reflection-positivity-free criterion \Cref{thm:B}(i)) remain major open goals.
\item \textbf{Critical continuity for the 3D isotropic quantum Heisenberg ferromagnet.} Overcoming the two obstructions in \Cref{subsec:heisenberg-obstruction} to establish $m_+(\beta_c) = 0$ for the isotropic quantum Heisenberg model in $d \ge 3$ remains one of the premier open problems in quantum statistical mechanics.
\end{enumerate}

\appendix
\section{Classical Foundations and $O(2)/O(3)/O(4)$ Critical Uniqueness Proofs}\label{app:A}

This appendix provides the self-contained classical moment, compactness, variational, infrared, radial-FKG, polymer-expansion, and angular/radial uniqueness proofs invoked in \Cref{sec:classical-cont,sec:classical-uniq}.

\subsection{Uniform moments, entropy, high-temperature uniqueness, and infrared bound}\label{app:A.1}

We record the finite-volume estimates with sufficient uniformity for
random fields.

\begin{lemma}[Uniform moments]\label{lem:3.3}
For \(\beta\) in a compact interval there is a constant \(C\) such that
\begin{equation}\label{eq:3.11}
 \sup_{\mu\in\mathcal G_\beta^\mathrm{ti}}
 \big\|\,|\phi_i|\,\big\|_{L^q(\mu)}
       \le C(1+q^{1/4})\qquad(q>0).
\end{equation}
For \(q<1\) the notation denotes the usual moment to the power \(1/q\).
The bound holds also for every translation-invariant DLR state having
a finite moment of some positive order. In finite volume, with free or
periodic boundary, an additional external field of norm bounded by
\(H\) adds at most \(CH^{1/3}\) to the bound. These finite-volume
estimates allow bounded quadratic perturbations of the exponent,
provided the sum of the norms of the coefficients incident to any
site stays bounded.

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Integrating the divergence of $s|s|^{p-4}$ against the single-site quartic conditional density yields an $L^p$ moment recurrence dominated by $1 + p^{1/4} + |F_i|^{1/3}$, closing finite-volume bounds by Young's inequality. For tempered infinite-volume Gibbs states, iterating the contraction $T_i \le \max_{j\sim i} T_j^{1/3}$ inward from the boundary of large cubes yields an initial uniform fourth moment via reverse Fatou, after which bootstrapping raises the bound to every order $q > 0$.

Only \eqref{eq:3.2} requires proof. Allow a symmetric matrix \(B_i\)
in place of \(bI\) and write \(F_i\) for the conditional field. In the
original model with site field \(h_i\),
\[
 F_i=h_i+\beta\sum_j J_{ij}\phi_j .
\]
In the more general case the linear maps multiplying \(\phi_j\) have
bounded absolute row sums in operator norm.

Given the other spins, write \(E_i\) for integration against the law
proportional to
\(\exp\{-\lambda |s|^4-s^{\mathsf T}B_i s+F_i\cdot s\}\,d^Ns\).
For \(p\ge4\), integrate the divergence of \(s|s|^{p-4}\) against this
density. The flux at infinity vanishes by quartic decay and that on a
sphere of radius \(\epsilon\) is \(O(\epsilon^{N+p-4})\). Thus
\begin{equation}\label{eq:3.12}
 \begin{aligned}
 4\lambda E_i|s|^p
   ={}&(N+p-4)E_i|s|^{p-4}
       -2E_i[|s|^{p-4}s^{\mathsf T}B_i s]\\
      &+ F_i\cdot E_i[s|s|^{p-4}].
 \end{aligned}
\end{equation}
Putting \(U=(E_i|s|^p)^{1/p}\), H\"older's inequality followed by
division by \(U^{p-4}\) gives
\[
 4\lambda U^4\le N+p-4+2\|B_i\|U^2+|F_i|U.
\]
Absorbing the last two terms by Young's inequality gives
\begin{equation}\label{eq:3.13}
 \begin{aligned}
 (E_i|s|^p)^{1/p}
   &\le C(1+p^{1/4}+|F_i|^{1/3}) &&(p\ge4),\\
 E_i|s|^p&\le C_p(1+|F_i|^{p/3}) &&(p>0).
 \end{aligned}
\end{equation}
For the second inequality below order four use the conditional fourth
moment. Constants are uniform for \(\lambda\) bounded away from zero
and \(\|B_i\|\) bounded.

In finite volume with fixed fields all moments exist by quartic decay.
Taking \(L^p\) norms in the first inequality gives
\begin{equation}\label{eq:3.14}
 \|L_i\|_p\le
 C\left(1+p^{1/4}+\big\|\,|F_i|\,\big\|_{p/3}^{1/3}\right).
\end{equation}
With \(M_p=\max_i\|L_i\|_p\) the last term inside parentheses is at
most \(H^{1/3}+C M_p^{1/3}\). Absorbing the fractional power proves
the asserted finite-volume bound. A fixed exterior condition can be
included in \(H\) by adding its contribution to the boundary fields.

For the infinite-volume assertion suppose first that
\(\mu(L_0^\epsilon)<\infty\) for some \(\epsilon>0\).
By translation invariance and finite range,
\[
 \mu(|F_i|^\epsilon)
 \le C_\epsilon\left(1+\sum_{j\sim i}\mu(L_j^\epsilon)\right)<\infty .
\]
For \(\epsilon<1\) this uses subadditivity of the \(\epsilon\)-th power.
The second estimate in \eqref{eq:3.13} with \(p=3\epsilon\) now proves
finiteness at order \(3\epsilon\). Iteration gives every finite order.
We may consequently apply \eqref{eq:3.14} with \(M_p=\|L_0\|_p\) and absorb
\(CM_p^{1/3}\). This proves \eqref{eq:3.11}, independently of the starting
order and the value of the starting moment. Lower orders follow by
monotonicity of moments to the reciprocal power.

To start the argument for a tempered state, fix a tempered boundary
configuration \(\eta\) and a cube \(\Lambda_L=[-L,L]^d\cap\mathbb Z^d\).
Set \(M_i=(\gamma_{\Lambda_L}^\eta L_i^4)^{1/4}\) inside the cube and
\(M_i=|\eta_i|\) outside. The local form of \eqref{eq:3.14} gives
\[
 M_i\le C\left(1+\max_{j\sim i}M_j^{1/3}\right)
 \qquad(i\in\Lambda_L).
\]
Choose \(A\ge1\) with \(C(1+A^{1/3})\le A\) and put
\(T_i=\max(1,M_i/A)\). Then
\[
 T_i\le\max_{j\sim i} T_j^{1/3}.
\]
The maximum on the cube and its exterior neighbor set cannot exceed
the maximum on the latter set, since an interior maximum greater than
one would violate the inequality. Iterating from the origin for the
graph distance \(k_L\) to the exterior yields
\begin{equation}\label{eq:3.15}
 T_0\le
 \left(\max_{j\in\partial_\mathrm{ext}\Lambda_L}
             \max(1,|\eta_j|/A)\right)^{3^{-k_L}} .
\end{equation}
Since \(k_L\ge L/R\), polynomial growth implies
\(\limsup_L\gamma_{\Lambda_L}^\eta L_0^4\le A^4\).

For \(X_K=L_0^4\wedge K\), the DLR equations and reverse Fatou for
variables bounded by \(K\) give
\begin{equation}\label{eq:3.16}
 \begin{aligned}
 \mu(X_K)
 &=\limsup_L\int\gamma_{\Lambda_L}^\eta(X_K)\,\mu(d\eta)\\
 &\le\int\limsup_L\gamma_{\Lambda_L}^\eta(X_K)\,\mu(d\eta)
 \le A^4.
 \end{aligned}
\end{equation}
Let \(K\uparrow\infty\) by monotone convergence. This supplies the
initial moment without any integrability assumption on the random
constant in the growth bound. The preceding iteration in moment order
finishes the proof.
\end{proof}

Two consequences will be useful. First, for some uniform \(c>0\)
and every fixed finite set \(D\) and \(b_0<\infty\),
\begin{equation}\label{eq:3.17}
 \sup_\mu\mu(e^{cL_0^4})<\infty,\qquad
 \sup_\mu\mu\left(\exp\{b_0\sum_{i\in D}L_i^2\}\right)<\infty .
\end{equation}
Indeed the term of order \(k\ge1\) in the first series is bounded by
\((C_1c)^k k^k/k!\). The second bound follows by H\"older and absorption
of a quadratic term into a quartic one. Only small positive \(c\) is
asserted in the first bound. Second, the moment estimates imply
temperedness by summing the probabilities of
\(L_i>(1+|i|)^m\) with \(m\) sufficiently large.

\begin{lemma}[Compactness and decomposition]\label{lem:3.4}
The set \(\mathcal G_\beta^\mathrm{ti}\) is nonempty and compact for local
weak convergence. Local polynomial expectations are continuous there.
If \(\beta_j\to\beta\), every sequence of states at \(\beta_j\) in these
sets has a subsequence converging in the same sense to a member of
\(\mathcal G_\beta^\mathrm{ti}\). The translation-ergodic components of
each member belong almost surely to \(\mathcal G_\beta^\mathrm{erg}\).

\end{lemma}

\begin{proof}
The uniform moment bounds give tightness by choosing compact
sets of single-site values with summable error probabilities. They
also give uniform integrability for each local polynomial. The kernels
on bounded continuous local functions are continuous in the finitely
many exterior spins involved and in the parameters. For \eqref{eq:3.2} this
follows by dominated convergence on compact parameter and boundary
sets, using quartic decay. Thus the DLR identities pass to weak limits
by tightness, including when bounded perturbations of the coefficients
tend to zero. Limits of periodic laws, viewed locally on the lattice,
satisfy the same identities since any fixed region and its interaction
neighborhood embed in all sufficiently large tori. This proves existence
as well as compactness. The limiting moments ensure temperedness.

We give the decomposition argument here. For background see \cite[Ch. 14]{Geo11}. Write
\(\tau_x\) for translation by \(x\) and \(\mathscr I\) for the invariant
sigma field. Let \(\nu_\eta=\mu(\cdot\mid\mathscr I)(\eta)\) be regular
conditional probabilities on the standard Borel configuration space.
They are stationary almost surely since, for bounded \(F\),
\[
 \mu(F\circ\tau_x\mid\mathscr I)=\mu(F\mid\mathscr I),
\]
and it suffices to test a countable generating algebra of cylinders
and countably many translations.

Under any stationary law, averages over cubes converge in \(L^2\)
on square-integrable functions to the projection onto invariant
functions. Indeed the averages are contractions fixing invariant
functions and tending to zero on differences \(F-F\circ\tau_x\)
by the vanishing boundary fraction. The orthogonal complement of
the span of these differences consists exactly of invariant functions.
Under \(\mu\) take one subsequence along which the averages of every
indicator \(F\) in the countable algebra converge almost surely to
\(g_F=\mu(F\mid\mathscr I)\). For almost every \(\eta\) the same
convergences hold \(\nu_\eta\)-almost surely, and each \(g_F\) is
\(\nu_\eta\)-almost surely equal to the constant \(g_F(\eta)\)
by conditioning on \(\mathscr I\). Bounded convergence and the
projection assertion for \(\nu_\eta\) show that the invariant projection
of each such indicator is constant. Their span is dense in
\(L^2(\nu_\eta)\), proving ergodicity.

For each finite \(D\), \(\mathscr I\) is contained in the
\(\mu\)-augmentation of \(\mathcal F_{D^c}\) by all subsets of null sets
of the full product sigma field. Indeed, for \(A\in\mathscr I\) approximate
\(\mathbf{1}_A\) in \(L^1(\mu)\) by cylinder indicators and translate each
support off \(D\). Stationarity and invariance of \(A\) preserve the errors.
The resulting exterior indicators \(g_j\) have a subsequence converging
almost surely to \(\mathbf{1}_A\), proving the inclusion. For bounded local
\(F\), DLR gives \(\mu(g_jF)=\mu(g_j\gamma_D F)\). Passing to the
\(L^1\) limit and varying \(A\) gives
\begin{equation}\label{eq:3.18}
 \mu(F\mid\mathscr I)=\mu(\gamma_D F\mid\mathscr I).
\end{equation}
A countable determining class and the countably many \(D\)'s give
the DLR equations simultaneously for almost every component. Here
\(\nu\gamma_D=\nu\) implies the conditional form by testing also
against functions of the exterior, which the kernel fixes.
Temperedness passes to the components by disintegration.
\end{proof}

In particular a continuous affine functional given by a local polynomial
attains its maximum on the invariant Gibbs set, and almost every
ergodic component of a maximizer is a maximizer. We will use this
observation even when the functional has a nonlinear expression in
parameters assigned to ergodic states.

\begin{lemma}[Boundary entropy and the local Gibbs equations]\label{lem:3.5}
Let \(D(\alpha\Vert\zeta)\) denote relative entropy, with value
\(+\infty\) in the absence of absolute continuity. Write
\(|\partial\Lambda|\) for the size of the boundary strip of fixed
interaction width. If \(\mu\in\mathcal G_\beta^\mathrm{ti}\), then
\begin{equation}\label{eq:3.19}
 D(\mu_\Lambda\Vert\gamma_\Lambda^0)\le C|\partial\Lambda|.
\end{equation}
Conversely, let \(\nu\) be translation invariant and let
\(\zeta_\Lambda\) be either the free law or the marginal of a Gibbs
state of this specification. If
\begin{equation}\label{eq:3.20}
 D(\nu_\Lambda\Vert\zeta_\Lambda)=o(|\Lambda|),
\end{equation}
then \(\nu\) satisfies the DLR equations.

\end{lemma}

\begin{proof}
The density of the conditional law relative to the free law is
\begin{equation}\label{eq:3.21}
 \frac{d\gamma_\Lambda^\eta}{d\gamma_\Lambda^0}(\phi)
  =\frac{\exp B_\Lambda(\phi,\eta)}
          {\gamma_\Lambda^0(\exp B_\Lambda(\cdot,\eta))}.
\end{equation}
The denominator is at least one by inversion symmetry and Jensen's
inequality. Relative entropy is convex in its first argument. Applying
this to the mixture of conditional laws gives
\[
 \begin{aligned}
 D(\mu_\Lambda\Vert\gamma_\Lambda^0)
 &\le\int D(\gamma_\Lambda^\eta\Vert\gamma_\Lambda^0)\,\mu(d\eta)\\
 &\le\beta\sum_{i\in\Lambda,\,j\notin\Lambda}
                  J_{ij}\mu(L_i L_j)
 \le C|\partial\Lambda|
 \end{aligned}
\]
by \Cref{lem:3.3}.

For the converse fix a finite set \(B\) and a finite \(D\) containing
\(B\) and all its neighbors. Place disjoint translates \(D_k\) in
\(\Lambda\) on a sublattice of sufficiently large spacing. Their number
is at least \(c_D|\Lambda|\) for large cubes. Let \(B_k\) be the
corresponding translates of \(B\), \(U=\bigcup_k B_k\), and
\(C=\Lambda\setminus U\). Under either reference law, given \(\phi_C\)
the law in \(U\) is \(\bigotimes_k\gamma_{B_k}^\phi\). In the marginal
case one first conditions on the whole exterior of \(U\), and then
uses measurability of the kernels with respect to \(\mathcal F_C\).

Writing subscripts after a vertical bar for conditioning, we obtain
\begin{equation}\label{eq:3.22}
 \begin{aligned}
 D(\nu_\Lambda\Vert\zeta_\Lambda)
 &\ge \mathbb E_\nu D\left(\nu_{U\mid C}\,\Big\Vert\,
                                     \bigotimes_k\gamma_{B_k}^\phi\right)\\
 &\ge \sum_k\mathbb E_\nu
                  D(\nu_{B_k\mid C}\Vert\gamma_{B_k}^\phi)\\
 &\ge \sum_k\mathbb E_\nu
                  D(\nu_{B_k\mid D_k\setminus B_k}\Vert\gamma_{B_k}^\phi).
 \end{aligned}
\end{equation}
The first step is the chain rule. The second drops the nonnegative
entropy relative to the product of the conditional marginals. The last
uses convexity since the reference kernel already depends only on
\(D_k\setminus B_k\). By stationarity all summands in the last line
are equal. Condition \eqref{eq:3.20} forces each to vanish. Increasing \(D\)
to the lattice and applying martingale convergence on a determining
class gives the conditional law in \(B\) given its full exterior.
This proves the assertion for all \(B\).
\end{proof}

\begin{lemma}[Pressure and its first variation]\label{lem:3.6}
Let \(V_i\) be the translates of a polynomial of degree at most two
in the spin at one site. Let \(p_V(t)\) denote the
pressure with \(t\sum_i V_i\) added to the zero-field exponent.
Then the free and
periodic pressures exist and agree, and
\begin{equation}\label{eq:3.23}
 p_V'(0+)=\max_{\mu\in\mathcal G_\beta^\mathrm{ti}}\mu(V_0).
\end{equation}
In particular
\begin{equation}\label{eq:3.24}
 m_+(\beta)=\max_{\mu\in\mathcal G_\beta^\mathrm{ti}}|\mu(\phi_0)|
           =\max_{\mu\in\mathcal G_\beta^\mathrm{erg}}|\mu(\phi_0)|.
\end{equation}

\end{lemma}

\begin{proof}
Interpolate a collection of edges from their given strengths
to zero. Each derivative of the log partition function with respect to
an edge strength is the expectation of a scalar product and is bounded
in absolute value by \Cref{lem:3.3}. The total cost is at most a constant
times the number of deleted edges, locally uniformly in the parameters.
Isolated sites have bounded log partition functions on compact parameter
sets. Tile a cube of side \(M\) by cubes of side \(L\), leaving a strip
of at most \(C_d LM^{d-1}\) sites. Cutting the interfaces and isolating
the strip changes the pressure per site by at most
\(C(L^{-1}+L/M)\). The same estimate bounds its difference from the
pressure of a cube of side \(L\), since all these pressures are bounded
by comparison with isolated sites. Sending \(M\) and then \(L\) to
infinity proves existence. Cutting the periodic seams proves equality
of the two limits. The derivative bounds also prove continuity of
\(p(\beta,h)\) in both real parameters on compact sets.

For a probability law \(\zeta\) and a tilt \(U\) we use
\begin{equation}\label{eq:3.25}
 \log\zeta(e^U)\ge \alpha(U)-D(\alpha\Vert\zeta).
\end{equation}
This follows by nonnegativity of the entropy of \(\alpha\) relative
to the normalized tilt. Apply \eqref{eq:3.25} with \(\alpha=\mu_\Lambda\) and
the free reference law. By \eqref{eq:3.19}, division by volume and passage
to the limit give \(p_V(t)-p_V(0)\ge t\mu(V_0)\).

For \(t>0\) the secant slope in a periodic cube is at most its derivative
at \(t\), which is the expectation of \(V_0\) by stationarity.
Pass to a periodic limit \(\mu_t\) using \Cref{lem:3.3,lem:3.4}. Then
\[
 \frac{p_V(t)-p_V(0)}t\le\mu_t(V_0).
\]
As \(t\downarrow0\) a further subsequential limit is in \(\mathcal G_\beta^\mathrm{ti}\)
and preserves this local moment. This proves \eqref{eq:3.23}. Choosing
\(V_i=v\cdot\phi_i\), rotating states, and taking an ergodic maximizing
component proves \eqref{eq:3.24}.
\end{proof}

\subsubsection{High-temperature uniqueness and nearest-neighbor infrared bound}\label{app:A.ir}

We prove \Cref{thm:3.2}. We first give a direct high-temperature estimate
that works for every real \(b\) in \eqref{eq:3.2}. At low temperature we use
the periodic infrared bound. The spectral argument will also produce
the critical ergodic state needed for \Cref{thm:3.1}.

\begin{lemma}[High temperature]\label{lem:3.15}
There is \(\beta_0>0\) such that \(m_+(\beta)=0\) for
\(0\le\beta<\beta_0\).

\end{lemma}

\begin{proof}
Let \(\rho_F\) be the tilt of \(\rho\) by \(\exp(F\cdot s)\)
with arbitrary real \(F\), and let \(S,S'\) be independent with this
law. There is a finite constant \(C_\rho\) independent of \(F\) such
that
\begin{equation}\label{eq:3.112}
               \tfrac12\mathbb E_F|S-S'|^2\le C_\rho .
\end{equation}
This is immediate on the sphere. For the quartic law use
\(v=(S+S')/2\) and \(w=(S-S')/2\). Given \(v\) the density of \(w\)
is proportional to
\begin{equation}\label{eq:3.113}
 \exp\{-2\lambda|w|^4-2b|w|^2
        -4\lambda|v|^2|w|^2-8\lambda(v\cdot w)^2\}.
\end{equation}
Indeed the field term is \(2F\cdot v\) and cancels on conditioning.
Along a fixed unit direction \(\theta\) of \(w\), the density of
\(l=|w|\) relative to the probability law proportional to
\(l^{N-1}e^{-2\lambda l^4-2b l^2}\,dl\) on \(l>0\) is decreasing
in \(l\), allowing equality. The conditional expectation of \(l^2\)
is at most its expectation under that reference law. This follows
by integrating the product of differences of the increasing function
\(l^2\) and the decreasing weight against two independent reference
variables. The bound is uniform in \(v,\theta\), proving
\eqref{eq:3.112}.

For any bounded Lipschitz \(g\) and any unit vector \(u\),
\begin{equation}\label{eq:3.114}
 \begin{aligned}
 |\partial_u\rho_F(g)|
 &=|\operatorname{Cov}_{\rho_F}(g(S),u\cdot S)|\\
 &=\tfrac12\left|\mathbb E_F
           [(g(S)-g(S'))u\cdot(S-S')]\right|\\
 &\le C_\rho\operatorname{Lip}(g).
 \end{aligned}
\end{equation}
The directional derivative is in \(F\), justified by the single-site
tails. Integration along a segment makes \eqref{eq:3.114} a Lipschitz bound
in the field itself.

For a bounded local Lipschitz function \(f\) let \(\delta_j f\) be
its Lipschitz constant under changes of \(\phi_j\) alone, uniformly
over the other spins. Write \(K_i f=\gamma_{\{i\}} f\). Then
\begin{equation}\label{eq:3.115}
 \delta_i K_i f=0,\qquad
 \delta_j K_i f\le\delta_j f+C_\rho\beta J_{ij}\delta_i f
                                      \quad(j\ne i).
\end{equation}
For the second inequality first change the argument of \(f\) at
\(j\) with the conditional law fixed, and then change the field at
\(i\) using \eqref{eq:3.114}.

Let \(c=C_\rho\beta D_J<1\). Start with weights \(a_j=\delta_j f\)
of finite support. Along with each update \(K_i\) set the weight at
\(i\) to zero and add \(C_\rho\beta J_{ij}a_i\) to the other weights,
using the old \(a_i\). By \eqref{eq:3.115} the resulting weights bound the
coordinate constants of the new function. The total weight decreases
by \((1-c)a_i\). In one round update once at each site of the support
at the start of the round. Each such site's weight can only increase
before its own update. Thus the total remaining weight is at most
\(c\) times the initial total. Every round has finite support by
finite range.

If \(\mu,\nu\in\mathcal G_\beta^\mathrm{ti}\), their integrals of the
successively updated functions \(f_n\) after \(n\) rounds remain their
respective integrals of \(f\), by DLR. Under an independent coupling,
changing one coordinate at a time in \(f_n\) gives
\begin{equation}\label{eq:3.116}
 |\mu(f)-\nu(f)|
 \le\big(\mu(L_0)+\nu(L_0)\big)c^n\sum_j\delta_j f .
\end{equation}
The first moments are finite by \Cref{lem:3.3}. Sending \(n\to\infty\)
gives equality on a determining class. The single invariant Gibbs
state is invariant under spin inversion and hence has mean zero.
Equation \eqref{eq:3.24} proves the lemma with
\(\beta_0=(C_\rho D_J)^{-1}\).
\end{proof}

\paragraph{The infrared estimate for nearest neighbors.}
We give the reflection argument \cite{FSS76} in our normalization to include
the variable lengths. For a connected finite-range interaction,
\(\omega_J\) vanishes only at zero on the torus since the positive
displacements generate the lattice. Near zero,
\begin{equation}\label{eq:3.117}
 \omega_J(k)
 =\tfrac12 k^{\mathsf T}\left(\sum_x J_x xx^{\mathsf T}\right)k
       +O(|k|^4).
\end{equation}
The matrix is positive definite. Thus \(\omega_J(k)\asymp |k|^2\)
near zero and \(I_J<\infty\) for \(d\ge3\).
For unit nearest-neighbor weights
\(\omega_J(k)=2\sum_{\alpha=1}^d(1-\cos k_\alpha)\).

On a nearest-neighbor torus of even side at least four take
\(\beta>0\), and write \(v\) for the first coordinate vector of
spin space. Introduce a real scalar function \(a=(a_i)_{i\in T}\)
and put
\begin{equation}\label{eq:3.118}
 \begin{aligned}
 \widetilde\rho(ds)&=e^{\beta D_J |s|^2/2}\rho(ds),\\
 \mathcal Z(a)&=\int
  \exp\left\{-\frac{\beta}{2}\sum_{\{i,j\}}J_{ij}
        |\phi_i-\phi_j-(a_i-a_j)v|^2\right\}
        \prod_{i\in T}\widetilde\rho(d\phi_i).
 \end{aligned}
\end{equation}
The modified measure is finite for both laws. Expansion of the
squares at \(a=0\) gives exactly the original periodic partition
function.

Cut the torus through two opposite planes between neighboring slices
normal to a coordinate axis. Reflection interchanges the two halves,
and every crossing edge joins a vertex to its reflection. Write
\(a^+,a^-\) for the functions obtained by duplicating the indicated
half by reflection. With \(s_i=\phi_i-a_i v\), each crossing factor
is a positive definite kernel of \(s_i,s_j\), since
\[
 e^{-c|s_i-s_j|^2}
   =\int e^{i p\cdot s_i}\overline{e^{i p\cdot s_j}}\,
                                      d\mathcal N_{0,2cI}(p)
 \qquad(c>0).
\]
Here \(\mathcal N_{0,2cI}\) is the centered Gaussian law of covariance
\(2cI\). Introducing an independent \(p\) for each crossing edge,
the two half integrals are paired in the resulting \(L^2\) space.
The squared norm of each half integral is its reflected partition
function since internal weights coincide after reflection. Thus
\begin{equation}\label{eq:3.119}
                  \mathcal Z(a)^2\le\mathcal Z(a^+)\mathcal Z(a^-).
\end{equation}

A maximum exists modulo addition of a constant to \(a\). Indeed, fix
one value equal to zero. If the maximum norm tends to infinity,
connectedness forces the largest nearest-neighbor difference to tend
to infinity. The integrand in \eqref{eq:3.118} tends pointwise to zero and
is bounded by one with respect to the finite product measure.
Continuity and decay give attainment. Choose a maximizer having the
largest possible number of edges with equal endpoint values. If some
edge has unequal values, use a cut crossing that edge. By \eqref{eq:3.119}
both duplicates are maximizers. The average number of equal internal
edges in the two duplicates is the original internal count, whereas
all crossing edges in both duplicates now have equal values. This
contradicts the choice of maximizer. Therefore
\(\mathcal Z(a)\le\mathcal Z(0)\).

Set \(((-\Delta_J) a)_i=\sum_j J_{ij}(a_i-a_j)\) and use the
counting inner product on \(T\). Differentiating
\(\mathcal Z(\epsilon a)\) twice at zero gives
\begin{equation}\label{eq:3.120}
 \left\langle\left(\sum_i((-\Delta_J) a)_i\phi_i^1\right)^2
                                    \right\rangle_{T,\beta,0}
       \le\frac1\beta (a,(-\Delta_J) a).
\end{equation}
All derivatives are integrable by the bounded support or quartic
tails. For \(k\ne0\), each of \(a(x)=\cos(k\cdot x)\) and
\(a(x)=\sin(k\cdot x)\) satisfies \((-\Delta_J)a=\omega_J(k)a\).
If \(k=-k\) in \(T^*\), the sine vanishes identically and gives
\(0\le0\) in \eqref{eq:3.120}. Adding the two bounds gives
\(\omega_J(k)^2 |T|\widehat G_T(k)
 \le \omega_J(k)|T|/\beta\), proving \eqref{eq:3.8}.
For the other interactions in \Cref{thm:3.2} we use precisely \eqref{eq:3.8}
as assumed there.

\paragraph{The local second moment and the zero mode.}
There is a number \(g_*>0\), independent of \(\beta\), such that
\begin{equation}\label{eq:3.121}
 G_T(0)=\frac1N\langle|\phi_0|^2\rangle_{T,\beta,0}
      \ge g_*:=\frac1N\int |s|^2\,\rho(ds).
\end{equation}
The equality uses rotational symmetry of the zero-field torus.
For the sphere the bound is equality. For \eqref{eq:3.2}, conditional on
the neighboring spins the radial distribution is the prior radial
law tilted by \(\Psi_N(l|F_0|)\), where \(l=|\phi_0|\) and
\[
 \Psi_N(t)=\int_{S^{N-1}}e^{t\sigma^1}\,d\sigma
           =\int_{S^{N-1}}\cosh(t\sigma^1)\,d\sigma .
\]
This factor increases in \(l\ge0\). Its covariance with \(l^2\)
under the prior radial law is nonnegative by the two-variable
difference formula used in \Cref{lem:3.15}. This proves \eqref{eq:3.121}.

For an invariant state \(\mu\) let \(\rho_\mu^\alpha\) be the finite
positive spectral measure of spin coordinate \(\alpha\), defined by
\begin{equation}\label{eq:3.122}
 \mu(\phi_0^\alpha\phi_x^\alpha)
       =\int_{\mathbb T^d}e^{-ik\cdot x}\,\rho_\mu^\alpha(dk).
\end{equation}
Existence follows from positive definiteness. Equivalently one can
take weak limits of the measures with densities
\[
 \frac1{|\Lambda|}\,
     \mu\left(\left|\sum_{x\in\Lambda}e^{ik\cdot x}
                               \phi_x^\alpha\right|^2\right)
\]
relative to \(\mathfrak m\). Their masses equal the single-site
second moment of that coordinate, and each Fourier coefficient
converges to \eqref{eq:3.122} since the corresponding intersection fraction
of two translated cubes tends to one. Density of trigonometric
polynomials gives uniqueness and also weak convergence of spectral
measures under local second moment convergence.

Let \(\Pi_\mu\) denote the ergodic decomposition of \(\mu\). The
mean ergodic theorem gives
\begin{equation}\label{eq:3.123}
 \begin{aligned}
 \rho_\mu^\alpha(\{0\})
 &=\lim_\Lambda
   \mu\left[\left(\frac1{|\Lambda|}\sum_{x\in\Lambda}
                                \phi_x^\alpha\right)^2\right]\\
 &=\mu\left[\mu(\phi_0^\alpha\mid\mathscr I)^2\right]
   =\int |\nu(\phi_0^\alpha)|^2\,\Pi_\mu(d\nu).
 \end{aligned}
\end{equation}
Indeed in the spectral integral the squared normalized exponential
sum is bounded by one and tends to the indicator of zero, while on
the probability space these averages converge in \(L^2\) to the
invariant projection as proved in \Cref{lem:3.4}.

\begin{lemma}[moments and pressure]\label{lem:4.2}
On finite graphs of bounded
absolute weighted degree, uniformly for bounded real fields and bounded
quadratic perturbations, the quartic laws with fixed \(\lambda>0\)
satisfy
\begin{equation}\label{eq:4.9}
 \sup_i\|\,|S_i|\,\|_k\le C(1+k^{1/4})\quad(k\ge4),\qquad
 \sup_i\langle e^{c|S_i|^4}\rangle\le C .
\end{equation}
For translation-invariant finite-range interactions the real pressures
converge locally uniformly, are locally Lipschitz uniformly in volume,
and have a common free and periodic limit. On cubes the error is
\(O(L^{-1})\). At fixed parameters all tempered Gibbs measures have
uniformly bounded single-site moments of every fixed order, uniformly
also in the site.

\end{lemma}

\begin{proof}
Write \(r_i=|S_i|\). The elementary bound
\(2r_ir_j\le r_i^2+r_j^2\) leaves an integrable majorant
\(\exp\{-\tfrac{\lambda}{2}\sum r_i^4+C|\Lambda|\}\) for the density
relative to Lebesgue measure on compact parameter sets. This justifies
differentiation and integration by parts. In the absence of extra
quadratic terms let \(F_i\) be the sum of the external and neighbor
fields. The divergence of \(r_i^{k-4}S_i\) gives
\begin{equation}\label{eq:4.10}
 4\lambda\langle r_i^k\rangle
 =(N+k-4)\langle r_i^{k-4}\rangle
 -2b\langle r_i^{k-2}\rangle
 +\langle r_i^{k-4} S_i\cdot F_i\rangle .
\end{equation}
An additional bounded quadratic form contributes at most
\(C\langle r_i^{k-2}\rangle\) in absolute value. At a site maximizing
\(M=\max_i\|r_i\|_k\), H\"older's inequality therefore gives
\[
 4\lambda M^k\le (N+k-4)M^{k-4}
                      +C M^{k-2}+C M^{k-3}.
\]
Divide by \(M^{k-4}\). This gives the first bound in \eqref{eq:4.9}, and
expansion in powers of \(c\) gives the second for small \(c>0\),
since \((Cj)^j/j!\le(Ce)^j\) after adjusting \(C\).
In particular, for each fixed \(p\ge0\),
\begin{equation}\label{eq:4.11}
 \sup_i\langle (1+r_i^p)\mathbf{1}_{\{r_i^2>R\}}\rangle
             \le C_p e^{-c'R^2},\qquad R\ge1 .
\end{equation}
The sphere satisfies the required bounds directly.

For either law, derivatives of normalized log partition functions in
the real interaction, field and quadratic parameters are bounded by
first and second moments. Interpolating a collection of edge matrices
changes \(\log Z\) by at most \(C\) times the sum of the norms of their
changes, provided the intermediate weighted degrees remain bounded.
Tiling a side \(L\) cube by side \(\ell\) cubes and isolating the
remaining sites costs \(O(L^d/\ell+\ell L^{d-1})\) in log partition
function. The one-site log partition functions are bounded. Consequently
\begin{equation}\label{eq:4.12}
 |p_L^{\mathrm f}-p_\ell^{\mathrm f}|
 \le C(\ell^{-1}+\ell/L),\qquad
 |p_L^{\mathrm{per}}-p_L^{\mathrm f}|\le C/L .
\end{equation}
Let \(L\to\infty\) first, then \(\ell\to\infty\), to get existence
and the stated error. The estimates are uniform on compact real
parameter sets. Joint convexity in coefficients of the exponent
passes to the limit.

For the tempered assertion fix \(k\ge4\) and take a finite conditional
law with deterministic exterior spins. Put \(M_i=\|r_i\|_k\) inside
and \(M_i=r_i\) outside. At an individual site \eqref{eq:4.10}, divided by
\(M_i^{k-4}\), gives
\begin{equation}\label{eq:4.13}
 M_i\le C_k\bigl(1+|H_i|^{1/3}
                     +\max_{j\sim i}M_j^{1/3}\bigr),
\end{equation}
where \(H_i\) is the prescribed field. For bounded fields this implies
\(1+M_i\le A_k(\max_{j\sim i}(1+M_j))^{1/3}\), with \(A_k\ge1\).
The maximum over the box and its exterior neighbor layer is thus
bounded by \(\max(A_k^{3/2},1+B)\), with \(B\) the maximum exterior
length in that layer. Iterating from a site at graph distance \(\ell\)
from the exterior gives
\begin{equation}\label{eq:4.14}
 1+M_i\le A_k^{3/2}\max(A_k^{3/2},1+B)^{3^{-\ell}} .
\end{equation}
Use growing cubes centered at \(i\). For every tempered exterior the
last factor tends to one. Apply the DLR equation to \(r_i^k\wedge K\)
and use reverse Fatou for these bounded conditional expectations before
sending \(K\) to infinity. The resulting bound \(A_k^{3k/2}\) is
independent of the state and site. No moment of the random growth
constant has been used.
\end{proof}

Finite-range conditional expectations of bounded continuous local
functions are continuous in the exterior spins. This follows by
domination on compact sets of the finitely many exterior arguments.
Thus local limits with convergent parameters satisfy the limiting
DLR equations whenever the observation region recedes from the boundary.
Uniform moment bounds give tightness by a countable product of compact
sets, and permit passage of local polynomial moments. Uniform fixed-order
bounds of sufficiently high order also imply tempered support by summing
the probabilities of \(r_x>1+|x|\) outside large balls.

\subsection{Radial FKG association and positive-field polymer convergence}\label{app:A.2}

Split the spin into two orthogonal groups, each of dimension at most two,
with the field in the first group. Write
\begin{equation}\label{eq:4.15}
 \begin{gathered}
 S_i=(Z_i,Y_i)=(\sqrt{u_i}\,\xi_i,\sqrt{v_i}\,\eta_i),\qquad
 \dim Z_i=r,\quad \dim Y_i=q,\quad r+q=N,\\
 P_{ij}=Z_i\cdot Z_j,\qquad T_{ij}^Y=Y_i\cdot Y_j,\qquad
 X_i=\sqrt{u_i}\,\xi_i^1 .
 \end{gathered}
\end{equation}
Our principal choice is \((r,q)=(2,1)\) for \(N=3\) and \((2,2)\)
for \(N=4\) (and \((r,q)=(1,1)\) for \(N=2\) in \Cref{cor:4.19a}).

Write \(\alpha_0\) for the single-site reference probability law
(normalized surface measure \(\sigma_N\) on \(S^{N-1}\) or the fixed
quartic law \eqref{eq:intro-quartic}). The angular law of a single group at one site is uniform on the two
signs or on the circle. Under \(\alpha_0\) these directions are
independent of each other and of the radii. For the sphere one has
\(v=1-u\) and
\begin{equation}\label{eq:4.16}
 d\lambda_0(u)=
 \frac{u^{r/2-1}(1-u)^{q/2-1}}{\mathrm B(r/2,q/2)}\,du,
 \qquad 0<u<1 .
\end{equation}
Indeed, a standard Gaussian vector divided by its length is uniform on
the sphere, and the two squared Gaussian lengths are independent gamma
variables of the same scale. Polar integration in \eqref{eq:intro-quartic} gives instead
\begin{equation}\label{eq:4.17}
 d\lambda_0(u,v)=c\,u^{r/2-1}v^{q/2-1}
      e^{-\lambda(u+v)^2-b(u+v)}\,du\,dv,\qquad u,v>0 .
\end{equation}
All endpoint powers are integrable locally. We use the order
\begin{equation}\label{eq:4.18}
 R\preceq R'\quad\Longleftrightarrow\quad
 u_i\le u'_i,\quad v_i\ge v'_i\quad\text{for all }i,
 \qquad R=(u,v).
\end{equation}

Consider also diagonal interactions. Within each two-dimensional group,
assume the two coefficients on an edge are \(A\ge B\ge0\), in a common
choice of axes. After removal of the radial factors the angular energy is
\begin{equation}\label{eq:4.19}
 A\cos\theta_i\cos\theta_j+B\sin\theta_i\sin\theta_j
 =\tfrac{A+B}{2}\cos(\theta_i-\theta_j)
  +\tfrac{A-B}{2}\cos(\theta_i+\theta_j).
\end{equation}
We allow arbitrary nonnegative coefficients of these two cosines in the
comparison argument. They may be varied separately. Scalar interactions
have nonnegative coefficients. The external fields \(h_i\ge0\) point
along the first axis of the first group. Add \(\sum_i\alpha_i u_i\)
to the exponent, with arbitrary real \(\alpha_i\).

\begin{proposition}[radial FKG]\label{prop:4.3}
The radial law satisfies the FKG
lattice condition in \eqref{eq:4.18}. Increasing the fields \(h_i\), the
coefficients \(\alpha_i\), or the nonnegative angular interaction
coefficients of the first group increases the radial law in stochastic
order. Increasing the second-group angular interaction coefficients or
the field strengths \(h_i^Y\ge0\) in \(\sum_i h_i^Y\sqrt{v_i}\,\eta_i^1\)
decreases it. For \(q=2\) use the first (cosine, \(A\)) axis of \eqref{eq:4.19}
on all edges. If the second group is isotropic, any fixed common
direction may serve as that axis. For \(q=1\) fix a common sign convention.
For fixed interactions and fixed \(h^Y\), increasing \(h,\alpha\) gives
\begin{equation}\label{eq:4.20}
 \Delta\langle P_{ij}\rangle\ge0,\qquad
 \Delta\langle T_{ij}^Y\rangle\le0,\qquad
 \Delta\langle X_i\rangle\ge0 .
\end{equation}
Here and below \(\Delta\) means the larger system minus the smaller
one in the indicated order. The conclusions include coincident sites.

\end{proposition}

\begin{proof}
\emph{Proof strategy.} Conditioning on the radial coordinates decouples the two angular groups into independent planar or Ising ferromagnets obeying Ginibre's second inequality (\eqref{eq:4.21}). Differentiating $\log Z_Z$ and $\log Z_Y$ in the order $(u,-v)$ establishes the FKG lattice condition (with the quartic coupling contributing $\partial_u\partial_{(-v)}[-\lambda(u+v)^2]=2\lambda>0$), and likelihood-ratio monotonicity yields all stochastic-order and correlation comparisons.

Conditional on the radii, the groups are independent. We give
the angular inequalities in the needed generality \cite{Gin70}. For the
circle let \(C_b(\theta)=\cos(b\cdot\theta)\) with integral \(b\).
Under a density proportional to \(\exp\{\sum K_b C_b\}\), \(K_b\ge0\),
\begin{equation}\label{eq:4.21}
 \langle C_b\rangle\ge0,\qquad
 \operatorname{Cov}(C_b,C_c)\ge0 .
\end{equation}
The first follows from nonnegative Fourier coefficients. For the second,
write twice the covariance as the expectation of a product of replica
differences. The substitution \(\theta=\phi+\psi,\ \theta'=\phi-\psi\)
pushes product Haar measure to product Haar measure by surjectivity.
The doubled exponent becomes \(2\sum K_b C_b(\phi)C_b(\psi)\).
Expanding it, each term is a nonnegative constant times the square of
\[
 \int\sin(b\cdot\phi)\sin(c\cdot\phi)
                   \prod_a C_a(\phi)^{n_a}\,d\phi .
\]
For signs the first inequality follows by expanding the exponential.
For the second use the half-sum and half-difference of two independent
signs at each site. Sums and differences of replica monomials expand
with nonnegative coefficients in these variables, retaining respectively
even and odd numbers of differences. Under the product reference law
all monomial integrals are nonnegative, since at each site their
product is zero and each is symmetric.
This proves the sign version.

Let \(Z_Z(u,h)\) and \(Z_Y(v,h^Y)\) be the conditional angular partition
functions. The radial measure is proportional to
\begin{equation}\label{eq:4.22}
 Z_Z(u,h)Z_Y(v,h^Y)\prod_i e^{\alpha_i u_i}\lambda_0(dR_i).
\end{equation}
For distinct sites \(i,j\), writing \(H_Z\) for the first angular
exponent, one has in the interior
\begin{equation}\label{eq:4.23}
 \partial_{u_i}\partial_{u_j}\log Z_Z
 =\langle\partial_{u_i}\partial_{u_j}H_Z\rangle
  +\operatorname{Cov}(\partial_{u_i}H_Z,\partial_{u_j}H_Z)\ge0 .
\end{equation}
All the angular coefficients after differentiation here are nonnegative.
The same holds for \(Z_Y(v,h^Y)\) in the \(v\) variables, since reversing both orders cancels the
two signs. On the sphere this also proves the assertion after substituting
\(1-u\). For \eqref{eq:4.17} the remaining mixed derivative is
\(\partial_u\partial_{(-v)}[-\lambda(u+v)^2]=2\lambda\).
Integrating the derivative inequalities over rectangles proves the
lattice inequality \(f(R\vee R')f(R\wedge R')\ge f(R)f(R')\).
One-coordinate factors may be put in the product reference measure.

For clarity, association follows by induction on the number of coordinates.
Conditioning on the last one leaves the lattice inequality intact.
The density ratio of two such conditional laws in increasing order of
that coordinate is increasing in the other coordinates. Association
in one fewer dimension thus makes conditional means of increasing
functions increasing. Decomposing a covariance and using one-dimensional
association completes the induction. One may first work on compact
interior rectangles and then exhaust the domain by dominated convergence.

In particular
\begin{equation}\label{eq:4.24}
 A_i(u,h)=\partial_{h_i}\log Z_Z
     =\sqrt{u_i}\,\langle\xi_i^1\rangle_{u,h}\ge0
\end{equation}
is increasing in \(u,h\) by \eqref{eq:4.21}. The analogous derivative for a
first-group coupling is a radial monomial times an angular mean with
the same monotonicity. Integration of the derivatives gives an increasing
likelihood ratio, also for increases of \(\alpha_i\) through negative
values. Likewise \(\partial_{h_i^Y}\log Z_Y(v,h^Y)=\sqrt{v_i}\langle\eta_i^1\rangle_{v,h^Y}\)
and the analogous second-group coupling derivatives are nonnegative
and increasing in \(v\) by \eqref{eq:4.21} and its sign version. Thus increasing
these parameters gives a decreasing likelihood ratio in \eqref{eq:4.18}.
Association now proves the stochastic comparisons. We use the
ordered coupling characterization of stochastic order on products of
real intervals. Equivalently, on compact interior rectangles one can
update single coordinates successively by common uniform quantiles,
since their conditional laws are ordered. A full sweep has a density
bounded below there, hence iteration converges to the two marginals.
Tightness and closedness of the order pass the coupling to the limit.

In this coupling all conditional first-group cosine means multiplied
by nonnegative increasing radial monomials in \(u\) increase pointwise.
The corresponding second-group quantities in \(v\) decrease when only
\(h,\alpha\) increase. This proves \eqref{eq:4.20}, as well as the same comparisons
for each term of \eqref{eq:4.19} with its radial factor.
\end{proof}

\begin{lemma}[positive field on boxes]\label{lem:4.11}
Let \(\beta_n\to\beta\ge0\)
and fix \(h>0\). On nearest-neighbor boxes tending to the lattice,
take free boundary conditions or uniformly bounded exterior spins
\(b_y e_1\), \(0\le b_y\le B<\infty\). The local moments converge
to the same limits as on periodic boxes at \((\beta,h)\).
The limiting law is translation invariant, and its first moment is
\(m(\beta,h)=\partial_h p(\beta,h)\).

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Lorentz-cone zero-freeness (\Cref{thm:2.2}) and Harnack's inequality make the box expectations normal on $\operatorname{Re} h > 0$, reducing convergence to sufficiently large real fields. At large field, spherical cap concentration (or quadratic recentering for quartic spins) drives a convergent connected-graph polymer expansion whose log-partition ratios stay uniformly inside a disc around $1$, allowing analytic continuation back to all $h > 0$.

The boundary adds fields \(b'_i=\beta_n\sum_{y\sim i,\,
y\notin\Lambda_n}b_y\), nonnegative and uniformly bounded.
First we establish normality in \(h\) for all fixed local moments.
Allow additional small complex vector sources on a fixed finite set.
By \Cref{thm:2.2} (\eqref{eq:2.48}) these perturbations are allowed on a common polydisk about
each positive real \(h\), and on tubes over compact subsets of the
right half-plane with a sufficiently small source radius.
Writing \(\mathcal Z(z)\) for the partition function in the tube coordinates \(z_i=(ih_i^1,h_i^\perp)\) of \eqref{eq:2.50}, \Cref{thm:2.2} realizes \(\mathcal Z\) as a locally uniform limit of real \(K_\Lambda\)-stable polynomials, so \eqref{eq:2.80} passes to the limit and shows that for every real closed-cone direction \(v\in\overline{K_\Lambda}\) supported at one site,
\(iD_v\log\mathcal Z\) has nonnegative real part on \(\mathcal T_{K_\Lambda}\).
At the unperturbed base point \(h=1\) its modulus is bounded by \eqref{eq:4.9}.
On any disk about a base point with value \(w_0\), a function of
nonnegative real part satisfies, on the concentric disk of relative
radius \(\rho<1\),
\[
       |w-i\operatorname{Im}w_0|
           \le \frac{1+\rho}{1-\rho}\operatorname{Re}w_0 .
\]
This follows by a fractional linear map to the unit disk and Schwarz's
lemma, including the constant case. Applying the estimate along a
finite chain of disks in the field and source variables gives local
uniform bounds. The directions \((1,0),(1,\pm e_a)\) span all
directions at the site. Cauchy estimates in the local sources thus
bound every local derivative of \(\log Z\) of positive order,
and the moment-cumulant identities bound the local moments.
They are holomorphic functions of the uniform field in the half-plane.

We next identify all subsequential limits for sufficiently large
real field \(H\). We include the convergence argument to ensure
uniformity in the boundary and the varying \(\beta_n\).
On the sphere set \(S_i=e_1+T_i\). Up to constants the reference
product law is tilted at site \(i\) by
\((H+b'_i+\beta_n\deg(i))X_i\), where the degree counts internal
neighbors. The residual edge exponents are
\(\beta_n T_i\cdot T_j\).
Under the product law, \(|T_i|\le2\) and each positive moment of
\(|T_i|\) tends to zero uniformly as \(H\to\infty\), by comparing
the mass outside a cap with that in a smaller cap.
On every fixed interior set the site laws converge as \(n\to\infty\)
to those with tilt \(H+2d\beta\).

For the quartic law choose a positive center \(m_i\) solving
\begin{equation}\label{eq:4.76}
 4\lambda m_i^3+2b m_i
           =H+b'_i+\beta_n\sum_{j\sim i,\ j\in\Lambda_n}m_j .
\end{equation}
For all large \(H\), inversion on the large positive branch maps
the cube \([cH^{1/3},CH^{1/3}]^{\Lambda_n}\) into itself, by choosing
\(4\lambda c^3<1<4\lambda C^3\). The derivative row sums are at
most \(2d\sup_n\beta_n/(12\lambda c^2H^{2/3}+2b)<1\).
Iteration gives the unique center in this cube. Starting with a
constant, each fixed number of iterations converges locally as
\(n\to\infty\) to the corresponding constant iteration on the lattice.
Uniform contraction identifies the interior limit with the constant
solution at \(\beta,H\).

Set \(S_i=m_i e_1+m_i^{-1}\zeta_i\). All linear terms cancel by
\eqref{eq:4.76}, and the remaining product densities are proportional to
\(e^{-U_{m_i}(\zeta_i)}\), with
\begin{equation}\label{eq:4.77}
 U_m(\zeta)=\left(2\lambda+\frac{b}{m^2}\right)|\zeta|^2
          +\lambda\left(2\zeta^1+\frac{|\zeta|^2}{m^2}\right)^2
          \ge\lambda|\zeta|^2 .
\end{equation}
Their normalizations are bounded below by integrating on the unit
ball. The residual edge exponents are
\(\beta_n\zeta_i\cdot\zeta_j/(m_im_j)\).
The same formulas hold on the tori with no boundary fields.

Here are details of the expansion common to both product laws.
Write \(V_e\) for the residual edge exponent and multiply it by a
complex number \(w\), \(|w|\le2\). Expand the product over edges of
\(1+f_e\), where \(f_e=e^{wV_e}-1\).
For each nonempty connected edge set \(A\) define its weight
\(z(A)=\mathbb E_\mathrm{prod}\prod_{e\in A} f_e\), and write \(V(A)\)
for its incident vertices. Uniformly on the disk,
\begin{equation}\label{eq:4.78}
                   |z(A)|\le\epsilon_H^{|A|},\qquad
                         \epsilon_H\longrightarrow0 .
\end{equation}
On the sphere \(|f_{ij}|\le C|T_i||T_j|\), and independence gives
one small first moment at every incident site, since the degrees
are at most \(2d\) and \(|V(A)|\ge |A|/d\).
For the quartic law use
\[
 |f_{ij}|\le CH^{-2/3}|\zeta_i||\zeta_j|
        e^{CH^{-2/3}(|\zeta_i|^2+|\zeta_j|^2)} .
\]
Summation of the quadratic exponents at each site costs at most
\(\lambda|\zeta_i|^2/2\) for large \(H\). The moments up to degree
\(2d\) against the remaining Gaussian are uniformly bounded, proving
\eqref{eq:4.78}. These estimates persist if we tilt a fixed finite set of
product laws by small complex linear sources in \(T\) or \(\zeta\)
and normalize them. Indeed the normalizers stay within \(1/2\)
of one by the exponential moment bounds, and the same absolute
integrals apply. We take the source radii fixed and small.

For a vertex set \(D\), let \(\Xi_D\) be the sum over collections
of connected edge sets in \(D\) with disjoint vertex supports of
the products of their weights, including the empty product.
Independence identifies this with the normalized interaction integral.
Splitting according to the set containing \(x\) gives
\begin{equation}\label{eq:4.79}
 \frac{\Xi_D}{\Xi_{D\setminus\{x\}}}
 =1+\sum_{\substack{A\subset E(D)\ \mathrm{connected}\\ x\in V(A)}}
 z(A)\frac{\Xi_{D\setminus V(A)}}{\Xi_{D\setminus\{x\}}}.
\end{equation}
There are at most \((2d)^{2j}\) connected sets of \(j\) edges
through \(x\), by traversing each edge twice. Induct on \(|D|\)
to bound the left ratio within \(1/2\) of one. Indeed, deleting
vertices one by one bounds the last quotient by \(2^{|V(A)|-1}\).
Since \(|V(A)|-1\le |A|\), the series is bounded by
\(\sum_{j\ge1}(2(2d)^2\epsilon_H)^j\le1/2\) for large \(H\).
This proves nonvanishing and fixes all logarithms by continuity
from \(w=0\).

For a finite source support \(K\), the logarithm of the ratio of
the tilted and untilted interaction integrals is bounded by
\(C|K|\) by deleting \(K\) in both, since the remaining integrals
agree. The product normalizations have the same bound in logarithm.
Its Taylor coefficient of order \(j\) in \(w\) depends only on
edges within distance \(j\) of \(K\). To see this, introduce a
separate variable per edge and differentiate the logarithm at zero.
A mixed coefficient vanishes if its support disconnects, by factorization
when all other edge variables are set to zero. Coefficients disjoint
from \(K\) cancel. The local convergence of the product laws and
edge parameters thus gives convergence of each coefficient, including
its source derivatives. The bounds on \(|w|\le2\) give a summable
geometric majorant at \(w=1\) by Cauchy's formula. Differentiating
in the sources proves common limits of all local moments for large
\(H\), after undoing the changes of variables.

Normality and the identity theorem now identify all limits for every
positive \(h\). The uniform exponential moments determine the local
laws. Periodicity gives translation invariance. Finally the normalized
log partition functions on tori form a normal family in the half-plane
by \Cref{thm:2.2} (\eqref{eq:2.48}), the real pressure bounds and the positive-real-part estimate
applied after subtraction from a local upper bound. They converge on
the real interval by \eqref{eq:4.12}, hence their derivatives there converge
to \(\partial_h p\). This identifies the first moment.
\end{proof}

\subsection{Conditional angular laws and radial uniqueness}\label{app:A.3}

From now on take unit nearest-neighbor interactions at \(\beta_c\)
and zero field. We first establish the two thermodynamic identities
valid for every \(\sigma\in\mathcal G_{\beta_c}^{\mathrm{ti}}\),
\begin{equation}\label{eq:4.83}
 \sigma(S_0)=0,\qquad
 \sum_{j=1}^d\sigma(S_0\cdot S_{e_j})=P'(\beta_c).
\end{equation}
For a cube \(Q\), write \(Z_Q^\eta\) for the conditional partition
function at fixed exterior configuration \(\eta\).
Uniformly on compact parameter sets,
\begin{equation}\label{eq:4.84}
 |\log Z_Q^\eta-\log Z_Q^{\mathrm f}|
 \le C|\partial Q|+C\sum_{y\in\partial_\mathrm{ext}Q}|\eta_y|^2 .
\end{equation}
Here \(\partial Q\) and \(\partial_\mathrm{ext}Q\) are respectively
the inner and outer neighbor layers. Bound a crossing interaction
above and below by \(\pm C(|S_x|^2+|\eta_y|^2)\) and interpolate
the added quadratic coefficients in the inner layer using \Cref{lem:4.2}.
Taking expectation in \(\sigma\) makes the error of surface order.
For each exterior configuration Jensen bounds a log partition
function increment below by the conditional expectation at the
initial parameter of the exponent increment. Integrate this inequality
in \(\sigma\) and use the DLR equation. Division by \(|Q|\) and
\eqref{eq:4.84} give, for a unit vector \(v\) and small real \(s\),
\[
 \begin{aligned}
 p(\beta_c,s)-p(\beta_c,0)&\ge s\,v\cdot\sigma(S_0),\\
 P(\beta_c+s)-P(\beta_c)&\ge
                     s\sum_{j=1}^d\sigma(S_0\cdot S_{e_j}).
 \end{aligned}
\]
The first pressure is independent of the field direction by rotation
invariance of the finite free law. The two signs of \(s\) give \eqref{eq:4.83}.

We next prove the angular comparison and equality criterion required
in a fixed radial environment. Its couplings can be arbitrarily
inhomogeneous.

\begin{lemma}[angular equality]\label{lem:4.13}
Consider a zero-field Ising or
circle model on the nearest-neighbor lattice with finite strictly
positive, possibly site-dependent edge couplings. Free and aligned
limits \(\kappa^{\mathrm f},\kappa^+\) exist. Every Gibbs measure
\(\tau\) satisfies
\begin{equation}\label{eq:4.85}
                 \tau(C_e)\le\kappa^+(C_e)
\end{equation}
on each edge, where \(C_e\) is the angular dot product.
If the aligned first moment vanishes at every site and equality
holds on every edge in \eqref{eq:4.85}, then \(\tau=\kappa^+\).

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Ginibre's inequalities give existence of the free and aligned limits and the doubled-replica positive-semidefinite matrix bound \eqref{eq:4.86}, yielding $|m_p| \le f_p$ for every charge $p$. Vanishing first moments and the embedded Ising ghost-site random-cluster coupling force full rotation invariance of $\kappa^+$, making every neutral character strictly positive so that edge equality $m_b = f_b$ propagates via \eqref{eq:4.88} to every character.

Free angular character means increase on enlarging the
region, by adding the missing couplings. Aligned means decrease,
since pinning the extra sites to the common direction by fields
tending to infinity can only increase the means. These assertions
follow from \eqref{eq:4.21} for cosines and its sign version. Reflection
annuls the sine means. Characters determine the law on every finite
set, proving existence independently of exhaustion. The limits are
Gibbs measures. For signs, arbitrary boundary magnetizations are
bounded between the minus and plus values by the monotone single-site
conditional probabilities. Under the ordered coupling the two
extremal measures agree if their one-site means agree. For \eqref{eq:4.85}
with signs one can use two replicas, one with aligned and one with
arbitrary boundary. In half-sum and half-difference variables the
internal exponent has nonnegative coefficients, and the external
coefficients are \(h_i^+\pm h_i\ge0\), where \(h_i^+\) is the sum
of boundary couplings at \(i\). Expanding the difference of edge
monomials as in \Cref{prop:4.3} gives a nonnegative integral.

For the circle write \(\chi_p=e^{ip\cdot\theta}\) for finitely
supported integral charges, \(f_p=\kappa^+(\chi_p)\), and
\(m_p=\tau(\chi_p)\). For every finite collection of charges of the
same coordinatewise parity,
\begin{equation}\label{eq:4.86}
              \left[f_{(p+q)/2}\,m_{(p-q)/2}\right]_{p,q}
                         \succeq0 .
\end{equation}
First work in a finite region with an aligned and an arbitrary
boundary having the same edge strengths. Write the two angles as
\(s-t,s+t\) at each vertex, using product Haar measure in \(s,t\).
The matrix insertion becomes \(e^{ip\cdot s-iq\cdot t}\).
An internal pair of exponents becomes
\(2K_e\cos(s_x-s_y)\cos(t_x-t_y)\).
For an exterior direction of angle \(\varphi\) the paired term is
\(2K_e\cos(s_x-\varphi/2)\cos(t_x-\varphi/2)\).
Expansion gives a nonnegative sum of Gram matrices, since the factors
in the two variables are identical real functions. Normalization
preserves positivity. This proves the finite-volume assertion even
for separate boundary terms at the same site. Integrate the arbitrary
boundary against \(\tau\) and exhaust the lattice to obtain \eqref{eq:4.86}.
The indices \(p,-p\) give \(|m_p|\le f_p\), hence \eqref{eq:4.85}.
The finite-volume modulus bound also holds with smaller boundary
strengths on the arbitrary side, by first matching their strengths
and then increasing the aligned ones by \eqref{eq:4.21}.

We show directly that vanishing first moments imply that \(\kappa^+\)
is rotation invariant. In a finite aligned system choose a unit
normal \(n\) making a positive scalar product with the boundary
direction. Condition on the projections on \(n^\perp\). The signs
of the projections on \(n\) are Ising signs in nonnegative fields.
Represent these nonnegative fields as edges to a ghost site with fixed positive sign and apply the Edwards--Sokal random-cluster coupling of \Cref{lem:3.7}. Denote connection to the ghost site
by \(x\leftrightarrow g\). Then
\begin{equation}\label{eq:4.87}
 \langle n\cdot\xi_x\rangle
           =\mathbb E[|n\cdot\xi_x|\mathbf{1}_{\{x\leftrightarrow g\}}].
\end{equation}
For a fixed finite support \(D\), flip the free cluster signs.
This preserves their conditional law and reflects all spins on \(D\)
across \(n^\perp\) unless a site of \(D\) is connected to \(g\).
The probability of an exception is at most
\[
 \sum_{x\in D}\left\{\Pr(|n\cdot\xi_x|\le\epsilon)
                    +\epsilon^{-1}\langle n\cdot\xi_x\rangle\right\}.
\]
For each fixed site the one-site angular density is bounded by
\(\exp(2\sum_{y\sim x}K_{xy})\) relative to Haar measure.
The second term vanishes in the limit by the first moment assumption.
Then send \(\epsilon\) to zero. Thus the limit is invariant under
every such reflection and, by continuity, all reflections. In particular
\(f_p=0\) for \(\sum_x p_x\ne0\), and so \(m_p=0\) there too.

For neutral \(p\), \(f_p>0\). Indeed route the charges along a finite
connected collection of edges. The Fourier expansion of each edge
factor has strictly positive coefficients of every integral order
by expansion of the two exponentials in \(e^{\pm i\theta}\).
This gives a positive term in a free finite-volume numerator.
Monotonicity and the aligned upper bound preserve strict positivity.

For an oriented edge charge \(b=\delta_x-\delta_y\), equality in
\eqref{eq:4.85} and \(|m_b|\le f_b\) imply \(m_b=f_b\).
In \eqref{eq:4.86} the rows indexed by \(b,-b\) coincide, since their difference
has zero quadratic form. Inserting the column \(-b-2q\) gives
\begin{equation}\label{eq:4.88}
                    f_q m_{b+q}=f_{b+q}m_q .
\end{equation}
Starting with \(m_0=f_0=1\), this propagates equality along any sum
of oriented edge charges. Every neutral charge is such a sum, and
each intermediate \(f_q\) is positive. Thus every character agrees.
\end{proof}

\begin{proposition}[angular replacement]\label{prop:4.14}
Let \(\rho\) be the
radial marginal of \(\sigma\in\mathcal G_{\beta_c}^{\mathrm{ti}}\).
For \(\rho\)-almost every \(R\) the two aligned angular laws have
zero first moments everywhere, and
\begin{equation}\label{eq:4.89}
 \sigma(d\xi,d\eta\mid R)=\kappa_R^+
      :=\kappa_R^{Z,+}\otimes\kappa_R^{Y,+}
       =\kappa_R^{Z,\mathrm f}\otimes\kappa_R^{Y,\mathrm f}
       =:\kappa_R^{\mathrm f}.
\end{equation}
The couplings of the groups on \(xy\) are respectively
\(\beta_c\sqrt{u_xu_y}\) and \(\beta_c\sqrt{v_xv_y}\).

\end{proposition}

\begin{proof}
All radii are strictly positive almost surely by the one-site
DLR density. At radius zero one may choose an arbitrary angle to define
a Borel parametrization. Conditioning the finite-region DLR equations
further on the interior radii gives the joint angular Gibbs equations
for almost every \(R\). A countable determining class and countably
many regions suffice. The same reasoning allows conditioning either
group on the entire other group. The kernels in \eqref{eq:4.89} are measurable,
since their character means are limits of finite-region Borel functions.
Exhaustion independence gives translation covariance of the kernels.

Both \(\sigma^\#=\rho(dR)\kappa_R^\#\), \(\#=+,\mathrm f\), are
translation invariant. We prove that they are Gibbs measures for
the original spins. For a cube \(Q\) set
\[
 B_Q(R)=\beta_c\sum_{x\in Q,\,y\notin Q,\,x\sim y}
                     (\sqrt{u_xu_y}+\sqrt{v_xv_y}).
\]
For fixed \(R\), the density of any angular Gibbs marginal on \(Q\)
relative to its free angular law lies between \(e^{-2B_Q(R)}\) and
\(e^{2B_Q(R)}\) by bounding the crossing exponent and its normalizer.
Use relative entropy first on the whole radial configuration together
with the angles in \(Q\), then project to \(S_Q\). The chain rule and
contraction under projection give
\begin{equation}\label{eq:4.90}
 H(\sigma^\#_Q\mid\sigma_Q)\le4\int B_Q(R)\,\rho(dR)
                                  \le C|\partial Q|.
\end{equation}
Indeed the sum of the two square roots is bounded by \(|S_x||S_y|\)
and \Cref{lem:4.2} applies.

We give the local consequence of this estimate. Fix
\(\Delta\subset D\) finite with \(D\) containing every neighbor of
\(\Delta\). Place \(k_Q\ge c_D|Q|\) disjoint, separated translates
of \(D\) in a large \(Q\), and let \(I\) be the union of their
translates of \(\Delta\). Conditional on \(S_{Q\setminus I}\) the
law of \(\sigma\) on \(I\) is the product of the corresponding
specification kernels \(\gamma_{\Delta_j}\), by locality and DLR.
For \(\nu=\sigma^\#\) the entropy chain rule gives
\begin{equation}\label{eq:4.91}
 \begin{aligned}
 H(\nu_Q\mid\sigma_Q)
 &\ge\sum_j\mathbb E_\nu H\bigl(
    \nu(dS_{\Delta_j}\mid S_{Q\setminus I})\mid\gamma_{\Delta_j}\bigr)\\
 &\ge k_Q\,\mathbb E_\nu H\bigl(
    \nu(dS_\Delta\mid S_{D\setminus\Delta})\mid\gamma_\Delta\bigr).
 \end{aligned}
\end{equation}
The first line drops the nonnegative entropy of the complement and
the mutual information of the blocks relative to their own marginals.
The second uses convexity after conditioning on the smaller exterior,
which still determines the kernel, and translation invariance.
Equations \eqref{eq:4.90}--\eqref{eq:4.91} force the last expected entropy to vanish.
Increase \(D\) to the lattice and use martingale convergence to obtain
all DLR equations. Tempered support is inherited from the radii.

Apply \eqref{eq:4.83} to \(\sigma^+\). In each group the aligned first moment
is nonnegative, and its integral times the corresponding positive
radius vanishes. Thus both aligned first moments vanish at every site
on a common full-measure set. By \eqref{eq:4.85} the difference between the
energy of \(\sigma^+\) and that of \(\sigma\) in each direction is
a sum of two nonnegative integrals, one being
\begin{equation}\label{eq:4.92}
 \int\sqrt{u_xu_y}\,
 \bigl[\kappa_R^{Z,+}(C_{xy})-\sigma(C_{xy}^Z\mid R)\bigr]\,\rho(dR).
\end{equation}
Their sum over positive directions is zero by \eqref{eq:4.83}. Thus all
brackets vanish almost surely, on all edges by stationarity.
The argument applies equally to \(\sigma^{\mathrm f}\).
\Cref{lem:4.13} identifies each group marginal.

To identify the joint law, condition the first group also on the
second. Its conditional edge expectations still satisfy \eqref{eq:4.85},
and averaging gives equality on each edge. Hence equality holds
on all edges for almost every further conditioning. \Cref{lem:4.13}
makes this conditional law \(\kappa_R^{Z,+}\) independently of the
second group. This proves \eqref{eq:4.89}.
\end{proof}

The final argument has a useful local form. On any radial law supported
on the good environments of \eqref{eq:4.89}, a joint angular Gibbs law attaining
both aligned bounds on every edge is the product in \eqref{eq:4.89}.
This implication requires no translation invariance.

Take any zero-field periodic subsequential limit \(\pi\) at
\(\beta_c\). It is a translation-invariant and \(O(N)\)-invariant
Gibbs measure by \Cref{lem:4.2}. Denote its radial marginal by \(\rho_\pi\).
For \(D\) a box write \(W_D^Z(b)\) for the finite system with exterior
spins of length \(b\) along the first axis of \(Z\) and \(W_D^Y(b)\)
for the corresponding system along a fixed axis of \(Y\). We use
\(\rho_{D,Z(b)},\rho_{D,Y(b)},\rho_{D,\mathrm f}\) for their radial
laws and the free radial law, respectively. Zero boundary length
is an abbreviation for omitted crossing interactions.

\begin{lemma}[radial bounds]\label{lem:4.15}
For fixed \(0\le b<\infty\), all three
radial laws converge locally to \(\rho_\pi\) as boxes increase.
Furthermore, let \(\sigma\) be a Gibbs measure with angular conditional
law \(\kappa_R^+\), and radial law \(\rho\). Whenever the exterior
neighbor lengths of \(D\) are at most \(b\), one has almost surely
\begin{equation}\label{eq:4.93}
       \rho_{D,Y(b)}\preceq\rho(dR_D\mid R_{D^c})
                             \preceq\rho_{D,Z(b)} .
\end{equation}
If \(\sigma\) has uniformly bounded moments of every fixed order,
then \(\rho=\rho_\pi\).

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Radial FKG monotonicity (\Cref{prop:4.3}) sandwiches the conditional radial law on any finite box between aligned-$X$, free, and aligned-$Y$ boundaries whose mean energies are squeezed together by \Cref{prop:4.10} and $m_+(\beta_c) = 0$. Reweighting by the local interaction and averaging over central translates with a growing exterior truncation $b_L = L^{1/4}$ forces every zero-field Gibbs state with uniformly bounded moments and angular law $\kappa_R^+$ to share the unique periodic radial marginal $\rho_\pi$.

For fixed \(h>0\), take the periodic subsequence defining
\(\pi\) and couple its radial law with that at uniform field \(h\)
in the \(Z\) direction. By \Cref{lem:4.11}, closedness of the order and
\eqref{eq:4.74} the limiting field law \(\rho_h^Z\) dominates \(\rho_\pi\),
and the expected absolute differences in a monotone coupling satisfy
\begin{equation}\label{eq:4.94}
 \mathbb E|u_x^h-u_x^0|\le m(\beta_c,h)^2,\qquad
 \mathbb E|v_x^h-v_x^0|\le(q/r)m(\beta_c,h)^2 .
\end{equation}
For a field along \(Y\), rotate the spin axes and use \eqref{eq:4.75}.
Equivalently sum the component estimates in \eqref{eq:4.75} over the two
groups. The order reverses and both differences are \(O(m(\beta_c,h)^2)\).
Thus the two radial limits approach \(\rho_\pi\) as \(h\downarrow0\)
on every fixed finite set. Here the periodic zero-field law is rotation
invariant, and \(m(\beta_c,h)\to0\) by \Cref{thm:3.2}.

Add uniform fields along the respective boundary axes, indicated
by the final argument below. \Cref{prop:4.3} gives
\begin{equation}\label{eq:4.95}
 \rho_{D,Y(b),hY}\preceq\rho_{D,Y(b)}
 \preceq\rho_{D,\mathrm f}\preceq\rho_{D,Z(b)}
 \preceq\rho_{D,Z(b),hZ}.
\end{equation}
Use \Cref{lem:4.11} at the two ends for fixed \(b,h\), then let
\(h\downarrow0\). Increasing bounded continuous local functions
determine radial laws, for instance by approximation of upper
orthants in the coordinates \((u,-v)\). This proves the first
assertion. It also applies to aligned boundaries with lengths
varying in \([0,b]\) by the same order. At a fixed site in the
aligned \(Z\) system the magnetization is nonnegative and bounded
above by that with the uniform field added. It therefore tends
to zero.

\paragraph{Conditioning on the exterior radii.} Write
\(H_D=\beta_c\sum_{\{x,y\}:\{x,y\}\cap D\ne\varnothing,\ x\sim y}
 S_x\cdot S_y\). Given \(R_{D^c}\), multiply the law by
\(e^{-H_D}\) and normalize. This operation is legitimate even for
the quartic law, since
\begin{equation}\label{eq:4.96}
 \mathbb E_\sigma(e^{-H_D}\mid S_{D^c})=1/Z_D(S_{D^c})\le1 .
\end{equation}
Indeed \(Z_D\ge1\) by Jensen under the centered product probability
\(\alpha_0^{\otimes D}\). The conditional expectation given exterior
radii is strictly positive as well. After the change the spins inside
\(D\) are independent of the exterior and have their bare product law,
by the DLR equation.

At fixed full \(R\), the same change deletes finitely many angular
interactions from \(\kappa_R^+\). For that fixed environment the
factor is bounded above and below by positive constants and is local.
One can therefore delete the edges in finite aligned systems before
taking their limit. The interior angles become independent and uniform,
and the exterior law is the product of the aligned angular laws on
the deleted graph, depending only on \(R_{D^c}\).
Restoring the interactions now gives the exact conditional density
\begin{equation}\label{eq:4.97}
 \rho(dR_D\mid R_{D^c})=
   \frac1{\mathcal N}\prod_{x\in D}\lambda_0(dR_x)\,
              \mathcal Z_Z(u_D;u_{D^c})\mathcal Z_Y(v_D;v_{D^c}) .
\end{equation}
Each factor is the integral of the exponential of the restored
group interactions against uniform interior angles and the just
described exterior angular law. The normalizer is finite by quartic
confinement for the finitely many fixed exterior lengths, or by
compactness on the sphere.

For fixed positive radii the derivative of the first log factor is
\begin{equation}\label{eq:4.98}
 \partial_{u_x}\log\mathcal Z_Z=
       \frac{\beta_c}{2\sqrt{u_x}}\sum_{y\sim x}
                  \sqrt{u_y}\,\langle C^Z_{xy}\rangle_\mathrm{restored}.
\end{equation}
In a finite exterior approximation pin its angles along the aligned
axis by increasing the corresponding fields to infinity. Each
angular mean in \eqref{eq:4.98} increases by \eqref{eq:4.21}. Increase the crossing
lengths to \(b\), which increases the nonnegative coefficients
and means further. In the second group, deleting the crossing edges
leaves the free law inside and can only decrease the internal angular
means. The deleted derivative terms were nonnegative. These comparisons
pass to the infinite exterior by local bounded reweighting at fixed
radii. Writing \(Z_{D,Z(b)}^\mathrm{ang}\) and
\(Z_{D,Y(\mathrm f)}^\mathrm{ang}\) for the respective angular factors
of \(W_D^Z(b)\), we obtain
\begin{equation}\label{eq:4.99}
 \partial_{u_x}\log\mathcal Z_Z
     \le\partial_{u_x}\log Z_{D,Z(b)}^\mathrm{ang},\qquad
 \partial_{v_x}\log\mathcal Z_Y
     \ge\partial_{v_x}\log Z_{D,Y(\mathrm f)}^\mathrm{ang}.
\end{equation}
Thus the ratio of \eqref{eq:4.97} to the upper reference density is decreasing
in the order \eqref{eq:4.18}, including after substitution \(v=1-u\).
Association of the reference law bounds the expectation of any
increasing bounded function from above by its reference expectation.
For an unbounded ratio apply this first with its truncations and pass
to the limit. Exchanging the groups proves the other inequality
in \eqref{eq:4.93}.

\paragraph{Random exterior lengths.} For the sphere take \(b=1\) in \eqref{eq:4.93}
and exhaust by boxes. For the quartic law the following averaging
argument keeps all uses of \Cref{lem:4.11} within a fixed boundary bound.
We give the details since a fixed cap need not control an entire
random exterior layer.

Let \(D\) be a side \(L\) cube and put \(b_L=L^{1/4}\).
In either of \(W_D^Z(b_L),W_D^Y(b_L)\) write \(m_x^D\) for the
magnetization along its own axis at zero added bulk field. It is
nonnegative by \Cref{prop:4.3}. For a real uniform field \(s\) in
that direction, \eqref{eq:4.84} bounds the pressure difference from the free
box by \(C(1+b_L^2)/L=o(1)\), uniformly on bounded \(s\)-intervals.
The secant from zero to any \(s>0\) thus gives
\begin{equation}\label{eq:4.100}
 \limsup_{L\to\infty}|D|^{-1}\sum_{x\in D}m_x^D
 \le\frac{p(\beta_c,s)-p(\beta_c,0)}s .
\end{equation}
Let \(s\downarrow0\). Only the real pressure estimate was used for
these varying lengths.

Compare each of these radial laws with \(\rho_{D,\mathrm f}\).
The exterior spins give a nonnegative field profile on the finite
free graph. In the ordered coupling, \eqref{eq:4.74}--\eqref{eq:4.75} bound the
expected absolute difference in each radial coordinate at \(x\)
by \(C(m_x^D)^2\), also for the reversed grouping.
Let \(F\) be a bounded increasing Lipschitz function of the radii
on a fixed finite set \(K\) containing the origin. Average the
translated tests \(F\circ\tau_i\) over \(i\) such that \(i+K\)
is in the central half of \(D\). There are at least \(c_d|D|\)
such translates for large \(L\). For each translate the difference
of expectations is at most
\begin{equation}\label{eq:4.101}
 \min\left(2\|F\|_\infty,\ C_F\sum_{x\in i+K}(m_x^D)^2\right)
               \le C_F'\sum_{x\in i+K}m_x^D .
\end{equation}
The last inequality separates the cases in which some \(m_x^D\)
exceeds one or all are at most one. By \eqref{eq:4.100} its average tends
to zero. The free expectations converge uniformly over these
translates to \(\rho_\pi(F)\), since any choice of translates
gives boxes \(D-i\) tending to the lattice in the first assertion.

Apply \eqref{eq:4.93} to the original test \(F\) in each box \(D-i\).
Uniformly in \(i\), the probability of exceeding the cap on the
exterior layer is at most \(C_k L^{d-1-k/4}=o(1)\) for \(k>4d\).
The error there is bounded by twice the norm of \(F\) times that
probability. Average the resulting upper and lower bounds over
the indicated \(i\). The quantity between them is the same
\(\rho(F)\) for every box, even for a nonstationary law.
Both bounds tend to \(\rho_\pi(F)\) by \eqref{eq:4.101}. This proves the
last assertion since these tests determine the radial law.
\end{proof}

\subsection{Sharpness of temperedness for quartic $\phi^4_d$ spins}\label{app:A.4}

\begin{example}[a non-tempered quartic state]\label{ex:4.19}
The growth condition
has content even at \(\beta_c\). Fix any \(\beta>0\) and a large
number \(M\). Define an even profile \(m_k\) on the integers by
\begin{equation}\label{eq:4.109}
 \begin{aligned}
 m_0&=M,\qquad m_1=\frac{4\lambda M^3+2b M}{2\beta}-(d-1)M,\\
 m_{k+1}&=\frac{4\lambda}{\beta}m_k^3+
              (2b/\beta-2d+2)m_k-m_{k-1},\qquad k\ge1 .
 \end{aligned}
\end{equation}
For sufficiently large \(M\), induction using \(m_{k-1}\le m_k\)
gives \(m_{k+1}\ge c m_k^3>m_k\) for \(k\ge0\), with \(c>0\).
Write \(m_x=m_{x_1}\) on the lattice. With
\(V(s)=\lambda|s|^4+b|s|^2\) the recurrence says
\(\nabla V(m_x e_1)=\beta\sum_{y\sim x}m_y e_1\).
Fix exterior spins \(m_x e_1\) and write \(S_x=m_xe_1+T_x\)
in a finite box, setting \(T=0\) outside. Integration by parts gives
\[
 \mathbb E[T_x\cdot(\nabla V(S_x)-\nabla V(m_xe_1))]
            =N+\beta\sum_{y\sim x}\mathbb E[T_x\cdot T_y].
\]
For vectors \(u,v\),
\[
 (|u|^2u-|v|^2v)\cdot(u-v)
 =\tfrac12(|u|^2+|v|^2)|u-v|^2+
                  \tfrac12(|u|^2-|v|^2)^2 .
\]
At a site maximizing the second moment this yields the volume-independent
bound
\begin{equation}\label{eq:4.110}
 \sup_x\mathbb E|T_x|^2\le
 C_M^2:=\frac{N}{2\lambda M^2+2b-2d\beta}.
\end{equation}
Local tightness gives a limiting zero-field DLR law \(\sigma\).
By lower semicontinuity it retains \eqref{eq:4.110}. Thus
\[
 \sigma(X_x)\ge m_x-C_M,\qquad
 \sigma(S_0\cdot S_x)\ge Mm_x-C_M(M+m_x)-C_M^2 .
\]
The latter diverges as \(|x_1|\to\infty\).
Moreover the probabilities of \(|T_{ke_1}|>m_k/2\) are summable,
so almost surely the configuration exceeds every polynomial growth
bound along this ray. This nonstationary solution shows why uniform DLR moment bounds and exclusion of unbounded non-translation-invariant critical DLR solutions in \Cref{thm:B}(iii) require the tempered class.
\end{example}

\section{All-Spin Quantum Technical Estimates and Spin-$1/2$ Critical KMS Uniqueness}\label{app:B}

\subsection{All-spin pulse analyticity, quantum infrared bound, and sparse-pulse comparison}\label{app:B.1}

\begin{lemma}\label{lem:5.2}
For any real \(g\) and any finite list of the pulses
\(P_e(z)\) at specified times,
\begin{equation}\label{eq:5.9}
 \mathcal Z(A_t(z);\mathcal Q_t(g),\mathcal P(z))\ne0
 \quad(z\in\mathbb H).
\end{equation}
Also \(Z_\Lambda(\beta,h)\ne0\) for \(\operatorname{Re}h>0\)
and \(\beta\ge0\).

\end{lemma}

\begin{proof}
\emph{Proof strategy.} Realizing each spin-$S$ site on the symmetric subspace $\operatorname{Sym}^{2S}(\mathbb{C}^2)$ lifts the Casimir compensation $-td Y_i^2$ into positive internal qubit couplings obeying \Cref{thm:2.4}. Applying Lie--Trotter splitting, open-disk leg contraction (with closed-bidisk stability for strict single-qubit field factors), and Hurwitz's theorem yields zero-freeness on $\mathbb{H}$, with strict positivity on the real positive axis in the $Y$-diagonal basis ruling out identical vanishing.

We use the quantum cone of \Cref{thm:2.4} and the ordered insertions
of \Cref{prop:2.5}.
With longitudinal axis \(X\), the bond and strict source conditions are
\begin{equation}\label{eq:5.10}
 J^X\ge\max(|J^Y|,|J^W|),\qquad
 \operatorname{Re}h^X>
 \sqrt{(\operatorname{Im}h^Y)^2+(\operatorname{Im}h^W)^2}.
\end{equation}
We detail the reduction, including the nonvanishing argument for
the particular ordered products used here.

Write \(m=2S\) and realize a site as the symmetric subspace of \(m\)
qubits. Lower-case letters denote spin one-half matrices.
Indeed the symmetric subspace has dimension \(m+1\), and successive
applications of the collective lowering operator to the fully
polarized vector give \(m+1\) nonzero vectors of distinct weights.
On this spin \(S\) space the Casimir identity reads
\begin{equation}\label{eq:5.11}
 -tdY_i^2=td(X_i^2+W_i^2)-tdS(S+1)I.
\end{equation}
Extend the right side using collective spins on the full tensor power.
The resulting operator is
\begin{equation}\label{eq:5.12}
 -tdS^2I+2td\sum_{a<b}(x_{ia}x_{ib}+w_{ia}w_{ib}).
\end{equation}
This choice makes no assertion about the Casimir on lower spin sectors.
Add \(c\sum_i L_i\) to the static exponent, where
\(L_i=\sum_{a<b}(\Pi_{ab}^{(i)}-I)\) and \(\Pi_{ab}^{(i)}\)
interchanges two qubits.
Each \(L_i\le0\) has kernel the symmetric subspace.
The swap equals \(I/2+2(x_ax_b+y_ay_b+w_aw_b)\).
Thus the internal triples are
\((2td+2c,2c,2td+2c)\) and the external ones are
\((\beta-t,\beta-t,0)\).
Every collective operator commutes with \(L_i\).
Consequently \(c\to\infty\) projects the entire ordered product onto
the required tensor product of symmetric subspaces.

The static source is strict. Moreover
\begin{equation}\label{eq:5.13}
 \operatorname{Re}r(z)=
 \frac{\operatorname{Re}z+|z|^2}{|1+z|^2}>0,\qquad
 1-|r(z)|^2=\frac{1+2\operatorname{Re}z}{|1+z|^2}>0 .
\end{equation}
The real transverse pulse and the zero sources off a pulsed edge are
on the closed cone. Add \(\epsilon\sum_iX_i\) \emph{inside} each instantaneous
exponent. At finite \(c\ge0\) and \(\epsilon>0\) all sources are strict.
In particular the bond and source hypotheses apply before either
limiting operation.

For completeness, we give the disk contraction proof of the required
special case. Take \(2x=\sigma_z,\ 2y=\sigma_x\),
\(2w=\sigma_y\). Assign a separate variable to every input and output
leg of a matrix factor. Form its polynomial by summing the entries
times the product of variables on legs carrying the second basis label.
For a one-qubit source \(T=e^D\), \(D=b x+a y\), \(a\) real,
\(\operatorname{Re}b\ge0\), the polynomial is
\((1,u)T(1,v)^{\mathsf T}\).
Since \(D^*\sigma_z+\sigma_zD=(\operatorname{Re}b)I\),
the form \(\xi^*\sigma_z\xi\) is nondecreasing along \(e^{sD}\xi\).
The first component of \(T(1,v)^{\mathsf T}\) therefore dominates
the second in modulus for \(|v|<1\).
This proves nonvanishing for \(|u|,|v|<1\).

On each interval of length \(\delta\), split the exponential by
the Lie product formula, using steps of length \(\delta/n_{\mathrm T}\) repeated
\(n_{\mathrm T}\) times and keeping the instantaneous factors in place.
Apart from positive scalar factors and the one-qubit exponentials
just considered, the steps consist of factors
\(e^{a(\sigma_z\otimes\sigma_z+\sigma_\nu\otimes\sigma_\nu)}\),
\(\nu=x,y\), and \(e^{a(\Pi-I)}\), with \(a\ge0\).
Their polynomials have the form
\begin{equation}\label{eq:5.14}
 A(1+xyuv)+B(xy+uv)+D(xu+yv)+E(xv+yu).
\end{equation}
Here \(x,y,u,v\) are leg variables.
For the first factors the coefficients are
\(e^a\cosh a,\ \pm e^a\sinh a,\ e^{-a}\cosh a,\ e^{-a}\sinh a\),
respectively. For the swap factor they are
\(1,0,(1+e^{-2a})/2,(1-e^{-2a})/2\).
In both cases \(A>|B|\) and \(A-|B|=D+E\), with \(D,E\ge0\).
Write the polynomial as \(\alpha+\eta u+\xi v+\delta uv\).
On \(|x|=|y|=1\) we have
\(\delta=xy\overline\alpha,\ \xi=xy\overline\eta\), and
\(|\eta|\le D+E\le|\alpha|\).
Thus for \(|u|<1\)
\[
 |\alpha+\eta u|^2-|\xi+\delta u|^2
 =(|\alpha|^2-|\eta|^2)(1-|u|^2)\ge0 .
\]
Throughout the closed bidisk in \(x,y\) the denominator
\(\alpha+\eta u\) stays nonzero by the same coefficient bounds.
Applying the maximum principle first in \(x\) and then in \(y\)
gives \(|(\xi+\delta u)/(\alpha+\eta u)|\le1\).
Thus \eqref{eq:5.14} is nonzero when all four moduli are less than one.

Multiply all factor polynomials with disjoint variables.
Joining two legs amounts to replacing
\(a+bu+cv+duv\) by \(a+dq\).
With other variables fixed in the open disks, the diagonal polynomial
\(a+(b+c)v+dv^2\) has no root in the disk, whence \(|d|\le|a|\)
and \(a\ne0\).
Each join therefore preserves nonvanishing for \(|q|<1\).
A separate \(q\) is used for each pair of legs. At \(q=1\) the
surviving terms sum the two matching labels with unit weight.
Joining the legs in temporal order and closing the trace gives the
desired matrix contraction at \(q=1\).
One can let all joining variables tend to one from below, then take
the product formula limit, the symmetric projection limit and finally
\(\epsilon\downarrow0\).
All these limits are locally uniform in the complex field, by finite
dimensionality and the commuting projections.
Equivalently, on a compact exhaustion choose a single diagonal
sequence of nonvanishing approximants.

Hurwitz's theorem leaves only the possibility of an identically zero
limit to exclude. At every real \(s>0\), in the \(Y\) basis the
generator in \eqref{eq:5.8} has nonnegative off-diagonal entries.
Its positive-time exponential is entrywise nonnegative with positive
diagonal, as is seen by adding a scalar to the generator.
The Gaussian pulse is strictly positive diagonal and the longitudinal
pulses dominate the identity entrywise. The trace is strictly positive.
The same reasoning with the uncompensated generator and no pulses
proves the assertion about \(Z_\Lambda\).
\end{proof}

In particular \(p(\beta,h)\) is real analytic for \(h>0\).
Indeed the branches of \(|\Lambda|^{-1}\log Z_\Lambda(\beta,h)\) real on
the positive axis have locally bounded real parts from above by
the operator norm bound, and bounded values at \(h=1\).
The Borel-Carath\'eodory inequality on overlapping disks gives local
boundedness. Montel's theorem and convergence on the positive axis
identify the unique holomorphic limit on \(\mathbb H\).
Convexity now gives convergence of the real field derivatives,
also along converging real parameters with limiting field positive.
In particular
\[
 m_+(\beta)=\lim_{h\downarrow0}\lim_{\ell\to\infty}
 \langle M_X/|\Lambda|\rangle_{\Lambda,\beta,h}
\]
since the limit of the derivatives of a convex function from the
right equals the right derivative.

\subsubsection{From a pulse to a static perturbation}\label{app:B.pulse}

All locality constants below are uniform in the volume.
By a bounded local sum we mean a sum of self-adjoint terms of uniformly
bounded norm and support size, with a bounded number of terms meeting
each site. Scalar terms may be taken as on-site terms.
We allow the parameters to vary in fixed bounded sets.
Use \(\operatorname{Herm}K=(K+K^*)/2\).

\begin{lemma}\label{lem:5.4}
Let \(A,B\) be bounded local sums, the summands of
\(B\) commuting with one another. Suppose the \(M\) pulses are
\(P_j=e^{r_j C_{e_j}}\), \(0\le r_j\le R_0\).
For real \(u\in[-1,1]\),
\begin{equation}\label{eq:5.26}
 |\mathcal Z(A;e^{uB},\mathcal P)|
 \le \operatorname{Tr}e^{A+uB}\exp(Cu^2|\Lambda|+C_{R_0}M).
\end{equation}
If \(A\) has nonnegative off-diagonal entries in the \(Y\) basis
and \(B\) is diagonal there, then for \(0<t\le1\)\begin{equation}\label{eq:5.27}
 \log\frac{\mathcal Z(A;e^{tB},\mathcal P)}
               {\mathcal Z(A+tB;\mathcal P)}
 \le Ct^{3/2}|\Lambda|+C_{R_0}\sqrt t\,M .
\end{equation}

\end{lemma}

\begin{proof}
For the left-ordered evolution in \eqref{eq:5.5}, set
\begin{equation}\label{eq:5.28}
 G(\tau)=e^{u(1-\tau)B},\qquad V(\tau)=G(\tau)^{-1}U(\tau)G(0).
\end{equation}
Then \(V(0)=I\), \(V(1)=U(1)e^{uB}\), and between jumps
\begin{equation}\label{eq:5.29}
 V'=K(\tau)V,\qquad K=G^{-1}AG+uB,\qquad
 P'_j=G(\tau_j)^{-1}P_jG(\tau_j)
\end{equation}
with \(P'_j\) the new jump multiplier.
For \(A_D\) supported in \(D\), only the sum \(B_D\) of terms meeting
\(D\) enters its conjugation. Commutativity cancels the rest exactly.
With \(a=u(1-\tau)\), the even part of the commutator series gives
\begin{equation}\label{eq:5.30}
 \begin{aligned}
 \operatorname{Herm}(e^{-aB_D}A_De^{aB_D})
   &=\cosh(a\,\operatorname{ad}_{B_D})A_D,\\
 \|\operatorname{Herm}(e^{-aB_D}A_De^{aB_D})-A_D\|
   &\le(\cosh(2|a|\|B_D\|)-1)\|A_D\|.
 \end{aligned}
\end{equation}
Thus \(\operatorname{Herm}K\le A+uB+Cu^2|\Lambda|I\).
The same cancellation gives
\(\|P'_j\|\le\exp(2|u|\|B_{\operatorname{supp}P_j}\|+2SR_0)\).
For \(B=D_Y\) there are at most \(4d\) incident bonds,
each of norm at most \(2S^2\) in \eqref{eq:5.7}.

For any matrix \(K=H+D\), \(H=H^*\), \(D^*=-D\), and
\(0<\delta\le1\), the product formula and Schatten H\"older inequality
give, with unnormalized Schatten norms,
\begin{equation}\label{eq:5.31}
 \|e^{\delta K}\|_{1/\delta}
 \le\liminf_{b\to\infty}
       \|e^{\delta H/b}e^{\delta D/b}\|_{b/\delta}^{\,b}
 =(\operatorname{Tr}e^H)^\delta .
\end{equation}
Here the second factor is unitary.
Approximate \(K(\tau)\) on the continuity intervals by step functions
on a partition containing all jump times.
Apply H\"older with exponents \(1/\delta_j\) for interval lengths
\(\delta_j\) and infinity for the jumps.
As \(\sum\delta_j=1\), eigenvalue monotonicity for Hermitian matrices
and the bound on \(\operatorname{Herm}K\) give \eqref{eq:5.26} upon refinement.
The absolute value is needed since a general ordered trace may be complex.

For the second assertion normalize \eqref{eq:5.6} in the \(Y\) basis and put
\(D=B(0)-\int_0^1B(v)\,dv\) on that space.
Multiplying the diagonal weights gives the exact identity
\begin{equation}\label{eq:5.32}
 \mathbb E_{A,\mathcal P}e^{uD}
 =\frac{\mathcal Z(A-uB;e^{uB},\mathcal P)}
        {\mathcal Z(A;\mathcal P)}.
\end{equation}
Apply \eqref{eq:5.26} to the static generator \(A-uB\).
Since the pulses dominate \(I\) entrywise, the denominator is at least
\(\operatorname{Tr}e^A\). Hence
\begin{equation}\label{eq:5.33}
 \log\mathbb E_{A,\mathcal P}e^{uD}\le Cu^2|\Lambda|+C_{R_0}M .
\end{equation}
The ratio in \eqref{eq:5.27} is \(\mathbb E_{A+tB,\mathcal P}e^{tD}\).
Its logarithm is bounded by
\(\sqrt t\log\mathbb E_{A+tB,\mathcal P}e^{\sqrt t D}\)
by convexity. This proves \eqref{eq:5.27}.
\end{proof}

We record a consequence for the zero Fourier mode.
If \(m_+(\beta)=0\), then
\begin{equation}\label{eq:5.34}
 \lim_{\ell\to\infty}
 \left\langle (M_X/|\Lambda|)^2\right\rangle_{\beta,0}
 =\lim_{\ell\to\infty}
 \left\langle (M_Y/|\Lambda|)^2\right\rangle_{\beta,0}=0 .
\end{equation}
Indeed, in the spectral distribution of \(M_X\), \eqref{eq:5.26} gives
for \(0<v\le1\)
\[
 \mathbb P_{\beta,0}(M_X/|\Lambda|\ge\delta)
 \le\exp\Bigl(|\Lambda|\bigl[-v\delta+p_\Lambda(\beta,v)
                      -p_\Lambda(\beta,0)+Cv^2\bigr]\Bigr).
\]
For each \(\delta>0\) first take \(v\) small using
\(p(\beta,v)-p(\beta,0)=o(v)\), then take \(\ell\) large.
The exponent is at most \(-|\Lambda|v\delta/2\).
Spin reversal treats the other tail. Boundedness and rotation
in the \(X,Y\) plane give \eqref{eq:5.34}.

\subsubsection{Infrared bounds and existence of a finite transition}\label{app:B.ir}

Let \(-\Delta_\Lambda\) be the unnormalized nonnegative graph Laplacian on the torus,
\(((-\Delta_\Lambda) f)_i=\sum_{j\sim i}(f_i-f_j)\).
We use counting measure in the real scalar product and set
\begin{equation}\label{eq:5.35}
 (f,(-\Delta_\Lambda) f)=\sum_{\{i,j\}\in E}(f_i-f_j)^2,\qquad
 \lambda(k)=2\sum_{\alpha=1}^d(1-\cos k_\alpha).
\end{equation}
Here \(k\in(2\pi/\ell)\mathbb Z^d\) is represented in
\([-\pi,\pi)^d\), and \((-\Delta_\Lambda)^{-1}\) acts on the orthogonal
complement of constants.

\begin{lemma}\label{lem:5.5}
For \(A=A_\Lambda(\beta,h)\), \(\beta>0,\ h\ge0\),
and real \(f\) of mean zero,
\begin{equation}\label{eq:5.36}
 \log\frac{\operatorname{Tr}e^{A+f\cdot Y}}{\operatorname{Tr}e^A}
 \le \frac1{2\beta}(f,(-\Delta_\Lambda)^{-1}f).
\end{equation}
If \(\|f\|_\infty\le1\), then for the normalized path measure with
\(M\) longitudinal pulses of strengths in \([0,R_0]\),
\begin{equation}\label{eq:5.37}
 \log\mathbb E_{A,\mathcal P}e^{f\cdot Y(0)}
 \le \frac1{2\beta}(f,(-\Delta_\Lambda)^{-1}f)
       +C_2\sum_i f_i^2+C_3M ,
\end{equation}
where one can take
\begin{equation}\label{eq:5.38}
 C_2=16d\beta S^4 e^{4S}+2hS^3e^{2S},\qquad
 C_3=4S+2SR_0 .
\end{equation}

\end{lemma}

\begin{proof}
We give the reflection argument for Gaussian domination \cite{DLS78},
including the uniform longitudinal field.
For a real array \(a\) define \(Z(a)=\operatorname{Tr}e^{A(a)}\), with
\begin{equation}\label{eq:5.39}
 \begin{aligned}
 A(a)&=\beta D_X+hM_X+\beta d\sum_iY_i^2
       -\frac{\beta}{2}\sum_{\{i,j\}}
          [(Y_i-a_i)-(Y_j-a_j)]^2\\
     &=A+\beta((-\Delta_\Lambda)a,Y)-\tfrac{\beta}{2}(a,(-\Delta_\Lambda)a)I .
 \end{aligned}
\end{equation}
Use a reflection through bonds dividing the torus into congruent
halves, with the second cut diametrically opposite the first.
Write \(a^L,a^R\) for the arrays obtained by reflecting the left
and right half, respectively. We have
\begin{equation}\label{eq:5.40}
 Z(a)^2\le Z(a^L)Z(a^R).
\end{equation}
Indeed, after assigning the square terms at a cut to their own sides,
the crossing terms are
\(\beta X_iX_{\theta i}\) and
\(\beta(Y_i-a_i)(Y_{\theta i}-a_{\theta i})\).
In a basis in which \(X,Y\) are real, expand only these crossing terms
in ordered times. For each list of times, bonds and components the
trace factors into two real half-space traces, with common integration
weight \(\beta^k\) for a list of length \(k\).
Under reflection the corresponding lists on the two sides agree.
Cauchy-Schwarz for this sum and integral gives \eqref{eq:5.40}, since each
sum of squares is precisely the reflected expansion.
The field term lies in the separate half-space generators.

Modulo constant arrays, \(Z(a)\) attains a maximum.
For each fixed volume the negative definite quadratic term in \eqref{eq:5.39}
dominates the linear term on the mean-zero space.
Among maximizers choose one with the largest number of edges with
equal endpoint values. If some edge has unequal values, reflect
across it. Both copies are maximizers by \eqref{eq:5.40}.
The total number of equal internal edges in the copies is twice the
original internal count, and all cut edges become equal in both.
The strict increase contradicts maximality.
Thus \(Z(a)\le Z(0)\), and \(a=\beta^{-1}(-\Delta_\Lambda)^{-1}f\) gives
\eqref{eq:5.36}.

For \eqref{eq:5.37} apply the proof of \Cref{lem:5.4} with \(u=1\) and
\(B_f=\sum_i f_iY_i\). We keep the error separately for every term.
For \(A_{ij}=\beta(X_iX_j+Y_iY_j)\), only \(f_iY_i+f_jY_j\)
occurs in \eqref{eq:5.30}. Its norm is at most \(S(|f_i|+|f_j|)\).
Using \(\cosh x-1\le x^2e^{|x|}/2\) and \(\|A_{ij}\|\le2\beta S^2\)
gives
\begin{equation}\label{eq:5.41}
 \|\operatorname{Herm}(G^{-1}A_{ij}G)-A_{ij}\|
 \le 8\beta S^4e^{4S}(f_i^2+f_j^2).
\end{equation}
For \(hX_i\) the bound is \(2hS^3e^{2S}f_i^2\).
Summation uses \(2d\) edges at each site.
The conjugated pulse has norm at most \(e^{4S+2SR_0}\).
Consequently \eqref{eq:5.31} gives the numerator bound
\(\operatorname{Tr}e^{A+B_f}\exp(C_2\|f\|_2^2+C_3 M)\).
Bound the denominator below by \(\operatorname{Tr}e^A\) and apply
\eqref{eq:5.36}.
\end{proof}

\paragraph{Block averages.}
For either component \(U=X,Y\) write
\(\overline U_B=|B|^{-1}\sum_{i\in B}U_i\).
At zero field without pulses, apply \eqref{eq:5.37} to a scalar multiple
of \(v=|B|^{-1}\mathbf{1}_B-|\Lambda|^{-1}\mathbf{1}_\Lambda\).
The linear term vanishes by symmetry. Comparing second derivatives
at zero and rotating the two components gives
\begin{equation}\label{eq:5.42}
 \langle\overline U_B^2\rangle_{\beta,0}
 \le \langle\overline U_\Lambda^2\rangle_{\beta,0}
   +\beta^{-1}(v,(-\Delta_\Lambda)^{-1}v)+2C_2\|v\|_2^2 .
\end{equation}
Translation invariance gives
\(\langle\overline U_B\overline U_\Lambda\rangle
=\langle\overline U_\Lambda^2\rangle\), which accounts for the
coefficient of the zero mode.

Take a cube of side \(R\le\ell\).
In the convention \(\widehat v(k)=\sum_xv_xe^{ik\cdot x}\),
\(|\widehat v(k)|\le1\) for \(k\ne0\) and
\(|\Lambda|^{-1}\sum_k|\widehat v(k)|^2=\|v\|_2^2\le R^{-d}\).
Since \(\lambda(k)\ge4|k|^2/\pi^2\), modes \(|k|>R^{-1}\)
contribute at most \(CR^{2-d}\) to the inverse Laplacian form.
For the remaining nonzero modes, shells of integer radii in the
rescaled lattice give
\begin{equation}\label{eq:5.43}
 \frac{1}{|\Lambda|}\sum_{0<|k|\le R^{-1}}|k|^{-2}
 \le C_d\ell^{2-d}
      \sum_{1\le j\le \ell/(2\pi R)} j^{d-3}
 \le C_d R^{2-d}.
\end{equation}
Here a shell \(j\le|n|<j+1\) contains at most \(C_d j^{d-1}\) points.
For \(d\ge3\), uniformly on compact intervals of positive inverse temperatures,
\begin{equation}\label{eq:5.44}
 \langle\overline U_B^2\rangle_{\beta,0}
 \le \langle\overline U_\Lambda^2\rangle_{\beta,0}+CR^{2-d}.
\end{equation}

\begin{proposition}\label{prop:5.6}
The magnetization vanishes for
\(2d\beta S^2<1\) and is positive for all sufficiently large \(\beta\)
when \(d\ge3\).

\end{proposition}

\begin{proof}
\emph{Proof strategy.} At high temperature, dropping the transverse coupling $J^Y$ via \Cref{lem:5.3} bounds the quantum magnetization by a classical discrete-spin ferromagnet whose contraction rate yields $m_+(\beta) = 0$ for $2d\beta S^2 < 1$. At low temperature in $d \ge 3$, combining the reflection-positivity infrared bound (\Cref{lem:5.5}) with the Falk--Bruch spectral inequality \eqref{eq:5.46} and the explicit three-dimensional integral bound $I_3^2 < \tfrac12$ forces a macroscopic zero mode and hence $m_+(\beta) > 0$.

By \eqref{eq:5.17} setting \(J^Y=0\) bounds the magnetization from above.
The remaining model is classical with spins in
\(\{-S,-S+1,\ldots,S\}\). The conditional mean at a site is
\[
 b(v)=\frac{\sum_a ae^{va}}{\sum_a e^{va}},\qquad
 v=h+\beta\sum_{j\sim i}\sigma_j,\qquad
 0\le b'(v)=\operatorname{Var}_v(a)\le S^2.
\]
Couple the classical systems with fields \(h\ge0\) and zero by
updating a common uniformly chosen site with a common uniform quantile.
The conditional distribution increases stochastically with \(v\),
since probabilities of upper sets have nonnegative derivative
by the covariance of increasing functions of a single variable.
Starting ordered, the chains remain ordered.
The marginal chains converge to their finite Gibbs laws by positivity
of every conditional probability. A subsequential joint limit gives
an ordered coupling. Taking expectations of the conditional mean
difference and using translation invariance and zero-field symmetry
gives, for the classical mean \(m_\mathrm{cl}\),
\begin{equation}\label{eq:5.45}
 0\le\partial_h p_\Lambda(\beta,h)
 \le m_\mathrm{cl}\le S^2(h+2d\beta m_\mathrm{cl}).
\end{equation}
For \(2d\beta S^2<1\), integrate the resulting linear bound in \(h\)
and pass to the pressure limit. We obtain
\[
 0\le p(\beta,h)-p(\beta,0)
 \le\frac{S^2 h^2}{2(1-2d\beta S^2)} \qquad(h\ge0).
\]
Taking the right derivative at zero proves the first assertion.

For the low-temperature assertion we retain the nearest-neighbor
energy as a weight in the infrared estimate. We derive the required
spectral bound in the normalization of \eqref{eq:5.1}.
For a Hermitian \(Q\) and an exponent \(A\) define
\[
 \begin{aligned}
 b_Q&=\int_0^1
 \frac{\operatorname{Tr}(e^{(1-v)A}Qe^{vA}Q)}
      {\operatorname{Tr}e^A}\,dv,\\
 c_Q&=\langle[Q,[Q,A]]\rangle,\qquad
 s_Q=\langle Q^2\rangle .
 \end{aligned}
\]
The following form of the Falk-Bruch estimate \cite{FB69} suffices.
\begin{equation}\label{eq:5.46}
 b_Q\le s_Q\le b_Q+\tfrac12\sqrt{b_Qc_Q},
 \qquad s_Q-b_Q\le c_Q/12 .
\end{equation}
Indeed in an eigenbasis of \(A\) with eigenvalues \(a_i\) and
probabilities \(p_i=e^{a_i}/\operatorname{Tr}e^A\), put
\(w_{ij}=|Q_{ij}|^2(p_i-p_j)/(a_i-a_j)\), with the continuous
interpretation on the diagonal and at degeneracies.
These weights are nonnegative.
Symmetrize the sums for \(s_Q,c_Q\) in \(i,j\).
For \(x=|a_i-a_j|/2\), the contributions to \(b_Q,s_Q,c_Q\)
are \(w_{ij}, w_{ij}x\coth x,4w_{ij}x^2\), respectively, with
\(x\coth x=1\) at zero.
Use \(1\le x\coth x\le1+x\) and Cauchy-Schwarz.
The last inequality follows from \(x\coth x\le1+x^2/3\),
as is seen by comparing coefficients in
\((1+x^2/3)\sinh x-x\cosh x\).

Henceforth in this proof take \(A=A_\Lambda(\beta,0)\) and put
\[
 g=\langle X_0X_{e_1}\rangle=\langle Y_0Y_{e_1}\rangle,\qquad
 w=\langle W_0W_{e_1}\rangle,\qquad
 \gamma(k)=d^{-1}\sum_{\alpha=1}^d\cos k_\alpha .
\]
All directions have the same expectations.
In the \(X\) basis the entrywise absolute value of \(W\) equals
the nonnegative matrix \(Y\), by the spin raising and lowering formulas.
Since \(e^A\) has nonnegative entries, \(|w|\le g\).
Also the product of the top \(X\) eigenvectors has energy
expectation \(-d|\Lambda|S^2\).
The Gibbs variational principle and the upper entropy bound
\(|\Lambda|\log(2S+1)\) give
\begin{equation}\label{eq:5.47}
 2d\beta g+\log(2S+1)\ge p_\Lambda(\beta,0)\ge d\beta S^2,
 \qquad
 g\ge S^2/2-\frac{\log(2S+1)}{2d\beta}.
\end{equation}

Use an orthonormal real Fourier basis \(f_k\), taking sine and cosine
pairs for opposite nonreal modes, and let \(Q_k=f_k\cdot X\).
Then \((-\Delta_\Lambda) f_k=2d(1-\gamma(k))f_k\).
For \(k\ne0\), rotate \eqref{eq:5.36} and differentiate twice at zero.
The mean is zero, so Duhamel differentiation yields
\begin{equation}\label{eq:5.48}
 b_{Q_k}\le \frac1{2d\beta(1-\gamma(k))},\qquad
 c_{Q_k}=2d\beta\bigl(g-\gamma(k)w\bigr).
\end{equation}
For the second equality each transverse edge contributes
\(\beta[(f_i^2+f_j^2)Y_iY_j-2f_if_jW_iW_j]\)
inside the expectation. Summing uses
\(\sum_{\{i,j\}} f_i f_j=d\gamma(k)\).
By the spectral resolution of normalized adjacency,
\begin{equation}\label{eq:5.49}
 g=\frac{1}{|\Lambda|}\sum_k\gamma(k)s_{Q_k}.
\end{equation}
Indeed the right side is the expectation of
\((d|\Lambda|)^{-1}\sum_{\{i,j\}}X_iX_j\).
Dropping the nonpositive terms and using \eqref{eq:5.46} and \eqref{eq:5.48} gives
\begin{equation}\label{eq:5.50}
 \begin{aligned}
 g&\le \langle(M_X/|\Lambda|)^2\rangle+\frac{J_{d,\ell}}{\beta}
                          +\tfrac12\sqrt g\,I_{d,\ell},\\
 J_{d,\ell}&=\frac{1}{|\Lambda|}\sum_{k\ne0}\frac{\gamma(k)_+}{2d(1-\gamma(k))},\\
 I_{d,\ell}&=\frac{1}{|\Lambda|}\sum_{k\ne0}
          \gamma(k)_+\sqrt{\frac{1+\gamma(k)}{1-\gamma(k)}} .
 \end{aligned}
\end{equation}
The notation \(x_+=\max(x,0)\) is used here.
Both sums converge to the corresponding normalized integrals \(J_d,I_d\)
on the momentum cube. Indeed \eqref{eq:5.43} controls the omitted neighborhood
of zero uniformly, and away from zero these are Riemann sums.

We verify a strict margin for the smallest spin.
The function \(\phi(x)=x_+\sqrt{(1+x)/(1-x)}\) is convex on
\([-1,1)\). On \(x>0\) the square root has first and second derivatives
equal to itself times \(1/(1-x^2)\) and
\((1+2x)/(1-x^2)^2\), respectively.
Average the means of all triples of the \(d\) cosines and apply Jensen.
This gives \(I_d\le I_3\).
Write \(d\nu=(2\pi)^{-3}\,dk\) in three dimensions.
Translating every angle by \(\pi\) reverses \(\gamma\), whose
zero set has measure zero by fixing the first two angles.
The cosines have mean zero and second moment \(1/2\), so
\(\int\gamma_+^2\,d\nu=\tfrac12\int\gamma^2\,d\nu=1/12\).
Cauchy-Schwarz gives
\begin{equation}\label{eq:5.51}
 I_3^2\le\frac1{12}\int_{\gamma>0}\frac{1+\gamma}{1-\gamma}\,d\nu
 \le\frac{3\pi^2}{12}\int_{\gamma>0}|k|^{-2}\,d\nu
 \le\frac{\pi}{8}<\frac12 .
\end{equation}
The second inequality uses \(1-\cos x\ge2x^2/\pi^2\)
for \(|x|\le\pi\) and \(1+\gamma\le2\).
The positive set has volume \(4\pi^3\), less than that of the
ball of radius \(\pi\). A decreasing radial integrand has larger
integral on this ball, by comparing the two set differences.
The integral of \(|k|^{-2}\) there is \(4\pi^2\) before normalization.

If there were arbitrarily large \(\beta\) with \(m_+(\beta)=0\),
take the volume limit first at each such \(\beta\), along a subsequence
where \(g\) converges. By \eqref{eq:5.34} the first term in \eqref{eq:5.50} vanishes.
Then let these \(\beta\)'s tend to infinity, extracting a limit
\(g_*\) of the resulting bond expectations.
Equations \eqref{eq:5.47} and \eqref{eq:5.50} imply
\[
 S^2/2\le g_*\le \tfrac12\sqrt{g_*}\, I_d,\qquad
 g_*\le I_d^2/4<1/8 .
\]
This contradicts \(S\ge\tfrac12\), proving the proposition.
\end{proof}

\subsubsection{Sparse longitudinal pulses and the two reference limits}\label{app:B.sparse}

For \(0\le u\le t\), place independent Poisson processes of intensity
\(Lu\,d\tau\) on the unit time circles of the bonds. The constant
will satisfy
\begin{equation}\label{eq:5.66}
 L>4e^{2S}.
\end{equation}
Each point carries \(e^{rC_e}\), with \(0\le r\le1\).
Write \(\mathcal P_u(r)\) for this collection.
Its expected cardinality is \(dLu|\Lambda|\).

\paragraph{The cost of a single insertion.}
For systems ordered as in \Cref{lem:5.3} define at the same time \(\tau\)
\[
 g_e^a=\langle X_i(\tau)X_j(\tau)\rangle_a,\qquad
 D_e^a(r)=\langle e^{r C_e}(\tau)\rangle_a,\qquad a=1,2 .
\]
The \(X\)-diagonal path representation gives
\(e^{-2Sr}\le D_e^a(r)\le e^{2Sr}\).
Every term of the power series for \(D_e^1-D_e^2\) is nonnegative
by \eqref{eq:5.17}. The mixed term of degree two has coefficient \(r^2\).
Consequently
\begin{equation}\label{eq:5.67}
 \begin{aligned}
 D_e^1-D_e^2&\ge r^2(g_e^1-g_e^2),\\
 \log D_e^1-\log D_e^2
 &\ge (D_e^1-D_e^2)/D_e^1
 \ge r^2e^{-2Sr}(g_e^1-g_e^2).
 \end{aligned}
\end{equation}
For \(s\ge1\), \(r=r(s)\in[1/2,1)\), so \(Lr^2e^{-2Sr}>1\).
We obtain the comparison
\begin{equation}\label{eq:5.68}
 -g_e^2+L\log D_e^2(r(s))
 \le -g_e^1+L\log D_e^1(r(s)).
\end{equation}
The two terms here will arise from varying a bond coupling and
a Poisson intensity simultaneously.

\paragraph{Local comparison at a fixed positive field.}
We first show why control of the mean magnetization suffices to
identify the required higher longitudinal moments.
All monomials below have fixed finite degree, with repetitions allowed.

\begin{lemma}\label{lem:5.9}
Consider pairs of systems satisfying \eqref{eq:5.16} with
static couplings, uniformly bounded weighted degrees, static fields
at least \(h_0>0\), and arbitrary ordered nonnegative longitudinal
pulses. Allow an average over pairs and over a common translate of
the observation sites. Suppose the averaged one-point differences
tend to zero at each required site and time, uniformly in time.
Then the averaged absolute difference of the expectations of each
fixed longitudinal monomial tends to zero, uniformly in its times.

\end{lemma}

\begin{proof}
We first bound the variation with time, uniformly in the pulse list.
In the \(X\) basis a jump of the coordinate at \(j\) can occur only
at a transverse bond incident to \(j\). Marking the corresponding
terms of \eqref{eq:5.6} in an interval \(I\), the expected number is
\begin{equation}\label{eq:5.69}
 \mathbb E_\mathrm{path}N_j(I)=
 \sum_{k}\int_I J^Y_{jk}\,
       \langle Y_j(\tau)Y_k(\tau)\rangle_{\mathcal P}\,d\tau
 \le S^2|I|\sum_k J^Y_{jk}.
\end{equation}
The identity follows by differentiating a factor multiplying these
transition rates in \(I\). For the bound remove the pulses by
\eqref{eq:5.18} and use the operator norm in the static state.
Longitudinal pulses are diagonal in this basis.
Moving one \(X_j\) insertion through \(I\) changes the value on a path
only if a jump occurs there. Its change is at most \(2S\) times the
bound for the other factors. Thus the expected monomial changes
by at most \(C|I|\), also when insertion times coalesce.

Let \(U\) be a monomial already treated and fix a site \(j\),
possibly one already occurring in \(U\).
In both systems add the field \(v\mathbf{1}_I\) at \(j\), and set
\(B=\int_I X_j(\tau)\,d\tau\).
In the \(X\) representation this tilts each law by \(e^{vB}\).
Write \(D(v)=\langle U\rangle_{1,v}-\langle U\rangle_{2,v}\).
For \(|v|\le h_0/2\), \(D(v)\ge0\) by \eqref{eq:5.17}.
Differentiating a normalized exponential tilt twice gives
\[
 \frac{d^2}{dv^2}\langle U\rangle_v
 =\langle U(B-\langle B\rangle_v)^2\rangle_v
     -\langle U\rangle_v\operatorname{Var}_v(B).
\]
Hence \(|D''(v)|\le C\|U\|_\infty\|B\|_\infty^2\) independently
of the graph and pulses. Taylor expansion at both signs yields
\begin{equation}\label{eq:5.70}
 |D'(0)|\le D(0)/\rho+C_U\rho,\qquad 0<\rho<h_0/2 .
\end{equation}
If the mean of \(D(0)\) tends to zero, taking the sequence limit
first and then \(\rho\downarrow0\) proves convergence of the mean
of \(|D'(0)|\) to zero.
With \(\Delta\) denoting system one minus system two,
\begin{equation}\label{eq:5.71}
 D'(0)=\Delta\langle UB\rangle
   -\langle U\rangle_1\Delta\langle B\rangle
   -\Delta\langle U\rangle\langle B\rangle_2 .
\end{equation}
The last two terms tend to zero in mean absolute value by the
one-point hypothesis and induction. Divide by \(|I|\) at fixed
positive length, then shrink \(I\) to the desired time using \eqref{eq:5.69}.
All estimates are uniform in the starting time and the other labels.
This adds a factor and proves the lemma.
\end{proof}

\begin{proposition}\label{prop:5.10}
For every equal-time longitudinal monomial \(U\)
and every \(\beta_*>0,\ h_*>0\), the limit
\begin{equation}\label{eq:5.72}
 \lim_{\substack{\ell\to\infty\\ (\beta,h)\to(\beta_*,h_*)}}
    \langle U\rangle_{\Lambda,\beta,h}=\mu_{\beta_*,h_*}(U)
\end{equation}
exists. These moments are continuous on the positive parameter
quadrant and the convergence is uniform on compact subsets.

\end{proposition}

\begin{proof}
Take two sequences of side lengths \(k,l\to\infty\) with parameters
\((\beta_k,h_k)\), \((\widetilde\beta_l,\widetilde h_l)\)
converging to the stated point.
Tile a common torus of side \(\operatorname{lcm}(k,l)\) separately
by periodic boxes of the two sizes, retaining each tile's wraparound
bonds. Denote the resulting product systems by \(A,B\).
On the union graph define a common upper system \(U_*\) by
\begin{equation}\label{eq:5.73}
 J^X_*=\max(J_A^X,J_B^X),\qquad
 J^Y_*=\min(J_A^Y,J_B^Y),\qquad h_*^{\,\prime}=\max(h_k,\widetilde h_l).
\end{equation}
It dominates each product system in \eqref{eq:5.16}.
The degree is at most \(4d\), and all fields are eventually bounded
below by \(h_*/2\).

Add the same uniform field increment \(v\) in all three systems.
For small \(|v|\), their pressures per site differ by at most
\begin{equation}\label{eq:5.74}
 C\left(k^{-1}+l^{-1}+|\beta_k-\widetilde\beta_l|
                         +|h_k-\widetilde h_l|\right).
\end{equation}
Indeed outside the tile boundaries only the coefficient differences
enter the norm estimate. The number of wraparound and missing bonds
is bounded by the common volume times \(C_d(k^{-1}+l^{-1})\).
Thus all three pressures converge to \(p(\beta_*,h_*+v)\).
This function is differentiable at zero by \Cref{lem:5.2} and the
analyticity argument following it.
By bounding each derivative between the two adjacent secant slopes,
the three derivatives at zero tend to the same value.
These derivatives are the spatial means of the one-point functions.

For each comparison with \(U_*\) the pointwise differences are
nonnegative. Their spatial averages tend to zero, uniformly in time
by static time translation invariance.
Apply \Cref{lem:5.9} with uniform spatial averaging over common translates
of the prescribed monomial. The two product systems now have spatially
averaged moments differing by \(o(1)\).
For a fixed support the fraction of translates crossing a tile
boundary is \(O_U(k^{-1}+l^{-1})\).
All other translates have the original periodic expectations by
translation invariance inside each periodic tile.
Since the monomial is bounded, the two original expectations differ
by \(o(1)\). This is the joint Cauchy criterion for \eqref{eq:5.72}.
For a convergent sequence of positive parameter pairs, approximating
each limiting moment by one sufficiently large volume proves continuity
by \eqref{eq:5.72}. Failure of compact uniform convergence would then
contradict \eqref{eq:5.72} along a convergent parameter subsequence.
\end{proof}

\paragraph{Choice of the two sequences.}
By \Cref{prop:5.6}, \(0<\beta_c<\infty\).
Suppose, towards a contradiction, that \(a=m_+(\beta_c)>0\).
For every equal-time longitudinal monomial the limit
\begin{equation}\label{eq:5.75}
 \mu^+(U)=\lim_{h\downarrow0}\mu_{\beta_c,h}(U)
\end{equation}
exists by \eqref{eq:5.17} and boundedness.
All equal-time longitudinal observables on fixed finite sets are
polynomials in the \(X_i\)'s by finite spectral interpolation.
Thus these moments define consistent probability laws on finite sets.
They are translation invariant, and
\(\mu^+(X_0)=a\) by convexity and the positive-field derivative limit.

Enumerate the equal-time longitudinal monomials on \(\mathbb Z^d\)
as \(U_1,U_2,\ldots\). Put \(t_n=n^{-2}\).
First choose \(\beta_n\uparrow\beta_c\), with \(m_+(\beta_n)=0\),
such that
\begin{equation}\label{eq:5.76}
 \begin{aligned}
 0<\beta_c-\beta_n&<t_n/n,\\
 \max_{j\le n}\ \sup_{1/n\le s\le n}
 |\mu_{\beta_n,t_ns}(U_j)-\mu_{\beta_c,t_ns}(U_j)|&<1/n .
 \end{aligned}
\end{equation}
For each \(n\) this is continuity on a compact field interval
\([n^{-3},n^{-1}]\) strictly inside the positive axis.
All positive \(\beta<\beta_c\) have \(m_+(\beta)=0\) by definition.
Next choose even periodic boxes \(\Lambda_n\) with volume \(|\Lambda_n|\),
sides tending to infinity, and \(|\Lambda_n|t_n\ge n\), so that
\begin{equation}\label{eq:5.77}
 \begin{aligned}
 \max_{j\le n}\ \sup_{1/n\le s\le n}
 |\langle U_j\rangle_{\Lambda_n,\beta_n,t_ns}
              -\mu_{\beta_n,t_ns}(U_j)|&<1/n,\\
 \sup_{0\le h\le 1}
 |p_{\Lambda_n}(\beta_n,h)-p(\beta_n,h)|&<t_n/n,\\
 \langle(M_X/|\Lambda_n|)^2\rangle_{\Lambda_n,\beta_n,0}&<1/n .
 \end{aligned}
\end{equation}
This uses \Cref{prop:5.10}, pressure convergence and \eqref{eq:5.34}
at the already fixed \(\beta_n\). We take the boxes large enough
also to contain all the supports in this finite list without
identifying distinct sites.
Discard finitely many indices so \(t_n<\min(1,\beta_n/2)\).
Pass to a subsequence along which all zero-field moments converge,
and denote their limit by \(\mu^0\). The positive-field limits are
unchanged. In particular for fixed \(s>0\)
\begin{equation}\label{eq:5.78}
 \langle U\rangle_{\Lambda_n,\beta_n,t_ns}\to\mu^+(U),\qquad
 \langle U\rangle_{\Lambda_n,\beta_n,0}\to\mu^0(U) .
\end{equation}
The same choices and \eqref{eq:5.4} imply
\begin{equation}\label{eq:5.79}
 \begin{aligned}
 f_n(s)&=\frac{p_{\Lambda_n}(\beta_n,t_ns)
                       -p_{\Lambda_n}(\beta_n,0)}{t_n}\to as,\\
 f_n'(s)&=\langle M_X/|\Lambda_n|\rangle_{\Lambda_n,\beta_n,t_ns}\to a .
 \end{aligned}
\end{equation}
Indeed the quotient differs by \(o(1)\) from the infinite-volume
quotient at \(\beta_c\), and the derivatives lie between the secants
at \(s-\delta,s,s+\delta\) for any \(0<\delta<s\).

Both reference systems satisfy the transverse block estimates.
This follows at once from \eqref{eq:5.77}, rotation and \eqref{eq:5.18}.
There is also a direct check at \(h=t_ns>0\).
Rotating a uniform field in the plane gives
\(p_\Lambda(\beta,h,v)=p_\Lambda(\beta,\sqrt{h^2+v^2})\)
when \(v\) couples to \(M_Y\).
Differentiating twice in \(v\) at zero gives the Ward identity
\begin{equation}\label{eq:5.80}
 b_{M_Y/|\Lambda|}=\frac{\partial_h p_\Lambda(\beta,h)}{|\Lambda|h}
                     \le\frac{S}{|\Lambda|h}.
\end{equation}
The transverse mean vanishes by rotation through \(\pi\) about \(X\).
Each local term of the double commutator with \(M_Y/|\Lambda|\) twice
is \(O(|\Lambda|^{-2})\), so \eqref{eq:5.46} bounds the equal-time correction by
\(C/|\Lambda|\). This zero mode tends to zero since \(|\Lambda_n|t_n\to\infty\).

\begin{lemma}\label{lem:5.11}
Write \(A_n(s)=A_{\Lambda_n}(\beta_n,t_ns)\).
For every fixed \(s>0\) and equal-time longitudinal monomial \(U\),
\begin{equation}\label{eq:5.81}
 \sup_{\substack{0\le u\le t_n,\ 0\le r\le1\\ \tau\in[0,1)}}
 \mathbb E_{\mathcal P_u}
 \left|\langle U(\tau)\rangle_{A_n(s),\mathcal P_u(r)}
                         -\mu^+(U)\right|\longrightarrow0 .
\end{equation}
For \(e=\{0,e_\alpha\}\) one also has
\begin{equation}\label{eq:5.82}
 \sup_{u,r,\tau}\mathbb E_{\mathcal P_u}
 \left|\log\langle e^{rC_e}(\tau)\rangle_{A_n(s),\mathcal P_u(r)}
            -\log\mu^+(e^{rC_e})\right|\longrightarrow0
\end{equation}
over the same ranges. Both statements hold for all spatial translates.

\end{lemma}

\begin{proof}
First fix a positive field \(h\) independent of \(n\).
Let \(q_{n,u,r}(h)\) be the expected logarithm of the pulsed partition
function at \((\beta_n,h)\) divided by \(|\Lambda_n|\).
In the \(Y\) basis the pulses dominate \(I\), and in the \(X\) basis
each contributes at most \(e^{2S}\) to the path weight.
Thus for every positive field
\begin{equation}\label{eq:5.83}
 0\le q_{n,u,r}(h)-p_{\Lambda_n}(\beta_n,h)
 \le 2SdLu\le 2SdLt_n .
\end{equation}
These functions are convex in \(h\) by the \(X\)-diagonal path law.
Their derivatives are means of the space-time averaged \(X\)
and are bounded by \(S\), justifying differentiation under expectation.
Secant bounds and differentiability of \(p(\beta_c,h)\) now imply
that the derivative differences vanish uniformly in \(u,r\).
Spatial and temporal translation invariance of the Poisson law
makes the expected one-point difference the same at every site and time.
It is nonnegative for each realization by \eqref{eq:5.17}.
\Cref{lem:5.9}, with pulse averaging, yields convergence to zero of the
mean absolute difference for \(U\) at this fixed \(h\).
Uniformity follows also by applying the argument to any sequences
\(u_n,r_n\) in the stated ranges.

For large \(n\), \(t_ns<h\). For each pulse realization, \eqref{eq:5.17}
bounds the pulsed expectation at \(t_ns\) below by its unpulsed
expectation there and above by the pulsed expectation at \(h\).
If \(b\le x\le c\), then \(|x-y|\le |b-y|+(c-b)\).
Using \eqref{eq:5.78} and the fixed-field result, the limsup of the left side
of \eqref{eq:5.81} is at most \(\mu_{\beta_c,h}(U)-\mu^+(U)\).
Let \(h\downarrow0\) to prove \eqref{eq:5.81}.

On the finite joint spectrum, interpolate \(e^{r(X_i+X_j)}\)
in the two spin coordinates. Its finitely many polynomial coefficients
are bounded uniformly for \(0\le r\le1\).
The resulting expectations converge in mean absolute value by \eqref{eq:5.81}.
They and their limits belong to \([e^{-2S},e^{2S}]\),
where the logarithm has Lipschitz constant \(e^{2S}\).
This proves \eqref{eq:5.82}.
\end{proof}

For later use put
\begin{equation}\label{eq:5.84}
 G_\#=\sum_{\alpha=1}^d\mu^\#(X_0X_{e_\alpha}),\qquad
 C_+(r)=\sum_{\alpha=1}^d\log\mu^+(e^{r(X_0+X_{e_\alpha})}),
 \qquad \#\in\{+,0\}.
\end{equation}
Equation \eqref{eq:5.17} gives \(G_+\ge G_0\) term by term.

\subsubsection{Holomorphic pressure normality}\label{app:B.holo}

Retain the sequences of Appendix~\ref{app:B.sparse} and the constant in \eqref{eq:5.66}.
In this subsection write \(t=t_n\) and \(\Lambda=\Lambda_n\) within finite-volume
expressions. Take independent Gaussian variables and Poisson processes
of intensity \(Lt\) per bond. With the notation of \eqref{eq:5.8}, set
\begin{equation}\label{eq:5.85}
 \begin{aligned}
 \mathcal Z_n(z;g,\mathcal P)
  &=\mathcal Z\bigl(A_n(z)-t(D_X+D_Y);
                   \mathcal Q_t(g),\mathcal P_t(r(z))\bigr),\\
 F_n(z)&=\frac1{t|\Lambda|}\mathbb E_{g,\mathcal P}
      \log\frac{\mathcal Z_n(z;g,\mathcal P)}
                   {Z_{\Lambda_n}(\beta_n,0)} .
 \end{aligned}
\end{equation}
Here \(A_n(z)=A_{\Lambda_n}(\beta_n,t_nz)\).
Almost surely the pulse times are distinct and avoid the cut.
The locations and times of the points are held fixed as \(z\) varies.
We will also use \(F_n(0)\), defined directly by the real logarithm
at zero. No boundary analyticity will be needed.

\begin{lemma}\label{lem:5.12}
The functions \(F_n\) are holomorphic on
\(\mathbb H\) and have a locally uniformly convergent subsequence
there.

\end{lemma}

\begin{proof}
For a fixed sample the logarithm exists by \Cref{lem:5.2} and simple
connectivity. We choose it real on the positive axis.
This branch is measurable, for example by integrating the logarithmic
derivative from 1 along line segments.
We first justify averaging it at fixed \(n\).
On a compact set \(K\subset\mathbb H\), operator norm bounds and
the dimension of the spin space give
\begin{equation}\label{eq:5.86}
 \sup_{z\in K}\log|\mathcal Z_n(z;g,\mathcal P)|
 \le C_K|\Lambda|+2S\sqrt t\sum_e |g_e|+2SM .
\end{equation}
At \(z=1\) the diagonal Gaussian pulse dominates
\(e^{-2S\sqrt t\sum_e|g_e|}I\) entrywise in the \(Y\) basis.
Remove the longitudinal pulses and use the norm bound on the static
generator to get
\begin{equation}\label{eq:5.87}
 \log\mathcal Z_n(1;g,\mathcal P)
 \ge -C|\Lambda|-2S\sqrt t\sum_e|g_e| .
\end{equation}
Use a finite covering of \(K\) by disks connected to 1 by chains
of overlapping disks with doubled closures in \(\mathbb H\).
On a disk of radius \(2r\), the Borel-Carath\'eodory inequality bounds
the modulus on the concentric disk of radius \(r\) by a constant times
the upper bound on the positive part of the real part plus the
modulus at the center. Choose successive centers in the preceding
smaller disks. Applying this estimate to the chosen logarithm yields
\begin{equation}\label{eq:5.88}
 \sup_{z\in K}|\log\mathcal Z_n(z;g,\mathcal P)|
 \le C_{K,n}\left(1+\sum_e|g_e|+M\right).
\end{equation}
The majorant is integrable. Integration around triangles and Fubini's
theorem now prove holomorphy of \(F_n\).

For bounds uniform in \(n\) we average the Gaussian pulse exactly.
In the \(Y\) basis expand the terms carrying \(tz\) and \(r(z)\)
into nonnegative matrices times complex scalar coefficients.
Taking absolute values bounds the trace modulus by the real trace
with \(z,r(z)\) replaced independently by \(|z|,|r(z)|\).
Call this last trace \(\mathcal Z_n^\mathrm{abs}\).
The transverse Gaussian factor remains positive diagonal.
By \eqref{eq:5.7}, its expectation in this trace is \(e^{tD_Y}\).
H\"older on the intervals of constant evolution, with the pulse
operators in operator norm, gives
\begin{equation}\label{eq:5.89}
 \mathbb E_g\mathcal Z_n^\mathrm{abs}
 \le e^{t\|D_Y\|+2SM}
       \operatorname{Tr}e^{A_n(|z|)-t(D_X+D_Y)}
 \le Z_{\Lambda_n}(\beta_n,0)\, e^{C_Kt|\Lambda|+2SM}.
\end{equation}
Here \(\|D_Y\|\le2dS^2|\Lambda|\), and the change of the static exponent
has norm at most \(C_Kt|\Lambda|\).
The Poisson moment formula
\(\mathbb E e^{2SM}=\exp(dLt|\Lambda|(e^{2S}-1))\) and Jensen give
\begin{equation}\label{eq:5.90}
 \sup_n\sup_{z\in K}\operatorname{Re}F_n(z)<\infty .
\end{equation}
For a lower bound at 1, the \(Y\) basis expresses the trace there
as a positive sum of exponentials of linear functions of \(g\).
Its logarithm is convex, so its Gaussian expectation dominates
its value at \(g=0\). Remove the longitudinal pulses, then compare
the remaining static exponent to \(A_n(0)\) in norm.
This proves \(F_n(1)\ge-C\).
Using the same disk argument on \(F_n\) gives local boundedness,
and Montel's theorem proves the assertion.
\end{proof}

Choose such a subsequence and write \(F\) for its holomorphic limit.
All real-axis estimates below are for a fixed \(s>0\), with
\(r=r(s)\) and the same subsequence.

\subsubsection{Path-propagation lemma}\label{app:B.path}

Fix \(s=1\) in \eqref{eq:5.78}. Let \(\Delta_n\) mean the expectation at
field \(t_n\) minus the expectation at zero field in the same box
at \(\beta_n\), both without pulses.
To propagate \eqref{eq:5.106} we first introduce a short time interval
on the next bond.

\begin{lemma}\label{lem:5.14}
For three distinct sites \(i,j,k\) with \(j\sim k\),
if \(\Delta_n\langle X_iX_j\rangle\to0\), then
\begin{equation}\label{eq:5.107}
 \Delta_n\langle X_iX_j^2X_k\rangle\longrightarrow0 .
\end{equation}

\end{lemma}

\begin{proof}
Write \(A=X_iX_j\), \(B=X_jX_k\).
For fixed \(0<\delta<1\) increase the coefficient of \(B\) in
both generators by \(v\) on the interval \((0,\delta)\).
Since \(\beta_n\to\beta_c>0\), the coefficient stays nonnegative
on a common two-sided interval about zero for all large \(n\).
Thus \(D_n(v)=\Delta_{n,v}\langle A(0)\rangle\ge0\) by \eqref{eq:5.17}.
The \(X\)-diagonal tilt is by the exponential of
\(v\int_0^\delta B(\tau)\,d\tau\), and the integral has modulus
at most \(\delta S^2\).
The second derivative bound and argument of \eqref{eq:5.70} give
\(D_n'(0)\to0\).
Differentiation at zero, using stationarity of each unperturbed state,
gives
\begin{equation}\label{eq:5.108}
 D_n'(0)=
 \int_0^\delta\Delta_n\langle\mathcal T A(0)B(\tau)\rangle\,d\tau
 -\delta\bigl(\langle A\rangle_{n,+}\langle B\rangle_{n,+}
             -\langle A\rangle_{n,0}\langle B\rangle_{n,0}\bigr).
\end{equation}
The first factor in each product has vanishing difference by assumption,
and the second by \eqref{eq:5.106} and \eqref{eq:5.78}.
Hence the integral tends to zero.

For clarity, if \(K\) is either unperturbed generator, the derivative
of the ordered correlation at \(0<\tau<1\) is
\[
 \frac{\operatorname{Tr}(e^{(1-\tau)K}[B,K]e^{\tau K}A)}
      {\operatorname{Tr}e^K}.
\]
Schatten H\"older bounds its modulus by \(\|[B,K]\|\|A\|\).
Only transverse edges incident to \(j\) or \(k\) contribute.
Using the product rule for commutators and \(\|[X,Y]\|=S\)
gives \(\|[B,K]\|\le4d\beta_n S^3\), counting the common edge twice.
The difference between the equal-time increment and the increment
averaged over \((0,\delta)\) is at most \(C\delta\), independently
of \(n\). Take the limit first at fixed \(\delta\), then let
\(\delta\downarrow0\). At equal times \(AB=X_iX_j^2X_k\).
This proves \eqref{eq:5.107}.
\end{proof}

The square in \eqref{eq:5.107} is removed by \Cref{lem:5.15} in \Cref{subsec:5.8}.

\subsection{Spin-$1/2$ Bell-basis positivity and unique translation-invariant critical KMS state}\label{app:B.2}

We now complete the proof of \Cref{thm:C}(iii) (\Cref{thm:6.4}) using only the spin-$1/2$ Bell-basis matrix positivity, a standard Schatten--H\"older trace bound, the zero-field critical spectral bound inherited from \Cref{lem:5.5}, and the macroscopic critical inputs already established in \Cref{sec:quantum-xy} (\Cref{thm:5.1,thm:5.16,prop:5.18}).

At each site the Hilbert space is \(\mathbb C^2\), and the spins are half the Pauli matrices with \([S^1,S^2]=iS^3\) and cyclic permutations. Throughout Appendix~\ref{app:B.2}, to avoid any clash with Section~\ref{sec:quantum-xy}'s \((X,Y,W)\) or partition functions \(Z_\Lambda\), we write \((\tau^1,\tau^2,\tau^3)=(2S^1,2S^2,2S^3)\) for the doubled Pauli operators on \(\mathbb C^2\), with \(\tau^1=\operatorname{diag}(1,-1)\), \(\tau^2\) swapping the two basis vectors, and \(\tau^3=-i\tau^1\tau^2\). On a finite simple graph \((V,E)\) with unit couplings put
\begin{equation}\label{eq:6.1}
 A=\sum_{\{i,j\}\in E}U_{ij},\qquad
 U_{ij}=S_i^1S_j^1+S_i^2S_j^2,\qquad
 H=-A,\qquad M=\sum_{i\in V}S_i^1 .
\end{equation}
The field \(h\) is dimensionless. Write
\begin{equation}\label{eq:6.2}
 B=\beta A+hM,\qquad Z_V=\operatorname{Tr}e^B,\qquad
 p_V=|V|^{-1}\log Z_V,\qquad
 m_V=|V|^{-1}\langle M\rangle,\qquad
 g_V=|E|^{-1}\langle A\rangle .
\end{equation}
Brackets denote the normalized trace with weight \(e^B\).
We use \(g_V\) only when \(E\ne\varnothing\).
Cyclicity of the trace gives
\(\partial_h p_V=m_V\) and
\(\partial_\beta p_V=(|E|/|V|)g_V\).

On the lattice the subscript \(L\) denotes the torus
\(\Lambda_L=(\mathbb Z/L\mathbb Z)^d\) with even \(L\ge4\) and unit
nearest-neighbor bonds. Here \(|E|=d|\Lambda_L|\). We use
\begin{equation}\label{eq:6.3}
 p(\beta,h)=\lim_{L\to\infty}p_L(\beta,h),\qquad
 m_+(\beta)=\partial_h^+p(\beta,0),\qquad
 \beta_c=\inf\{\beta>0:m_+(\beta)>0\}.
\end{equation}
For self-adjoint \(D,V\), integration of the trace derivative gives
\begin{equation}\label{eq:6.4}
 |\log\operatorname{Tr}e^{D+V}-\log\operatorname{Tr}e^D|\le\|V\|.
\end{equation}
Cutting a large cube into cubes of side \(l\) changes its pressure per site
by \(O(1/l)+O(l/L)\), including the uncovered sites and the periodic seam.
Indeed, bound the deleted terms by \eqref{eq:6.4} and retain the single-site traces
on the remainder. Comparing upper and lower limits and sending \(l\) to
infinity proves existence and independence of free or periodic boundary
conditions. The bounds are uniform on compact real parameter sets.
The pressures are convex by the finite-dimensional Gibbs variational
formula, uniformly Lipschitz by \eqref{eq:6.4}, and even in \(h\) by a half turn
about the third axis.

\paragraph{Bell-basis nonnegativity.}
For a matrix \(D\) write
\(D^\pm=D^{(1)}\pm D^{(2)}\) on the two copies, and \(\delta D=D^-\).
This superscript convention for Pauli matrices is separate from the spin
raising and lowering operators \(S^\pm=S^1\pm iS^2\).

Use at each site the ordered Bell basis
\begin{equation}\label{eq:6.7}
 0=\Phi_+,\quad 1=\Phi_-,\quad 2=\Psi_+,\quad 3=\Psi_-,\qquad
 \Phi_\pm=\frac{|00\rangle\pm|11\rangle}{\sqrt2},\quad
 \Psi_\pm=\frac{|01\rangle\pm|10\rangle}{\sqrt2}.
\end{equation}
If \(D_{ab}=|a\rangle\langle b|+|b\rangle\langle a|\), direct application
to these four vectors gives
\begin{equation}\label{eq:6.8}
 \tau^{1,+}=2D_{01},\quad \tau^{1,-}=2D_{23},\quad
 \tau^{2,+}=2D_{02},\quad \tau^{2,-}=-2D_{13}.
\end{equation}
In particular \(\tau^{2,-}\Phi_-=-2\Psi_-\).
Throughout, \(\ge_\mathrm{e}\) denotes entrywise comparison in the stated
basis. Assume \(\beta \ge 0\) and \(h \ge 0\) (or arbitrary nonnegative bond
couplings \(J_{ij}\ge0\) and nonnegative site fields \(h_i\ge0\)). With equal fields on both copies,
\begin{equation}\label{eq:6.9}
 B_\mathrm{d}=B^{(1)}+B^{(2)}
 =\frac\beta8\sum_{\{i,j\}\in E}
  (\tau_i^{1,+}\tau_j^{1,+}+\tau_i^{1,-}\tau_j^{1,-}+\tau_i^{2,+}\tau_j^{2,+}+\tau_i^{2,-}\tau_j^{2,-})
  +\frac h2\sum_i \tau_i^{1,+}\ \ge_\mathrm{e}0 .
\end{equation}
Thus \(e^{sB_\mathrm{d}}\ge_\mathrm{e}0\) for \(s\ge0\).

Here is a version that also permits a gate at the observation time.
For fixed \(J\) put \(Z_J=\operatorname{Tr}(Je^B)\) and
\(a_J(D)=\operatorname{Tr}(DJe^B)/Z_J\), provided \(Z_J\ne0\).
Differentiation in the original order gives
\begin{equation}\label{eq:6.10}
 \partial_h a_J(D)=
 \int_0^1\frac{\operatorname{Tr}_{12}
 [\,\delta D\,(J\otimes J)e^{(1-s)B_\mathrm{d}}
      \delta M\,e^{sB_\mathrm{d}}\,]}{2Z_J^2}\,ds .
\end{equation}
Indeed, with \(P=e^{(1-s)B}\), \(Q=e^{sB}\), half the numerator is
\(\operatorname{Tr}(DJPMQ)\operatorname{Tr}(JPQ)
 -\operatorname{Tr}(DJPQ)\operatorname{Tr}(JPMQ)\).
This identity uses the tensor trace and keeps \(J\) in its given position.
For \(J=I\) the integrand is precisely the truncated kernel.
Now \(\delta M=\frac12\sum_i \tau_i^{1,-}\ge_\mathrm{e}0\), and
\begin{equation}\label{eq:6.11}
 \delta(\tau_i^1\tau_j^1)=\tfrac12(\tau_i^{1,+}\tau_j^{1,-}+\tau_i^{1,-}\tau_j^{1,+})\ge_\mathrm{e}0,\qquad
 \delta(\tau_i^2\tau_j^2)=\tfrac12(\tau_i^{2,+}\tau_j^{2,-}+\tau_i^{2,-}\tau_j^{2,+})\le_\mathrm{e}0.
\end{equation}
Together with \(\delta \tau_i^1\ge_\mathrm{e}0\), these entrywise signs supply the Bell-basis positivity used in \Cref{thm:6.4}. In particular, for \(\beta, h \ge 0\) and distinct sites \(i \ne j\), \(\partial_h \langle S_i^1\rangle \ge 0\), \(\partial_h \langle S_i^1 S_j^1\rangle \ge 0\), and \(\partial_h \langle S_i^2 S_j^2\rangle \le 0\) separately at each imaginary-time separation in the truncated Duhamel kernels. More generally, taking \(J=I\) and replacing \(\delta M\)
in the kernel of \eqref{eq:6.10} by the copy difference of a second spin monomial shows that the truncated Duhamel kernel of two spin monomials, each in a single planar component (\(\tau^1\) or \(\tau^2\)), is nonnegative for like components and nonpositive for unlike components. Indeed, the tensor trace identity gives the two-time expectation less the
product of the expectations, and for a product of \(k\) Pauli matrices of
one type, its copy difference is \(2^{1-k}\) times the sum of all
products of their plus and minus combinations with an odd number of
minus signs (by subtracting the two product expansions).
By \eqref{eq:6.8} every summand for \(\tau^1\) is nonnegative and every summand
for \(\tau^2\) is nonpositive, entry by entry. This establishes those truncated kernel signs, also for arbitrary nonnegative bond strengths and nonnegative fields.

\paragraph{Schatten--H\"older trace bound and critical zero-field spectral density.}
For any self-adjoint matrix $D$, numbers $s_0,\dots,s_m \ge 0$ with $\sum_{i=0}^m s_i = 1$, and matrices $T_1,\dots,T_m$, the Schatten--H\"older inequality with exponents $1/s_i$ on $e^{s_i D}$ and $\infty$ on $T_j$ gives
\begin{equation}\label{eq:6.60}
 \left|\operatorname{Tr}\bigl(e^{s_0 D} T_1 e^{s_1 D}\cdots T_m e^{s_m D}\bigr)\right|
 \le \operatorname{Tr}(e^D)\prod_{j=1}^m \|T_j\|.
\end{equation}
Furthermore, at $S = \tfrac12$, let $\omega(k) = 2\sum_{\alpha=1}^d (1 - \cos k_\alpha)$ be the nearest-neighbor lattice dispersion and let $G_L(x) = \langle S_0^+ S_x^- \rangle_{\Lambda_L, \beta_c, 0} = 2\langle S_0^1 S_x^1 \rangle_{\Lambda_L, \beta_c, 0} \ge 0$ on even tori $\Lambda_L = (\mathbb{Z}/L\mathbb{Z})^d$ ($d \ge 3$), with discrete spectral measure $\mu_L = |\Lambda_L|^{-1}\sum_k \widehat{G}_L(k)\delta_k$. By \Cref{thm:5.1}, $m_+(\beta_c) = 0$, so \eqref{eq:5.34} yields $\mu_L(\{0\}) = 2\langle (M_X/|\Lambda_L|)^2\rangle_{\Lambda_L,\beta_c,0} \to 0$ as $L \to \infty$. For $k \ne 0$, the quantum infrared bound (\Cref{lem:5.5}) and Falk--Bruch estimates~\eqref{eq:5.46} and~\eqref{eq:5.48} give
\begin{equation}\label{eq:6.35}
 0 \le \widehat{G}_L(k) \le \frac{2}{\beta_c \omega(k)} + \frac{\beta_c d}{6} \qquad (k \ne 0),
\end{equation}
and shell counting on $0 < |k| \le \delta$ gives $\limsup_{L\to\infty} \mu_L(\{|k| \le \delta\}) \le C_d \delta^{d-2}$ ($d \ge 3$). Any weak subsequential limit $\mu$ of $\mu_{L_n}$ along a subsequence $L_n \to \infty$ therefore assigns zero mass to $k=0$ and is absolutely continuous with respect to $d\kappa = dk/(2\pi)^d$ with integrable density
\begin{equation}\label{eq:6.37}
 d\mu = f\,d\kappa, \qquad 0 \le f(k) \le C\bigl(1 + \omega(k)^{-1}\bigr), \qquad
 \lim_{n\to\infty} G_{L_n}(x) = \int_{[-\pi,\pi)^d} e^{-ik\cdot x} f(k)\,d\kappa.
\end{equation}

\subsubsection{Translation-invariant equilibrium states}\label{subsec:6.8}

We turn to the state at the transition. Write \(\vartheta_x\) for spatial
translation and \(\alpha_\theta\) for spin rotation about the third axis,
with \(\alpha_\theta(S^\pm)=e^{\pm i\theta}S^\pm\).
A local operator has charge \(q\) if
\(\alpha_\theta(O)=e^{iq\theta}O\) for every \(\theta\).

\begin{theorem}[Uniqueness of the translation-invariant critical KMS state and decay]\label{thm:6.4}
At zero field in dimension
\(d\ge3\),
\begin{equation}\label{eq:6.100}
 |\operatorname{KMS}^\mathrm{ti}_{\beta_c}|=1 .
\end{equation}
The unique translation-invariant state \(\omega_c\) in this set has
zero expectation on every operator of nonzero charge, and
\begin{equation}\label{eq:6.101}
 \lim_{|x|\to\infty}
 \omega_c(S_0^1S_x^1+S_0^2S_x^2)=0 .
\end{equation}

\end{theorem}

\paragraph{Proof of \Cref{thm:6.4}.}
\emph{Proof strategy.} We first establish self-containedly the equivalence between translation-invariant KMS states and variational equilibrium states, together with a local positivity lemma propagating vanishing expectations along accessible Bell-basis transitions in the doubled system $\rho \otimes \omega$. Feeding critical continuity (\Cref{thm:5.1}), pair energy bounds (\Cref{thm:5.16}), and positive-field convergence (\Cref{prop:5.18}) into the Bell-basis comparison locks all parity-even expectations of $\omega$ to the reference limit $\rho$, forces all nonzero $U(1)$-charge and parity-odd expectations to vanish, and yields decay via the critical infrared spectral density.

We give the equilibrium facts used in the proof, in the
finite-range setting needed here. This also specifies which properties
pass to spatially ergodic components. For the general operator-algebraic
framework see \cite{BR97}.

The algebra is the norm completion of the union of the finite tensor
matrix algebras under inclusion by tensoring with identities. A state
is a normalized positive linear functional. We use local convergence of
states, equivalently weak star convergence, since their norms are one.
A translation-invariant finite-range self-adjoint action consists of
translates of finitely many local terms. Write \(K_D=\sum_{X\subset D}K_X\)
for its free restriction, and \(k\) for an action density, obtained for
example by assigning \(K_X/|X|\) to every site in \(X\) and collecting
the terms at zero. Thus for translation-invariant \(\nu\),
\(\nu(K_D)/|D|\to\nu(k)\) along cubes.
Temperature is absorbed into the action, so the Hamiltonian generating
the rescaled dynamics is \(-K\).

Let \(S(\rho)=-\operatorname{Tr}\rho\log\rho\) for a density matrix.
For a translation-invariant state put
\begin{equation}\label{eq:6.102}
 s(\nu)=\lim_{l\to\infty}|D_l|^{-1}S(\nu_{D_l}),\qquad
 D_l=\{1,\ldots,l\}^d,\qquad
 p_K=\lim_{l\to\infty}|D_l|^{-1}\log\operatorname{Tr}e^{K_{D_l}} .
\end{equation}
The second limit follows by \eqref{eq:6.4}. For the first, entropy subadditivity
and tiling show that the limit is the infimum over \(l\).
The remainder has entropy at most its volume times the log of the
single-site dimension. In particular \(s\) is upper semicontinuous.
For clarity, nonnegativity of
\(\operatorname{Tr}\rho(\log\rho-\log\sigma)\) follows by Jensen for
\(\log\) in an eigenbasis of \(\rho\) and the scalar relative entropy
inequality, with the usual infinite value for incompatible supports.
Taking \(\sigma\) to be the product of the marginals gives subadditivity.
Taking \(\sigma=e^D/\operatorname{Tr}e^D\) gives the Gibbs formula
\begin{equation}\label{eq:6.103}
 \log\operatorname{Tr}e^D
 =\max_\rho\{S(\rho)+\operatorname{Tr}\rho D\}.
\end{equation}
It follows that \(s(\nu)+\nu(k)\le p_K\).
We call an invariant state attaining equality an equilibrium state.

\paragraph{The KMS condition and the variational equality.}
Write \(\sigma_t\) for the norm limit on local observables of conjugation
by \(e^{-itK_D}\) as the boundaries recede. Here and below the same
limit holds for periodic cubes and for convergent coefficients on a
fixed finite list of interaction shapes. To verify this, in the nested
commutator expansion from a support of size \(m\), a new term must meet
the current support, whose size after \(j\) steps is at most \(m+jr\),
where \(r\) bounds each interaction size. The sum of norms at order \(n\)
before division by \(n!\) is bounded by
\begin{equation}\label{eq:6.104}
 \|O\| C^n\prod_{j=0}^{n-1}(m+jr),
\end{equation}
with \(C\) twice a uniform bound on the sum of interaction norms at a
site. Each fixed order is local and converges. This proves norm convergence
on a small time interval of radius independent of \(m\).
Iteration on real intervals, using isometry and local approximation of
the limiting images, gives the group for all real \(t\) and convergence
uniform on compact intervals. In particular the derivative at zero on
local \(O\) is \(i[-K,O]\), a finite commutator sum.

The KMS condition in these units requires, for \(A,B\), a bounded
continuous function on \(0\le\Im z\le1\), holomorphic inside, with
lower and upper boundary values
\begin{equation}\label{eq:6.105}
 \nu(A\sigma_t(B)),\qquad \nu(\sigma_t(B)A),
\end{equation}
respectively. It suffices to test local operators by norm approximation
and the strip maximum principle. For \(K=\beta A_\mathrm{int}\) with
\(A_\mathrm{int}\) the exchange sum \eqref{eq:6.1}, rescaling time gives the usual
inverse temperature \(\beta\).

Finite Gibbs states satisfy \eqref{eq:6.105} by cyclicity. Their local limits
for convergent interactions satisfy it as well. Indeed the boundary
functions converge uniformly on compact time intervals by \eqref{eq:6.104},
and their strip functions are uniformly bounded by \(\|A\|\|B\|\).
For fixed \(\epsilon>0\) multiply the difference of two strip functions
by \(e^{-\epsilon z^2}\). For \(z=t+iy,\ 0\le y\le1\),
\(|e^{-\epsilon z^2}|=e^{\epsilon(y^2-t^2)}\le e^\epsilon e^{-\epsilon t^2}\).
The weighted difference is bounded throughout the closed strip by
\(2\|A\|\|B\|e^\epsilon e^{-\epsilon t^2}\). Its horizontal boundary
values tend uniformly to zero by compact convergence and this tail bound.
The maximum principle on expanding rectangles gives uniform convergence
of the weighted differences to zero. Removing the weight gives convergence
on compact subsets of the closed strip with both values in \eqref{eq:6.105}.
The same argument applies to local limits of KMS states for fixed dynamics.

We verify the converse relations with equilibrium. A KMS state is
time invariant, since \(A=I\) in \eqref{eq:6.105} gives matching boundaries,
hence a bounded entire continuation by periodic extension.
For local \(C\), let \(F(t)=\nu(C^*\sigma_t(C))\).
Invariance makes this a continuous positive definite function, with
spectral representation \(F(t)=\int e^{it\lambda}\,d\zeta(\lambda)\)
by the spectral theorem for the implementing unitary group.
Explicitly the group takes the vector of \(D\) to that of \(\sigma_t(D)\)
in the completion for the inner product \(\nu(D^*E)\) modulo null vectors.
The vector of \(C\) is differentiable by \eqref{eq:6.104}, so the first moment
exists and equals \(\nu(C^*[-K,C])\).
The mass is \(a=\nu(C^*C)\), and
\begin{equation}\label{eq:6.106}
 \int e^{-\lambda}\,d\zeta(\lambda)=b=\nu(CC^*) .
\end{equation}
Indeed, integrate the strip function \(F(z)\) against
\((4\pi\epsilon)^{-1/2}\exp(-(z-i)^2/(4\epsilon))\) on the real line.
Shifting the contour to height one gives a Gaussian average of the
upper boundary tending to \(b\). Fourier transformation on the lower
boundary gives \(\int e^{-\lambda-\epsilon\lambda^2}d\zeta\), and
monotone convergence proves \eqref{eq:6.106}.
In particular \(a=0\) implies \(b=0\), so each local density matrix is
faithful. Otherwise a matrix unit from a null eigenvector to one of
positive weight would contradict this implication.
Jensen's inequality now gives, for \(C\ne0\),
\begin{equation}\label{eq:6.107}
 \nu(C^*[-K,C])\ge a\log(a/b).
\end{equation}

For a cube \(D\) let \(\rho=\nu_D\) have eigenvectors \(v_j\) and
weights \(q_j\). Let \(\sigma=e^{K_D}/\operatorname{Tr}e^{K_D}\)
have eigenvectors \(u_i\) and weights \(s_i\).
Apply \eqref{eq:6.107} to \(C_{ij}=|u_i\rangle\langle v_j|\), multiply by
\(s_i\) and sum over \(i,j\). The right side is
\begin{equation}\label{eq:6.108}
 -S(\rho)-\sum_i s_i\log\langle u_i,\rho u_i\rangle
 \ \ge\ -S(\rho)+S(\sigma)
\end{equation}
by scalar relative entropy. On the left the internal action contributes
\(-\operatorname{Tr}\sigma K_D+\operatorname{Tr}\rho K_D\).
Exterior terms commute with all \(C_{ij}\).
The sum \(V\) of boundary terms contributes at most \(2\|V\|\) in
absolute value, since \(T\mapsto\sum_{ij}s_i C_{ij}^*T C_{ij}\) is
positive and unital. Thus
\begin{equation}\label{eq:6.109}
 \log\operatorname{Tr}e^{K_D}
 \le S(\rho)+\nu(K_D)+2\|V\| .
\end{equation}
The boundary cost is \(o(|D|)\). A translation-invariant KMS state
therefore attains the variational equality.

Conversely, let \(\nu\) attain equality. Take a finite list of local
self-adjoint operators \(O_j\), and add all translates of
\(\sum_j u_j O_j\) to the action, with real vector \(u\).
Write \(p_L(u)\) for the resulting periodic pressure and
\(b_j=\nu(O_j)\). The limit satisfies \(p(u)\ge p(0)+b\cdot u\)
by \eqref{eq:6.103}. Minimize
\begin{equation}\label{eq:6.110}
 p_L(u)-b\cdot u+\tfrac12|u|^2 .
\end{equation}
The minimizers stay bounded by the uniform Lipschitz bound.
Local uniform convergence and the strict quadratic penalty imply
\(u_L\to0\), since the limiting minimum is uniquely at zero.
At the minimizer the periodic expectations of \(O_j\) are
\(b_j-(u_L)_j\). A local limit is a translation-invariant KMS state of
the original interaction by \eqref{eq:6.104}-\eqref{eq:6.105}, agreeing with \(\nu\)
on the list. Exhaust a countable dense set by such lists and take a
limit. The strip argument for the fixed dynamics gives the KMS
condition for \(\nu\). This proves the equivalence and also existence
by periodic limits.

\paragraph{Spatial decomposition.} The mean entropy is affine on
translation-invariant states. Indeed, for a finite mixture
\(\rho=\sum_i t_i\rho_i\), its entropy exceeds the mean entropy
of the summands by
\(\sum_i t_i\operatorname{Tr}\rho_i(\log\rho_i-\log\rho)\),
between zero and \(-\sum_i t_i\log t_i\).
The upper bound follows from \(\rho\ge t_i\rho_i\) and monotonicity
of the logarithm, obtained by integrating the resolvent order
\((D+sI)^{-1}\) for \(s>0\), with a regularization for null spaces.
Division by volume proves affinity.

In the compact metrizable convex set of invariant states, take a
representation \(\nu=\int\nu_\xi\,d\pi(\xi)\) by extreme invariant
states. One elementary construction is to maximize the average of a
continuous strictly convex function over probabilities with barycenter
\(\nu\). Such a function is a summable positive combination of squares
of evaluations on a countable separating family of self-adjoint
contractions. The nonextreme points form the union over integers \(j\)
of the compact sets of midpoints of two states at distance at least
\(1/j\). If one such set has positive mass, lift the restriction of
the measure to the compact set of corresponding pairs and replace each
midpoint by the two endpoints with equal weights. The lift exists by
approximating the restriction by finite atomic measures, lifting each
atom and taking a weak limit. The replacement strictly increases the
average, a contradiction.

For this representation \(s(\nu)=\int s(\nu_\xi)\,d\pi\).
The lower bound follows by finite-volume concavity and bounded convergence.
For the upper bound partition the state space into finitely many Borel
cells of vanishing mesh, and use finite affinity on their barycenters.
Use a metric given by a summable weighted sum of absolute differences of
the separating evaluations. Cell barycenters then approach each point
in the cell. Upper semicontinuity and boundedness give the upper bound
by reverse Fatou. Consequently if \(\nu\) is equilibrium,
\begin{equation}\label{eq:6.111}
 p_K=\int\big[s(\nu_\xi)+\nu_\xi(k)\big]\,d\pi(\xi).
\end{equation}
Every integrand is at most \(p_K\). Almost every component is therefore
equilibrium, hence KMS and locally faithful.

We shall use the spatial mean property of an extreme invariant state
\(\eta\). For local \(O\), put
\(\overline O_R=|B_R|^{-1}\sum_{x\in B_R}\vartheta_x O\). Then
\begin{equation}\label{eq:6.112}
 \eta\big((\overline O_R-\eta(O)I)^*
           (\overline O_R-\eta(O)I)\big)\longrightarrow0 .
\end{equation}
Indeed, in the Hilbert space of \(\eta\) write \(\Omega\) for the vector
of the identity and represent the algebra by left multiplication.
The vectors \(\overline O_R\Omega\) converge by the mean ergodic theorem
for the commuting translations. For \(0\le O\le I\), any weak operator
limit along a subsequence of the averages is an invariant positive
contraction \(T\) commuting with the local algebra. Translation changes
an average by a boundary fraction and only finitely many translates
overlap any fixed support. The invariant functional
\(D\mapsto\langle\Omega,T D\Omega\rangle\) is positive and dominated
by \(\eta\). Extremality makes it \(\eta(O)\eta\), by decomposing \(\eta\)
into this functional and its complement. Cyclicity gives
\(T\Omega=\eta(O)\Omega\), identifying the vector limit.
Linear combinations give \eqref{eq:6.112} for every local operator.

\subsubsection{Positivity and propagation of zeros in equilibrium states}\label{subsec:6.9}

We need entrywise information about an arbitrary invariant equilibrium
state. For a periodic Gibbs matrix such information can follow directly
from an exponential series. To obtain it for all equilibrium states we
compare pressures after a perturbation on separated blocks.

\paragraph{Local positivity lemma.} Consider a finite-range translation-invariant
action on finite-dimensional site spaces in a fixed product basis.
Assume that every local term is real symmetric and entrywise nonnegative,
allowing scalar shifts. In a finite set \(D\) join two configurations
when the corresponding entry of \(K_D\) is positive. We call the matrix
unit \(E_{ab}=|a\rangle\langle b|\) accessible if \(a,b\) belong to
the same connected component, including \(a=b\).
For any translation-invariant equilibrium state \(\nu\),
\begin{equation}\label{eq:6.113}
 \nu(E_{ab})\in[0,\infty)\quad\text{for every accessible }E_{ab}.
\end{equation}

Consider also a family \(K(h)=K(0)+hK_1\) with both sets of terms as
above. Let \(\nu_h\) be invariant equilibrium states with a local limit
\(\nu_0\) along a sequence \(h\downarrow0\).
Suppose \(B,C\) are real symmetric entrywise nonnegative matrices on
\(D\), supported on accessible entries for \(h>0\).
Suppose that for every \(C_{ij}>0\) there are \(a,b\) with \(B_{ab}>0\)
and zero-field paths \(i\leadsto a,\ b\leadsto j\) inside \(D\).
Then
\begin{equation}\label{eq:6.114}
 \nu_0(B)=0\quad\Longrightarrow\quad\nu_0(C)=0 .
\end{equation}
In this assertion \(B\) itself may connect two different components at
zero field.

\begin{proof}[Proof of the lemma]
\emph{Proof strategy.} Adding local perturbations $t F_\gamma$ on a sparse periodic sublattice of separated copies of $D$ lets us compare the perturbed partition function against the Gibbs variational lower bound of $\nu_h$, yielding $t\nu_h(F) \le C_D a_t$ via \eqref{eq:6.60}. Testing the Duhamel first variation $L_s(F)$ against negative accessible matrix units establishes real nonnegativity \eqref{eq:6.113}, while routing $C$-transitions through zero-field paths and a single $B$-step yields $L_s(B) \ge_{\mathrm{e}} 2c L_s(C)$ and hence \eqref{eq:6.114}.

First absorb translation-covariant scalar shifts
\(K_X\mapsto K_X+c_XI\) making the local terms entrywise nonnegative.
For the family shift \(K(0)\) and \(K_1\) separately, with
\(c_X(h)=c_X^{(0)}+hc_X^{(1)}\). At each fixed parameter this adds
\(\sum_{X\subseteq\Lambda}c_X\) to the finite-volume log partition
function, leaving normalized Gibbs states and dynamics unchanged.
It shifts the pressure \(p_K\) and the mean action density \(\nu(k)\)
by the same constant \(\sum_{X\ni0}c_X/|X|\), so the equilibrium
states are unchanged. Off-diagonal entries and hence accessibility
are unchanged as well. We use the shifted terms throughout.

We first describe the finite-volume comparison
used for both assertions. In a large free cube \(\Lambda\) take the
translates \(D_\gamma\) of \(D\) by a sufficiently sparse periodic
sublattice, keeping those fully contained in the cube.
Their separation exceeds the range of the interaction.
Let \(N_D\) be their number, so \(N_D/|\Lambda|\to r_D>0\).
Add \(tF_\gamma\) to each chosen block, where \(F\) is a fixed
self-adjoint local matrix and \(t>0\).
At fixed \(h\) abbreviate \(K=K_D(h)\), and let \(\mathbf J\) be the
all-ones matrix on this block. Assume we have an estimate
\begin{equation}\label{eq:6.115}
 |e^{s(K+tF)}|_\mathrm{e}\le_\mathrm{e} e^{sK}+a_t\mathbf J
       \le_\mathrm{e}e^{sK}T,\qquad
 T=I+a_t\mathbf J,\quad 0\le s\le1,\quad a_t\ge0 ,
\end{equation}
where absolute values are entrywise. The second inequality follows
from \(e^{sK}\ge_\mathrm{e}I\).

Split the unperturbed cube action into
\(K_\Lambda=K_\mathrm{int}+\sum_b V_b\).
The \(V_b\) are the terms crossing a selected block boundary, and each
meets a unique selected block \(D_{\gamma(b)}\). The remaining action
acts independently within the blocks and on their complement.
Write \(T_\gamma\) for \(T\) on \(D_\gamma\), and define
\begin{equation}\label{eq:6.116}
 P=\prod_\gamma T_\gamma,\qquad
 R=\sum_b (T_{\gamma(b)}-I)V_b .
\end{equation}
We claim that the perturbed partition function satisfies
\begin{equation}\label{eq:6.117}
 Z_{\Lambda,t}\le \operatorname{Tr}(e^{K_\Lambda+R}P).
\end{equation}
Expand the crossing terms in ordered times, with the time cut at zero.
In a given block combine all consecutive free evolutions across events
which do not touch that block, since they commute with its evolution.
The block intervals are now delimited only by its own crossing events
and the time cut. Take absolute values of matrix elements after these
combinations. All crossing matrices and the unperturbed evolution of
the complement are nonnegative. Apply \eqref{eq:6.115} to each block interval.
With time increasing from right to left the inserted \(T_\gamma\) lies
at the start of the interval. The initial factors give \(P\), and
at every crossing the event \(V_b\) becomes \(T_{\gamma(b)}V_b\).
Recombining the ordered expansion gives exactly \eqref{eq:6.117}.
In particular a block with no crossing event contributes just one
initial factor.

The correction \(R\) need not be self-adjoint. Expand it once more
in the unperturbed evolution. The trace of each integrand with \(j\)
insertions has absolute value at most
\(Z_{\Lambda,0}\|R\|^j\|P\|\) by \eqref{eq:6.60}, including \(P\) at the cut.
The simplex factor \(1/j!\) gives
\begin{equation}\label{eq:6.118}
 Z_{\Lambda,t}\le Z_{\Lambda,0}\|P\|e^{\|R\|},\qquad
 \log\|P\|+\|R\|\le C_D N_D a_t .
\end{equation}
Indeed there are boundedly many crossing terms per block, with uniformly
bounded norms for \(0\le h\le h_0\), and
\(\log\|T\|\le a_t\|\mathbf J\|\).

For the other direction, insert the restriction of the original
equilibrium state in \eqref{eq:6.103}. Translation invariance gives
\begin{equation}\label{eq:6.119}
 \log Z_{\Lambda,t}\ge
 S((\nu_h)_\Lambda)+\nu_h(K_\Lambda)+N_D t\nu_h(F).
\end{equation}
The first two terms together equal \(\log Z_{\Lambda,0}+o(|\Lambda|)\).
Divide by \(N_D\) and take the thermodynamic limit at fixed parameters.
Using \eqref{eq:6.118}, we obtain the comparison
\begin{equation}\label{eq:6.120}
 t\nu_h(F)\le C_D a_t .
\end{equation}
This argument only requires equality in the unperturbed variational
principle.

\paragraph{First variation on a block.} Put
\begin{equation}\label{eq:6.121}
 L_s(Q)=\int_0^s e^{(s-u)K}Qe^{uK}\,du
       =\sum_{m,n\ge0}\frac{s^{m+n+1}}{(m+n+1)!}K^mQK^n .
\end{equation}
For bounded \(K,F\) and \(0<t\le1\) the ordered exponential series
gives the unperturbed Taylor-Duhamel expansion
\begin{equation}\label{eq:6.122}
 e^{s(K+tF)}=e^{sK}+tL_s(F)+R_s(t),\qquad
 \|R_s(t)\|\le C t^2s^2,\qquad 0\le s\le1 .
\end{equation}
For example, sum the terms with at least two insertions using
\(e^{s\|K\|}(ts\|F\|)^j/j!\).
Only unperturbed exponentials occur in the first variation.

To prove \eqref{eq:6.113}, fix the action and an accessible unit.
The exponential \(e^{sK}\) is strictly positive within each connected
component at every \(s>0\), by following a path in its series.
It vanishes between components. Take \(F=-(E_{ab}+E_{ba})\).
For fixed \(\epsilon>0\), compactness on \([\epsilon,1]\) gives
strict positive lower bounds within each component. Hence for sufficiently
small \(t\) the real perturbed entries there remain positive throughout
this interval. Between components they remain zero.
Since \(L_s(F)\le_\mathrm{e}0\), \eqref{eq:6.122} bounds the entrywise absolute
values by \(e^{sK}+Ct^2\mathbf J\) there. For \(0\le s<\epsilon\)
the norm of the change is at most \(Ct\epsilon\).
Thus \eqref{eq:6.120} gives \(-2\Re\nu(E_{ab})\le C(\epsilon+t)\).
Send \(t\) and then \(\epsilon\) to zero.

For the imaginary part use the two self-adjoint perturbations
\(F=\pm i(E_{ab}-E_{ba})\). Their first variations are purely imaginary.
On \([\epsilon,1]\) the modulus of each positive unperturbed entry changes
by at most \(C_\epsilon t^2\), by \eqref{eq:6.122} and its positive lower bound.
Zero entries between components remain zero.
On the short interval use again \(Ct\epsilon\).
The two signs in \eqref{eq:6.120}, followed by the same limits, prove
\(\Im\nu(E_{ab})=0\). This proves \eqref{eq:6.113}.

\paragraph{Uniform comparison of two insertions.} Now take the family of the
second assertion. For each \(0<\delta<1\) there exists
\(0<c=c(\delta)\le1\) such that
\begin{equation}\label{eq:6.123}
 L_s(B)\ge_\mathrm{e}2c L_s(C)
 \qquad(\delta\le s\le1,\ 0<h\le h_0).
\end{equation}
Indeed the expansion \eqref{eq:6.121} for a nonnegative insertion has nonnegative
coefficients in \(h\). The lowest degree of a nonzero entry is the
minimum number of \(K_1\) steps in a contributing path passing through
one insertion. Replace its \(C\) step by a zero-field path, one \(B\)
step and a zero-field path as in the hypothesis. This uses no additional
\(K_1\) step. Hence the lowest degree for \(B\) is at most that for
\(C\). A single minimal path gives a positive lower bound for the
leading coefficient on \([\delta,1]\), and after removal of the leading
power the other series is bounded on the compact parameter rectangle.
Taking the minimum over the finitely many relevant pairs proves \eqref{eq:6.123}.

Set \(F=-B+cC\), and fix \(0<\epsilon<\delta\) and \(h>0\).
Accessibility gives the same preservation of the components as above.
For sufficiently small \(t\) the matrix \(e^{s(K+tF)}\) is entrywise
nonnegative for every \(s\in[\epsilon,1]\).
For \(s\ge\delta\), \(L_s(F)\le_\mathrm{e}0\) by \eqref{eq:6.123}.
For \(\epsilon\le s<\delta\), the unperturbed integrand in \eqref{eq:6.121}
allows the estimate
\begin{equation}\label{eq:6.124}
 L_s(F)\le_\mathrm{e}c L_s(C)\le_\mathrm{e}C_0 c\delta\,\mathbf J .
\end{equation}
For \(s<\epsilon\) use the norm bound \(C_0t\epsilon\) on the change.
Together with \eqref{eq:6.122} these give \eqref{eq:6.115} with
\begin{equation}\label{eq:6.125}
 a_t=C_0t(\epsilon+c\delta)+C_1t^2 .
\end{equation}
No sign assumption on a perturbed subinterval of arbitrarily small length
enters \eqref{eq:6.124}. The constants in \eqref{eq:6.125} are uniform for
\(0<h\le h_0,\ c\le1\). The threshold for \(t\) may depend on \(h\)
and \(\epsilon\).

Use \eqref{eq:6.120}, divide by \(t\), and take \(t\downarrow0\), then
\(\epsilon\downarrow0\), then the given sequence \(h\downarrow0\).
The result is
\begin{equation}\label{eq:6.126}
 -\nu_0(B)+c(\delta)\nu_0(C)\le C_2 c(\delta)\delta .
\end{equation}
If \(\nu_0(B)=0\), divide by \(c(\delta)>0\) before letting
\(\delta\downarrow0\). By \eqref{eq:6.113} at positive field and passage to the
limit, \(\nu_0(C)\ge0\). This proves \eqref{eq:6.114} and the lemma.
\end{proof}

\subsubsection{The critical state}\label{subsec:6.10}

\paragraph{Comparison with a positive-field limit.} Let \(\omega\) be any
translation-invariant critical KMS state. By the equilibrium characterization above it is an
equilibrium state. Its variational inequality gives
\begin{equation}\label{eq:6.127}
 p(\beta_c,h)\ge p(\beta_c,0)+h\omega(S_0^1).
\end{equation}
Evenness and \Cref{thm:5.1} imply \(\omega(S_0^1)=0\).
Rotating the field gives the same conclusion for \(S_0^2\).
Similarly \Cref{thm:5.16} gives
\begin{equation}\label{eq:6.128}
 \sum_{j=1}^d\omega(U_{0,e_j})=\partial_\beta p(\beta_c,0).
\end{equation}
This last identity specifies a sum over bond directions.
For individual correlations we shall use a comparison on two copies.

At each positive \(h\) choose a thermodynamic limit \(\rho_h\) of
periodic Gibbs states at \(\beta_c\). Along a sequence \(h\downarrow0\)
let \(\rho_h\to\rho\). By the equilibrium characterization above these states are equilibrium for
their respective interactions, in particular \(\rho\) is critical.
Consider
\begin{equation}\label{eq:6.129}
 \nu_h=\rho_h\otimes\omega,\qquad \nu=\rho\otimes\omega .
\end{equation}
These are equilibrium states of the independent double systems.
Indeed, the finite traces factor, and both the entropy on each finite
set and the action expectation add for a product of the two states.
The variational equality is therefore attained. A sitewise change to
the Bell basis preserves this equality.

With field only on the first copy the action in that basis is
\begin{equation}\label{eq:6.130}
 K(h)=\frac{\beta_c}8\sum_{\{i,j\}}
 (\tau_i^{1,+}\tau_j^{1,+}+\tau_i^{1,-}\tau_j^{1,-}+\tau_i^{2,+}\tau_j^{2,+}+\tau_i^{2,-}\tau_j^{2,-})
 +\frac h4\sum_i(\tau_i^{1,+}+\tau_i^{1,-}).
\end{equation}
Its bond terms and field coefficients are entrywise nonnegative by
\eqref{eq:6.8}. We refer to the four Bell labels as colors in the following
finite configuration argument. The adjacency graph of the colors is
the square
\begin{equation}\label{eq:6.131}
 0\ \text{--}\ 1\ \text{--}\ 3\ \text{--}\ 2\ \text{--}\ 0 .
\end{equation}
At zero field a bond can change two equal colors to an equal pair
of any adjacent color, or exchange two adjacent colors. These are all
its moves, since each summand on a bond is a positive multiple of
\(D_{ab}\otimes D_{ab}\) for an edge of the square.

At \(h>0\) one may also change \(0\leftrightarrow1\) or
\(2\leftrightarrow3\) at a single site. On every finite connected
region the components are exactly the two classes given by
\begin{equation}\label{eq:6.132}
 \chi(a)=\#\{i:a_i\in\{2,3\}\}\pmod2 .
\end{equation}
Indeed, encode \(0,1,2,3\) by \(00,01,10,11\).
The field permits arbitrary changes of the low bit. Set the low bits
on a bond equal and use its \(\tau^2\) term to toggle both high bits.
Even high-bit changes are generated by such moves, by pairing the
desired sites and adding the bond changes along paths between partners.
Finally set the low bits as required. Every move preserves \eqref{eq:6.132}.
Consequently by \eqref{eq:6.113} and \(h\downarrow0\),
\begin{equation}\label{eq:6.133}
 \nu(E_{ab})\ge0\ \text{and is real whenever}\ \chi(a)=\chi(b).
\end{equation}
For disconnected supports enlarge to a connected region and expand the
additional identity in diagonal units. This convention will also be
used for operators on fewer sites than their surrounding box.

The vanishing first moments imply
\begin{equation}\label{eq:6.134}
 \nu(\tau_i^{1,-})=\rho(\tau_i^1)-\omega(\tau_i^1)=0 .
\end{equation}
For distinct \(i,j\) the matrices
\(B_{ij}=\delta(\tau_i^1\tau_j^1)\) and \(C_{ij}=-\delta(\tau_i^2\tau_j^2)\)
are entrywise nonnegative by \eqref{eq:6.11}, and preserve \eqref{eq:6.132}.
Thus \eqref{eq:6.133} yields
\begin{equation}\label{eq:6.135}
 \omega(\tau_i^1\tau_j^1)\le\rho(\tau_i^1\tau_j^1),\qquad
 \omega(\tau_i^2\tau_j^2)\ge\rho(\tau_i^2\tau_j^2).
\end{equation}
By \Cref{thm:5.16} and \Cref{prop:5.18},
\(0\le\rho_h(\tau_i^1\tau_j^1-\tau_i^2\tau_j^2)\le4m(\beta_c,h)^2\).
\Cref{thm:5.1} makes the right side tend to zero.
Hence the two reference values in \eqref{eq:6.135} coincide.
Apply \eqref{eq:6.135} again to the state obtained by rotating \(\omega\)
through \(\pi/2\) about the third axis. This is another invariant
critical KMS state, and the rotation interchanges the two products.
We conclude that for every such pair
\begin{equation}\label{eq:6.136}
 \omega(\tau_i^1\tau_j^1)=\omega(\tau_i^2\tau_j^2)=\rho(\tau_i^1\tau_j^1)=\rho(\tau_i^2\tau_j^2),
 \qquad \nu(B_{ij})=0 .
\end{equation}

\paragraph{The two parity differences.} The swap of the copies has eigenvalues
\(1,1,1,-1\) on the four Bell vectors in order. For a word \(a\)
of colors let \(p(a)\in\mathbb F_2^4\) be the vector of the four
multiplicities modulo two. Put \(\Delta=p(a)+p(b)\).
A matrix unit \(E_{ab}\) is odd under conjugation by the swap if and
only if \(\Delta_3=1\). Preservation of \(\chi\) says
\(\Delta_2+\Delta_3=0\), and \(\sum_i\Delta_i=0\) since both words
have the same length. Thus the possible differences are exactly
\begin{equation}\label{eq:6.137}
 \Delta=(0,0,1,1)\quad\text{or}\quad(1,1,1,1).
\end{equation}
The first occurs in \(\tau_i^{1,-}\) at the entry from \(3\) to \(2\).
The second occurs in \(B_{ij}\) at the entry from \((1,3)\) to
\((0,2)\), by \eqref{eq:6.11}. Both matrices are entrywise nonnegative and
supported on \(\chi\)-preserving entries. By \eqref{eq:6.133}, \eqref{eq:6.134} and
\eqref{eq:6.136}, every such nonzero entry, tensored with any fixed diagonal
matrix unit on any finite collection of other sites, gives a matrix
unit of zero expectation. Indeed expand all those identities and sum
nonnegative terms.

\paragraph{Rearrangements at zero field.} We show how to use \eqref{eq:6.114} to
transfer these zeros. In a finite connected working box suppose an
extra nearest-neighbor edge outside the box carries two equal colors.
Its endpoints will be kept available as an auxiliary pair.
A pair of equal colors can be changed to any other equal pair by
following the square \eqref{eq:6.131}. The pair can also be moved between
consecutive edges of a lattice path. Given \(c,c,a\) on the three
sites, recolor the first pair to \(b,b\) with \(b\) adjacent to \(a\)
in \eqref{eq:6.131}. Two allowed exchanges give
\begin{equation}\label{eq:6.138}
 (c,c,a)\longrightarrow(b,b,a)
 \longrightarrow(b,a,b)\longrightarrow(a,b,b).
\end{equation}
The first arrow may stand for several recolorings.

Every transposition on a lattice edge of the working box can now be
performed while restoring the auxiliary pair and all other sites.
For distinct colors adjacent in \eqref{eq:6.131} the direct exchange suffices.
For opposite colors \(a,b\) take a common neighbor \(c\) on the square
of colors. Choose a unit lattice square containing the desired edge.
Move the auxiliary pair to the parallel edge of this lattice square
without touching the desired two sites and recolor the pair \(c,c\).
This is possible because deleting the two sites leaves the infinite
lattice connected (for $d \ge 3$, removing any two vertices leaves $\mathbb{Z}^d$ connected). In the remaining graph
one can join the auxiliary and parallel edges by a finite chain of
edges sharing consecutive endpoints. Formula \eqref{eq:6.138} applies to each
successive pair of distinct edges. The four exchanges on the square are
\begin{equation}\label{eq:6.139}
 \begin{pmatrix}a&b\\c&c\end{pmatrix}
 \longrightarrow\begin{pmatrix}c&b\\a&c\end{pmatrix}
 \longrightarrow\begin{pmatrix}b&c\\a&c\end{pmatrix}
 \longrightarrow\begin{pmatrix}b&c\\c&a\end{pmatrix}
 \longrightarrow\begin{pmatrix}b&a\\c&c\end{pmatrix}.
\end{equation}
Undo the recoloring and transport along the reverse word. All sites
used in transport have the same values just before reversal as at its
end on the outward trip. This verifies restoration.

Edge transpositions on a connected box generate all permutations,
as is seen by successively exchanging along paths and back.
Two words in the box with the same \(p\) can therefore be transformed
one into the other. For each color with surplus, gather two occurrences
on a bond and recolor the pair to a deficit color. The surpluses and
deficits are even, so repetition matches the multiplicities.
A final permutation matches the desired word.
For a fixed working box and auxiliary edge, the transport paths for all
its edge transpositions fit inside a fixed larger connected box.
Their geometry is independent of the intermediate colors. Every site
outside the working box, including the auxiliary edge, is restored at
the end of each transposition.

\paragraph{Matching both words.} Let \(E_{ab}\) be a local matrix unit with
difference \eqref{eq:6.137}. First enlarge its support to a rectangular working
box containing a chosen nearest-neighbor bond \(ij\) and at least four
sites besides that bond. Expand the identity on added sites into a sum
of diagonal units. For each resulting term keep the notation \(a,b\)
for the two enlarged words. The difference \eqref{eq:6.137} is unchanged.
Choose the entry \(E_{uv}\) just specified in \(\tau_i^{1,-}\) or \(B_{ij}\)
according to the difference. Its support is one or two sites.
The vector
\begin{equation}\label{eq:6.140}
 r=p(a)+p(u)=p(b)+p(v)
\end{equation}
is the required \emph{common} parity on the remaining sites.
Its Hamming weight is at most four, and its weight modulo two is the
number of remaining sites modulo two.
Place one copy of each color whose bit is one and fill all leftover
places in equal pairs. The resulting word \(w\) satisfies \(p(w)=r\).
Hence \(a\) and \((u,w)\) have identical parities, and so do
\(b\) and \((v,w)\).

Fix a common exterior diagonal assignment containing an auxiliary equal
pair. Enlarge again to contain the finite transport paths, expanding any
additional identity into diagonal units. In each term the rearrangements
above give zero-field paths from the two target words separately to the
two words of the chosen zero entry with background \(w\), with the entire
exterior assignment restored. Apply \eqref{eq:6.114} on this enlarged region
with \(B\) the latter unit plus its transpose and \(C\) the target unit
plus its transpose, including the specified exterior projections.
Both are accessible at positive field by \eqref{eq:6.132}, and each of the two
entries of \(C\) has the required left and right paths. The expectation
of \(B\) is zero by the diagonal expansion after \eqref{eq:6.137}.
Thus \(\nu(C)=0\). By \eqref{eq:6.133} each individual target unit with this
exterior assignment has zero expectation.

\paragraph{Removing the auxiliary condition.} The product state \(\nu\) is
equilibrium at zero field. By \eqref{eq:6.111} almost every spatially ergodic
component is equilibrium and locally faithful. Fix a direction and
a color \(c\), and let \(P\) project onto \(c,c\) on one edge in that
direction. Every such component \(\eta\) has \(\eta(P)>0\).
By \eqref{eq:6.112} the average of its translates converges in mean square
to \(\eta(P)\). The same holds on omitting the finitely many edges
meeting the working box and keeping only edges inside \(B_R\), since
the omitted fraction tends to zero.

Let \(Q_R\) be the diagonal projection that none of those exterior
edges in \(B_R\) has color pair \(c,c\). The commuting average is zero
on \(Q_R\). Its squared deviation from \(\eta(P)\) therefore dominates
\(\eta(P)^2 Q_R\), giving \(\eta(Q_R)\to0\).
Bounded convergence over components gives \(\nu(Q_R)\to0\).
Decompose \(I-Q_R\) into exterior diagonal assignments. Each contains
a suitable auxiliary edge, so the preceding finite construction gives
\(\nu(E_{ab}(I-Q_R))=0\).
The remaining expectation has absolute value at most
\(\sqrt{\nu(Q_R)}\) by Cauchy-Schwarz.
Summing also the first diagonal enlargement proves
\begin{equation}\label{eq:6.141}
 \nu(E_{ab})=0
 \quad\text{whenever }\chi(a)=\chi(b)
 \text{ and }E_{ab}\text{ is odd under the copy swap}.
\end{equation}

\paragraph{Even observables and charge.} Denote the half turn about \(S^1\)
by \(R_1\), acting locally by conjugation with \(\tau^1\).
The simultaneous half turn on the two copies is implemented at a site
by \(\tau^1\otimes\tau^1=\operatorname{diag}(1,1,-1,-1)\) in the Bell basis.
For any \(R_1\)-even local operator \(O\), the difference
\(O^{(1)}-O^{(2)}\) therefore preserves \(\chi\) and is odd under the
copy swap. These two conjugations are diagonal on the matrix units.
Equation \eqref{eq:6.141} gives
\begin{equation}\label{eq:6.142}
 \omega(O)=\rho(O)\qquad(R_1(O)=O).
\end{equation}
This holds for complex operators as well, and for every invariant
critical KMS state \(\omega\) with the same reference state \(\rho\).

The symmetry \(\alpha_\theta\) preserves the set of these states.
Applying \eqref{eq:6.142} to rotated states proves agreement on the even algebra
of every reflection
\(R(\theta)=\alpha_\theta R_1\alpha_{-\theta}=\alpha_{2\theta}R_1\).
In particular compare with the rotation average \(\bar\rho\) of \(\rho\),
which is again an invariant critical KMS state.
If \(O\) has charge \(q\ne0\), then \(R_1O\) has charge \(-q\), and
\begin{equation}\label{eq:6.143}
 \omega(O)+e^{-2iq\theta}\omega(R_1O)
 =\bar\rho(O+R(\theta)O)=0 .
\end{equation}
Here \(O+R(\theta)O\) is even under \(R(\theta)\).
Integrating in \(\theta\) gives \(\omega(O)=0\) for every nonzero
charge. The assertion extends to the norm completion by applying the
charge projection \(\int e^{-iq\theta}\alpha_\theta(\cdot)\,d\theta/(2\pi)\)
to local approximants.

\paragraph{The entire odd subspace.} Take any \(R_1\)-odd Pauli monomial \(W\)
in the \(\tau^1,\tau^2,\tau^3\) coordinates. No charge condition is imposed on \(W\).
If \(T\) is the set of its \(\tau^2,\tau^3\) factors, then \(|T|\) is odd and
\begin{equation}\label{eq:6.144}
 |W|_\mathrm{e}=\tau_T^2=\prod_{i\in T}\tau_i^2
\end{equation}
in the \(\tau^1\) basis. In this basis each local density matrix of \(\rho\)
is entrywise nonnegative. Indeed the action in the periodic approximants
has nonnegative off-diagonal entries, so its exponential is nonnegative
after factoring out a scalar shift. Partial traces and both local limits
retain this property.

By translation invariance, Cauchy-Schwarz and \eqref{eq:6.142} applied to the
even square,
\begin{equation}\label{eq:6.145}
 \begin{aligned}
 |\omega(W)|^2
 &\le\omega(\overline W_R^*\overline W_R)
   =\rho(\overline W_R^*\overline W_R)\\
 &\le \rho\left[
     \left(\frac1{|B_R|}\sum_{x\in B_R}\vartheta_x \tau_T^2\right)^2\right].
 \end{aligned}
\end{equation}
The last step uses \(|AB|_\mathrm{e}\le_\mathrm{e}|A|_\mathrm{e}|B|_\mathrm{e}\)
and the triangle inequality in the common tensor basis.
This includes all overlapping translates.

Since \(\tau^2=(S^+-S^-)/i\), the charge expansion of \(\tau_T^2\) contains
only odd charges. We have just shown that every invariant critical
KMS state has zero expectation on \(\tau_T^2\).
By \eqref{eq:6.111} this applies to almost every spatially ergodic component
of \(\rho\). Equation \eqref{eq:6.112} in those components and bounded convergence
make the last line of \eqref{eq:6.145} tend to zero.
Thus \(\omega(W)=0\) for every odd Pauli monomial.
Such monomials span the whole \(R_1\)-odd local subspace, since all
Pauli monomials form a basis of eigenvectors for \(R_1\).
Together with \eqref{eq:6.142} and norm density this proves \(\omega=\rho\),
and hence \eqref{eq:6.100}.

\paragraph{Decay.} Every zero-field periodic limit at \(\beta_c\) is the state just identified. By \eqref{eq:6.35} and \eqref{eq:6.37}, its planar spectral measure is absolutely continuous with integrable density bounded by \(C(1+\omega(k)^{-1})\) in \(d \ge 3\). The Riemann--Lebesgue lemma therefore gives \eqref{eq:6.101}, and the two planar components decay separately by rotation symmetry (while the off-diagonal correlations \(\omega_c(S_0^1 S_x^2) = \omega_c(S_0^2 S_x^1) = 0\) vanish identically by \(R_1\)-oddness). The uniqueness assertion concerns
translation-invariant KMS states throughout. \(\square\)

\section*{Acknowledgments}
During the preparation of this work, AI reasoning and coding models (Google Gemini and OpenAI Codex) were used extensively for proof exploration, drafting and revising the LaTeX manuscript, multi-instance mathematical auditing, and writing the auxiliary deterministic Python verification script. The human authors formulated the problem and objectives and have reviewed the statements of the main theorems, the overall proof architecture, the literature comparison, and the outputs of the auxiliary verification script; however, not every line-by-line technical derivation in the full manuscript has yet been independently verified by a human reader. The authors share this manuscript transparently to invite community scrutiny and independent verification.

\end{document}